\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,enumitem}
\usepackage{xcolor,listings}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Multiplicity gaps and degree bounds in Mulmuley and Sohoni's permanent--determinant program},pdfsubject={Geometric complexity theory and representation multiplicities},pdfkeywords={permanent, determinant, multiplicity obstruction, plethysm}}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.2em}}
\renewcommand*\l@subsubsection{\@dottedtocline{3}{4.7em}{4.1em}}
\makeatother
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\GL}{\operatorname{GL}}\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\per}{\operatorname{per}}
\newcommand{\Hess}{\operatorname{Hess}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Det}{\operatorname{Det}}\newcommand{\Perm}{\operatorname{Perm}}
\newcommand{\sk}{\operatorname{sk}}\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Span}{\operatorname{span}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}

\newcommand{\mult}{\operatorname{mult}}

\newtheorem{question}[theorem]{Question}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\diag}{diag}
\title{Multiplicity gaps and degree bounds in Mulmuley and Sohoni's permanent--determinant program\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro mode), refereed by separate instances of it, and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing section for who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it, they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
In Mulmuley and Sohoni's comparison of the full representation
multiplicities in permanent and determinant orbit-closure coordinate
rings, under independent padding from permanent size $m\ge17$ to
determinant size $n>m$, every fixed partition direction with
$4\le r\le2m$ positive parts and first part above the padding bound
has ratio of permanent to determinant multiplicity asymptotic, at
stretch $j$, to a positive constant times
$j^{rm^2-(r-2)n^2-2m+r-1}$. In four rows the eventual positive range is
$n^2\le2m^2-m+1$, and for sizes eight and nine we give an explicit gap.
Any padded gap at a partition $\lambda$ in coefficient degree $d$ requires $md>n$ and
$m^2\lambda_2>n$.
Without padding we construct explicit gaps in every size at least
three. B\"urgisser, Ikenmeyer, and Panova excluded occurrence
obstructions at polynomial padding and left multiplicities open.
These results concern full multiplicities and do not provide
a superpolynomial complexity separation. The mathematics and text were
AI-produced and checked by separate instances of GPT-6 Astra (OpenAI),
ChatGPT Pro mode, on 1 December 2026; Claude Fable~5.2 (Anthropic) at
effort max rewrote the abstract and opening;
no human has checked them.
\end{abstract}
\tableofcontents
\section{Multiplicity comparison and the main results}

Mulmuley and Sohoni proposed to separate the permanent from the determinant by representation theory. One compares, for each partition $\lambda$, the multiplicity of the irreducible representation of highest weight $\lambda$ in the coordinate ring of the orbit closure of the padded permanent of size $m$ with its multiplicity in the coordinate ring of the orbit closure of the determinant of size $n$; a partition for which the first is larger is an obstruction \citep[\S2, p.~4 of the author version, the paragraph preceding Definition~2.2]{MS2}. Their programme looked first for occurrence obstructions, where the second multiplicity is zero. For the internally padded form $X_{11}^{n-m}\per_m$ used in their statement, B\"urgisser, Ikenmeyer, and Panova prove that there are none whenever $n\geq m^{25}$: every representation occurring in the padded permanent closure also occurs in the determinant closure \citep[Conjecture 1.3 and Theorem 1.4, p.~3 of the author version]{BIP}. Their theorem leaves multiplicity comparisons open, and those are the subject of this paper. We prove that multiplicity gaps exist: without padding in every size at least three, and with independent padding for every $n>m\ge17$ with $n^2\le2m^2-m+1$, so for $n$ up to about $\sqrt2\,m$. We determine in which fixed directions of partitions they occur, and we give conditions that every padded gap must satisfy. None of this is a superpolynomial lower bound.

The results are stated in this section and proved as follows. Without padding, Theorem~\ref{thm-iii-thm-family}, Corollary~\ref{cor-iii-cor-ray} and Theorem~\ref{thm-iii-thm-lmr} give explicit gaps in every size $n\ge3$ and the complete comparison in the cubic example of Landsberg, Manivel, and Ressayre (Sections~\ref{sec-iii-binary} to~\ref{sec-iii-sec-lmr}), and Theorem~\ref{thm-iii-thm-limits} shows that these Hessian constructions do not survive padding (Section~\ref{sec-iii-partial-hessians}). Two results give necessary conditions for a padded gap: Theorem~\ref{thm-iii-weighted-tail} with Corollary~\ref{cor-iii-padding-degree} (Section~\ref{sec-iii-weighted-tail}), and Theorem~\ref{thm-iii-thm-staircase} for $n\ge m^{25}$ (Section~\ref{sec-iii-sec-largepadding}). For padded gaps in four rows, Theorems~\ref{thm-iii-thm-criterion} and~\ref{thm-iii-thm-finite} give the criterion and the exact dimension behind it (Sections~\ref{sec-iii-restriction} to~\ref{sec-iii-p2ind-section}), Theorem~\ref{thm-iii-thm-ray} and Corollary~\ref{cor-iii-cor-ceiling} the comparison in every fixed direction (Section~\ref{sec-iii-hilbert}), Theorem~\ref{thm-iii-thm-specified-ray} the explicit gap for sizes eight and nine (Section~\ref{sec-iii-sec-specified-ray}), and Theorem~\ref{thm-iii-thm-quartic-exclusion} the exclusion for quartics (Section~\ref{sec-iii-sec-quartic-exclusion}). Theorems~\ref{thm-iii-main-higher} and~\ref{thm-iii-main-rectangles} treat more rows (Sections~\ref{sec-iii-higher-dimensions} to~\ref{sec-iii-higher-boundary}). For a reader with little time: these fifteen statements are on pages~\pageref{thm-iii-thm-family}--\pageref{thm-iii-main-rectangles} and their proofs on pages~\pageref{sec-iii-binary}--\pageref{sec-iii-higher-next-row}. The sections from Section~\ref{sec-iii-higher-next-row} on (page~\pageref{sec-iii-higher-next-row}) contain further results on particular families of partitions and on equations of low degree, which the proofs of the fifteen statements do not cite (they cite only the data of Appendix~\ref{app-iii-app-graph-data}); Section~\ref{sec-iii-open} (page~\pageref{sec-iii-open}) says what remains open, and the appendices are data.

The permanent-versus-determinant problem asks how large a determinant is required to represent a permanent by linear or affine substitution. Mignon and Ressayre proved the quadratic lower bound on determinantal complexity \citep[Theorem 2, p.~10 of the author version]{MR}; Landsberg, Manivel, and Ressayre proved the corresponding lower bound on determinantal border complexity \citep[Theorem 1.1.1, p.~470]{LMR}. The later cubic lower bound for complex border determinantal complexity in \citet[Theorem~1.1 and \S9]{OpenAI2026Border} strengthens the asymptotic lower-bound context. Our contribution is the full multiplicity comparison and explicit functions described below. In particular, for every $n\geq3$ the permanent of size $n$ is outside the determinant orbit closure of that same size. The separation established here is therefore known geometrically. Our question is how to exhibit it by explicit irreducible representations and how to compare all copies of those representations.

Multiplicity obstructions are known in other settings: for products of linear forms against sums of few powers \citep[Theorem~2.1, pp.~51:4--51:5]{DIP}, and for a power sum against a product of variables, from the two symmetry groups \citep[Theorem~4.3, pp.~7--8 of the accepted manuscript]{IK}. For the determinant of size three, Ikenmeyer's computations, reported by \citet[\S6.6, pp.~16--17 of the author version]{LandsbergSurvey}, found about three thousand partitions $\lambda$ of degree $d\leq15$ with $\sk(\lambda,(d^3))<a_\lambda(d,3)$, in the notation below, about one hundred of them with $\sk(\lambda,(d^3))=0$. The lowest degree of the latter is ten; the survey displays $(9,9,2^6)$. Our family gives the different degree-ten representation $(13,3,2^7)$ in Corollary~\ref{cor-iii-cor-ray} for $n=3$. The equations in the representation of degree $n^2+1$ of that corollary vanish on a nonzero form $F$ exactly when the full Hessian determinant of $F$ is a constant multiple of $F^{n(n-2)}$, as it is for $\det_n$. Here such representations are given in every size, with functions that can be evaluated and with a comparison of all copies.

Work over $\C$. Let $V=\operatorname{Mat}_n(\C)$, $R=n^2$, and let
\[
 \Det_n=\overline{\GL(V)\cdot\det_n},\qquad
 \Perm_n=\overline{\GL(V)\cdot\per_n}
 \subseteq\Sym^nV^*.
\]
The action on forms is $(gF)(v)=F(g^{-1}v)$; on polynomial coordinate functions it is $(gP)(F)=P(F\circ g)$. For a partition $\lambda\vdash nd$, write
\begin{align*}
 a_\lambda(d,n)&=[\Sym^d(\Sym^nV):S_\lambda V],\\
 K_n(\lambda)&=[\C[\Det_n]_d:S_\lambda V],\qquad
 q_n(\lambda)=[\C[\Perm_n]_d:S_\lambda V].
\end{align*}
Brackets denote multiplicity. Fix the upper unitriangular subgroup $U$. A polynomial function $P$ is highest-weight of weight $\lambda$ if it is fixed by $U$ and satisfies $tP=t_1^{\lambda_1}\cdots t_R^{\lambda_R}P$ for every diagonal $t$. The dimension of this space is the multiplicity of $S_\lambda V$, by complete reducibility in characteristic zero. This lets us compare all copies by comparing spaces of explicit functions. A strict inequality $q_n(\lambda)>K_n(\lambda)$ is a multiplicity obstruction; it is an occurrence obstruction if $K_n(\lambda)=0$. We use $g(\lambda,\mu,\nu)$ for an ordinary Kronecker coefficient, and $\sk(\lambda,(d^n))$ for the multiplicity of the Specht module $[\lambda]$ in $\Sym^2[(d^n)]$. The standard determinant orbit calculation gives
\begin{equation}\label{eq-iii-eq-orbitbound}
 K_n(\lambda)\leq\sk(\lambda,(d^n))\leq g(\lambda,(d^n),(d^n)).
\end{equation}
The first inequality is restriction from the orbit closure to its dense orbit; the orbit multiplicity is the symmetric rectangular Kronecker coefficient \citep[\S1(b), p.~3 of the author version, following Theorem 1.4]{BIP}.

Set
\[
 h_n(k)=[z^k]\prod_{i=2}^n(1-z^i)^{-1},\qquad
 p_n(k)=[z^k]\prod_{i=1}^n(1-z^i)^{-1},
\]
with negative coefficients interpreted as zero.

\begin{theorem}[Explicit equal-size family]\label{thm-iii-thm-family}
Let $n\geq3$, $R=n^2$, and $q_0=R(n-2)$. For integers $u\geq0$ and $a\geq k\geq0$, define
\begin{align*}
 d&=a+uR,\\
 \Lambda&=\bigl(na+u(q_0+2)-k,\;2u+k,\;(2u)^{R-2}\bigr).
\end{align*}
Zero terminal parts are omitted. Then $|\Lambda|=nd$, and
\begin{align}
 K_n(\Lambda)&=\sk(\Lambda,(d^n))
 =g(\Lambda,(d^n),(d^n))=h_n(k),\label{eq-iii-eq-exactdet}\\
 q_n(\Lambda)&\geq\sum_{j=0}^{\min(u,k)}h_n(k-j).\label{eq-iii-eq-perlower}
\end{align}
The functions giving \eqref{eq-iii-eq-perlower} are specified in \eqref{eq-iii-eq-familyfunctions}. In particular, strict inequality holds when $k=1$ and $u\geq1$, when $k=2$ and $u\geq2$, or when $k\geq3$ and $u\geq1$.
\end{theorem}

\begin{corollary}[One ray in every size]\label{cor-iii-cor-ray}
For $n\geq3$ put
\[
 D=n^2+1,\qquad \lambda_n=(n(n-1)^2+1,3,2^{n^2-2}).
\]
For every integer $s\geq1$,
\[
 q_n(s\lambda_n)\geq p_n(s)>h_n(s)=K_n(s\lambda_n),
\]
in coefficient degree $sD$. The determinant multiplicity is zero for $s=1$ and positive for every $s\geq2$.
\end{corollary}

The scalar polynomial giving the first occurrence obstruction is especially simple. For a form $F$, write $H(F)=\det\Hess_R(F)$ and normalize its binary coefficients by
\begin{equation}\label{eq-iii-eq-binary}
 F(xe_1+ye_2)=\sum_{i=0}^n\binom niF_i x^{n-i}y^i,
 \quad H(F)(xe_1+ye_2)=\sum_{i=0}^{q_0}\binom{q_0}iH_i x^{q_0-i}y^i.
\end{equation}
Then $Z=F_0H_1-F_1H_0$ is a highest-weight equation. The full Hessian is used before restriction to the binary plane.

The next comparison uses only seven rows and has a different construction.
\begin{theorem}[The cubic seven-row example]\label{thm-iii-thm-lmr}
Let $n=3$, $d=12$, and $\lambda=(19,7,2,2,2,2,2)$. Then
\[
 a_\lambda(12,3)=6,\qquad K_3(\lambda)=5,\qquad q_3(\lambda)=6.
\]
There are six explicitly evaluable highest-weight functions $P_0,\ldots,P_4,R_0$, defined in Section~\ref{sec-iii-sec-lmr}, forming the complete ambient multiplicity space. Its determinant kernel is the line spanned by
\[
 \Psi=2P_0+21P_1+7P_2+35P_3+7P_4.
\]
Its permanent kernel is zero.
\end{theorem}

On p.~476, Section~3.2, \citet{LMR} already print that the module of highest weight $12\omega_1+5\omega_2+2\omega_7$ has ambient multiplicity six and that exactly one copy lies in the determinant ideal. That weight is the partition in Theorem~\ref{thm-iii-thm-lmr}, and their numbers already imply $K_3(\lambda)=5$. The number $q_3(\lambda)=6$ is not one of those two printed assertions. Section~\ref{sec-iii-sec-lmr} gives explicit functions, a determinant identity, and a complete evaluation comparison.

We state padding conventions explicitly. For $m<n$, let $z$ be independent of the $m^2$ permanent variables and embed $z^{n-m}\per_m$ into $\Sym^n(\C^{n^2})^*$. Denote its orbit closure by $\Perm_{m,n}$ and its multiplicities by $q_{m,n}$. Internal padding, obtained by replacing $z$ with one matrix entry, is a specialization and has at most $m^2$ essential variables. Independent padding has at most $m^2+1$.

\begin{theorem}[Limits of the Hessian constructions]\label{thm-iii-thm-limits}
Let $n\geq3$ and $1\leq m<n$. For independent padding, every weight of Theorem~\ref{thm-iii-thm-family} with $u>0$ has $q_{m,n}(\Lambda)=0$.
For $2\leq r\leq n^2$, put
\[
 q_r=r(n-2),\quad D_r=r+1,\quad
 \lambda_{n,r}=(n+q_r+1,3,2^{r-2}).
\]
The degree-$D_r$ ambient multiplicity at this weight is one. Its determinant multiplicity equals one for $r<n^2$ and zero for $r=n^2$. Hence no basic partial-Hessian bracket yields a multiplicity obstruction for any proper padding.
For $3\leq r<n^2$, the explicit proper partial-Hessian ray algebra generated in degrees $1,2,\ldots,n$ is a polynomial algebra already on $\Det_n$. In particular,
\[
 K_n(s\lambda_{n,r})\geq p_n(s)\qquad(s\geq0).
\]
The comparison concerns this algebra; it does not compute the full multiplicity at its stretched weights.
\end{theorem}

The classical trace stable range gives a degree restriction at every
padding scale, before any restriction on the number of rows.
B\"urgisser, Ikenmeyer, and Panova already exclude all-copy gaps in
the small-degree regime $md^2\le n$
\citep[Proposition~2.4, arXiv version~3, p.~5]{BIP}.
The following theorem strengthens that degree restriction to $md\le n$.

\begin{theorem}[A trace bound on determinant equations]
\label{thm-iii-weighted-tail}
Let $n\ge2$, $d\ge0$, and $\lambda\vdash nd$. If
$nd-\lambda_1\le n$, then
\[
 K_n(\lambda)=a_\lambda(d,n).
\]
Thus the determinant ideal contains no copy of this irreducible
representation, in any coordinate degree satisfying the weight bound.
\end{theorem}

\begin{corollary}[The degree and second row of a padded obstruction]
\label{cor-iii-padding-degree}
Let $n>m\ge1$. If $q_{m,n}(\lambda)>K_n(\lambda)$ in coefficient
degree $d$, then
\[
 md>n,\qquad m^2\lambda_2>n.
\]
Equivalently, $d\ge\lfloor n/m\rfloor+1$ and
$\lambda_2\ge\lfloor n/m^2\rfloor+1$ are necessary conditions.
\end{corollary}

Section~\ref{sec-iii-weighted-tail} proves these statements by polarizing
trace words and making an invertible Newton change of coefficient
variables. At a polynomial padding scale, coefficient-support
constructions impose a further staircase across the subsequent rows.

\begin{theorem}[A necessary staircase under large padding]\label{thm-iii-thm-staircase}
Let $m\geq2$, $n\geq m^{25}$, and use the independent variable $z$ in
$z^{n-m}\per_m$. If $q_{m,n}(\lambda)>K_n(\lambda)$ for
$\lambda\vdash nd$, then
\[
 m\geq190,\qquad 52\leq\ell(\lambda)\leq m^2+1,\qquad d\geq m^{24}+1,
 \qquad \lambda_{2j}\geq28-j\quad(1\leq j\leq26).
\]
In addition $\lambda_2\geq m^{23}+1$. In particular $\lambda_4\geq26$ and
$\lambda_{52}\geq2$. These are necessary conditions, not assertions that
any of these shapes yields a gap.
\end{theorem}

\subsection{Independent padding and four-row directions}
For the padded results let $n>m\ge3$, set $a=n-m$, and let $V=\C^4$ be the space spanned by four linear forms. Define the
irreducible affine cones
\begin{align}
 \mathcal P_m&=\overline{\{\per_m(x_0A_0+\cdots+x_3A_3):
                    A_i\in\operatorname{Mat}_m(\C)\}},\label{eq-iii-eq-P}\\
 \mathcal D_n&=\overline{\{\det_n(x_0A_0+\cdots+x_3A_3):
                    A_i\in\operatorname{Mat}_n(\C)\}},\label{eq-iii-eq-D}\\
 \mathcal Z_{m,n}&=\{\ell^a f:\ell\in V,\ f\in\mathcal P_m\},
 \qquad c_m=\dim\mathcal P_m.\label{eq-iii-eq-Z}
\end{align}
The last set is closed; this will be proved below.

\begin{theorem}[Dimension criterion]\label{thm-iii-thm-criterion}
If \(c_m+3>2n^2+2\), then for every sufficiently large integer \(d\)
there is a partition \(\lambda\vdash nd\) with exactly four nonzero parts
such that
\[
 q_{m,n}(\lambda)>K_n(\lambda).
\]
For every degree and every partition with at most three rows, the opposite
weak inequality holds.
\end{theorem}

\begin{theorem}[Exact four-variable dimension]\label{thm-iii-thm-finite}
For every integer \(m\geq1\),
\begin{equation}\label{eq-iii-eq-uniformtarget}
 c_m=\min\left\{\binom{m+3}{3},\,4m^2-2m+2\right\}.
\end{equation}
Thus the image fills the entire quaternary form space exactly through size
sixteen; in all sizes at least seventeen its generic tangent kernel consists
precisely of row--column scaling directions.
Consequently the strict dimension criterion holds for the following pairs:
\[
\begin{array}{c|cccccccccc}
m&8&9&10&11&12&13&14&15&16&17\\\hline
n&9&10&11&12\!:\!13&13\!:\!15&14\!:\!16&15\!:\!18&16\!:\!20&17\!:\!22&18\!:\!23.
\end{array}
\]
A colon denotes every integer in the indicated interval. For \(m\geq17\), the criterion is equivalent to
\(n^2\leq2m^2-m+1\).
\end{theorem}

The first pair is \((m,n)=(8,9)\). Its two quaternary varieties have affine
dimensions
\[
 \dim\mathcal Z_{8,9}=165+3=168,
 \qquad \dim\mathcal D_9=2\cdot9^2+2=164.
\]
The first is the variety of nonics with a linear factor: the octic factor
is unrestricted. Section~\ref{sec-iii-sec-specified-ray} proves a gap at the
explicit partition $6\cdot10^{47}(24,1,1,1)$, by lower and upper
bounds on the full multiplicity spaces. Finding an obstruction at a degree
that permits a practical coefficient calculation remains a concrete
problem in the space of quaternary nonics.

A partition \(\nu\vdash ns\) specifies a \emph{direction}: its positive
integer stretches \(j\nu\) occur in coordinate degree \(sj\).

\begin{theorem}[Asymptotic comparison in a fixed direction]\label{thm-iii-thm-ray}
Let \(n>m\geq3\), \(s\geq1\), and \(\nu\vdash ns\) have at most four
rows, with zero parts appended. Assume
\begin{equation}\label{eq-iii-eq-strict}
 \nu_4>0,\qquad \nu_1>(n-m)s.
\end{equation}
Both \(q_{m,n}(j\nu)\) and \(K_n(j\nu)\) are positive for every
sufficiently large integer \(j\), and there is a constant
\(\kappa_\nu>0\) such that
\begin{equation}\label{eq-iii-eq-ratio}
 \frac{q_{m,n}(j\nu)}{K_n(j\nu)}
 =\kappa_\nu j^{\,c_m-2n^2+1}\bigl(1+O(j^{-1})\bigr).
\end{equation}
If either strict condition fails, no positive stretch is a multiplicity
obstruction. In particular, if \(c_m+3>2n^2+2\), the two conditions
\eqref{eq-iii-eq-strict} characterize the directions containing a multiplicity
obstruction, and every sufficiently large stretch in each such direction
is an obstruction between two positive multiplicities.
\end{theorem}

\begin{corollary}[The square-root ceiling for fixed four-row directions]
\label{cor-iii-cor-ceiling}
If \(n\geq\sqrt2\,m\), then every direction satisfying
\eqref{eq-iii-eq-strict} has \(K_n(j\nu)>q_{m,n}(j\nu)\) for all sufficiently
large integers \(j\). This does not exclude a gap at an earlier stretch,
or a family whose direction varies with the degree.
\end{corollary}

\begin{theorem}[An explicit padded multiplicity comparison]
\label{thm-iii-thm-specified-ray}
Use independent-variable padding $z\operatorname{per}_8$ against
$\det_9$. For $b\geq0$, put
\[
 d_b=3b,\qquad \mu_b=(24b,b,b,b),
\]
and define
\[
 h(b)=[z^b]\frac{1}{(1-z^2)(1-z^4)^6(1-z^6)^{50}
                   (1-z^7)^{26}(1-z^8)^{70}(1-z^9)^3}.
\]
Then
\[
 q_{8,9}(\mu_b)\geq h(b),\qquad
 K_9(\mu_b)\leq
 \min\left\{\binom{3b+151}{151},
 \binom{b+5}{5}\binom{b+69}{69}\binom{b+77}{77}\right\}.
\]
Moreover, for every integer $b\geq7$,
\[
 h(b)\geq\frac{(b-7)^{155}}{155!\,2^{273}3^{56}7^{26}},
\]
and consequently
\[
 q_{8,9}(\mu_b)>K_9(\mu_b)
 \qquad\text{for every integer }b\geq6\cdot10^{47}.
\]
In particular, $\lambda=6\cdot10^{47}(24,1,1,1)$ gives a fully
specified multiplicity gap in coefficient degree
$18\cdot10^{47}=1.8\cdot10^{48}$.
The lower bound is realized by monomials in $156$ explicit evaluable
highest-weight functions, defined by the graphs in
Appendix~\ref{app-iii-app-graph-data}. This comparison does not select a
separating equation among their polynomial combinations.
\end{theorem}

\begin{theorem}[An all-degree quartic exclusion]\label{thm-iii-thm-quartic-exclusion}
For every quaternary quartic $q$, every linear form $\ell$, and every
$n\geq7$, one has $\ell^{n-4}q\in\mathcal D_n$.
Consequently, when $m=4$ and $n\geq7$,
\[
 q_{4,n}(\lambda)\leq K_n(\lambda)
 \quad\text{for every }d\geq0\text{ and }\lambda\vdash nd
 \text{ with }\ell(\lambda)\leq4.
\]
The same inequality holds for the orbit closure of an independently padded
quartic in any number of variables that fits in the ambient space.
\end{theorem}

\subsection{The comparison in more variables}

The four-variable argument extends to a precise range of row lengths.
Here $q_{m,n}$ and $K_n$ continue to mean multiplicities in the original
orbit closures: restriction to $r$ variables preserves every multiplicity
whose partition has at most $r$ rows.

\begin{theorem}[Fixed directions through twice the permanent size]
\label{thm-iii-main-higher}
Let $n>m\ge17$, $4\le r\le2m$, $s\ge1$, and let $\nu\vdash ns$
have exactly $r$ positive parts. Put
\[
 \Delta_{m,n,r}=rm^2-(r-2)n^2-2m+r-1.
\]
This integer is nonzero. If $\nu_1>(n-m)s$, both multiplicities are
positive for every sufficiently large integer $j$, and
\[
 \frac{q_{m,n}(j\nu)}{K_n(j\nu)}
 =\kappa_\nu j^{\Delta_{m,n,r}}(1+O(j^{-1}))
 \quad\text{for some }\kappa_\nu>0.
\]
These strict directions with
$\Delta_{m,n,r}>0$ are exactly the directions with eventual permanent
dominance. In every other direction,
$K_n(j\nu)>q_{m,n}(j\nu)$ for all sufficiently large integers $j$.
In the added range $m<r\le2m$, the positive exponent occurs only at
$r=n=m+1$, where it equals one. In particular,
$\nu=(3,2^{m-1},1)$ in degree $s=2$ gives a multiplicity obstruction
at every sufficiently large stretch against the determinant of size
$m+1$.
\end{theorem}

The strict part, with explicit numerical stretch bounds, is proved in
Theorem~\ref{thm-iii-higher-phase}. The boundary comparison
is proved in Section~\ref{sec-iii-higher-boundary}. The latter also gives
determinant dominance on the first-row boundary in the larger range
$m<r\le\min(2n-2,m^2)$, even when $r>2m$. It requires no assertion
that the permanent comparison ring has degree period one.

\begin{theorem}[Rectangular directions]
\label{thm-iii-main-rectangles}
Let $n>m\ge17$ and $4\le r\le\min\{2n-2,m^2\}$.
For every sufficiently large
positive degree $d$ with $r\mid nd$,
\[
 q_{m,n}((nd/r)^r)>K_n((nd/r)^r)
 \quad\Longleftrightarrow\quad m<n<\frac{rm}{r-1}.
\]
If $(r-1)n>rm$, the permanent multiplicity is zero at every positive
admissible degree and the determinant multiplicity is eventually
positive. If $(r-1)n=rm$, the determinant multiplicity is strictly
larger at every sufficiently large admissible degree.
\end{theorem}

Theorem~\ref{thm-iii-higher-rectangles} proves the assertion and gives
explicit bounds on the equality boundary. For $r>m$ the positive
interval is empty, so every rectangular direction in the stated
range has eventual strict determinant dominance.

\subsection{Earlier multiplicity comparisons}

\citet[Theorem~1.2(1)--(2) and the first assertion of Theorem~1.3,
arXiv version~1, p.~2]{KL} give necessary padding conditions on row
length and first part, and describe equations of padded polynomials. Their Theorem~1.7 and Proposition~1.8 (author version p.~3)
identify the normalization. The first-part boundary
used here is compatible with those conditions; the equality case is
excluded by a ternary determinant argument. Proposition~\ref{prop-iii-prop-padding-safe-bound}
below distinguishes the sufficient first-part bound used here from an
unrestricted bound in that preprint. \citet[Theorem~2.1,
pp.~51:4--51:5]{DIP} compare the Chow variety with varieties of bounded
border Waring rank, including the concrete multiplicity inequality
\(7<8\) at \((34,6,2)\). \citet[Theorem~4.3, author version pp.~7--8]{IK}
construct multiplicity obstructions using the symmetries of both a power
sum and a product of variables. Their varieties differ from the two
permanent--determinant varieties here. Our arguments use the full
coordinate rings of restricted orbit closures, together with dimensions
and stable quotients. They establish no separation of algebraic complexity
classes and no efficient construction of a highest-weight equation.

\section{Proof overview}

A single separating equation identifies an ideal copy, but a multiplicity obstruction requires a comparison of all copies. On the determinant side we match an explicit lower bound with a Kronecker upper bound. Multiplication by a nonzero Hessian coefficient preserves an entire binary highest-weight space, while a determinant-character twist reduces the upper bound to the classical two-row rectangle formula. On the permanent side, products with different powers of $Z$ must remain independent. On a block-diagonal slice with one two-by-two block, the full Hessian factors into powers of that block's permanent and determinant. Its logarithmic derivative gives a parameter independent of all binary permanent coefficients. The candidate functions become distinct monomials in independent parameters, after removing one common nonzero factor. This is where the hypothesis $a\geq k$ enters: it ensures that the displayed products are polynomials and that the two-row width bound is inactive.

The small cubic comparison uses a different mechanism. A seven-variable Hessian determinant is divisible by the restricted determinant cubic. An identity expressing this divisibility gives the one ideal copy. Six explicit functions and nonzero finite-field minors then compare the full spaces. The padding limitations are structural: the full Hessian requires too many essential variables, whereas proper partial Hessians gain an additional determinant-side generator.

The ambient determinant has \(n^2\) variables, but a highest-weight
polynomial indexed by a partition of length four can be written using
only coefficients of monomials in four variables. Restriction therefore
preserves the multiplicity being compared. Three variables give no room:
every ternary form is a limit of linear determinants of the same degree.
Four variables give room because the determinant image has quadratic
dimension in its degree. For the permanent, an exact Jacobian calculation
shows that the corresponding image is much larger at the first relevant
sizes.

Padding contributes three dimensions, the projective choice of its linear
factor. If the resulting dimension exceeds the determinant dimension,
Hilbert-polynomial growth forces a multiplicity gap. To concentrate that
comparison on one partition direction, we tensor with the cone over a
partial flag variety. Invariant functions on this enhanced cone extract
exactly the desired stretched multiplicity. A common stable point ensures
that taking invariants subtracts the same group dimension on both sides.
Moving its padding line removes residual scalar symmetries, which makes
the comparison valid through all sufficiently large integer stretches.

The trace bound addresses a different obstruction to low-degree gaps.
After setting the first matrix coefficient equal to the identity,
determinant coefficients are related triangularly to symmetrized traces
by Newton identities. Polarization identifies traces of total word
weight at most the matrix size with independent permutation operators.
This proves injectivity on the entire weighted coefficient space, and
hence on every highest-weight multiplicity space within it. The fixed
ordinary coordinate degree is what makes setting the leading coefficient
to one injective.

For more rows, independent cofactors extend the exact four-variable
image dimensions. Products of linear forms with prescribed moment
matrices produce common stable points, including two endpoint row
counts that require a separate padding-line argument. Their residual
scalar symmetries must be removed before a Hilbert comparison can be
made in every integer stretch. On the first-row equality face, Pieri's
rule instead removes that row and bounds the padded multiplicity by a
tail algebra in one fewer variable. A quotient-dimension upper bound
for that algebra is sufficient; its degree period need not be one.
These are the separate ingredients behind the strict phase and boundary
theorems.
\section{Binary highest-weight functions and the determinant upper bound}\label{sec-iii-binary}
\begin{lemma}[Binary coefficients]\label{lem-iii-lem-binary}
For $a\geq k\geq0$ and $n\geq2$, the multiplicity of $(na-k,k)$ in $\Sym^a(\Sym^n\C^2)$ is $h_n(k)$. Both $\Det_n$ and $\Perm_n$ retain that full multiplicity.
\end{lemma}
\begin{proof}
The weight $(na-j,j)$ has a basis of coefficient monomials indexed by partitions of $j$ into at most $a$ parts, each at most $n$. The multiplicity of the highest weight $(na-k,k)$ is the difference of the weight dimensions at $k$ and $k-1$, since a binary irreducible has one-dimensional consecutive weights. The hypotheses give $k\leq a\leq na/2$ and make the number-of-parts bound inactive. Therefore the difference is
\[
 [z^k](1-z)\prod_{i=1}^n(1-z^i)^{-1}=h_n(k).
\]
A highest-weight vector with no weight after coordinate two uses only coefficient generators in those two coordinates: every coefficient generator has nonnegative torus weights. Consequently restriction to two variables preserves the entire ambient highest-weight space. Every binary degree-$n$ form factors over $\C$ into $n$ linear factors, hence is the determinant and permanent of a diagonal pencil. Such possibly singular substitutions are in the respective orbit closures, because invertible endomorphisms are dense in all endomorphisms. A function vanishing on either closure therefore vanishes on all binary forms and is zero.
\end{proof}

The classical two-row rectangle formula is
\begin{equation}\label{eq-iii-eq-rectformula}
 g((nb-k,k),(b^n),(b^n))=p_k(n,b)-p_{k-1}(n,b),
\end{equation}
for $0\leq k\leq nb/2$, where $p_j(n,b)$ counts partitions inside an $n$ by $b$ rectangle. It is Lemma~3, p.~2 of the author version, in \citet{PP}. For $b\geq k$ the width bound is inactive, and the difference reduces to $h_n(k)$.

\begin{lemma}[Hessian covariance and normalization]\label{lem-iii-lem-hessian}
For a degree-$n$ form in $R$ variables,
\[
 H(F\circ g)(v)=\det(g)^2 H(F)(gv).
\]
For $R=n^2$ and the ordered matrix-entry basis,
\begin{equation}\label{eq-iii-eq-detHessian}
 H(\det_n)=c_n\det_n^{n(n-2)},\qquad
 c_n=(n-1)(-1)^{n(n+1)/2-1}\ne0.
\end{equation}
\end{lemma}
\begin{proof}
The chain rule gives the covariance identity. The power in \eqref{eq-iii-eq-detHessian} is classical \citep[pp.~203--207]{Muir}; we compute the constant for ordinary second derivatives. At the identity matrix the Hessian bilinear form is
\[
 (A,B)\longmapsto\tr(A)\tr(B)-\tr(AB).
\]
Relative to the entrywise pairing it has eigenvalues $n-1$ on scalars, $-1$ on symmetric trace-zero matrices, and $1$ on skew-symmetric matrices. Its determinant is $c_n$. At an invertible matrix $X$, pullback by $A\mapsto X^{-1}A$ has determinant $\det(X)^{-n}$, and the Hessian acquires the scalar $\det(X)$. Its determinant therefore equals $c_n\det(X)^{n^2-2n}$. Equality on the dense open set of invertible matrices proves the polynomial identity.
\end{proof}

\begin{proof}[Proof of the determinant equality in Theorem~\ref{thm-iii-thm-family}]
The partition condition follows from $na+uq_0-2k\geq(n-2)k+uq_0\geq0$, and summing its parts gives $nd$. The function $H_0=H(F)(e_1)$ has coefficient degree $R$ and highest weight
\[
 \eta=(q_0+2,2^{R-1}).
\]
It is nonzero on $\Det_n$ by Lemma~\ref{lem-iii-lem-hessian}. Since the coordinate ring of this irreducible closure is a domain, multiplication by $H_0^u$ injects the entire $(na-k,k)$ highest-weight space into the $\Lambda$ space. Lemma~\ref{lem-iii-lem-binary} gives $K_n(\Lambda)\geq h_n(k)$.

For the reverse inequality, subtract $2u$ from every one of the $R$ parts and put
\[
 b=d-2un=a+un(n-2),\qquad \sigma=(nb-k,k).
\]
For $V=A\otimes B$, $\dim A=\dim B=n$, the identity $\det(A\otimes B)=(\det A)^n(\det B)^n$ gives
\[
 g(\Lambda,(d^n),(d^n))=g(\sigma,(b^n),(b^n))=h_n(k),
\]
where $b\geq k$ permits \eqref{eq-iii-eq-rectformula}. The two inequalities in \eqref{eq-iii-eq-orbitbound} now give equality throughout. If $d=0$, all statements refer to the one-dimensional constant space and hold directly.
\end{proof}

\section{Independent permanent functions in every size}
For $2\leq i\leq n$ define polynomial centered coefficients
\begin{equation}\label{eq-iii-eq-centered}
 I_i=(-1)^{i-1}(i-1)F_1^i+
 \sum_{\ell=2}^i(-1)^{i-\ell}\binom i\ell F_0^{\ell-1}F_1^{i-\ell}F_\ell.
\end{equation}
On $F_0\ne0$, this is $F_0^{i-1}\sum_{\ell=0}^i\binom i\ell(-F_1/F_0)^{i-\ell}F_\ell$. Under $x\mapsto x+ty$, the ratio $F_1/F_0$ increases by $t$, so this centered expression is unchanged. The resulting invariance is polynomial and extends over $F_0=0$. The diagonal character gives
\[
 \deg I_i=i,\qquad\wt(I_i)=(i(n-1),i).
\]
Set $Z=F_0H_1-F_1H_0$. The normalized coefficients transform so that
\[
 \deg Z=R+1,\qquad\wt(Z)=\eta+(n-1,1).
\]
These are highest-weight statements for the full upper triangular group: it preserves the first coordinate line and the first two-coordinate plane, and contributes the common determinant-square factor to $H$.

For $0\leq j\leq\min(u,k)$, take every monomial $T$ in $I_2,\ldots,I_n$ of weighted degree $k-j$, where $I_i$ has weight $i$, and form
\begin{equation}\label{eq-iii-eq-familyfunctions}
 Z^jH_0^{u-j}F_0^{a-k}T(I_2,\ldots,I_n).
\end{equation}
Its coefficient degree is $j(R+1)+(u-j)R+(a-k)+(k-j)=d$. Its highest weight is $u\eta+(na-k,k)=\Lambda$. We prove independence of this complete collection on $\Perm_n$.

\begin{lemma}[Two evaluations of the permanent Hessian]\label{lem-iii-lem-fixedzero}
Let $P=\per_n$, $n\geq3$, and let $A_*$ have all entries one except $(A_*)_{11}=3-n$. Then
\[
 P(A_*)=2(n-1)!\ne0,\qquad H(P)(A_*)=0,
\]
and $H(P)$ is not the zero polynomial. 
\end{lemma}
\begin{proof}
Write $X(t)$ for the matrix with $11$ entry $t$ and all other entries one. Put $k_0=n-1$, $b_0=(n-2)!$, and $c_0=(n-3)!(t+n-3)$. A Hessian entry is zero for two variables in a common row or column. For compatible entries it is $b_0$ if one deleted row or column is the first, and $c_0$ otherwise, by differentiation of the permanent sum.

Decompose the last $k_0$ row and column coordinates as the constant line plus its sum-zero complement. On the bottom-block tensor product of the two sum-zero complements, the Hessian is $c_0$ times the identity, of dimension $(k_0-1)^2$. The first-row and first-column sum-zero modes, paired with their bottom-block counterparts, give $2(k_0-1)$ blocks
\[
 \begin{pmatrix}0&-b_0\sqrt{k_0}\\-b_0\sqrt{k_0}&-c_0(k_0-1)\end{pmatrix}.
\]
The remaining constant modes have matrix
\[
 \begin{pmatrix}
 0&0&0&b_0k_0\\
 0&0&b_0k_0&b_0\sqrt{k_0}(k_0-1)\\
 0&b_0k_0&0&b_0\sqrt{k_0}(k_0-1)\\
 b_0k_0&b_0\sqrt{k_0}(k_0-1)&b_0\sqrt{k_0}(k_0-1)&c_0(k_0-1)^2
 \end{pmatrix}.
\]
The block determinants are $-b_0^2k_0$ and $b_0^4k_0^4$, respectively. Their product gives
\begin{equation}\label{eq-iii-eq-perHessian}
 H(P)(X(t))=b_0^{4k_0}k_0^{2k_0+2}c_0^{(k_0-1)^2}.
\end{equation}
This vanishes at $t=3-n$ and is nonzero elsewhere. Also $P(X(t))=(t+n-1)(n-1)!$, proving the stated value.

\end{proof}

At the Mignon--Ressayre point $A=X(1-n)$, formula~\eqref{eq-iii-eq-perHessian} gives $H(P)(A)\ne0$, while $P(A)=0$ and $dP_A(E_{11})=(n-1)!$. This is the classical full-rank point of \citet[Proposition 3.1 and Lemma 3.4, p.~8 of the author version]{MR}. It gives a direct nonzero evaluation of the first bracket:
\[
 Z(A,E_{11})=-\frac{(n-1)!}{n}H(P)(A)\ne0.
\]
For $n=3$, the formula is especially small: $P(X(t))=2(t+2)$ and $H(P)(X(t))=64t$. Thus $A_{11}=-2$ gives $H(P)(A)=-128$ and $Z(A,E_{11})=256/3$. The resulting highest weight is $(13,3,2^7)$ in coefficient degree ten. Lemma~\ref{lem-iii-lem-unique} below shows that its ambient multiplicity is one, so its permanent multiplicity is exactly one and its determinant multiplicity is zero.

\begin{lemma}[The full Hessian on a block-diagonal slice]\label{lem-iii-lem-blockslice}
Put $t=n-2$. For a two-by-two matrix $C$, write $p=\per_2(C)$ and
$r=\det_2(C)$. Then
\[
 H(\per_n)(\operatorname{diag}(C,z_3,\ldots,z_n))
 =\gamma_n p^{t^2}r^{2t}(z_3\cdots z_n)^{n(n-2)},
 \qquad \gamma_n=(n-1)(-1)^{t(t+1)/2}.
\]
The Hessian is taken in all $n^2$ matrix variables before evaluation.
\end{lemma}
\begin{proof}
First set every $z_i=1$. The Hessian splits into three kinds of blocks.
For the four entries of $C$ and the $t$ singleton diagonal entries,
write $H_p$ for the Hessian of $p$ and $v=\nabla p$. The block is
\[
 \begin{pmatrix}H_p&v\mathbf1^t\\ \mathbf1v^t&p(J_t-I_t)\end{pmatrix}.
\]
Here $J_t$ is the all-ones matrix, $\det H_p=1$, $H_p^{-1}=H_p$,
and $v^tH_p^{-1}v=2p$. Its determinant is therefore
$\det[-p(I_t+J_t)]=(-1)^t(t+1)p^t$.
For each singleton index, its four connecting off-block entries form a
block $\left(\begin{smallmatrix}0&M\\M^t&0\end{smallmatrix}\right)$,
where $M$ is the two-by-two matrix of complementary entries of $C$.
Its determinant is $r^2$. For every pair of singleton indices, the two
opposite off-diagonal entries form
$\left(\begin{smallmatrix}0&p\\p&0\end{smallmatrix}\right)$,
of determinant $-p^2$. All other cross-block second derivatives vanish:
the complementary permanent minor contains an unmatched zero row or
column between the original diagonal blocks. These blocks account for
$(4+t)+4t+t(t-1)=(t+2)^2$ variables. Multiplying their determinants
proves the formula with $z_i=1$.

Scaling one singleton row by $z$ multiplies the permanent by $z$ and
has determinant $z^n$ on the full matrix-entry variable space. Hessian
covariance therefore multiplies its Hessian determinant by
$z^{n^2-2n}$. This proves the formula for nonzero $z_i$; polynomiality
extends it to every $z_i$.
\end{proof}

\begin{proof}[Proof of the permanent inequality in Theorem~\ref{thm-iii-thm-family}]
Let $P=\per_n$, $Q=H(P)$, and fix
\[
 A=\operatorname{diag}\left(\begin{pmatrix}1&1\\1&2\end{pmatrix},I_{n-2}\right).
\]
Then $P(A)=3$ and $Q(A)=\gamma_n3^{(n-2)^2}\ne0$.
Vary
\[
 B=\operatorname{diag}\left(\begin{pmatrix}\alpha&\beta\\\gamma&\delta\end{pmatrix},
 b_3,\ldots,b_n\right).
\]
An independent pair $A,B$ extends to an element of $\SL_R$ by completing
its columns and rescaling one remaining vector. On the resulting orbit
point the binary coefficients are those of $P(xA+yB)$, and Hessian
covariance has no additional determinant factor. Put
\[
 J=\frac Z{H_0}
 =\frac{P(A)}{q_0}d(\log Q)_A(B)-\frac1n dP_A(B).
\]
This expression is linear in $B$ because $A$ is fixed. By
Lemma~\ref{lem-iii-lem-blockslice}, the singleton logarithmic derivatives cancel,
and
\[
 J=\frac2{n^2}\left(\frac p r\,dr-dp\right)_{C=\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)}
 =\frac4{n^2}(2\alpha+\delta-2\beta-2\gamma).
\]
On the same slice, put $L=2\alpha+\delta+\beta+\gamma$ and
$Q_2=\alpha\delta+\beta\gamma$. The binary permanent is
\[
 P(xA+yB)=(3x^2+Lxy+Q_2y^2)\prod_{i=3}^n(x+b_i y).
\]
The three functions $L,Q_2,J$ are algebraically independent. At
$(\alpha,\beta,\gamma,\delta)=(1,0,0,0)$ the gradients of
$L,Q_2,n^2J/4$ are
\[
 (2,1,1,1),\qquad (0,0,0,1),\qquad(2,-2,-2,1),
\]
which have rank three. The map from these three parameters and
$b_3,\ldots,b_n$ to $(F_1,\ldots,F_n,J)$ is dominant: every binary
form with leading coefficient three factors into normalized linear
factors, any two of which can be grouped into the displayed quadratic,
while $J$ remains an independent parameter. Since $F_0=3$, formula
\eqref{eq-iii-eq-centered} is an invertible triangular change from
$(F_1,\ldots,F_n)$ to $(F_1,I_2,\ldots,I_n)$. Thus
$J,I_2,\ldots,I_n$ are algebraically independent.

The functions \eqref{eq-iii-eq-familyfunctions} evaluate to
\[
 Q(A)^u3^{a-k}\,J^jT(I_2,\ldots,I_n).
\]
Their common factor is nonzero, and the remaining monomials are distinct.
They are independent on the open set of independent pairs $A,B$, so they
are independent on $\Perm_n$. Counting the monomials proves
\eqref{eq-iii-eq-perlower}.
Finally $h_n(0)=1$, $h_n(1)=0$, and $h_n(t)>0$ for every $t\geq2$,
since two and three generate those integers. The additional $j=1$ term
proves strictness for $k=1$ or $k\geq3$; the $j=2$ term proves it for
$k=2$ and $u\geq2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-iii-cor-ray} and its algebraic form]
Set $u=a=k=s$ in Theorem~\ref{thm-iii-thm-family}. Then the lower bound is $\sum_{j=0}^sh_n(s-j)=p_n(s)$, and $p_n(s)-h_n(s)=p_n(s-1)>0$.
More precisely, put $U_i=H_0^iI_i$. The block-slice independence argument proves that $Z,U_2,\ldots,U_n$ are algebraically independent on $\Perm_n$, with ray degrees $1,2,\ldots,n$. On $\Det_n$, identity \eqref{eq-iii-eq-detHessian} gives $Z=0$, and the monomials in $U_2,\ldots,U_n$ are independent by binary restriction and multiplication in a domain. Their number in ray degree $s$ is the entire determinant multiplicity $h_n(s)$. Consequently the determinant ray highest-weight algebra is precisely $\C[U_2,\ldots,U_n]$, while $\C[Z,U_2,\ldots,U_n]$ embeds in the permanent ray algebra. The kernel of restriction of this universal subalgebra to $\Det_n$ is exactly $(Z)$.
\end{proof}

For example, at $n=3$ the first values for $s=1,\ldots,6$ are
\[
\begin{array}{c|rrrrrr}
s&1&2&3&4&5&6\\\hline
K_3(s\lambda_3)&0&1&1&1&1&2\\
\text{proved lower bound for }q_3(s\lambda_3)&1&2&3&4&5&7
\end{array}
\]
The entry at $s=2$ is the explicit positive comparison $q_3(26,6,4^7)\geq2>1=K_3(26,6,4^7)$ in degree twenty. The degree-one support hole is compatible with the polynomial determinant ray algebra: its generator degrees are two and three, and normality of that algebra does not force saturation of the degree support.

\section{Six explicit functions for the cubic example}\label{sec-iii-sec-lmr}
Work first with seven variables indexed $0,\ldots,6$. Write $F(v)=T(v,v,v)$ with symmetric trilinear $T$, and set
\[
 a=T_{000},\quad b=T_{001},\quad c=T_{011},\quad d_0=T_{111},\qquad
 S_i=(T_{ijk})_{0\leq j,k\leq6},\quad A=(T_{00j})_{0\leq j\leq6}.
\]
Here $S_i$ is used only for $i=0,1$. Define
\begin{align*}
 H(X,Y)&=\det(XS_0+YS_1)=\sum_{k=0}^7\binom7k h_kX^{7-k}Y^k,\\
 B(X,Y)&=\det\begin{pmatrix}XS_0+YS_1&A\\A^t&0\end{pmatrix}
 =\sum_{k=0}^6\binom6k b_kX^{6-k}Y^k.
\end{align*}
The letters $b$ and $b_k$ have different roles: $b=T_{001}$ is a cubic coefficient; $b_k$ is a bordered-determinant coefficient. The bordered determinant has degree six in $X,Y$ because every nonzero determinant term uses one border entry from the last row and one from the last column. Define
\begin{align*}
 P_0={}&h_0(2b^5-5ab^3c+3a^2bc^2+a^2b^2d_0-a^3cd_0),\\
 P_1={}&h_0(b^5-2ab^3c+a^2bc^2)
       +h_1(-ab^4+2a^2b^2c-a^3c^2),\\
 P_2={}&h_0(2b^5-3ab^3c+a^2b^2d_0)
       +h_1(-4ab^4+6a^2b^2c-2a^3bd_0)\\
       &+h_2(2a^2b^3-3a^3bc+a^4d_0),\\
 P_3={}&h_0(b^5-ab^3c)+h_1(-3ab^4+3a^2b^2c)\\
       &+h_2(3a^2b^3-3a^3bc)+h_3(-a^3b^2+a^4c),\\
 P_4={}&h_0b^5-5h_1ab^4+10h_2a^2b^3-10h_3a^3b^2
       +5h_4a^4b-h_5a^5,\\
 R_0={}&b_0(5b^3c-3abc^2-ab^2d_0+a^2cd_0)-10b_1b^4\\
       &+20b_2ab^3-20b_3a^2b^2+10b_4a^3b-2b_5a^4.
\end{align*}

\begin{lemma}\label{lem-iii-lem-sixhw}
These six functions have coefficient degree twelve and highest weight $(19,7,2^5)$.
\end{lemma}
\begin{proof}
For an upper triangular $g$ fixing $e_0,e_1$, the transformations are $S_i\mapsto g^tS_ig$ and $A\mapsto g^tA$. Both determinant constructions acquire the factor $\det(g)^2$. The unipotent radical fixing the binary plane pointwise therefore fixes all six functions. For the remaining raising operator $D=E_{0,1}$,
\[
 \begin{gathered}
 Da=0,\quad Db=a,\quad Dc=2b,\quad Dd_0=3c,\\
 Dh_k=kh_{k-1},\quad Db_k=kb_{k-1}.
 \end{gathered}
\]
The product rule gives $DP_i=DR_0=0$; these six finite polynomial identities are also included in the exact certificate below. The diagonal characters of $h_k,b_k$ are respectively
\[
 \det(g)^2t_0^{7-k}t_1^k,\qquad
 \det(g)^2t_0^{10-k}t_1^k.
\]
The second formula includes the extra two factors of $t_0^2$ from the border. Every displayed term consequently has character $\det(g)^2t_0^{17}t_1^5$, as asserted. The degrees of $h_k$ and $b_k$ in $T$ are seven and eight, and their multipliers have degrees five and four.
\end{proof}

\begin{lemma}[The determinant identity]\label{lem-iii-lem-psi}
The function $\Psi=2P_0+21P_1+7P_2+35P_3+7P_4$ vanishes on $\Det_3$.
\end{lemma}
\begin{proof}
Let $f(X,Y)=aX^3+3bX^2Y+3cXY^2+d_0Y^3$. If $H=fQ$ for $Q=\sum_{j=0}^4\binom4j q_jX^{4-j}Y^j$, then
\begin{equation}\label{eq-iii-eq-division}
 h_k=\binom7k^{-1}\sum_{i+j=k}\binom3i\binom4j f_iq_j,
 \qquad(f_0,f_1,f_2,f_3)=(a,b,c,d_0).
\end{equation}
Substitution in the five displayed formulas for $P_i$ yields $\Psi=0$. This is an identity in the nine independent variables $a,b,c,d_0,q_0,\ldots,q_4$ over $\Q$; collecting the coefficient of each $q_j$ is an explicit verification.

Now let $F(x)=\det_3(\sum_{i=0}^6x_iM_i)$. At $\operatorname{diag}(1,1,0)$ the quadratic term of the determinant is
\[
 x_{33}(x_{11}+x_{22})-x_{13}x_{31}-x_{23}x_{32},
\]
which has rank six. Left and right invertible changes show that the determinant Hessian has rank six at every matrix of rank two. A seven-dimensional pullback therefore has zero Hessian determinant at such points. For a general pencil $XM_0+YM_1$, its determinant cubic is squarefree and all three roots have rank two. This is a nonempty open condition, as witnessed by $M_0=I$ and diagonal $M_1$ with distinct entries. Hence $f$ divides $H$, because $6^7H$ is the ordinary seven-variable Hessian determinant. Equation~\eqref{eq-iii-eq-division} proves $\Psi(F)=0$ on that open set, and polynomiality proves it for every pencil and every remaining $M_i$.

The functions depend only on the first seven variable directions and extend to highest-weight functions for $\GL_9$ with two terminal zero weights. Every linear substitution is in the determinant orbit closure, so the identity proves the claim on $\Det_3$.
\end{proof}

\subsection*{A complete arithmetic certificate}
The ambient value six and the determinant ideal value one are already published on p.~476 of \citet{LMR}. We give an additional exact computation of the ambient value so that the six-function certificate can be reproduced without a character-table input.
Write $h_j$, $p_j$, and $s_\lambda$ for the complete homogeneous, power-sum, and Schur symmetric functions, respectively. Square brackets denote plethysm, and $\langle\ ,\ \rangle$ denotes the Hall inner product, in which Schur functions are orthonormal. For a partition $\mu$ put $z_\mu=\prod_jj^{m_j}m_j!$, where $m_j$ is the multiplicity of $j$ in $\mu$. The power-sum expansion is determined by
\begin{equation}\label{eq-iii-eq-cycleindex}
 h_{12}[h_3]=\sum_{\mu\vdash12}\frac1{z_\mu}
 \prod_{\ell\in\mu}\frac{p_\ell^3+3p_\ell p_{2\ell}+2p_{3\ell}}6.
\end{equation}
To pair a term $p_\rho$ with $s_\lambda$, use Murnaghan--Nakayama. A finite specification avoiding any stored characters is as follows. Start with the seven beta numbers $\lambda_i+7-i$. To remove a cycle of length $t$, move a beta number $b$ to $b-t\geq0$ when that position is empty. The sign is $(-1)^e$, where $e$ is the number of beta numbers strictly between the two positions. Sum over all such moves recursively, ending with value one only at the beta numbers $0,\ldots,6$. Expansion of \eqref{eq-iii-eq-cycleindex} has 3560 nonzero power-sum types and gives
\[
 \langle h_{12}[h_3],s_{(19,7,2^5)}\rangle=6.
\]
As consistency checks, its cycle-index mass is one, and the identity character equals the hook-length value $919850631932232$.

For the evaluations, use the prime $p=1000003$. Given a seed $s$, set
\[
 u_0=s,\qquad u_{j+1}=1664525u_j+1013904223\pmod{2^{32}},
 \quad v_j=\lfloor u_{j+1}/2^{16}\rfloor\pmod{101}.
\]
For determinant and permanent samples, fill seven $3$ by $3$ matrices in row order with the first 63 values, and polarize their determinant or permanent to obtain $T$. Explicitly,
\[
 T_{ijk}=\frac16\sum_{\tau\in S_3}\sum_{\sigma\in S_3}
 \epsilon(\sigma)\prod_{r=1}^3(M_{i_{\tau(r)}})_{r,\sigma(r)},
 \quad(i_1,i_2,i_3)=(i,j,k),
\]
where $\epsilon(\sigma)=\operatorname{sgn}(\sigma)$ or $1$, respectively. For generic cubic samples, fill the 84 symmetric entries $T_{ijk}$, $0\leq i\leq j\leq k\leq6$, in lexicographic order with the same generator. Evaluate binary determinants at the consecutive integers $0,\ldots,7$ or $0,\ldots,6$ and interpolate to obtain $h_k,b_k$. These denominators are all invertible modulo $p$.

Use seeds $20261122,\ldots,20261127$ in that order. Number rows and columns from zero, with columns $P_0,\ldots,P_4,R_0$. The specified minors are
\[
\begin{array}{c|c|c|r}
 \text{family}&\text{rows}&\text{columns}&\text{minor modulo }p\\\hline
 \text{generic cubic}&0,1,2,3,4,5&0,1,2,3,4,5&921522\\
 \det_3&0,1,2,3,4&0,1,2,3,5&170120\\
 \per_3&0,1,2,3,4,5&0,1,2,3,4,5&851602
\end{array}
\]
On the first permanent sample, $\Psi\equiv715852\pmod p$. The \emph{Cubic multiplicity comparison} verifier reconstructs the cycle-index calculation, the raising identities, and all displayed evaluations from these definitions.

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-lmr}]
A rational minor with denominators prime to $p$ cannot reduce to a nonzero element modulo $p$ if it is zero in characteristic zero. The generic minor proves that the six functions are independent; the ambient value six makes them a basis. The determinant minor gives $K_3(\lambda)\geq5$. Lemma~\ref{lem-iii-lem-psi} and the nonzero permanent value prove a nonzero determinant kernel, so $K_3(\lambda)\leq6-1=5$. The permanent minor gives $q_3(\lambda)\geq6$, and the ambient bound gives equality. Thus the kernel dimensions are one and zero, respectively.
\end{proof}

\section{Partial Hessians and padding}\label{sec-iii-partial-hessians}
We first compute the one ambient multiplicity used for the basic partial bracket. This computation also proves exact ambient multiplicity one for the first occurrence obstruction of Corollary~\ref{cor-iii-cor-ray}.

\begin{lemma}[A multiplicity-one plethysm]\label{lem-iii-lem-unique}
For $d\geq3$ and $n\geq3$,
\[
 [\Sym^d\Sym^n:S_{(d(n-2)+3,3,2^{d-3})}]=1.
\]
The ambient variable dimension must be at least $d-1$.
\end{lemma}
\begin{proof}
Use the polynomial algebra on matrices with row space $U$ and column space $E=\C^d$. Its column multidegree $(n^d)$ is $(\Sym^nU)^{\otimes d}$, and column-permutation invariants are $\Sym^d\Sym^nU$. The Cauchy decomposition identifies the multiplicity in question with
\[
 \dim\bigl((S_\lambda E)_{(n^d)}\bigr)^{S_d}.
\]
Put $a=n-2$, $D=da$, and twist by $\det(E)^{-2}$. This changes the highest weight to $\theta=(D+1,1,0^{d-3},-2)$ and the balanced weight to $(a^d)$. The square determinant twist acts trivially on column permutations.

Let $L_\mu$ denote the irreducible rational $\GL(E)$-module of highest weight $\mu$, and write $H_j=\Sym^jE$. The dual Pieri rule gives the following five summands of $S_{(D+1,1)}E\otimes\Sym^2E^*$:
\[
 L_\theta,\quad L_{(D,1,0^{d-3},-1)},\quad
 L_{(D+1,0^{d-2},-1)},\quad S_{(D-1,1)}E,\quad H_D.
\]
The one-box dual Pieri decompositions of $S_{(D,1)}E\otimes E^*$ and $H_{D+1}\otimes E^*$ contain, respectively, the second, fourth, and fifth terms, and the third and fifth terms. Subtracting them and adding $H_D$, then using ordinary one-box Pieri, gives the exact character identity
\begin{align*}
 [L_\theta]={}&[H_{D+1}\otimes E\otimes\Sym^2E^*]
 -[H_{D+2}\otimes\Sym^2E^*]\\
 &-[H_D\otimes E\otimes E^*]+[H_D].
\end{align*}
These Pieri lists follow directly from interlacing: the two-box removals have decrements $(0,0,2),(1,0,1),(0,1,1),(2,0,0),(1,1,0)$ in the first, second, and last coordinates. They are all distinct for $d\geq3$, $D\geq3$.

Taking the balanced weight and then $S_d$ invariants is exact in characteristic zero. Each displayed tensor space has a permutation basis at that weight. In the first term, choose the index $j$ of $E$ and a dual degree-two monomial $\beta$; the symmetric exponent is forced to be $(a^d)+\beta-e_j$, and is nonnegative because $a\geq1$. There are four permutation orbits: both indices of $\beta$ equal $j$; both equal another index; one equals $j$; or both are distinct from $j$ and each other. The second term has two orbits, according as the two dual indices agree or differ. The third has two orbits, according as its standard and dual indices agree or differ. The last has one balanced monomial. The desired multiplicity is therefore $4-2-2+1=1$.
\end{proof}

For a form $F$, let $H_r(F)$ be the Hessian determinant after restriction to its first $r$ variables. Define its normalized binary coefficients using degree $q_r=r(n-2)$, and put $Z_r=F_0H_1-F_1H_0$. The same covariance calculation as before gives degree $D_r=r+1$ and highest weight $\lambda_{n,r}$. This covariant is nonzero in the ambient space: for $F=\sum_{i=1}^rx_i^n$, the one-form
\[
 q_rH_r(F)dF-nF\,dH_r(F)
\]
at $x=(2,1,\ldots,1)$ evaluated on $e_1$ equals
\[
 \frac{n(n-2)(r-1)(2^n-1)}2H_r(F)(x)\ne0.
\]
Pieri identifies its coefficients with the irreducible of weight $\lambda_{n,r}$, because Euler's identity places the one-form in the kernel of symmetrization. By Lemma~\ref{lem-iii-lem-unique}, it is the unique ambient copy.

\begin{proposition}[Every proper basic bracket survives]\label{prop-iii-prop-partial}
For $2\leq r<n^2$, $Z_r$ is nonzero on $\Det_n$. Consequently $K_n(\lambda_{n,r})=1$.
\end{proposition}
\begin{proof}
Put $P=\det_n$, $A=\operatorname{diag}(1,\ldots,1,0)$, and $B=E_{nn}$. At $A$ the Hessian is
\[
 (C,D)\longmapsto\tr(C')D_{nn}+\tr(D')C_{nn}
 -\sum_{i<n}(C_{in}D_{ni}+D_{in}C_{ni}),
\]
where primes denote the leading $(n-1)$ by $(n-1)$ blocks. It has rank $2n$, and is nondegenerate on $\langle A,B\rangle$. For $r\leq2n$, enlarge that plane to a nondegenerate $r$-space in the rank-$2n$ quotient and complete its frame to a basis of all matrices. Then $F_0=0$, $F_1=1/n$, and $H_0\ne0$, so $Z_r=-H_0/n\ne0$.

For $2n<r<n^2$ let $k=r-2n$. Choose a $k$-space $L\subseteq\operatorname{sl}_{n-1}$ on which the trace pairing is nondegenerate; this is possible since $k\leq n^2-2n$. Use the frame beginning with $A,B,E_{1n},E_{n1},\ldots,E_{n-1,n},E_{n,n-1}$, followed by a basis of $L$. Along $X(t)=A+tB$, its restricted Hessian has blocks
\[
 \begin{pmatrix}(n-1)(n-2)t&n-1\\n-1&0\end{pmatrix},\quad
 \begin{pmatrix}0&-1\\-1&0\end{pmatrix}\ (n-1\text{ copies}),\quad -tT_L.
\]
Here $T_L$ is the trace Gram matrix. The determinant is $ct^k$, where $c=(-1)^{n+k}(n-1)^2\det T_L\ne0$. Replacing the first frame vector by $X(t)$ has determinant one. Since $P(X(t))=t$ and $dP_{X(t)}(B)=1$,
\[
 Z_r=ct^k\left(\frac{k}{q_r}-\frac1n\right)
 =-\frac{2(n^2-r)}{nq_r}ct^k.
\]
At $t=1$ this is nonzero. At $r=n^2$, the full Hessian identity instead gives $Z_r=0$ on all of $\Det_n$.
\end{proof}

\begin{proposition}[The proper partial ray algebra]\label{prop-iii-prop-partialalgebra}
For $3\leq r<n^2$, the functions
\[
 Z_r,\quad U_i=H_0^iI_i\quad(2\leq i\leq n)
\]
are algebraically independent on $\Det_n$.
\end{proposition}
\begin{proof}
Write $R=n^2$ and identify the variable space of $P=\det_n$ with
$\operatorname{Mat}_n(\C)$. At the identity matrix its Hessian is the
nondegenerate form
\[
 Q(U,V)=\tr(U)\tr(V)-\tr(UV).
\]
Choose a diagonal matrix $B=\operatorname{diag}(b_1,\ldots,b_n)$ with
$\tr B=0$, pairwise distinct entries, and $\tr(B^2)\ne0$.
Let $Q_B(U,V)=D^3P(I)[B,U,V]$. Direct differentiation gives
\[
 Q_B(U,V)=Q(T_BU,V),\qquad
 T_BU=\tr(U)B+\frac{\tr(BU)}{n-1}I-BU-UB.
\]
For example, substituting this formula into $Q$ gives
$-\tr(U)\tr(BV)-\tr(V)\tr(BU)+\tr(BUV+UBV)$,
which is the third derivative of the determinant because $\tr B=0$.
Thus $T_B$ is self-adjoint for $Q$.

The plane $S=\langle I,B\rangle$ is nondegenerate, with orthogonal
basis of norms $n(n-1)$ and $-\tr(B^2)$. Its orthogonal complement
$N=S^\perp$ is nondegenerate of dimension $R-2$. For any nondegenerate
$(r-2)$-plane $L\subset N$, put $W=S\oplus L$ and choose its frame
beginning with $I,B$. Complete this frame to an invertible linear change
of all $R$ variables. The resulting determinant form has $F_0=1$,
$F_1=0$, and
\[
 J_r:=\frac{Z_r}{H_0}
 =\frac1{q_r}\operatorname{tr}\bigl(Q_W^{-1}(Q_B)_W\bigr).
\]
This is the trace of the orthogonal compression of $T_B$ to $W$, divided
by $q_r$. We vary that trace while fixing the binary determinant pencil.

The two vectors
\[
 x=E_{12}+E_{21},\qquad y=E_{13}+E_{31}
\]
lie in $N$, are orthogonal with norm $-2$, and are eigenvectors of $T_B$
with distinct eigenvalues
$\alpha=-(b_1+b_2)$ and $\beta=-(b_1+b_3)$.
Choose a nondegenerate $(r-3)$-plane $L_0$ in their orthogonal complement
inside $N$. This is possible because $r-3\leq R-4$.
Set $L(t)=L_0\oplus\langle x+ty\rangle$. For $1+t^2\ne0$, its last
line contributes
\[
                 \frac{\alpha+t^2\beta}{1+t^2}
\]
to the compression trace; all other contributions are fixed. Hence
$J_r$ varies nontrivially with $t$, whereas
$F(x_1,x_2)=\det(x_1I+x_2B)$ stays fixed.

On the trace-zero diagonal space,
\[
 I_i=F_i=\frac{e_i(b_1,\ldots,b_n)}{\binom ni}
 \qquad(2\leq i\leq n).
\]
These $n-1$ functions are algebraically independent: the elementary
symmetric map identifies the quotient of the trace-zero diagonal space
by the finite permutation group with affine $(n-1)$-space. For generic
values of these functions, the plane parameter makes $J_r$ nonconstant.
The joint map to $(I_2,\ldots,I_n,J_r)$ is therefore dominant.

Finally, scale the third frame vector. This leaves $I,B,W$, every $I_i$,
and $J_r$ unchanged, while multiplying both $H_0$ and $Z_r$ by the square
of the scale. Since $r\geq3$ and $H_0\ne0$, a complex scale makes $H_0=1$.
On these frames the functions in the proposition are precisely
$(J_r,I_2,\ldots,I_n)$, whose image is dense. They are consequently
algebraically independent on the determinant orbit and its closure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-limits}]
A form depending on at most $s$ variables lies in a subspace variety whose coordinate ring contains only Schur modules of length at most $s$. Indeed the polynomial-functor decomposition of $\Sym^d\Sym^n$ is natural for linear substitutions. Restriction to an $s$-dimensional variable space takes its $S_\lambda$ summand to $S_\lambda\C^s$, which is zero when $\ell(\lambda)>s$. Thus the entire summand vanishes on every such subspace, and hence on the subspace variety. Independent padding uses at most $m^2+1<n^2$ variables for $m<n$. Every $u>0$ weight in Theorem~\ref{thm-iii-thm-family} has $n^2$ nonzero parts and therefore vanishes there.

Lemma~\ref{lem-iii-lem-unique} and Proposition~\ref{prop-iii-prop-partial} prove the basic-bracket assertions. If its row count exceeds $m^2+1$, the padded multiplicity is zero; otherwise the determinant already retains the sole ambient copy. Proposition~\ref{prop-iii-prop-partialalgebra} proves the polynomial ray-algebra assertion and the bound $K_n(s\lambda_{n,r})\geq p_n(s)$. The same universal span has dimension at most $p_n(s)$ on any permanent closure, so it cannot certify a strict advantage there. For $r=2$, Lemma~\ref{lem-iii-lem-binary}'s all-copy binary restriction argument applies at every degree, without the stable-range simplification of its formula.
\end{proof}

\section{An entire partial-Hessian coefficient algebra survives}
The preceding polynomial-algebra limitation extends to all binary coefficients of the partial Hessian when its variable count is at most $2n$.

\begin{theorem}[Binary second-order coefficient projection]\label{thm-iii-thm-jet}
Let $n\geq2$. For $2\leq r\leq2n$, let $W=\Span(x,y,z_3,\ldots,z_r)$ and $Z=\Span(z_3,\ldots,z_r)$. The projection of $r$-variable determinant pencils to
\[
 \begin{aligned}
 \mathcal J_{n,r}={}&\Sym^n\Span(x,y)
 \oplus\bigl(\Sym^{n-1}\Span(x,y)\otimes Z\bigr)\\
 &\oplus\bigl(\Sym^{n-2}\Span(x,y)\otimes\Sym^2Z\bigr).
 \end{aligned}
\]
is dominant. The same is true for permanent pencils of the same size. Consequently the ambient polynomial algebra generated by the coefficients of $F(x,y,0)$ and of $H_r(F)(x,y,0)$ restricts injectively to $\Det_n$.
\end{theorem}
\begin{proof}
It suffices to treat $r=2n$ and then set unnecessary variables to zero. Put $N=n-1$, $Z=\bigoplus_{i=1}^{N}V_i$, $V_i=\Span(z_{i1},z_{i2})$. Choose distinct $a_1,\ldots,a_n$, let $\ell_i=y-a_ix$, and write $\Delta=\prod_i\ell_i$. Define a matrix of linear forms by
\[
 A_{ii}=\ell_i,\quad
 A_{ij}=z_{i1}+2z_{j1},\quad A_{ji}=z_{i2}+2z_{j2}\quad(i<j<n),
\]
and $A_{in}=z_{i1}$, $A_{ni}=z_{i2}$ for $i<n$. Its quadratic transverse part is
\[
 \pm\sum_{i<j}\frac{\Delta}{\ell_i\ell_j}A_{ij}A_{ji},
\]
with plus for the permanent and minus for the determinant. Only transpositions contribute at transverse degree two.

Let $H_n=\{(c_i)\in\C^n:\sum c_i=0\}$ and put
\[
 U_{ij}=\Span(z_{i1}+2z_{j1},z_{i2}+2z_{j2}),\quad U_{in}=V_i.
\]
We claim that the map
\[
 \bigoplus_{i<j}U_{ij}\otimes Z\longrightarrow H_n\otimes\Sym^2Z,
 \qquad (u\otimes v)_{ij}\longmapsto(e_i-e_j)\otimes uv
\]
is onto. A functional in its dual kernel is represented by symmetric bilinear forms $Q_i$ on $Z$, with $Q_n=0$, such that $Q_i-Q_j$ kills $U_{ij}$ in either argument. The edges to $n$ imply $Q_i(V_i,Z)=0$. The edge $i,j$ then kills the $V_i$ diagonal block of $Q_j$ and the $V_j$ diagonal block of $Q_i$. Every remaining block involves three distinct indices. For $i<j<k<n$, write
\[
 A=(Q_i)_{jk},\quad B=(Q_j)_{ik},\quad C=(Q_k)_{ij}.
\]
The three edge conditions give $B=2A$, $C=2A^t$, and $C=2B$. Hence $A^t=2A$, and transposing gives $A=4A$, so all three blocks vanish. All $Q_i$ are zero, proving the claim.

The residue map
\[
 \Sym^{n-2}\Span(x,y)\longrightarrow H_n,
 \quad f\longmapsto\left(\frac{f(1,a_i)}{\prod_{j\ne i}(a_i-a_j)}\right)_i
\]
is an isomorphism: partial fractions put its image in $H_n$, and vanishing at the $n$ distinct points proves injectivity. It takes $\Delta/(\ell_i\ell_j)$ to $(e_i-e_j)/(a_i-a_j)$. Varying any off-diagonal matrix entry by a linear form in $Z$ thus gives the claimed surjective map onto all quadratic transverse coefficients, with no constant or linear transverse terms.

Varying diagonal entry $i$ by a linear form in $Z$ gives $(\Delta/\ell_i)Z$ modulo transverse degree at least three. The $n$ binary forms $\Delta/\ell_i$ form a basis of degree $n-1$, so these variations supply all linear transverse coefficients. Finally varying diagonal entries by $x$ and $y$ supplies all binary degree-$n$ coefficients; their possible quadratic contributions are removed using the already obtained quadratic directions. The complete differential is surjective.

A polynomial map with a surjective differential has injective coordinate pullback in characteristic zero. One direct proof restricts to a linear right inverse at the chosen point, translates source and target, and observes that substitution $t\mapsto t+O(t^2)$ preserves the lowest nonzero homogeneous term of every polynomial. This proves dominance.

Each Hessian entry along $z=0$ differentiates at most two transverse variables, and therefore depends only on $\mathcal J_{n,r}$. The same holds after taking the determinant and extracting its binary coefficients. The stated algebra is a subalgebra of the coordinate algebra on $\mathcal J_{n,r}$, proving its injection.
\end{proof}

For a finite-dimensional highest-weight space $E$ of fixed degree and weight contained in this algebra, Theorem~\ref{thm-iii-thm-jet} gives
\[
 \dim\operatorname{res}_{\Perm_{m,n}}E\leq\dim E
 =\dim\operatorname{res}_{\Det_n}E\leq K_n(\wt E).
\]
It therefore excludes multiplicity advantages certified by those functions. Under independent padding, every useful partial Hessian falls into this range if $m^2+1\leq2n$; with internal padding, the corresponding sufficient condition is $m^2\leq2n$. These statements do not assert that the algebra exhausts the entire ambient highest-weight space of every weight.

\section{Necessary shapes at a polynomial padding scale}\label{sec-iii-sec-largepadding}
The following limitations apply to every highest-weight polynomial, beyond
the Hessian algebras. They use independent padding throughout. Their numerical
scale agrees with the exponent in the internally padded no-occurrence theorem,
but the proof is a direct comparison of the two coordinate rings and does not
transfer that theorem between padding conventions.

We prove Theorem~\ref{thm-iii-thm-staircase} below.

We give the coefficient-support statement and determinant constructions
needed for this all-copy comparison. A coefficient generator of
$\Sym^d(\Sym^n\C^r)$ is a monomial of degree $n$ in the $r$ variable
directions; a polynomial in such generators is a function on forms.

\begin{lemma}[Support of every highest-weight copy]\label{lem-iii-lem-nestedsupport}
Let $\lambda\vdash nd$ have $r$ parts. Every highest-weight vector of
weight $\lambda$ in $\Sym^d(\Sym^n\C^r)$ is a polynomial using only
coefficient generators $x^\alpha$ with
\[
 |\alpha|=n,\qquad \alpha_j+\cdots+\alpha_r\leq\lambda_j
 \quad(2\leq j\leq r).
\]
If the ambient multiplicity is positive, then $r\leq d$.
\end{lemma}
\begin{proof}
Use the polynomial ring on $r$ by $d$ matrices, with the general linear
group on the row directions and a second general linear group on columns.
The Cauchy decomposition identifies its row-highest-weight space of weight
$\lambda$ with $S_\lambda\C^d$, which is zero for $r>d$.
Products of flag minors with heights equal to the column lengths of
$\lambda$ span this space: their span is nonzero and stable under the
column group inside that irreducible module. Exactly $\lambda_j$ minor
factors have height at least $j$. A shorter minor uses none of rows
$j,\ldots,r$, and each longer minor uses a fixed matrix column at most
once in each of its monomials. Every monomial in the entire span therefore
has degree at most $\lambda_j$ in those rows of any fixed column.

The column multidegree $(n,\ldots,n)$ is
$(\Sym^n\C^r)^{\otimes d}$. The bound just proved applies separately
to every tensor factor. Taking column-permutation invariants gives the
stated subspace of $\Sym^d(\Sym^n\C^r)$. Distinct unordered products
of coefficient generators have disjoint column assignments, so this
symmetrization cannot conceal a forbidden generator by cancellation.
\end{proof}

\begin{lemma}[A determinant for a bounded coefficient support]\label{lem-iii-lem-mixedtrees}
Let $L$, $p$ variables $x$, $q$ variables $w$, and $R$ variables $y$ be
independent. Fix nonnegative integers $u,v$ and a homogeneous degree-$m$
form $f$ whose total degree in $y$ is at most $u+v+1$. Put
\[
 S=\binom{m+p}{p}\binom{R+u}{u}
   +\binom{m+q}{q}\binom{R+v}{v}-1.
\]
For every $n\geq\max(m,S)$ there is a homogeneous linear matrix of
size $n$ with determinant $L^{n-m}f$. The coefficient identity is defined
over $\Z$ in the coefficients of $f$. The case $R=0$ is allowed.
\end{lemma}
\begin{proof}
Make two rooted monomial trees. The first has vertices
$(\alpha,\gamma)$ with $|\alpha|\leq m$ in the $x$ variables and
$|\gamma|\leq u$ in all the $y$ variables. The second has vertices
$(\beta,\delta)$ with $|\beta|\leq m$ in $w$ and
$|\delta|\leq v$ in all of $y$. In each tree choose the parent by
removing the last nonzero coordinate. Orient the first tree away from
its root and the second toward its root, and label each edge by minus
the variable removed or added. Identify the roots, giving $S$ vertices,
and put an $L$ loop at every other vertex.

Consider a monomial $c x^\alpha w^\beta y^\eta
L^{m-|\alpha|-|\beta|-|\eta|}$ of $f$. If $\eta=0$, add an edge
from $(\alpha,0)$ in the first tree to $(\beta,0)$ in the second,
labelled $cL$. Otherwise choose one occurrence $y_i$ in $y^\eta$ and
split $\eta-e_i=\gamma+\delta$, with $|\gamma|\leq u$ and
$|\delta|\leq v$. Such a split exists because $|\eta|-1\leq u+v$.
Add an edge from $(\alpha,\gamma)$ to $(\beta,\delta)$ labelled
$c y_i$. Parallel edges contribute the sum of their labels to the
adjacency matrix. The central diagonal contains only the coefficient
loops furnished by this rule.

Every non-loop cycle passes through the common root and uses one
coefficient edge, with the unique tree paths before and after it.
Consequently a cycle cover selects one monomial of $f$ and loops at
all unused vertices. If $\eta=0$, its cycle has
$|\alpha|+|\beta|+1$ edges. Otherwise it has
$|\alpha|+|\beta|+|\eta|$ edges. In either case the permutation sign
cancels the signs of the tree edges. The resulting determinant term is
\[
 c x^\alpha w^\beta y^\eta
 L^{S-|\alpha|-|\beta|-|\eta|}.
\]
Its exponent is nonnegative, since the cycle uses distinct vertices.
Appending the block $LI_{n-S}$ and summing proves the identity.
This termwise argument also covers $S<m$ without introducing a negative
power in the intermediate polynomial.
\end{proof}

The preceding construction gives the following comparison. Suppose
$r=\ell(\lambda)$, $2\leq k\leq r$, $\lambda_k\leq s$, and
\[
 p+q=k-2,\qquad u+v=s-1,\qquad R=r-k+1.
\]
If $n\geq S$ with $S$ as in Lemma~\ref{lem-iii-lem-mixedtrees}, then
\begin{equation}\label{eq-iii-eq-mixedcomparison}
 q_{m,n}(\lambda)\leq K_n(\lambda).
\end{equation}
Indeed, let $P$ be any highest-weight vector of this weight in the
determinant ideal. A restriction of a translate of the padded permanent
to its first $r$ coordinates is $L^{n-m}f$. On the dense chart where
$L(e_1)\ne0$, an upper-unitriangular substitution takes $L$ to a scalar
multiple of $x_1$; it leaves $P$ invariant. By
Lemma~\ref{lem-iii-lem-nestedsupport}, deleting from $f$ the terms of degree
greater than $s$ in $x_k,\ldots,x_r$ leaves $P(x_1^{n-m}f)$ unchanged.
Lemma~\ref{lem-iii-lem-mixedtrees} represents the truncated padded form as a
size-$n$ determinant. Hence $P$ vanishes on the padded orbit and its
closure. This proves inclusion of the entire highest-weight ideal spaces,
and thus \eqref{eq-iii-eq-mixedcomparison}.

One more construction treats the first step of the staircase.
\begin{lemma}[A dominant coefficient-jet map]\label{lem-iii-lem-compressedjet}
Let $r\geq2$, $R=r-1$, $h=\lceil\sqrt R\rceil$, and $\ell\geq0$.
If
\[
 n\geq J=2h\binom{R+\ell}{\ell},
\]
the determinant-pencil map to all coefficients of
$\det A(1,y)$ of total $y$ degree at most $2\ell+2$ is dominant.
Consequently $K_n(\lambda)=a_\lambda(d,n)$ whenever
$\ell(\lambda)\leq r$ and $\lambda_2\leq2\ell+2$.
\end{lemma}
\begin{proof}
Assign each of the $R$ variable labels to a distinct pair $(a,c)$ in
$\{1,\ldots,h\}^2$, writing it as $y_{ac}$. For each $a$ make a
monomial tree of degrees at most $\ell$ oriented toward its root;
for each $c$ make another such tree oriented away from its root.
Label tree edges by their variables with positive sign. Join inward
root $a$ to outward root $c$ by the edge $y_{ac}$ when that label exists.
No roots are identified. This is an acyclic graph on $J$ vertices.
Its adjacency matrix $B$ is nilpotent after a topological ordering.
For $A_0=x_1I-B$, therefore, $\det A_0=x_1^J$ and
$A_0(1,y)^{-1}=I+B+B^2+\cdots$.

The inverse entry from inward vertex $(\alpha,a)$ to outward vertex
$(\beta,c)$ is the unique path monomial $y^\alpha y_{ac}y^\beta$.
These entries include every monomial of degree one through
$2\ell+1$: designate one factor as the bridge and split the remaining
factors into two groups of size at most $\ell$. Diagonal inverse entries
give one. The cofactor derivative from varying a matrix entry by $x_1$
therefore gives every such monomial, and varying an entry by one $y_i$
also gives every monomial of degree $2\ell+2$. If $n>J$, add
$x_1I_{n-J}$ before taking these derivatives.

Thus individual source coefficient directions give an identity minor
onto the detected coefficients. The corresponding polynomial map,
translated at $A_0$, has the form $t\mapsto t+O(t^2)$. Substitution
preserves the lowest nonzero homogeneous part of a polynomial, proving
injectivity of coordinate pullback and hence dominance. This particular
injectivity argument holds after every commutative base change; the
representation consequence here is over $\C$.
Finally Lemma~\ref{lem-iii-lem-nestedsupport} puts every highest-weight polynomial
with $\lambda_2\leq2\ell+2$ in the detected coefficient algebra. No
nonzero polynomial in that algebra can vanish on all determinant pencils.
The entire determinant ideal multiplicity space is zero, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-staircase}]
Grenet's size-$2^m-1$ affine representation
\citep[unnumbered theorem, p.~3]{Grenet} homogenizes to a determinant
of $z^{2^m-1-m}\per_m$: replace each affine entry $A(X)$ by
$zA(X/z)$ and compare degrees. Further diagonal $z$ entries give
containment of the entire independently padded orbit closure whenever
$n\geq2^m-1$. The integer inequalities
\[
 2^{189}\leq189^{25},\qquad 2^{190}-1>190^{25},\qquad
 191^{25}<2\cdot190^{25}
\]
are direct finite comparisons. Convexity of
$t\log2-25\log t$, together with its nonpositive values at $2$ and
$189$, proves $2^m-1\leq m^{25}$ for $2\leq m\leq189$.
Thus a gap in the stated range requires $m\geq190$.

For every $r\leq51$, apply Lemma~\ref{lem-iii-lem-mixedtrees} with $R=0$
and at most $25$ variables in each of the two trees. It represents
every $r$-variable $L^{n-m}f$ at size at most
$2\binom{m+25}{25}-1$. The ratio
\[
 \frac{2\binom{m+25}{25}}{m^{25}}
 =\frac2{25!}\prod_{i=1}^{25}(1+i/m)
 \leq\frac{26\cdot27}{2^{25}}<1
\]
decreases with $m\geq2$. Every highest-weight equation with at most
$51$ rows consequently vanishes on the padded closure by the same
restriction argument as \eqref{eq-iii-eq-mixedcomparison}. Hence $r\geq52$.
The essential-variable bound gives $r\leq m^2+1$, and
Lemma~\ref{lem-iii-lem-nestedsupport} gives $d\geq r$.

Since $R=r-1\leq m^2$ and $h\leq m$, Lemma~\ref{lem-iii-lem-compressedjet}
with $\ell=12$ detects every coefficient through degree $26$ at size
\[
 J\leq2m\binom{m^2+12}{12}
 \leq\frac{2\binom{16}{12}}{4^{12}}m^{25}
 =\frac{455}{2097152}m^{25}<n.
\]
The middle ratio is largest at $m=2$, by the product formula.
Thus $\lambda_2\leq26$ would give full ambient determinant
multiplicity, so a gap requires $\lambda_2\geq27$.

For $1\leq s\leq25$, put $k=54-2s$. Suppose
$\lambda_k\leq s$, choose $u=\lfloor(s-1)/2\rfloor$ and
$v=\lceil(s-1)/2\rceil$, and set $p=25-2u$, $q=25-2v$.
Then $0\leq u,v\leq12$, $p,q\geq1$, and $p+q=k-2$.
The bound $R=r-k+1\leq m^2$ gives, for $a=25-2j$,
\[
 \binom{m+a}{a}\binom{R+j}{j}
 \leq A_a B_j m^{25},\qquad
 A_a=\frac{\binom{a+2}{2}}{2^a},\quad
 B_j=\frac{\binom{j+4}{4}}{4^j}.
\]
Both inequalities follow by decreasing each product factor as $m$
increases. If $j\leq8$, then $a\geq9$, $A_a\leq55/512$, and
$B_j\leq5/4$, so $A_aB_j\leq275/2048$. If $j\geq9$, then
$A_a\leq3/2$ and $B_j\leq715/262144$, giving a smaller bound.
Here $A_a$ decreases for $a\geq1$, and
$B_{j+1}/B_j=(j+5)/(4j+4)$ shows its stated bounds.
The determinant size in \eqref{eq-iii-eq-mixedcomparison} is therefore at most
$(275/1024)m^{25}-1<n$, excluding the proposed gap. We have proved
$\lambda_{54-2s}\geq s+1$ for every $s$ in that range.
Together with $\lambda_2\geq27$, this is exactly the stated staircase.
Finally Corollary~\ref{cor-iii-padding-degree} gives
$d\ge\lfloor n/m\rfloor+1\ge m^{24}+1$ and
$\lambda_2\ge\lfloor n/m^2\rfloor+1\ge m^{23}+1$.
\end{proof}
\section{Stronger multiplicity bounds on the Hessian ray}
This section strengthens the permanent side of Corollary~\ref{cor-iii-cor-ray}. The determinant multiplicity is already exact there.

\begin{proposition}[Three copies at the second stretch]\label{prop-iii-three-copies}
For every $n\ge3$, the weight $\lambda_n$ of Corollary~\ref{cor-iii-cor-ray} satisfies
\[
 q_n(2\lambda_n)\ge3>1=K_n(2\lambda_n).
\]
More generally, for every $u\ge0$,
\[
 q_n(2u\lambda_n)\ge2u+1,\qquad
 q_n((2u+1)\lambda_n)\ge2u+1.
\]
These are lower bounds; no algebraic independence of three degree-two generators is asserted.
\end{proposition}
\begin{proof}
Use the full Hessian and normalized binary coefficients in \eqref{eq-iii-eq-binary}, and put $q=n^2(n-2)$ and $E=n+q$. Consider
\[
 W_1=(F_0F_2-F_1^2)H_0^2,\qquad
 W_2=F_0^2(H_0H_2-H_1^2),\qquad
 W_3=(F_0H_1-F_1H_0)^2.
\]
If an upper triangular $g$ has $ge_1=ae_1$ and $ge_2=be_1+ce_2$, its first three normalized binary coefficients are
\[
 a^nF_0,\quad a^{n-1}(bF_0+cF_1),\quad
 a^{n-2}(b^2F_0+2bcF_1+c^2F_2).
\]
The Hessian coefficients transform by the same formulas with $n$ replaced by $q$, and the extra factor $\det(g)^2$. Substitution gives
$W_i(F\circ g)=\det(g)^4a^{2E-2}c^2W_i(F)$.
Each $W_i$ therefore has highest weight $2\lambda_n$ and coefficient degree $2(n^2+1)$.

Let $J$ be the all-ones matrix, $Z_0=E_{11}$, and
$A_t=J+(t-n+2)Z_0$. An independent pair $A_0,Z_0$ extends to the first two columns of an element of $\SL_{n^2}$; the replacement $A_0\mapsto A_0+tZ_0$ preserves its determinant. Thus all following evaluations take place on the permanent orbit, with no additional Hessian scalar. Put
\[
 h=(n-2)^2,\quad \alpha=(n-1)!,\quad
 \beta=((n-3)!)^{n^2}(n-2)^{4(n-1)}(n-1)^{2n}.
\]
The permanent sum and \eqref{eq-iii-eq-perHessian} give
\[
 \per_n(xA_t+yZ_0)=\alpha x^{n-1}((t+2)x+y),\qquad
 H(\per_n)(xA_t+yZ_0)=\beta x^{q-h}(tx+y)^h.
\]
After removing the common nonzero polynomial factor
$\alpha^2\beta^2t^{2h-2}$, the evaluations of $(W_1,W_2,W_3)$ are
\[
 -\frac{t^2}{n^2},\qquad
 \frac{h(h-q)}{q^2(q-1)}(t+2)^2,\qquad
 \frac4{n^4}(t-(n-2))^2.
\]
For $h=1$ the second Hessian coefficient is zero and the same displayed formula holds. All three scalar factors are nonzero. The coefficient determinant of
$t^2,(t+2)^2,(t-(n-2))^2$ in the basis $(t^2,t,1)$ is $4n(n-2)$, so the three restrictions are independent. Corollary~\ref{cor-iii-cor-ray} gives the determinant multiplicity $h_n(2)=1$.

The three residual quadratics span every polynomial of degree at most two. Their $u$-fold products span every polynomial of degree at most $2u$, of dimension $2u+1$. Multiplication by the common polynomial factor to the $u$th power preserves that dimension. These products all have highest weight $2u\lambda_n$, proving the even bound. Multiplication by the nonzero highest-weight function $Z$ of weight $\lambda_n$ is injective in the permanent coordinate ring, a domain, and proves the odd bound.
\end{proof}

\begin{proposition}[An integral cubic Hessian identity]\label{prop-iii-cubic-hessian-identity}
For a $3\times3$ matrix $X=(x_{ij})$, put $P=\per_3(X)$, $D=\det_3(X)$ and $\Pi=\prod_{i,j}x_{ij}$. Then, as an identity over $\mathbb Z$,
\[
 \det\Hess_9P=64\Pi-2PD^2.
\]
\end{proposition}
\begin{proof}
Under row and column scaling, put $\chi=\prod_i u_i\prod_jv_j$. The two degree-three polynomials $P,D$ scale by $\chi$, and the entry-space transformation has determinant $\chi^3$. Hessian covariance shows that its determinant scales by $\chi^3$, as does the right side. On the dense open set with nonzero first row and column we may therefore normalize
\[
 X=\begin{pmatrix}1&1&1\\1&a&b\\1&c&d\end{pmatrix}.
\]
For a row vector $w$ set
$M(w)=\left(\begin{smallmatrix}0&w_3&w_2\\w_3&0&w_1\\w_2&w_1&0\end{smallmatrix}\right)$.
If the rows of $X$ are $u,v,w$, its Hessian has blocks
\[
 \begin{pmatrix}0&M(w)&M(v)\\M(w)&0&M(u)\\M(v)&M(u)&0\end{pmatrix}.
\]
Here $M(u)=J-I$, $M(u)^{-1}=(J-2I)/2$, and the bottom $6\times6$ block has determinant $-4$. Its Schur complement gives $\det\Hess P=\tfrac12\det T$, where
$T=M(w)(J-2I)M(v)+M(v)(J-2I)M(w)$. Its upper-triangular entries are
\begin{align*}
T_{11}&=-2(a-b)(c-d),&T_{22}&=-2(b-1)(d-1),&T_{33}&=-2(a-1)(c-1),\\
T_{12}&=ad-a+bc+2bd+b-c+d,\\
T_{13}&=2ac+ad+a+bc-b+c-d,\\
T_{23}&=-ad+a-bc+b+c+d+2.
\end{align*}
Put $e=ad+b+c$ and $o=bc+a+d$. Expanding
\[
 \det T=T_{11}T_{22}T_{33}+2T_{12}T_{13}T_{23}
 -T_{11}T_{23}^2-T_{22}T_{13}^2-T_{33}T_{12}^2
\]
gives $128abcd-4(e+o)(e-o)^2$. Since $P=e+o$, $D=e-o$ and $\Pi=abcd$, the identity follows on the dense open set. Both sides have integer coefficients, so equality of their coefficients proves it over $\mathbb Z$.
\end{proof}

\begin{theorem}[A stronger cubic ray bound]\label{thm-iii-cubic-ray-bound}
For $\lambda=(13,3,2^7)$ and every $s\ge1$,
\[
 q_3(s\lambda)\ge C_s>h_3(s)=K_3(s\lambda),\qquad
 C_s=[z^s]\frac{1}{(1-z)(1-z^2)(1-z^3)\prod_{j=2}^9(1-z^j)}.
\]
The coefficient degree is $10s$. The first six values of $C_s$ are $1,3,5,9,14,24$.
\end{theorem}
\begin{proof}
We first prove dominance of the map from a pair of matrices $(A,B)$ to the binary pair
\[
 (\per_3(xA+yB),\ H(\per_3)(xA+yB))\in
 \Sym^3(\C^2)^*\oplus\Sym^9(\C^2)^*.
\]
At the integer point
\[
 A=\begin{pmatrix}4&1&-1\\1&4&3\\4&0&-1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&-2&-4\\4&-1&-2\\4&-1&2\end{pmatrix},
\]
order the source coordinates by the nine entries of $A$ in row order followed by those of $B$. For target coordinates use the four evaluations $P(A+tB)$, $t=0,1,2,3$, followed by the ten evaluations $H(P)(A+tB)$, $t=0,\ldots,9$. These are invertible Vandermonde changes from coefficient coordinates. For either polynomial $p$, its row is
\[
 (\partial_0p,\ldots,\partial_8p,t\partial_0p,\ldots,t\partial_8p)_{A+tB}.
\]
The derivatives of $P$ are the six-term permanent derivatives. Proposition~\ref{prop-iii-cubic-hessian-identity} gives the other derivatives explicitly:
\[
 \partial_kH(P)=64\prod_{j\ne k}x_j-2(\partial_kP)D^2-4PD(\partial_kD).
\]
Thus every one of the $252$ Jacobian entries is specified by integer additions and multiplications. Exact elimination on its columns $0,1,\ldots,13$ gives a determinant congruent to $8357$ modulo $1000003$. This nonzero integer minor proves dominance in characteristic zero. It can also be checked without the compact identity: form the Hessian from the six permanent monomials and differentiate its determinant by cofactors; the two formulas agree entry by entry.

Every independent pair $A,B$ extends to an $\SL_9$ basis, by rescaling one of the seven complementary vectors. Hessian covariance then realizes the same pair on the permanent orbit. Independent pairs are dense, so the complete polynomial algebra on the binary pair injects into the permanent coordinate ring.

In pair bidegree $(a,b)$ the binary representation is
$\Sym^a\Sym^3\C^2\otimes\Sym^b\Sym^9\C^2$.
A binary highest weight $(\rho_1,\rho_2)$ lifts to the full highest weight
$(\rho_1+2b,\rho_2+2b,(2b)^7)$, by the determinant-square covariance. Take $a=b=s$ and $(\rho_1,\rho_2)=(11s,s)$. For second weight $k\le s$, the number-of-generators bounds in either symmetric power are inactive; the weight dimension is
\[
 w_k=[z^k]\frac1{\prod_{i=1}^3(1-z^i)\prod_{j=1}^9(1-z^j)}.
\]
Subtracting $w_{s-1}$ from $w_s$ gives exactly $C_s$. Injectivity preserves this entire highest-weight space. Finally its series is the product of $\sum h_3(s)z^s$ with $\prod_{j=1}^9(1-z^j)^{-1}$. The distinct terms of core degrees $s$ and zero show $C_s>h_3(s)$ for $s\ge1$. Corollary~\ref{cor-iii-cor-ray} gives the exact determinant side.
\end{proof}
\section{Discriminant equations and their limits}\label{sec-iii-discriminant}
This section identifies an explicit irreducible equation copy, whose nonvanishing can be certified without asserting a comparison of complete multiplicity spaces.

\begin{theorem}[A rectangular discriminant copy]\label{thm-iii-discriminant}
Let $m\geq3$, put $N=m^2$, and work over $\mathbb C$.
Here $V=\mathbb C^N$ is the argument space, forms lie in
$\operatorname{Sym}^m V^*$, and coefficient functions of degree
$D$ lie in $\operatorname{Sym}^D(\operatorname{Sym}^m V)$.
We use $g\cdot F=F\circ g^{-1}$, hence
$(g\cdot h)(F)=h(F\circ g)$.
Let $5\leq k\leq2m$. This is precisely the range, among
$5\leq k\leq N$, in which the restriction discriminant of the
permanent is not identically zero.
Define
\[
 D=k(m-1)^{k-1},\qquad \delta=m(m-1)^{k-1},\qquad
 \lambda=(\delta^k).
\]
There is an explicit highest-weight polynomial $h$ of coefficient
degree $D$ and weight $\lambda$, namely the discriminant of the
restriction to the first $k$ variables, with these properties.

Its generated irreducible module $W$ is contained in the ideal of
the determinant orbit closure, while its restriction to the
permanent orbit closure is nonzero and therefore injective on $W$.
With this explicit dual convention, $W$ has positive polynomial
type $S_\lambda V$. For normalized Haar measure, and any
$U(N)$-invariant Hermitian inner product on $W$, one has
\begin{equation}\label{eq-iii-discriminant-haar}
 \int_{U(N)}|h(g\cdot F)|^2\,dg
   =\frac{\|h\|^2}{\dim W}\sum_{j=1}^{\dim W}|h_j(F)|^2,
 \qquad
 \dim W=\prod_{i=1}^k\prod_{j=k+1}^{N}
                     \frac{\delta+j-i}{j-i},
\end{equation}
where $(h_j)$ is an orthonormal basis of $W$.
This integral is zero at $F=\det_m$ and strictly positive at
$F=\operatorname{per}_m$.

There is also a positive integer Gaussian certificate. Normalize
the discriminant to have primitive integer coefficients, let
$A:\mathbb C^k\longrightarrow\mathbb C^N$ have independent
matrix entries, and write
\[
 H_m(A)=\operatorname{Disc}_{k,m}(\operatorname{per}_m\circ A)
        =\sum_{|\alpha|=mD}c_\alpha A^\alpha.
\]
Then $H_m$ is a nonzero integer polynomial, and for independent
standard complex Gaussian entries $Z$ normalized by
$\mathbb E|Z_{ij}|^2=1$,
\begin{equation}\label{eq-iii-discriminant-gaussian}
 \mathbb E|H_m(Z)|^2=\sum_\alpha c_\alpha^2\alpha!\ \geq1.
\end{equation}
For the determinant in place of the permanent, the polynomial
and expectation are identically zero. There exists an integer
matrix $A$ with all entries in $\{0,1,\ldots,mD\}$ and
$H_m(A)\ne0$.

This separates a specified irreducible copy, not the total
multiplicities of its isomorphism type. It proves neither
$q_m(\lambda)>K_m(\lambda)$ nor
$K_m(\lambda)=0$. Moreover the analogous degree-$n$
discriminant construction vanishes on every positively padded
form $\ell^{n-m}f_m$, so it supplies no such separator when
$n>m$.
\end{theorem}

\paragraph{Known inputs and the precise deduction.}
The geometric determinant input is \citet[Theorem~1.7, author version p.~3, proof p.~5]{ABV2017}: every linear determinant in at least five variables
defines a singular projective hypersurface. The permanent
singular-locus codimension is exactly $2m$, by
\citet[Corollary~1.2, p.~2; proof in \S6, p.~7]{Xie2026},
whose Theorem~1.1 computes dimensions of arbitrary proper
subpermanent varieties in characteristic different from two.
The earlier lower bounds are
\citet[Theorem~4.14, and Theorem~4.23 for $m\geq6$]{BCMV2025}.
The discriminant and its
invariance are \citet[Definition~5.20 and Corollary~5.21, p.~170]{Mukai}. Its degree and change-of-variable weight follow
from \citet[Theorem~1.3, equations~(1.4)--(1.6), pp.~1190--1191]{Benoist2012}, specialized to one equation; the
coefficient-degree specialization is also Example~1.8, p.~1192.
The second displayed formula of that example omits the factor
$d_1$ (written $m$ here) in the variable-change degree; we use equation~(1.4),
Theorem~1.3(1.6), and scalar dilation for the correct weight.
These known theorems are not reproved. The deduction below
identifies a concrete rectangular module and its Haar/Gaussian
certificates, and states explicitly why this does not compare
the total multiplicities or survive padding. No historical
priority claim is made for the underlying discriminant separator.

\begin{proof}
Let $X=\{\operatorname{per}_m=0\}\subset\mathbb P^{N-1}$.
The codimension equality $\operatorname{codim}\operatorname{Sing}
(\operatorname{per}_m)=2m$ implies that a general projective
$(k-1)$-plane misses $\operatorname{Sing}X$: its expected
intersection dimension is at most
$(k-1)+(N-1-k)-(N-1)=-1$.
Iterated Bertini on the smooth locus then makes its intersection
with $X$ smooth. This is the same linear-section argument used
in the cited proof of Alper--Bogart--Velasco Theorem~1.7, now
applied to the permanent's singular-locus codimension. Consequently
\[
 \operatorname{Disc}_{k,m}(\operatorname{per}_m\circ A)\ne0
\]
for $A$ in a nonempty Zariski-open subset of the space of linear
maps. In contrast, the cited determinant theorem makes
$\operatorname{Disc}_{k,m}(\det_m\circ A)=0$ for every $A$.
If a restriction is the zero form, its discriminant is zero as
well, so no exceptional lower-rank map changes this conclusion.

The upper endpoint is sharp. If $2m<k\leq N$, every projective
$(k-1)$-plane meets the projective singular locus of the permanent:
their dimensions sum to at least $N-1$. A full-rank restriction
is therefore singular at a point of that intersection, since all
ambient first derivatives vanish there. A restriction by a map of
rank less than $k$ is a cone with a nonzero vertex direction; its
homogeneous degree-$m$ polynomial and all first derivatives vanish
at any such vertex point. Thus its discriminant is zero as well.
This proves identically zero restriction discriminants for every
$k>2m$ in the stated ambient range.

The discriminant has coefficient degree $D=k(m-1)^{k-1}$.
Under substitution $x\mapsto Bx$ it transforms by
$\det(B)^\delta$, where $k\delta=mD$; thus
$\delta=m(m-1)^{k-1}$. Regard this determinant-character vector
as an element of the plethysm in $N$ variables using the first
$k$ coordinate vectors. It is killed by the raising operators
inside $\mathrm{GL}_k$, because it is a determinant character,
and by the raising operators from later coordinate indices,
because no such index occurs. It is therefore a highest-weight
vector of weight $(\delta^k,0^{N-k})$. Semisimplicity shows that
the module generated by this one vector is one irreducible copy
$W$ of that type, even if the ambient plethysm contains other
copies of the same type. The displayed Weyl dimension formula
is the usual formula with all equal-row factors canceled.

Every translate of $h$ vanishes on $\det_m$, and hence $W$
vanishes on its entire orbit closure. A full-rank map $A$ with
smooth permanent restriction can be completed to an invertible
change of the $N$ variables. Therefore some translate of $h$
is nonzero at $\operatorname{per}_m$. The restriction map from
$W$ to the permanent coordinate ring is equivariant and nonzero;
irreducibility makes it injective.

Averaging the rank-one Hermitian operator $h\otimes h^*$ over $U(N)$ gives an operator commuting with the irreducible action. Schur's lemma makes it scalar, and its trace fixes the scalar as $\|h\|^2/\dim W$. Applying the resulting quadratic form to evaluation at $F$ gives
\eqref{eq-iii-discriminant-haar}. At least one basis vector evaluates nontrivially
at the permanent, so its energy is strictly positive. Every
basis vector evaluates to zero at the determinant. This proof
uses compact integration only after identifying the actual
copy and its two restriction maps.

Choose the primitive integer equation of the discriminant,
as permitted by the rational discriminant construction in
\citet[Theorem~1.7, p.~1191]{Benoist2012}. The coefficients of
$\operatorname{per}_m\circ A$ are integer polynomials of degree
$m$ in the entries of $A$, so $H_m$ is integral and homogeneous
of degree $mD$. It is nonzero by the smooth-section argument.
For independent standard complex Gaussian variables, $\mathbb E[Z^\alpha\overline{Z^\beta}]=\delta_{\alpha\beta}\alpha!$, by angular integration and the elementary radial gamma integral. Expanding $|H_m(Z)|^2$ therefore gives
\eqref{eq-iii-discriminant-gaussian}; some nonzero integer coefficient has
square at least one, and every $\alpha!$ is a positive integer.
Finally a nonzero polynomial of total degree at most $mD$
cannot vanish on the entire grid
$\{0,\ldots,mD\}^{kN}$, by successive univariate interpolation.
This proves the finite integer witness bound. It does not
give a polynomial-time search through that grid or an efficient
evaluation procedure for its permanent coefficients.

For the two limitations, the kernel on one specified copy $W$
does not determine the kernel on the whole $\lambda$-isotypic
space: other copies may survive on the determinant, while other
independent copies may vanish on the permanent. Thus no total
multiplicity inequality follows from this argument.
If $n>m$, every nonzero $k$-variable restriction of
$\ell^{n-m}f_m$ has a linear factor and a positive-degree
remaining factor. If the linear factor repeats, its hypersurface
is singular along that hyperplane. Otherwise the hyperplane
meets the remaining positive-degree hypersurface in projective
space, and all first derivatives of the product vanish at their
intersection. Here $k\geq5$ ensures that this intersection is
nonempty. A zero restriction again has zero discriminant.
Hence the degree-$n$ discriminant vanishes on the entire padded
orbit closure. The displayed module and energy cannot remove
this padding obstruction by themselves.
\end{proof}

\paragraph{An explicit smooth five-variable cubic slice.}
For $m=3$, the following matrix provides a concrete witness to
the permanent nonvanishing in Theorem~\ref{thm-iii-discriminant}:
\[
 M(x)=\begin{pmatrix}
 x_1+x_2&x_3&x_4\\
 x_4&x_0&x_1\\
 x_2+x_3&x_1&x_0+x_2
 \end{pmatrix}.
\]
Writing $f=\operatorname{per}M$, direct expansion gives
\begin{align*}
 f={}&x_0^2x_1+x_0^2x_2+x_0x_1x_2+x_0x_2^2
        +x_0x_2x_4+2x_0x_3x_4\\
    &+x_1^3+x_1^2x_2+x_1x_2x_3+x_1x_3^2
        +x_1x_4^2+x_2x_3x_4.
\end{align*}
Here is a finite integer certificate of its smoothness, with its complete finite specification below. Put
$S=\mathbb Z[x_0,x_1,x_2,x_3,x_4]$, and form the coefficient
matrix of
\[
 \bigoplus_{j=0}^4 S_4\longrightarrow S_6,
 \qquad (g_j)_j\longmapsto\sum_{j=0}^4g_j\partial_{x_j}f.
\]
Order each monomial basis by decreasing lexicographic order on
its exponent tuple. The matrix has $210$ rows and $350$ columns;
column $70j+b$ corresponds to the $b$th degree-four monomial
times $\partial_{x_j}f$, with all indices starting at zero.
Keep all rows and select the following multiplier indices in
each derivative block:
\begin{center}
\begin{tabular}{r p{0.82\linewidth}}
\toprule
$j$ & Selected values of $b$ (inclusive intervals)\\
\midrule
0 & $0$--$69$\\
1 & $0$--$12$, $14$--$22$, $24$--$28$, $30$--$31$,
    $34$--$42$, $44$--$48$, $50$--$51$, $54$--$58$,
    $60$--$61$, $64$--$65$, $69$\\
2 & $0$--$12$, $15$--$22$, $25$--$28$, $35$--$42$,
    $45$--$48$, $55$--$58$\\
3 & $0$--$10$, $12$, $15$--$20$, $22$, $25$,
    $35$--$40$, $42$, $45$\\
4 & $0$--$8$, $10$, $12$, $15$--$18$, $35$\\
\bottomrule
\end{tabular}
\end{center}
The resulting $210\times210$ determinant, in the displayed
increasing row and column orders, is $94$ modulo $101$.
It is therefore a nonzero integer. After extension to
$\mathbb C$, every degree-six monomial belongs to the ideal
generated by the five partial derivatives. A common nonzero
projective zero of those derivatives would make all degree-six
monomials vanish, including the sixth power of a nonzero
coordinate, which is impossible. Thus $\{f=0\}\subset\mathbb P^4$
is smooth. This proof uses neither a numerical tolerance nor an
inference from a randomly sampled point.

The programs \emph{Discriminant Cubic Slice} and \emph{Independent Cubic Macaulay Check}, available through the workbench, reconstruct the integer permanent, all $73{,}500$ matrix entries, and the selected minor from this specification. Their computations give the residue $94$ independently.

Consequently the specified-copy separator at $m=3$ has
coefficient degree $D=80$ and rectangular weight $(48^5)$.
Five is the minimum possible number of rows for such a
highest-weight separating equation: the determinant-dimension formula proved in Section~\ref{sec-iii-higher-dimensions} gives dimension $2\cdot3^2+2=20$, equal to the full four-variable cubic coefficient dimension. A highest-weight equation with at
most four rows lies in the corresponding coefficient
subalgebra, so vanishing on the determinant forces it to be
zero. Theorem~\ref{thm-iii-discriminant} and the displayed smooth slice supply a nonzero
five-row equation. This row-minimality assertion concerns
specified polynomial equations, and does not assert a total
multiplicity gap at weight $(48^5)$.
\section{The trace stable range and the degree of a padded obstruction}
\label{sec-iii-weighted-tail}
This section proves that determinant equations cannot have small total
weight away from the first row. The underlying trace identity statement
is classical: Procesi identifies the multilinear trace identities by the
symmetric-group representations with at least $n+1$ rows
\citep[\S4, pp.~316--318, Theorem~4.3(a)]{Procesi1976}.
We give the elementary stable-range argument and then pass from traces
to all polynomial functions of the coefficients of a form. This latter
passage is needed to compare complete multiplicity spaces.

B\"urgisser, Ikenmeyer, and Panova already prove that every
highest-weight vector survives on the determinant closure when
$|\lambda|-\lambda_1\le md$ and $md^2\le n$
\citep[Proposition~2.4, arXiv version~3, p.~5; proof pp.~18--19]{BIP}.
Their result therefore gives equality with the ambient multiplicity
in its stated small-degree regime. The trace argument below replaces
that sufficient condition by $|\lambda|-\lambda_1\le n$; for padded
labels it enlarges the excluded degree range from $md^2\le n$ to
$md\le n$. The classical trace statement is credited to Procesi;
the comparison here concerns its consequence for all coefficient
polynomials of a fixed highest weight.

\begin{lemma}[The stable range of the formal trace algebra]
\label{lem-iii-trace-stable-range}
Fix $n\ge1$ and a finite number $L$ of matrix variables. Let
$\mathcal T_L$ be the polynomial algebra over $\C$ with one generator
$t_{[w]}$ for each cyclic equivalence class of nonempty words in
$X_1,\ldots,X_L$. Give this generator weight equal to the word length.
The evaluation homomorphism
\[
 t_{[i_1\cdots i_k]}\longmapsto
 \tr(A_{i_1}\cdots A_{i_k}),\qquad A_i\in\operatorname{Mat}_n(\C),
\]
is injective on the sum of the subspaces of total weight at most $n$.
\end{lemma}
\begin{proof}
An evaluated identity can be separated into its multihomogeneous parts
by independently scaling the $L$ matrices. Polarize a nonzero such
part of total weight $k\le n$, introducing a distinct matrix variable
for each occurrence of a letter. In characteristic zero, restitution
of this polarization is a nonzero product of factorials times the
original element. It is therefore enough to exclude multilinear
trace identities in $k$ distinct matrices.

Multilinear trace monomials correspond to permutations $\sigma\in S_k$:
each cycle contributes the trace of the word given by that cycle.
Cyclic order within a cycle and the order of the cycles give exactly
the relations already imposed in $\mathcal T_L$. Under the natural
pairing between endomorphisms of $(\C^n)^{\otimes k}$, these multilinear
trace functions correspond, up to replacing $\sigma$ by $\sigma^{-1}$,
to the permutation operators $P_\sigma$. Decomposable tensors
$A_1\otimes\cdots\otimes A_k$ span that endomorphism space, so an
identity among the trace functions would be an identity among the
$P_\sigma$. Apply it to $e_1\otimes\cdots\otimes e_k$. Since $n\ge k$,
its $k!$ permuted tensors are distinct basis elements. All coefficients
are zero. Restitution proves the asserted injectivity.
\end{proof}

Only nonempty words occur here. In particular $\tr(I)=n$ is a scalar,
not an additional independent generator. The identity matrix used to
normalize a determinant pencil below is distinct from the $L$ arbitrary
matrices of Lemma~\ref{lem-iii-trace-stable-range}.

\begin{lemma}[Injectivity for normalized coefficients]
\label{lem-iii-normalized-coefficients}
Write a normalized degree-$n$ form in $L+1$ variables as
\[
 F(t_0,t)=t_0^n+
 \sum_{1\le|\alpha|\le n}c_\alpha
                 t_0^{n-|\alpha|}t^\alpha,
 \qquad \wt(c_\alpha)=|\alpha|.
\]
Substitution of the coefficients of
$\det(t_0I+\sum_{i=1}^L t_iA_i)$ is injective on the entire vector
space of coefficient polynomials of total weight at most $n$.
\end{lemma}
\begin{proof}
Set $X(t)=\sum_i t_iX_i$. For every nonzero multi-index $\alpha$,
with $r=|\alpha|$, let
\[
 p_\alpha=[t^\alpha]\operatorname{Tr}(X(t)^r)\in\mathcal T_L,
\]
where formal trace sends a word to its cyclic generator.
This is a nonzero linear combination of generators with content
$\alpha$. Distinct multi-indices give disjoint sets of generators.
Consequently the $p_\alpha$ are linearly independent in the vector
space spanned by the generators of $\mathcal T_L$. Extend them to a
basis of that vector space. Taking its symmetric algebra shows that
$\C[p_\alpha:\alpha\ne0]$ is a polynomial subalgebra of $\mathcal T_L$.
Thus arbitrary polynomial expressions in the symmetrized traces are
formally independent, before evaluating at matrices.

Let $c_r(t)=\sum_{|\alpha|=r}c_\alpha t^\alpha$ and
$p_r(t)=\sum_{|\alpha|=r}p_\alpha t^\alpha$. Newton's identities for
$\det(t_0I+X(t))$ give, for $1\le r\le n$,
\[
 c_r(t)=\frac{(-1)^{r-1}}r p_r(t)
            +\text{a polynomial in }p_1(t),\ldots,p_{r-1}(t).
\]
Taking each coefficient in $t$ gives an invertible triangular
polynomial change of variables between the collections
$\{c_\alpha:1\le|\alpha|\le n\}$ and
$\{p_\alpha:1\le|\alpha|\le n\}$. Its diagonal coefficients are
$(-1)^{r-1}/r$, and it preserves weight. A nonzero coefficient
polynomial of weight at most $n$ therefore becomes a nonzero element
of $\mathcal T_L$ of that same weight. It cannot evaluate to zero by
Lemma~\ref{lem-iii-trace-stable-range}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-iii-weighted-tail}]
Take $L=n^2-1$. In the full coefficient space let $c_0$ denote the
coefficient of $t_0^n$, of weight zero. A coefficient polynomial $P$
homogeneous of ordinary degree $d$ has a unique expansion
\[
 P=\sum_M a_M c_0^{d-\deg M}M(c_\alpha),
\]
where $M$ ranges over monomials in the nonleading coefficients of
ordinary degree at most $d$. Setting $c_0=1$ is injective on this
fixed ordinary-degree space: the resulting distinct monomials $M$
still have the coefficients $a_M$. This does not assert injectivity
on the whole coefficient ring without its degree fixed.

A torus weight $\lambda$ in degree $d$ has
\[
 \sum_{\alpha\ne0}|\alpha|\,deg_{c_\alpha}M
       =nd-\lambda_1
\]
on every monomial of its normalized polynomial. If this number is at
most $n$, Lemma~\ref{lem-iii-normalized-coefficients} shows that every
nonzero polynomial of this weight stays nonzero on normalized
determinant pencils. The tuples $I,A_1,\ldots,A_L$ that form a basis
of $\operatorname{Mat}_n(\C)$ constitute a nonempty open subset.
Their pencils are invertible linear substitutions of the determinant.
A polynomial identity on the determinant orbit would vanish there
and hence on all tuples, contradicting the preceding injectivity.

This argument applies to every linear combination in the entire
highest-weight space of type $\lambda$. Its intersection with the
determinant ideal is zero. Complete reducibility then gives
$K_n(\lambda)=a_\lambda(d,n)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-iii-padding-degree}]
Let $a=n-m$. Pullback under $(\ell,f)\mapsto\ell^af$ embeds the
degree-$d$ coordinate space of the multiplication image into
\[
 \Sym^{ad}V\otimes\Sym^d(\Sym^mV),
\]
and the same conclusion for possible irreducible constituents holds
after restricting the residual form to the permanent orbit closure.
Pieri's rule adds a horizontal strip of length $ad$. Since such a
strip occupies at most one box per column, every occurring partition
satisfies $\lambda_1\ge ad$. Thus $nd-\lambda_1\le md$.
If $md\le n$, Theorem~\ref{thm-iii-weighted-tail} makes the determinant
multiplicity equal to the full ambient multiplicity, which bounds
the permanent multiplicity from above. A strict gap is impossible.

In general a gap therefore requires
$\sum_{i\ge2}\lambda_i>n$. Independent padding has at most $m^2+1$
essential variables, so $\ell(\lambda)\le m^2+1$ and
$\sum_{i\ge2}\lambda_i\le m^2\lambda_2$. This gives the second
inequality. Integer rounding gives the displayed bounds on $d$ and
$\lambda_2$.
\end{proof}

For example, the trace argument is still injective at weight $n$;
the first formal multilinear trace identity has weight $n+1$
\citep[Theorem~4.3(b) and Corollary~4.4(a), pp.~318--319]{Procesi1976}.
This explains the strict inequalities in
Corollary~\ref{cor-iii-padding-degree}. It does not assert that a
determinant equation, or a permanent multiplicity gap, occurs at the
first degree not excluded by the theorem.
\section{Restriction, ternary forms, and padding}\label{sec-iii-restriction}

\subsection{The restriction lemma}

We use the following convention to keep duals visible. If forms belong to
\(\Sym^n V\), their degree-\(d\) coordinate ring is a quotient of
\(\Sym^d(\Sym^n V^*)\), and its irreducible constituents are labeled
\(S_\lambda V^*\), \(\lambda\vdash nd\). Replacing \(V\) by its dual
recovers the usual polynomial coordinate convention. Multiplicity labels
and their comparisons are unchanged by this simultaneous dualization.

\begin{lemma}[Preservation of multiplicities under restriction]
\label{lem-iii-lem-restriction}
Let \(f\) be a degree-\(n\) form in \(N\) variables and let \(r\leq N\).
Let \(Y_f(r)\) be the closure of all substitutions of \(r\) linear
variables into \(f\). For each \(\lambda\vdash nd\) with
\(\ell(\lambda)\leq r\), its multiplicity in \(\C[Y_f(r)]_d\) equals
its multiplicity in the full orbit-closure coordinate ring of \(f\).
\end{lemma}
\begin{proof}
Choose a coordinate \(r\)-plane and the compatible Borel convention for
highest weights. In the ambient polynomial coordinate ring, a monomial
with zero weight in each position beyond \(r\) uses only coefficient
variables whose underlying monomials involve the first \(r\) variables.
The full weight-\(\lambda\) space therefore lies in this smaller
polynomial ring. Its raising equations are exactly the \(\GL_r\)
raising equations: operators with a later input index act as zero.

Let \(\pi\) restrict a form to the coordinate \(r\)-plane. For a
polynomial \(P\) in these coefficient variables, vanishing on the full
orbit is equivalent to vanishing on all \(\pi(gf)\), \(g\in\GL_N\).
The restrictions of invertible substitutions are dense among all linear
maps from the \(r\)-plane to the original variable space. Thus this is
equivalent to vanishing on \(Y_f(r)\). The two ideals have identical
intersections with the relevant highest-weight space. Subtract their
dimensions from the common ambient highest-weight multiplicity.
Complete reducibility over \(\C\) gives the assertion.
\end{proof}

\subsection{Why three rows never suffice}

\begin{proposition}[Ternary saturation]\label{prop-iii-prop-ternary}
For \(n\geq2\), every ternary degree-\(n\) form belongs to \(\Det_n\).
Consequently \(K_n(\lambda)\) equals the ambient plethysm multiplicity
whenever \(\ell(\lambda)\leq3\).
\end{proposition}
\begin{proof}
For a smooth plane curve \(C\) of degree \(n\) and genus \(g\),
\citet[Proposition~3.1(a), author version p.~9]{Beauville} constructs a linear determinantal
representation from a line bundle of degree \(g-1\) without sections.
Such a line bundle exists. If \(g=0\), use degree \(-1\). If \(g\geq1\),
the effective locus in \(\Pic^{g-1}(C)\) is the image of
\(C^{(g-1)}\), of dimension at most \(g-1\), whereas
\(\dim\Pic^{g-1}(C)=g\). Scaling one matrix row absorbs the nonzero
scalar in the determinantal representation.

An endomorphism substitution into \(\det_n\) is a limit of invertible
substitutions, because invertible matrices are Zariski dense in the
endomorphism space. Smooth ternary forms are dense among all ternary
forms. Closedness therefore proves the first assertion. No nonzero
polynomial in ternary coefficient variables vanishes on every ternary
form, so Lemma~\ref{lem-iii-lem-restriction} proves the second. Every other
orbit-closure coordinate ring is a quotient of the ambient ring; its
multiplicity cannot exceed this ambient value.
\end{proof}

\subsection{The two dimensions}

\begin{lemma}\label{lem-iii-lem-dimensions}
For \(n\geq2\), \(\dim\mathcal D_n=2n^2+2\). For \(n>m\geq2\),
the set \(\mathcal Z_{m,n}\) is closed and irreducible, has dimension
\(c_m+3\), and is the four-variable restriction variety of
\(\Perm_{m,n}\).
\end{lemma}
\begin{proof}
The determinant dimension is the affine-cone form of
\citet[Theorem~1.3, p.~614]{RV}, applied to hypersurfaces
in \(\PP^3\). Their projective dimension is \(2n^2+1\). To relate their
normalization to \eqref{eq-iii-eq-D}, work on the dense open subset where the
coefficient of \(x_0\) is invertible, multiply by its inverse, and extract
its determinant as a scalar. This gives the same projective image.

For the second assertion, projectivize multiplication:
\[
 \PP(V)\times\PP(\mathcal P_m)\longrightarrow\PP(\Sym^nV),
 \qquad ([\ell],[f])\longmapsto[\ell^a f].
\]
Its domain is projective, so its image is closed. Every fiber is finite:
a nonzero polynomial has finitely many linear factors up to scalar;
after choosing \([\ell]\), the class \([f]\) is determined. The image
therefore has dimension \(3+(c_m-1)\), and its affine cone has dimension
\(c_m+3\). The affine cone equals the set in \eqref{eq-iii-eq-Z}, including zero,
and is irreducible.

Because \(z\) is independent of the permanent variables, arbitrary
linear forms \(\ell\) and arbitrary permanent-pencil entries can be
prescribed simultaneously by an endomorphism substitution. Conversely,
every restriction of a substitution has exactly this product form.
Taking closures proves equality with the restriction variety.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-criterion}]
The Hilbert function of a nonzero standard graded domain of dimension
\(c\) agrees eventually with a polynomial of degree \(c-1\) and positive
leading coefficient. Lemma~\ref{lem-iii-lem-dimensions} and the strict inequality
give, for every sufficiently large \(d\),
\[
 \dim\C[\mathcal Z_{m,n}]_d>\dim\C[\mathcal D_n]_d.
\]
Decompose each side into Schur modules. Their dimensions are sums of
multiplicities times the same positive Schur dimensions. At least one
multiplicity on the permanent side is therefore greater. Restriction
preserves the corresponding full orbit-closure multiplicities, by
Lemma~\ref{lem-iii-lem-restriction}; Proposition~\ref{prop-iii-prop-ternary} forces the
partition to have exactly four rows.
\end{proof}

\subsection{The closed padding boundary}

\begin{lemma}\label{lem-iii-lem-boundary}
If \(\lambda\vdash nd\) has at most four rows and
\(\lambda_1\leq ad\), then \(q_{m,n}(\lambda)\leq K_n(\lambda)\).
If \(\lambda_1<ad\), the left side is zero.
\end{lemma}
\begin{proof}
Use a highest-weight polynomial \(P\) of weight \(\lambda\) in the
coefficient variables. First fix the padding factor to be \(x_0^a\).
Every surviving coefficient of \(x_0^a f\) has \(x_0\)-degree at least
\(a\). A degree-\(d\) coefficient monomial therefore has
\(x_0\)-weight at least \(ad\). If \(\lambda_1<ad\), evaluation is
zero. If \(\lambda_1=ad\), every coefficient factor must have exactly
that minimum degree. Evaluation then depends only on
\(f|_{x_0=0}\), a ternary form. By Proposition~\ref{prop-iii-prop-ternary}, this
ternary form is a limit of size-\(m\) linear determinants, and
\(x_0^a f|_{x_0=0}\) is a limit of size-\(n\) determinants by block
padding. Thus every such \(P\) belonging to the determinant ideal
vanishes on the product with fixed padding line.

For completeness, fixing the line loses no highest-weight equation.
Choose the Borel convention so that the orbit of \([x_0]\) in the space
of padding lines is open. A highest-weight polynomial transforms under
that Borel by a character. The vanishing just proved therefore holds
on a dense open set of padding lines and hence on all of
\(\mathcal Z_{m,n}\). The determinant ideal's highest-weight space
embeds in the padded ideal's highest-weight space. Subtracting from the
ambient multiplicity proves the inequality.
\end{proof}

\subsection{The two padding conventions}

\begin{proposition}\label{prop-iii-prop-independent-no-occurrence}
If $n\geq(m+1)^{25}$, every partition occurring in the coordinate ring
of $\Perm_{m,n}$ also occurs in that of $\Det_n$, in the same degree.
Thus independent-variable padding has no occurrence obstruction in this range.
\end{proposition}
\begin{proof}
The padding in \citet[Theorem~1.4, author version p.~3]{BIP} uses the
entry $X_{11}$ of the permanent matrix. Apply their theorem at permanent
size $m+1$. In the form
\[
             X_{11}^{\,n-m-1}\per_{m+1}(X),
\]
set the matrix $X$ equal to $\diag(z,A)$, where $A$ is an $m$ by $m$
matrix of independent variables. The resulting form is
$z^{n-m}\per_m(A)$. This is an endomorphism substitution and therefore
belongs to the orbit closure of the former padded permanent: invertible
linear substitutions are dense among all endomorphisms. The full orbit
closure $\Perm_{m,n}$ is consequently contained in that orbit
closure. Restriction of coordinate rings is equivariantly surjective,
so an irreducible representation occurring on $\Perm_{m,n}$ occurs
on the latter variety. The cited theorem puts it in $\C[\Det_n]$.
The degree is unchanged throughout.
\end{proof}

\subsection{A sufficient first-part bound and its scope}

The distinction between a necessary first-part condition and a sufficient
condition for injective restriction matters when every copy is compared.
The following elementary statement separates the two.

\begin{proposition}\label{prop-iii-prop-padding-safe-bound}
Let $n>m\geq1$, and let $X_{m,n}$ be the variety of forms
$\ell^{n-m}Q$ with $Q$ an arbitrary degree-$m$ form. If
$\lambda\vdash nd$ satisfies $\lambda_1\geq nd-m$, restriction to
$X_{m,n}$ is injective on the whole ambient highest-weight space of
weight $\lambda$. The condition $\lambda_1\geq d(n-1)$ alone does
not imply this injectivity.
\end{proposition}
\begin{proof}
Write a degree-$n$ form as
$\sum_{j=0}^n x_0^{n-j}F_j(v)$, where $F_j$ is homogeneous of degree
$j$ in the remaining variables. A coefficient monomial of weight
$\lambda$ has total transverse degree
$\lambda_2+\cdots+\lambda_r=nd-\lambda_1\leq m$.
Every coefficient appearing in it consequently belongs to one of
$F_0,\ldots,F_m$. These coefficients vary freely on the subfamily
$x_0^{n-m}Q$. Therefore a nonzero polynomial of that weight cannot
vanish on this subfamily, proving injectivity.

For the second assertion, take binary sextics, $n=6$, $m=2$, and write
\[
 F(x,y)=\sum_{i=0}^6\binom6i F_i x^{6-i}y^i.
\]
The quadratic polynomial
\[
 Q(F)=2F_0F_6-12F_1F_5+30F_2F_4-20F_3^2
\]
is a relative invariant of weight $(6,6)$. Indeed, the infinitesimal
upper unipotent action $D(F_i)=iF_{i-1}$ annihilates it: the
coefficients of $F_0F_5,F_1F_4,F_2F_3$ cancel separately. Reversing
the indices proves the lower-unipotent assertion, and the diagonal
weight is $(6,6)$. Thus $Q(gF)=\det(g)^6Q(F)$.
When $F=x^4q_2$, all $F_i$ with $i>2$ vanish, so $Q(F)=0$.
Equivariance proves vanishing on every $\ell^4q_2$.
Nevertheless $F_0^4Q$ is a nonzero degree-six highest-weight polynomial
of weight $(30,6)$. For example, its value on $x^6+y^6$ is $2$.
Its first part is $30=d(n-1)$, proving the claimed failure.
\end{proof}

Theorem~1.3 of the preprint \citet[arXiv:1204.4693v1, p.~2]{KL}
states injectivity under
$\lambda_1\geq\min\{d(n-1),dn-m\}$. The binary example has
$\min\{30,34\}=30$ and contradicts that unrestricted first branch.
The necessary conditions, the bound $\lambda_1\geq dn-m$ and their statements on the normalization are
unaffected. The comparison here is with the explicitly identified
preprint statement.

\section{Exact finite Jacobian certificates}\label{sec-iii-sec-jacobian}

\subsection{The parameter bound}

Let \(\Phi_m\) be the polynomial map in \eqref{eq-iii-eq-P}. The group
\[
 T=\{(u_1,\ldots,u_m,v_1,\ldots,v_m)\in(\C^*)^{2m}:
                      \prod_i u_i\prod_jv_j=1\}
\]
acts on a pencil by \(L_{ij}\mapsto u_iv_jL_{ij}\), preserving its
permanent. Its dimension is \(2m-1\). When every pencil entry is a
nonzero linear form, its stabilizer consists of
\(u_i=t,\ v_j=t^{-1}\), and has dimension one. A generic fiber of
\(\Phi_m\) therefore contains a \((2m-2)\)-dimensional orbit. The
dimension-of-fibers theorem gives
\begin{equation}\label{eq-iii-eq-torusbound}
 c_m\leq4m^2-2m+2.
\end{equation}
The other upper bound is the dimension \(\binom{m+3}{3}\) of the
ambient form space.

\paragraph{A small example by hand.}
At size two the four-variable image is already the entire ten-dimensional
space of quadrics. Over \(\C\), a linear change of variables writes any
quadric as a sum of at most four squares, including zero coefficients.
Pair the squares and use
\[
 x_1^2+x_2^2+x_3^2+x_4^2
 =\per\begin{pmatrix}
 x_1+\mathrm i x_2&x_3+\mathrm i x_4\\
 x_3-\mathrm i x_4&x_1-\mathrm i x_2
 \end{pmatrix}.
\]
Specializing variables covers the smaller ranks. Thus the ten-dimensional
rank in the first finite table also has a direct geometric explanation.
The same parameter bound at size seventeen is \(4\cdot17^2-34+2=1124\),
whereas the ambient dimension is \(\binom{20}{3}=1140\); there full
ambient dominance is impossible, and the certificate must attain the
parameter bound instead.

\subsection{The matrices and their entries}

The following specification uses only integer arithmetic and reduction
modulo \(101\). For \(1\leq m\leq17\), let
\begin{align*}
 s_0&=20261121+1009m,\\
 s_{t+1}&=(1664525s_t+1013904223)\bmod2^{32},\\
 b_t&=\lfloor s_{t+1}/2^{16}\rfloor\bmod101.
\end{align*}
The pencil is
\[
 L_m(x)_{ij}=\sum_{k=0}^3 b_{4(mi+j)+k}x_k,
 \qquad 0\leq i,j<m.
\]
Order the nonnegative quadruples \(\alpha\) with \(|\alpha|=m\) in
decreasing lexicographic order. Form the
\(\binom{m+3}{3}\times4m^2\) matrix
\begin{equation}\label{eq-iii-eq-jac}
 J_m(\alpha,4(mi+j)+k)
 =\alpha_k\per\bigl(L_m(\alpha)_{\widehat i,\widehat j}\bigr)
 \pmod{101}.
\end{equation}
Here the hats mean deletion of the specified row and column. This is
the differential of the coefficient map followed by evaluation of the
resulting form at the listed points. Evaluation need not be invertible:
it can only decrease the rank, which is the direction needed here.

For \(m\leq16\), scan columns from left to right, retaining a column
when it enlarges the span. Gaussian elimination uses the first available
nonzero pivot row. The selected square minors, in the original row and
column orders, have these residues:
\begin{center}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
\(m\)&rank&minor&\(m\)&rank&minor\\\midrule
1&4&1&9&220&67\\
2&10&11&10&286&67\\
3&20&64&11&364&42\\
4&35&49&12&455&87\\
5&56&85&13&560&25\\
6&84&28&14&680&69\\
7&120&25&15&816&73\\
8&165&59&16&969&8\\\bottomrule
\end{tabular}
\end{center}
At \(m=17\), retain the first \(1124\) rows and all columns except
\[
 \{68i+67:1\leq i\leq15\}
 \ \cup\ \{1091+4j:0\leq j\leq16\}.
\]
This is a \(1124\times1124\) minor; its determinant is \(88\) modulo
\(101\). The seed above becomes \(20278274\).

\subsection{How the arithmetic is certified}

For a numerical matrix \(A\), define
\[
 F(\varnothing)=1,\qquad
 F(S)=\sum_{j\in S}A_{|S|-1,j}F(S\setminus\{j\}).
\]
Induction on \(|S|\) proves that \(F(S)\) is the permanent using the
first \(|S|\) rows and the columns in \(S\). Set \(B([m])=1\) and
all other reverse coefficients to zero. In decreasing subset order,
for \(j\in S\), add
\[
 B(S)A_{|S|-1,j}\ \text{to }B(S\setminus\{j\}),
 \qquad B(S)F(S\setminus\{j\})\ \text{to }G_{|S|-1,j}.
\]
The chain rule gives \(G_{ij}=\partial\per(A)/\partial A_{ij}\),
the complementary permanent in \eqref{eq-iii-eq-jac}.

Every entry is also computed from the differentiated Ryser identity
\[
 \per(A)=\sum_{S\subseteq[m]}(-1)^{m-|S|}
                   \prod_{i=0}^{m-1}\Bigl(\sum_{j\in S}A_{ij}\Bigr).
\]
To verify the identity, expand the product as maps from rows to columns.
For a fixed map with image \(U\), inclusion--exclusion gives coefficient
\(\sum_{S\supseteq U}(-1)^{m-|S|}\), which is one when \(U=[m]\)
and zero otherwise. The surviving maps are precisely permutations.
After differentiation, prefix and suffix products of row sums compute
complementary products without division; thus zero row sums cause no
exception. Gray-code subset order updates each row sum by one matrix
entry. The two formulas agree entry by entry in all seventeen matrices.
The selected minor is then computed by exact modular elimination.

The \emph{Quaternary permanent dimension} verifier reconstructs these integer matrices and their selected minors; the arithmetic specification above fixes its inputs completely.
All rows, columns, coefficients, algorithms, and nonzero residues needed
to reconstruct the proof have been given above.

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-finite}]
Each displayed minor is the reduction of an integer minor. Its nonzero
residue implies that the characteristic-zero differential has at least
the displayed rank. For \(m\leq16\), this is the dimension of the full
target, so \(\Phi_m\) is dominant. At \(m=17\), the rank \(1124\)
equals the upper bound \eqref{eq-iii-eq-torusbound}. This proves the finite initial values. Theorem~\ref{sec-iii-p2ind-uniform}
below propagates equality with the parameter bound to every \(m\geq17\).
The cubic ambient bound is smaller through sixteen and larger thereafter;
indeed six times its difference from the parameter bound is
\(m^3-18m^2+23m-6\), positive for \(m\geq17\). This proves
the dimension formula. Substitution into Theorem~\ref{thm-iii-thm-criterion} gives the table.
For \(m\leq7\), already \(c_m+3\leq2(m+1)^2+2\), so the criterion
does not hold for any \(n>m\). For every other listed size, solve the
integer inequality \(c_m+1>2n^2\) directly. None has an equality case
\(c_m+1=2n^2\).
\end{proof}

\section{The uniform dimension formula}\label{sec-iii-p2ind-section}
The differential of a permanent projection is the span of the linear
multiples of its complementary permanents. The parameter count gives the
upper bound $4m^2-2m+2$: the row and column rescalings preserving the
permanent have dimension $2m-2$. To propagate equality, it suffices to
produce precisely the increment of this upper bound when a row and a column
are added. The proof below does this with a ternary normal slice. A fourth
variable separates the old tangent directions from the new ones.

The only finite inputs are the full-rank size seventeen projection, the seventeen
small path matrices listed below, and one boundary matrix together with its
first two coefficient jets. The insertion argument makes the last two
inputs uniform in the size. Every arithmetic operation is over the integers
or a specified prime field; the conclusions about generic ranks are over
$\mathbb C$.

\subsection{An exact bordered increment}
Let $E=\mathbb C^3$, and let $A(x)$ be an $m\times m$ matrix of
linear forms on $E$. Write $P(A)=\operatorname{per}(A)$ and
$G_{ij}(A)=\partial P/\partial A_{ij}$. For vectors $u(x),v(x)$
of linear forms, define
\[
 Q_A(u,v)=DP_A[uv^t]
          =\sum_{i,j}u_iv_jG_{ij}(A),\qquad
 R_A(u,v)=\tfrac12D^2P_A[uv^t,uv^t].
\]
Thus $P(A+tuv^t)=P(A)+tQ_A(u,v)+t^2R_A(u,v)+O(t^3)$.
The derivatives in $u,v$ below mean differentiation in independent
auxiliary coordinates, followed by substitution of the indicated
linear forms. Put
\begin{align*}
 a_i&=\partial_{u_i}Q_A=(Gv)_i,&
 b_j&=\partial_{v_j}Q_A=(G^tu)_j,\\
 t_i&=\partial_{u_i}R_A
          =D^2P_A[e_iv^t,uv^t],&
 t'_j&=\partial_{v_j}R_A
          =D^2P_A[ue_j^t,uv^t].
\end{align*}
All forms in
\begin{equation}\label{eq-iii-p2ind-border-C}
 \mathcal C_A(u,v)
 =E^*P(A)
   +\sum_i E^*a_i+\sum_j E^*b_j
   +\operatorname{span}\{t_i,t'_j:1\leq i,j\leq m\}
 \ \subseteq\operatorname{Sym}^{m+1}E^*
\end{equation}
have the same degree. This space is generated by $8m+3$ displayed
columns. If at least one of $u,v$ is nonzero, the identity
\begin{equation}\label{eq-iii-p2ind-border-scaling-relation}
 \sum_i u_i a_i-\sum_jv_jb_j=0
\end{equation}
is a nonzero relation on the corresponding $6m$ linear-multiple
columns. In particular,
\[
 \dim\mathcal C_A(u,v)\leq8m+2.
\]

\begin{lemma}[Bordered differential increment]\label{lem-iii-p2ind-borderlemma}
If some ternary data $A,u,v$ satisfy
\begin{equation}\label{eq-iii-p2ind-border-rank-hypothesis}
 \dim\mathcal C_A(u,v)=8m+2,
\end{equation}
then, with $c_m=\dim\mathcal P_m$,
\begin{equation}\label{eq-iii-p2ind-border-increment}
 c_{m+1}\geq c_m+8m+2.
\end{equation}
Consequently, if $m\geq17$ and $c_m=4m^2-2m+2$, the same
equality holds at $m+1$. \end{lemma}

\begin{proof}
Adjoin a fourth variable $\ell$, and write $W^*=E^*\oplus\mathbb C\ell$.
Extend $A,u,v$ to matrices and vectors of quaternary linear forms.
The condition \eqref{eq-iii-p2ind-border-rank-hypothesis} on their restrictions
to $\ell=0$ is a nonempty Zariski open condition on these
quaternary parameters. The condition that the differential image
\[
 T_A=\{DP_A[U]:U\in\operatorname{Mat}_m(W^*)\}
\]
have dimension $c_m$ is also nonempty and Zariski open. The
parameter space is irreducible, so both conditions hold
simultaneously for some quaternary $A,u,v$. No maximal-rank
assumption is made on the initial ternary matrix itself.

Consider the single family of quaternary pencils
\[
 B_\varepsilon=
 \begin{pmatrix}A&\varepsilon u\\
                 \varepsilon v^t&\ell\end{pmatrix}.
\]
Every permutation uses either the bottom-right entry, or one
entry from each off-diagonal block. Hence exactly
\begin{equation}\label{eq-iii-p2ind-border-exact-permanent}
 \operatorname{per}(B_\varepsilon)
       =\ell P(A)+\varepsilon^2Q_A(u,v).
\end{equation}
Differentiation in the bottom-right entry gives every form in
$W^*P(A)$. Differentiation in the upper-right and lower-left
entries, divided by $\varepsilon$, gives every form in
$\sum W^*a_i+\sum W^*b_j$, for $\varepsilon\ne0$.

The remaining $2m$ columns come from exact cancellations, not
from independently chosen deformations. Fix a constant vector
$h\in\mathbb C^m$. Vary the upper-right block by $\ell h$ and
the upper-left block by $-\varepsilon hv^t$, leaving all other
entries fixed. The differential of
\eqref{eq-iii-p2ind-border-exact-permanent} in that direction is
\begin{align*}
 \varepsilon\ell\,DP_A[hv^t]
  -\varepsilon\ell\,DP_A[hv^t]
  -\varepsilon^3D_AQ_A(u,v)[hv^t]
   &=-\varepsilon^3D^2P_A[hv^t,uv^t]\\
   &=-\varepsilon^3\sum_i h_it_i.
\end{align*}
Every entry of this parameter variation is a linear form, as
required. Varying instead the lower-left block by $\ell h^t$
and the upper-left block by $-\varepsilon uh^t$ similarly gives
$-\varepsilon^3\sum_jh_jt'_j$. Division by
$-\varepsilon^3$ is permitted in the differential image for
every nonzero $\varepsilon$.

Choose $8m+2$ of the fixed polynomial columns in
\eqref{eq-iii-p2ind-border-C} whose restrictions to $\ell=0$ are independent.
All belong to the differential image of this same
$B_\varepsilon$, for every $\varepsilon\ne0$.
Choose constant quaternary variations $U_1,\ldots,U_{c_m}$ such
that $DP_A[U_i]$ form a basis of $T_A$. Their derivatives at
$B_\varepsilon$ are
\[
 \ell DP_A[U_i]+\varepsilon^2D_AQ_A(u,v)[U_i].
\]
At $\varepsilon=0$ these become a basis of $\ell T_A$.
The combined $c_m+8m+2$ limit columns are independent: restriction
to $\ell=0$ first annihilates all coefficients of the selected
normal columns, and multiplication by the nonzero polynomial
$\ell$ is injective on $T_A$.

A coefficient minor of the combined columns is therefore a
polynomial in $\varepsilon$ with nonzero constant term. It is
nonzero at some $\varepsilon\ne0$, proving
\eqref{eq-iii-p2ind-border-increment}. Finally the torus upper bound increases
by exactly
\[
 [4(m+1)^2-2(m+1)+2]-[4m^2-2m+2]=8m+2,
\]
so equality propagates whenever the hypothesis is available.
\end{proof}

\subsection{A base pencil with seven relations}
\begin{lemma}\label{lem-iii-p2ind-baselemma}
For every $m\geq17$, some tridiagonal ternary pencil
$A_{ii}=\alpha_i x$, $A_{i,i+1}=y$, $A_{i+1,i}=\delta_i z$,
with all parameters nonzero, and endpoint vectors
$u=(x,0,\ldots,0,y)^t$, $v=(x,0,\ldots,0,z)^t$, satisfy
\begin{equation}\label{sec-iii-p2ind-base-lower}
\dim\mathcal C_A(u,v)\geq8m-4.
\end{equation}
\end{lemma}
\begin{proof}
We prove the lower bound by decomposing the coefficient space into cyclic characters. Write $L=m-1$ and $h=yz$.
For an interval of vertices define its continuant
\[
 P_{[a,b]}(x,h)=\operatorname{per}(A_{[a,b],[a,b]}),\qquad
 P_{[a,a-1]}=1.
\]
Its recurrence is
\begin{equation}\label{eq-iii-p2ind-base-continuant}
 P_{[a,b]}=\alpha_bxP_{[a,b-1]}
                   +\delta_{b-1}hP_{[a,b-2]}\quad(b>a),
 \qquad P_{[a,a]}=\alpha_ax.
\end{equation}
The two summands distinguish whether the last vertex is fixed or
paired with its predecessor. An interval of $s$ vertices is
homogeneous of weighted degree $s$ for $\deg x=1$, $\deg h=2$.
Put
\[
 D_i=\prod_{e=i}^{L-1}\delta_e,\qquad
 E_i=\prod_{e=0}^{i-1}\delta_e,
\]
with empty products one.

\paragraph{Exact endpoint formulas and character spaces.}
The complementary matching for a tridiagonal matrix consists of
the forced path between the removed row and column, and independent
matchings on the intervals outside that path. Thus the first
auxiliary derivatives of Lemma~\ref{lem-iii-p2ind-borderlemma} are exactly
\begin{align}
 a_i&=x y^iP_{[i+1,L]}+D_i z^{m-i}P_{[0,i-1]},\label{eq-iii-p2ind-base-a}\\
 b_i&=x E_i z^iP_{[i+1,L]}+y^{m-i}P_{[0,i-1]}.
                                                        \label{eq-iii-p2ind-base-b}
\end{align}
These formulas include the endpoints using empty intervals.
For $0<i<L$, differentiating the quadratic coefficient of
$\operatorname{per}(A+tuv^t)$ gives
\begin{align}
 t_i&=2x^2D_i z^{m-i}P_{[1,i-1]}
           +2xy^ihP_{[i+1,L-1]},\label{eq-iii-p2ind-base-t}\\
 t'_i&=2x^2y^{m-i}P_{[1,i-1]}
           +2xE_i z^ihP_{[i+1,L-1]}.
                                                        \label{eq-iii-p2ind-base-tp}
\end{align}
Indeed, the two selected columns are the endpoints. The other
selected row is either endpoint $0$ or endpoint $L$; the intervening
path is forced, leaving the indicated residual interval. The two
assignments of the rank-one entries give the factor $2$.
At the endpoints, with $M=P_{[1,L-1]}$,
\begin{equation}\label{eq-iii-p2ind-base-endpoints}
 t_0=t'_0=2xhM,\qquad t_L=2x^2zM,\qquad t'_L=2x^2yM.
\end{equation}

Let a primitive $m$th root $\omega$ act by
$(x,y,z)\mapsto(x,\omega y,\omega^{-1}z)$.
Equations \eqref{eq-iii-p2ind-base-a}--\eqref{eq-iii-p2ind-base-tp} show that $a_i,t_i$
have character $i$, and $b_i,t'_i$ have character $-i$ modulo $m$.
The polynomial $P=P_{[0,L]}$ has character zero.
Consequently different character spaces can be added independently.

\paragraph{Eight columns in each ordinary character.}
Fix $2\leq r\leq m-2$ and put $j=m-r$.
We will prove that the following eight columns are generically
independent:
\begin{equation}\label{eq-iii-p2ind-base-eight-columns}
 xa_r, ya_{r-1}, za_{r+1}, xb_j, yb_{j+1}, zb_{j-1}, t_r, t'_j.
\end{equation}
For this assertion specialize $\alpha_i=1$ and select the
$\delta_i$ as parameters. Each column has the unique form
$y^r p(x,h)+z^jD_rq(x,h)$, where $p$ has weighted degree $j+1$
and $q$ has weighted degree $r+1$. These two summands have different
integer weights, so they occupy disjoint monomial coordinates.
When the edges are nonzero, dividing the second component by
$D_r$ preserves rank. Write
\begin{equation}\label{eq-iii-p2ind-base-K}
 K=\frac{E_j}{D_r}
  =\frac{\prod_{e=0}^{\min(r,j)-1}\delta_e}
         {\prod_{e=\max(r,j)}^{m-2}\delta_e}.
\end{equation}
The eight resulting pairs $(p,q)$, in the order
\eqref{eq-iii-p2ind-base-eight-columns}, are
\begin{equation}\label{eq-iii-p2ind-base-pair-matrix}
\begin{array}{c|l|l}
 &p&q\\ \hline
1&x^2P_{[r+1,L]}&xP_{[0,r-1]}\\
2&xP_{[r,L]}&\delta_{r-1}hP_{[0,r-2]}\\
3&xhP_{[r+2,L]}&\delta_r^{-1}P_{[0,r]}\\
4&xP_{[0,j-1]}&Kx^2P_{[j+1,L]}\\
5&P_{[0,j]}&K\delta_jxhP_{[j+2,L]}\\
6&hP_{[0,j-2]}&K\delta_{j-1}^{-1}xP_{[j,L]}\\
7&2xhP_{[r+1,L-1]}&2x^2P_{[1,r-1]}\\
8&2x^2P_{[1,j-1]}&2KxhP_{[j+1,L-1]}.
\end{array}
\end{equation}
All entries in this display follow directly from
\eqref{eq-iii-p2ind-base-a}--\eqref{eq-iii-p2ind-base-tp}; in particular the long path
products have disappeared except for the single scalar $K$.

\paragraph{Interpreting cut limits correctly.}
For the moment regard $K$ as an independent nonzero scalar in
\eqref{eq-iii-p2ind-base-pair-matrix}. We allow some edges to tend to zero,
while keeping $\delta_r$ and $\delta_{j-1}$ nonzero. Such a limit
is a valid rank witness whenever it is approached by nonzero edges
with \eqref{eq-iii-p2ind-base-K} tending to the specified $K$.

There are two situations used below. If all zero edges are between
$\min(r,j)$ and $\max(r,j)-1$, they do not occur in the reduced
ratio \eqref{eq-iii-p2ind-base-K}; its value is the ratio of the fixed outer
products. If there are additionally equally many zero edges in
the left outer interval $[0,\min(r,j)-1]$ and the right outer
interval $[\max(r,j),m-2]$, with at least one on each side, then
any prescribed nonzero $K$ is possible. To see this, replace each
zero edge by $\tau$ times a nonzero constant. The powers of
$\tau$ in the outer products cancel. Adjust the constant of one
left edge to give the desired ratio; the other constants can be
one. For every $\tau\ne0$ all edges are nonzero, and the entries
of \eqref{eq-iii-p2ind-base-pair-matrix} have the stated finite limit.

Thus a nonzero limit minor proves a nonzero minor before taking
the limit. This is a rational row normalization followed by a
limit; it is not a claim about the rank of the literal pencil
obtained by simply setting its edges to zero.

\paragraph{Two exact insertion operations.}
The following operations on the normalized matrix preserve its
rank. They use only \eqref{eq-iii-p2ind-base-continuant}: inserting an isolated
vertex with diagonal $x$ at a zero edge multiplies every interval
continuant containing that vertex by $x$.

First suppose $r,j\geq6$, with zero edges at positions $2$ and
$m-4$. Insert one isolated vertex at each of these two cuts,
replacing each zero edge by two zero edges. Then
\[
 (m,r,j)\longmapsto(m+2,r+1,j+1).
\]
Every interval in the $p$ column of \eqref{eq-iii-p2ind-base-pair-matrix}
contains exactly one new vertex: prefixes contain the left one
and suffixes the right one. The same is true in the $q$ column.
The cuts are away from every endpoint shifted by one in that
display, since $\min(r,j)\geq6$. Accordingly every pair becomes
$(xp,xq)$. The distinguished nonzero edges $\delta_r$,
$\delta_{j-1}$ and the adjacent coefficients are merely
reindexed. The new outer zero-edge counts remain equal, so $K$
can keep its previous value by the preceding limit argument.
Multiplication by $x$ is injective in both components and
preserves the rank. The new pattern still has a left cut at $2$
and a right cut at the new position $(m+2)-4$, allowing repetition.

Second suppose $j-r\geq4$, with a zero edge at $r+1$.
Insert an isolated vertex there. This sends $(m,r,j)$ to
$(m+1,r,j+1)$. Every $p$ interval in
\eqref{eq-iii-p2ind-base-pair-matrix} contains the new vertex, including
$[r+2,L]$ and $[0,j-2]$; every $q$ interval avoids it.
Thus the pairs become $(xp,q)$. The cut lies in the middle
interval absent from the reduced ratio \eqref{eq-iii-p2ind-base-K}, so $K$
is unchanged. If instead $r-j\geq4$, a cut at $j+1$ gives
$(m+1,r+1,j)$ and pairs $(p,xq)$. The same endpoint check applies.
Both operations preserve injectivity and leave a cut at the
appropriate position for repetition.

\paragraph{Complete finite core certificate.}
It remains to supply finitely many starting matrices. Work
modulo $101$. Before imposing cuts, let $\delta_i$ be the
residue of $7i^2+13i+36$ in $\{1,\ldots,100\}$, replacing a
zero residue by $1$. Take the following cores.

For the nine pairs $(r,j)=(6+\max(-g,0),6+\max(g,0))$,
$-4\leq g\leq4$, put $\delta_2=\delta_{m-4}=0$ and $K=14$.
If $|g|=4$, also put $\delta_{\min(r,j)+1}=0$.
For the eight pairs $r+j=17$, $\min(r,j)\in\{2,3,4,5\}$,
put only $\delta_{\min(r,j)+1}=0$ and define $K$ by the exact
rational outer-product ratio \eqref{eq-iii-p2ind-base-K}. The residues of
these latter $K$ values are shown below. The edges appearing
in denominators in \eqref{eq-iii-p2ind-base-pair-matrix} are nonzero in all
these cases.

Expand the positive components in the ordered basis
$x^{j+1-2k}h^k$, $0\leq k\leq\lfloor(j+1)/2\rfloor$, followed
by the negative components in $x^{r+1-2k}h^k$,
$0\leq k\leq\lfloor(r+1)/2\rfloor$. Number these coefficient
rows from zero. All eight columns are used, in the displayed
order. The following ordered row lists have the stated nonzero
determinants modulo $101$:
\begin{center}
\begin{tabular}{rrrlr}
$r$&$j$&$K\bmod101$&ordered rows&determinant\\ \hline
10&6&14&$(0,1,4,2,3,5,6,7)$&73\\
9&6&14&$(0,1,4,2,3,5,6,7)$&58\\
8&6&14&$(0,1,4,2,3,5,6,7)$&16\\
7&6&14&$(0,1,4,2,3,5,6,7)$&8\\
6&6&14&$(0,1,4,2,3,5,6,7)$&53\\
6&7&14&$(0,1,5,3,2,6,7,8)$&51\\
6&8&14&$(0,1,5,3,4,6,2,7)$&72\\
6&9&14&$(0,1,6,3,4,7,2,8)$&20\\
6&10&14&$(0,1,6,3,4,7,2,8)$&90\\
2&15&34&$(0,1,9,3,4,10,6,7)$&51\\
15&2&34&$(0,1,2,3,4,5,6,7)$&16\\
3&14&61&$(0,1,8,3,4,9,6,7)$&88\\
14&3&61&$(0,1,3,4,2,5,6,7)$&93\\
4&13&88&$(0,1,8,3,4,9,6,7)$&23\\
13&4&88&$(0,1,3,2,4,5,6,7)$&24\\
5&12&82&$(0,1,7,3,4,8,6,2)$&83\\
12&5&82&$(0,1,4,2,3,5,6,7)$&40
\end{tabular}
\end{center}
The recurrence and the displayed row lists specify seventeen square matrices
without any choice of basis left implicit. Their entries are obtained by
summing the weights of matchings of each path interval. Gaussian elimination
in $\mathbb F_{101}$ gives the listed determinants. Each residue is nonzero,
so the corresponding rational minor is a nonzero polynomial. The program in the records recomputes them.

For any target $r,j\geq6$, first choose the core with the same
signed gap, truncated to $[-4,4]$. Repeated paired insertions
raise the smaller index from $6$ to $\min(r,j)$, preserving
the gap. If the desired absolute gap exceeds $4$, repeated
central insertions then raise the larger index to its target.
For $\min(r,j)\in\{2,3,4,5\}$ and $r+j\geq17$, start at
the corresponding size seventeen core and use central insertions.
Every ordinary character $2\leq r\leq m-2$, $m\geq17$, is
therefore covered. Its eight-column minor is nonzero for some
nonzero edge parameters, so it is nonzero on a nonempty Zariski
open set of the full Jacobi parameter space.

\paragraph{The three exceptional characters.}
Here put all $\delta_i=1$ and all $\alpha_i=1$ except
$\alpha_{m-2}=2$. Let $C_0=1,C_1=x$ and
$C_s=xC_{s-1}+hC_{s-2}$ denote the unperturbed continuants.
Consecutive $C_s,C_{s-1}$ are coprime in $\mathbb C[x,h]$.
Indeed, a common irreducible divisor divides $hC_{s-2}$.
If it does not divide $h$, repeat the recurrence until it divides
$C_0=1$, a contradiction. If it divides $h$, it is associated
to $h$, whereas $C_s(x,0)=x^s$ shows that $h$ is not a factor.
For the degree arguments below, $x,h$ have weights $1,2$.

Set
\[
 S_0=P_{[1,L]},\quad S_1=P_{[2,L]},\quad
 F=P_{[0,L-1]},\quad M=P_{[1,L-1]},\quad
 A_0=C_{m-3},\quad B_0=C_{m-4}.
\]
The single changed diagonal gives
\begin{align*}
 S_0&=(2x^2+h)A_0+xhB_0,&
 S_1&=xA_0+(h+x^2)B_0,\\
 F&=(2x^2+h)A_0+2xhB_0,&
 M&=2xA_0+hB_0.
\end{align*}

In character zero, the available columns span
\begin{equation}\label{eq-iii-p2ind-base-zero-basis}
 x^2S_0,\quad xhS_1,\quad hF,\quad xhM,\quad xy^m,\quad xz^m.
\end{equation}
For clarity, $xP=x^2S_0+xhS_1$;
$xa_0=x^2S_0+xz^m$ and $za_1=xhS_1+xz^m$;
$xb_0=x^2S_0+xy^m$; $ya_L=xy^m+hF$;
and $t_0=2xhM$. These identities recover all six displayed
forms, since $2\ne0$.
The two extreme monomials are independent of the balanced
polynomials in $x,h$. To prove that the four balanced forms
are independent, suppose their coefficients are $a,b,c,d$.
Their relation becomes
\begin{align*}
0={}&A_0\big(2ax^4+(a+b+2c+2d)x^2h+ch^2\big)\\
 &+B_0xh\big((a+b)x^2+(b+2c+d)h\big).
\end{align*}
Coprimeness and $\deg A_0=m-3>5$ imply that both coefficient
polynomials vanish. Their coefficients then give
$a=b=c=d=0$. Thus character zero has dimension at least six.

In character one, the space contains the four pure weight-one
forms
\begin{equation}\label{eq-iii-p2ind-base-one-basis}
 yP,\qquad x^2yM,\qquad x^2yS_1,\qquad xyF.
\end{equation}
The first two are $yP$ and $t'_L/2$. The identity
$za_2-xa_1-ya_0=-2x^2yS_1$ gives the third, and
$xa_1-xb_L=x^2yS_1-xyF$ gives the fourth.
After removing the factor $y$, a relation with coefficients
$a,b,c,d$ becomes
\begin{align*}
0={}&A_0x\big((2a+2b+c+2d)x^2+(2a+d)h\big)\\
 &+B_0\big(ah^2+(2a+b+c+2d)x^2h+cx^4\big).
\end{align*}
Now $\deg A_0>4$ and coprimeness again force all four
coefficients to vanish. Modulo pure integer weight one, the
columns $xa_1,ya_0,yb_0$ have the independent images
$x^2z^{m-1},yz^m,y^{m+1}$. Character one therefore has dimension
at least seven. Transposition together with $y\leftrightarrow z$
preserves this Jacobi pencil and exchanges $u,v$, so character
$-1$ has the same lower bound. All degree inequalities hold
throughout the stated range $m\geq17$.

\paragraph{One common pencil and the uniform consequences.}
Each ordinary-character minor and each exceptional-character
minor is nonzero at some point of the irreducible Jacobi parameter
space with nonzero $\alpha_i,\delta_i$. Their nonempty open
sets have nonempty finite intersection. At one common pencil,
the character dimensions therefore add to
\[
 8(m-3)+6+7+7=8m-4,
\]
proving \eqref{sec-iii-p2ind-base-lower}. This intersection step is essential:
the separate cut specializations are witnesses that the different
minor polynomials are nonzero, not simultaneous zero-edge choices.

\end{proof}

\subsection{Repairing the six remaining normal directions}
\begin{theorem}\label{sec-iii-p2ind-uniform}
For every $m\geq17$, there is a ternary pencil $A$ with endpoint-supported
linear vectors $u,v$ such that
\begin{equation}\label{sec-iii-p2ind-rank}
\dim\mathcal C_A(u,v)=8m+2.
\end{equation}
Consequently, if the four-variable permanent projection has dimension
$4m^2-2m+2$ at $m=17$, it has this dimension at every $m\geq17$.
\end{theorem}
\begin{proof}
We use the tridiagonal pencils and path continuants of the preceding lemma. In particular,
$L=m-1$, $h=yz$, $A_{ii}=\alpha_i x$, $A_{i,i+1}=y$,
$A_{i+1,i}=\delta_i z$, and
\[
 D_i=\prod_{e=i}^{L-1}\delta_e,\qquad
 E_i=\prod_{e=0}^{i-1}\delta_e,\qquad D=D_0=E_L.
\]
All parameters are initially nonzero. We work over
characteristic zero; reduction modulo $101$ will certify specified
nonzero rational minors.

\paragraph{General endpoint formulas and the seven base relations.}
Allow arbitrary endpoint linear forms
\[
 u=(U_0,0,\ldots,0,U_1)^t,\qquad
 v=(V_0,0,\ldots,0,V_1)^t.
\]
The path decomposition used in Lemma~\ref{lem-iii-p2ind-baselemma} gives
\begin{align}
 a_i&=V_0y^iP_{[i+1,L]}+V_1D_i z^{L-i}P_{[0,i-1]},
                                                    \label{sec-iii-p2ind-repair-a}\\
 b_i&=U_0E_i z^iP_{[i+1,L]}+U_1y^{L-i}P_{[0,i-1]}.
                                                    \label{sec-iii-p2ind-repair-b}
\end{align}
For $0<i<L$ the second auxiliary derivatives are
\begin{align}
 t_i&=2V_0V_1\bigl(U_0D_i z^{L-i}P_{[1,i-1]}
                         +U_1y^iP_{[i+1,L-1]}\bigr),
                                                    \label{sec-iii-p2ind-repair-t}\\
 t'_i&=2U_0U_1\bigl(V_0y^{L-i}P_{[1,i-1]}
                         +V_1E_i z^iP_{[i+1,L-1]}\bigr).
                                                    \label{sec-iii-p2ind-repair-tp}
\end{align}
At $i=0$ omit the first summand in each parenthesis, and at
$i=L$ omit the second. These are exact polynomial identities:
each complementary matching has a forced path and an independent
interval matching, while the two assignments of the rank-one
entries give the factor $2$.

Let $C(\varepsilon)$ be the coefficient matrix of the $8m+3$
columns defining $\mathcal C_A(u,v)$, when
\begin{equation}\label{sec-iii-p2ind-repair-endpoint-line}
 (U_0,U_1,V_0,V_1)
 =(x,y,x,z)+\varepsilon(y+2z,\,3x+4z,\,5y+6z,\,7x+8y).
\end{equation}
Its entries have degree at most three in $\varepsilon$. Write
$C=C_0+\varepsilon C_1+\varepsilon^2C_2+\cdots$.
At $\varepsilon=0$ the character decomposition of Lemma~\ref{lem-iii-p2ind-baselemma} applies.
There are eight columns in each character $2,\ldots,m-2$ and
nine columns in each of $0,1,-1$.

For later upper bounds we give all seven independent base
relations. Three have character zero:
\begin{align}
 xa_0+ya_L-xb_0-zb_L&=0,\label{sec-iii-p2ind-repair-scaling-base}\\
 K_{00}:=yb_1-\delta_0za_1+\alpha_0xa_0-\alpha_0xb_0&=0,
                                                    \label{sec-iii-p2ind-repair-K00}\\
 K_{01}:=t_0-t'_0&=0.                              \label{sec-iii-p2ind-repair-K01}
\end{align}
Two have character one:
\begin{align}
 K_{10}&:=\delta_0t_1-2xb_L+\alpha_0t'_L=0,
                                                    \label{sec-iii-p2ind-repair-K10}\\
 K_{11}&:=\alpha_L\delta_0
       (\delta_1za_2-ya_0+\alpha_1xa_1)\notag\\
 &\hspace{17mm}-\alpha_0\alpha_1
       (\delta_{L-1}zb_{L-1}-yP+\alpha_Lxb_L)=0.
                                                    \label{sec-iii-p2ind-repair-K11}
\end{align}
The remaining two are the transposed and gauged versions of
\eqref{sec-iii-p2ind-repair-K10}--\eqref{sec-iii-p2ind-repair-K11}, of character $-1$.
Here and below identities involving these $K$'s without a stated
endpoint specialization mean the displayed constant linear
combination of the corresponding columns.

For precision, the symmetry producing the two negative-character
relations is as follows. Transpose $A$, exchange $y,z$, and
conjugate by the diagonal matrix with entries $1/E_i$, in the
form $S^{-1}AS$. The upper and lower coefficients again become
$1,\delta_i$, while the endpoint pair becomes
$(U_0,U_1,V_0,V_1)=(x,Dy,x,D^{-1}z)$.
Next make the variable change $(y,z)\mapsto(ty,t^{-1}z)$ and
conjugate by $\operatorname{diag}(t^{-i})$, choosing
$t^m=D^{-1}$. This restores $(x,y,x,z)$. These operations are
invertible over $\mathbb C$, preserve the Jacobi family, exchange
characters $r,-r$, and take arbitrary endpoint perturbations to
arbitrary endpoint perturbations.

All five displayed identities follow by the left or right
continuant recurrence. For example, the two parentheses in
\eqref{sec-iii-p2ind-repair-K11}, at the base endpoints, equal respectively
$2\alpha_0\alpha_1D_1x^2z^{m-1}$ and
$2\alpha_LDx^2z^{m-1}$. The three character-zero relations are
independent: the Hessian columns distinguish $K_{01}$, and the
columns with index one distinguish $K_{00}$ from scaling.
In character one, $K_{10}$ has Hessian support and $K_{11}$ has
a nonzero $yP$ coefficient. The same argument applies after the
symmetry. Thus the seven relations are independent whenever the
parameters are nonzero. Lemma~\ref{lem-iii-p2ind-baselemma} proves the reverse generic rank
bound. Consequently
\begin{equation}\label{sec-iii-p2ind-repair-base-rank}
 \operatorname{rank}C_0=8m-4
\end{equation}
on a nonempty open set, and its kernel consists of these seven
relations, entirely in characters $0,1,-1$.

\paragraph{A universal upper bound of four for the first normal.}
This step is needed to control the second-order continuation.
It holds for arbitrary linear endpoint perturbations, not just
\eqref{sec-iii-p2ind-repair-endpoint-line}.
For general endpoint forms, direct use of the same recurrences
gives the exact identity
\begin{equation}\label{sec-iii-p2ind-repair-K11-general}
 K_{11}=2\alpha_0\alpha_1\alpha_LD\,
       xz^{L-1}(xV_1-zU_0)
          -\alpha_0\alpha_1(U_1-y)P.
\end{equation}
Indeed, its first parenthesis is
$2\alpha_0\alpha_1D_1x^2z^{L-1}V_1$, and its second is
$2\alpha_LDxz^LU_0+(U_1-y)P$. This proves
\eqref{sec-iii-p2ind-repair-K11-general}, including every endpoint factor.

We show that the first derivative of this identity lies in
$\operatorname{im}C_0$. The term involving $P$ already does.
The other terms are linear combinations of
\begin{equation}\label{sec-iii-p2ind-repair-five-pure}
 x^3z^{m-2},\quad x^2yz^{m-2},\quad x^2z^{m-1},
 \quad xyz^{m-1},\quad xz^m.
\end{equation}
Here are explicit base-column witnesses for all five.
For $r=2,3$, put $j=m-r$ and define
\begin{align}
 R_A(r)&=ya_{r-1}-\alpha_rx a_r-\delta_rza_{r+1}
       =-2\alpha_rD_r xz^{m-r}P_{[0,r-1]},
                                                    \label{sec-iii-p2ind-repair-RA}\\
 R_B(r)&=yb_{j+1}-\alpha_jxb_j-\delta_{j-1}zb_{j-1}
       =-2\alpha_jE_jx^2z^jP_{[j+1,L]}.
                                                    \label{sec-iii-p2ind-repair-RB}
\end{align}
The unwanted path branch cancels by one continuant recurrence;
the remaining branch is the displayed expression by the recurrence
at the other end. When $r=2$, the two residual polynomials span
$x^3$ and $xh$, because
$P_{[0,1]}=\alpha_0\alpha_1x^2+\delta_0h$ and
$P_{[L,L]}=\alpha_Lx$. Hence the first and fourth forms in
\eqref{sec-iii-p2ind-repair-five-pure} are available. When $r=3$ they span
$x^4$ and $x^2h$ provided
\begin{equation}\label{sec-iii-p2ind-repair-Delta}
 \Delta=\alpha_0\alpha_1\alpha_2\delta_{L-1}
       -\alpha_{L-1}\alpha_L(\alpha_2\delta_0+\alpha_0\delta_1)
       \ne0.
\end{equation}
This follows by expanding $xP_{[0,2]}$ and
$x^2P_{[L-1,L]}$; their coefficient determinant is precisely
$\Delta$. It supplies the second form in \eqref{sec-iii-p2ind-repair-five-pure}.
Finally
\begin{align*}
 \delta_1za_2-ya_0+\alpha_1xa_1
       &=2\alpha_0\alpha_1D_1x^2z^{m-1},\\
 \delta_0za_1-xP+\alpha_0xa_0
       &=2\alpha_0D xz^m
\end{align*}
supply the other two. Condition \eqref{sec-iii-p2ind-repair-Delta} defines a
nonempty open set: when all parameters equal one, $\Delta=-1$.

Thus $K_{11}$ has zero first normal on a nonempty open set.
The symmetry above proves the same assertion for its independent
negative-character counterpart. Scaling also has zero first
normal, since the polynomial relation
\begin{equation}\label{sec-iii-p2ind-repair-scaling-relation}
 U_0a_0+U_1a_L-V_0b_0-V_1b_L=0
\end{equation}
holds for every endpoint tuple; differentiating it gives its
first-order lift. These are three independent vectors in the
seven-dimensional base kernel. Therefore, generically,
\begin{equation}\label{sec-iii-p2ind-repair-first-upper}
 \operatorname{rank}\left(\ker C_0\longrightarrow
         \operatorname{coker}C_0,\quad k\longmapsto[C_1k]\right)
 \leq4.
\end{equation}
The witnesses above for $K_{11}$ use only the complete character
blocks $0,1,2,3$, and the transposed witnesses use only
$0,-1,-2,-3$.

\paragraph{The finite-order rank lemma and the complete boundary projection.}
We record the elementary linear algebra used below. Let
$M(\varepsilon)=M_0+\varepsilon M_1+\varepsilon^2M_2+\cdots$.
Let $r_0=\operatorname{rank}M_0$ and let $r_1$ be the rank of
\[
 N_1:\ker M_0\longrightarrow\operatorname{coker}M_0,
 \qquad k_0\longmapsto[M_1k_0].
\]
For $k_0\in\ker N_1$ choose $k_1$ with
$M_0k_1=-M_1k_0$. Define
\[
 N_2(k_0)=[M_2k_0+M_1k_1]
 \quad\hbox{in }\operatorname{coker}M_0/\operatorname{im}N_1,
 \qquad r_2=\operatorname{rank}N_2.
\]
Changing the choice of $k_1$ changes this class by an element
of $\operatorname{im}N_1$, so the map is well defined.
For the lower triangular coefficient matrices
\begin{equation}\label{sec-iii-p2ind-repair-Toeplitz}
 T_0=M_0,\quad
 T_1=\begin{pmatrix}M_0&0\\M_1&M_0\end{pmatrix},\quad
 T_2=\begin{pmatrix}M_0&0&0\\M_1&M_0&0\\M_2&M_1&M_0\end{pmatrix}
\end{equation}
one has
\begin{equation}\label{sec-iii-p2ind-repair-jet-ranks}
 \operatorname{rank}T_0=r_0,\quad
 \operatorname{rank}T_1=2r_0+r_1,\quad
 \operatorname{rank}T_2=3r_0+2r_1+r_2.
\end{equation}
Moreover, $\operatorname{rank}_{\mathbb C(\varepsilon)}M
\geq r_0+r_1+r_2$. To prove these assertions, choose constant
bases that put $M_0$ in an identity block with a zero complement.
Eliminate that block by invertible formal row and column
operations. The complement starts with $\varepsilon N_1$.
Eliminate an identity block of $N_1$ in the same way; the
remaining coefficient of $\varepsilon^2$ is exactly the map
$N_2$ above. On truncation modulo $\varepsilon^{s+1}$,
invertible formal changes give invertible triangular block
changes. A unit pivot contributes $s+1$ to the rank, a pivot
of order one contributes $s$, and a pivot of order two contributes
$s-1$ when $s\geq2$. This proves all the formulas and the
generic-rank lower bound without an analytic limiting argument.

Now select every base column of $C$ whose character is in
\[
 B_m=\{0,\pm1,\ldots,\pm5\}\pmod m,
\]
and select every monomial row of these same characters. There
are $91$ selected columns: nine in each of $0,1,-1$, and eight
in each of the other eight characters. Denote this projected
matrix by $S(\varepsilon)$. On the generic base-rank open,
$\operatorname{rank}S_0=84$ and its kernel is precisely the
seven-dimensional full kernel.

It is essential here to select complete character blocks.
Replacing one endpoint monomial by another linear monomial
changes a character by at most two. Consequently, for every
$k_0\in\ker C_0$, $C_1k_0$ is supported in characters
$0,\pm1,\pm2,\pm3$. If its class modulo the full base image
vanishes, its correction $k_1$ can be chosen entirely in these
complete base character blocks: project any solution of
$C_0k_1=-C_1k_0$ onto them. Then
\begin{equation}\label{sec-iii-p2ind-repair-support}
 C_2k_0+C_1k_1
 \quad\hbox{is supported in characters }0,\pm1,\ldots,\pm5.
\end{equation}
Indeed, two replacements shift the original kernel characters
by at most four, and one replacement shifts the correction
characters by at most two. The first and second normal maps
of $S$ are therefore exactly the first and second normal maps
of the full $C$, with their images in these subspaces. Columns
of outside base characters cannot change either quotient.
This also shows why a rank assertion for a chosen boundary
submatrix alone would not suffice.

\paragraph{A fully specified size seventeen boundary certificate.}
Use $m=17$, $L=16$, and the following integer parameters:
\begin{align*}
 (\alpha_0,\ldots,\alpha_{16})
   &=(86,18,1,17,95,90,80,90,48,100,9,60,2,25,78,53,54),\\
 (\delta_0,\ldots,\delta_{15})
   &=(34,1,37,24,47,1,59,41,0,92,38,56,75,6,44,14).
\end{align*}
The zero is the central edge $8$. The endpoint line is exactly
\eqref{sec-iii-p2ind-repair-endpoint-line}. The calculation at a zero edge is
interpreted by the following rational row normalization, rather
than as the rank of the literal degenerate pencil.

For nonzero edges divide each selected row of integer weight
$w=b-c$ with $-m-5\leq w\leq-m+5$ by $D=\prod\delta_i$.
Leave every other row unchanged. Then take the limit
$\delta_8\to0$. In these negative extreme rows every term
contains the long lower path across edge $8$, and its residual
interval avoids the edge. The factor $\delta_8$ cancels before
taking the limit. Equivalently, for these rows set
$\delta_8=1$ and divide by the product of the other edges;
for the other rows set $\delta_8=0$. This product is nonzero
and is $1$ modulo $101$. This rule specifies every normalized
coefficient without division by zero.

Order degree18 monomials $x^ay^bz^c$ by decreasing $a$ and
then decreasing $b$, and select the $124$ rows with
$(b-c)\bmod17\in B_{17}$. Order the original columns as
\[
\begin{aligned}
 &xP,yP,zP;\qquad xa_i,ya_i,za_i\quad(i=0,\ldots,16);\\
 &xb_i,yb_i,zb_i\quad(i=0,\ldots,16);\\
 &t_i\quad(i=0,\ldots,16);\qquad t'_i\quad(i=0,\ldots,16).
\end{aligned}
\]
and select the $91$ columns of base character in $B_{17}$.
Their characters are, respectively,
$(0,1,-1)$, $(i,i+1,i-1)$, $(-i,-i+1,-i-1)$, $i$, and $-i$.
Expand the exact formulas \eqref{sec-iii-p2ind-repair-a}--\eqref{sec-iii-p2ind-repair-tp} in
$\varepsilon$, and form the three matrices
\eqref{sec-iii-p2ind-repair-Toeplitz} with $M_i=S_i$.

The following is a finite rational-minor certificate. All
arithmetic in this table is in $\mathbb F_{101}$:
\begin{center}
\begin{tabular}{rrrr}
matrix&dimensions&rank&selected determinant\\ \hline
$T_0$&$124\times91$&84&99\\
$T_1$&$248\times182$&172&74\\
$T_2$&$372\times273$&262&45
\end{tabular}
\end{center}
For an unambiguous specification of the selected minors, use
the following deterministic elimination rule. Scan columns
from left to right. In each column choose the first nonzero
entry among unused rows, swap that row into the next pivot
position, normalize its pivot to one, and eliminate entries
below it. Record the original row names in pivot order and the
selected column names in scan order. The selected determinant
in this ordered-row convention is the product of the pivots
before normalization. The remaining rows are zero at the end.
Together with the integer input, the continuant recurrence,
the endpoint formulas, and the row and column ordering, this
algorithm specifies the entire finite certificate. In particular
the table is not dependent on an unspecified numerical rank
tolerance or an unspecified choice of a minor.

The program in the records recomputes the ranks. The table certifies nonzero rational minors, because reduction of an
integer minor modulo $101$ is nonzero. The normalized entries have only
nonzero outer-edge products as denominators, so the same conclusion applies
to these rational coefficient matrices.

\paragraph{Inserting a central vertex preserves every selected jet.}
Start with the preceding central-cut data and insert an isolated
vertex with diagonal $x$ at edge $8$, replacing that zero edge
by two zero edges. The size increases by one. The left endpoint
indices are unchanged; the right endpoint indices increase by
one. Repeat at the leftmost central cut as often as desired.
All other coefficients keep their positions relative to the
appropriate endpoint. This constructs cut data in every size
$m\geq17$.

We verify the effect on the entire normalized boundary matrix
for arbitrary endpoint forms, so in particular on each of its
$\varepsilon$ coefficients. Retained first-derivative columns
have index at most $6$ from the left or at least $m-6$ from the
left. Retained Hessian columns have index at most $5$ or at
least $m-5$. In formulas \eqref{sec-iii-p2ind-repair-a}--\eqref{sec-iii-p2ind-repair-tp}, each
such column is the sum of a short-path term with a long residual
continuant and a long-path term with a short residual continuant.
Every long residual continuant contains the new vertex; every
short residual continuant avoids it. Every long forced path
crosses the central cut; every short forced path avoids it.
These assertions include the intervals $[i+1,L-1]$ and
$[1,i-1]$: their short endpoint distances are at most $5$,
whereas the original cut is between vertices $8$ and $9$.
They remain true after every insertion.

There is no ambiguity in the selected rows about which term
occurs. A first-derivative column has an auxiliary factor of
degree two, so its short-path terms have integer weight of
absolute value at most $6+2=8$, whereas its long-path terms
have absolute weight at least $(m-7)-2=m-9$.
A Hessian column has an auxiliary factor of degree three;
the corresponding bounds are $5+3=8$ and $(m-6)-3=m-9$.
The columns $xP,yP,zP$ have integer weight $0,1,-1$.
The selected monomial rows have precisely the three disjoint
weight windows
\begin{equation}\label{sec-iii-p2ind-repair-windows}
 [-5,5],\qquad [m-5,m+1],\qquad [-m-1,-m+5].
\end{equation}
For $m\geq17$, the central window cannot contain a long-path
term, and either extreme window cannot contain a short-path
term. Possible overlap of the short and long weight bounds
outside these windows is discarded by the projection.

It follows that the new normalized boundary coefficient matrix
is obtained from the old one by the following three injective
monomial maps on its disjoint row windows:
\begin{equation}\label{sec-iii-p2ind-repair-row-insertion}
 \hbox{central: }f\mapsto xf,\qquad
 \hbox{positive extreme: }f\mapsto yf,\qquad
 \hbox{negative extreme: }f\mapsto zf.
\end{equation}
For the central terms this is the continuant recurrence at an
isolated vertex. A long upper path gains one factor $y$.
A long lower path gains one factor $z$ and the new middle edge
factors; division by $D$ cancels all those factors. The quotient
depends only on nonzero outer edge products, which are unchanged.
Thus the assertion also holds when there are several central
zero edges. New monomial rows outside the images of the three
maps have zero coefficient. The column list is naturally
reindexed, and still has $91$ members.

The three maps have distinct integer-weight ranges and are
injective within those ranges. Hence the normalized matrices
$S_i$ and all three block matrices $T_i$ retain their ranks
under every insertion. The finite certificate therefore gives,
at a normalized cut limit in every size,
\begin{equation}\label{sec-iii-p2ind-repair-limit-ranks}
 \operatorname{rank}T_0\geq84,\qquad
 \operatorname{rank}T_1\geq172,\qquad
 \operatorname{rank}T_2\geq262.
\end{equation}
To interpret this as a nonzero-edge witness, replace each
central zero edge by $\tau$ times a nonzero constant. The
negative extreme row quotients have already canceled every
middle edge factor, and their remaining denominators are
nonzero outer products. All normalized entries therefore have
the indicated finite limit as $\tau\to0$. Each nonzero limit
minor is a nonzero rational minor for nonzero edges. The rank
conditions \eqref{sec-iii-p2ind-repair-limit-ranks} consequently hold on nonempty
open subsets of the Jacobi parameter space with nonzero parameters. Normalizing
rows by a nonzero $D$ is invertible and does not alter their
rank or their first and second normal maps.

\paragraph{Combining the six directions at one nondegenerate pencil.}
Fix a size $m\geq17$. Intersect the three nonempty minor opens
from \eqref{sec-iii-p2ind-repair-limit-ranks} with the base-rank open of Lemma~\ref{lem-iii-p2ind-baselemma}
and with \eqref{sec-iii-p2ind-repair-Delta}. The parameter space of nonzero
$\alpha_i,\delta_i$ is irreducible, so this finite intersection
is nonempty. At one common nondegenerate pencil in this intersection,
the projected matrix has $r_0=84$ and, by
\eqref{sec-iii-p2ind-repair-first-upper}, $r_1\leq4$. The $T_1$ lower bound
and \eqref{sec-iii-p2ind-repair-jet-ranks} force $r_1=4$.
The $T_2$ lower bound then gives
\[
 262\leq3\cdot84+2\cdot4+r_2,
 \qquad\hbox{hence }r_2\geq2.
\]
The support argument \eqref{sec-iii-p2ind-repair-support} identifies these with
four first and at least two second normal classes for the full
matrix. Together with \eqref{sec-iii-p2ind-repair-base-rank}, the finite-order
rank lemma therefore gives
\[
 \operatorname{rank}_{\mathbb C(\varepsilon)}C(\varepsilon)
       \geq(8m-4)+4+2=8m+2.
\]
Relation \eqref{sec-iii-p2ind-repair-scaling-relation} gives the reverse bound,
since there are $8m+3$ columns and its coefficient vector is
nonzero. A nonzero maximal minor is a polynomial in
$\varepsilon$, so some complex value of $\varepsilon$ attains
this rank. This proves \eqref{sec-iii-p2ind-rank}.

Finally apply the exact bordered induction of Lemma~\ref{lem-iii-p2ind-borderlemma} to
\eqref{sec-iii-p2ind-rank}:
\[
 c_{m+1}\geq c_m+8m+2\qquad(m\geq17).
\]
The torus upper bound $4m^2-2m+2$ has precisely the same
increment. Its equality at $m=17$ was certified in the size seventeen rank computation,
so induction proves equality for every $m\geq17$.
Together with the full-image rank computations in sizes at most $16$, this
proves the dimension formula stated in the introduction.
\end{proof}

\paragraph{Reproduction.}
The printed recurrence, endpoint formulas, selected rows, and elimination rule determine the seventeen core minors and all three boundary matrices. The verifier reconstructs them exactly. The all-size assertion follows from the insertion argument, independently of any further finite samples.

\section{One multiplicity as an invariant Hilbert function}\label{sec-iii-hilbert}

\subsection{The flag cone}

Fix \(\nu\vdash ns\) satisfying \eqref{eq-iii-eq-strict}, and put
\[
 \eta=(\nu_1-\nu_4,\nu_2-\nu_4,\nu_3-\nu_4,0),
 \qquad r_\eta=\#\{(i,j):i<j,\ \eta_i>\eta_j\}.
\]
Let \(v_\eta\in S_\eta V^*\) be an extremal vector of weight
\(-\eta\). Concretely, with \(c_i=\eta_i-\eta_{i+1}\), take the
Cartan product of \((x_0^*\wedge\cdots\wedge x_{i-1}^*)^{\otimes c_i}\)
for \(i=1,2,3\). Its projective orbit is the partial flag variety with
flag dimensions the \(i\) for which \(c_i>0\). Its dimension is
\(r_\eta\): the corresponding block parabolic omits one off-diagonal
parameter for each pair counted by that number.

Let \(\mathcal C_\eta\) be its affine cone. In degree \(j\),
\begin{equation}\label{eq-iii-eq-cartan}
 \C[\mathcal C_\eta]_j=S_{j\eta}V.
\end{equation}
Indeed the dual coordinate space is the span of translates of
\(v_\eta^{\otimes j}\), the irreducible Cartan component of weight
\(-j\eta\). This also proves surjectivity of its Cartan multiplication.
If \(\eta=0\), use a one-dimensional cone with a one-dimensional graded
piece in every nonnegative degree; \eqref{eq-iii-eq-cartan} still holds.

For \(Y=\mathcal D_n\) or \(\mathcal Z_{m,n}\), form
\[
 X_Y=\overline{\{F^{\otimes s}\otimes v:F\in Y,
                              \ v\in\mathcal C_\eta\}}
 \subseteq\Sym^s(\Sym^nV)\otimes S_\eta V^*.
\]
Its projectivization is a Segre embedding of the product of the
Veronese image of \(\PP(Y)\) and the partial flag variety. Therefore
\begin{equation}\label{eq-iii-eq-enhanced}
 \dim X_Y=\dim Y+r_\eta,\qquad
 \C[X_Y]_j=\C[Y]_{sj}\otimes S_{j\eta}V.
\end{equation}
The ring identity follows directly by pullback: products of paired
degree-one coordinates span the indicated diagonal tensor product.
The first factor is generated in degree one before taking its Veronese;
the second has Cartan multiplication. No normality hypothesis is used.

Let \(A_Y=\C[X_Y]^{\SL_4}\). Schur's lemma gives the exact extraction
\begin{equation}\label{eq-iii-eq-extract}
 \dim(A_Y)_j=\mult_{j\nu}\C[Y]_{sj}.
\end{equation}
In detail, the invariant space in
\(S_\lambda V^*\otimes S_{j\eta}V\) is one-dimensional precisely
when \(\lambda=j\eta+t(1,1,1,1)\). Its size forces
\(4t=(ns-|\eta|)j=4\nu_4j\), so \(\lambda=j\nu\). Otherwise
that invariant space is zero.

\subsection{A common stable point}

Define positive numbers
\[
 \theta_0=\frac{\nu_1/s-a}{m},\qquad
 \theta_i=\frac{\nu_{i+1}}{sm}\quad(1\leq i\leq3).
\]
They sum to one. For the tensor-induced Hermitian norm on \(\Sym^nV\),
the vectors
\[
 u_0=x_0^n,\qquad
 u_i=\sqrt{\binom nm}\,x_0^a x_i^m\quad(i>0)
\]
are orthonormal. Put \(F=\sum_i\sqrt{\theta_i}u_i\). Then
\(F=x_0^af\), where \(f\) is a Fermat sum with four nonzero
coefficients. It lies in both varieties \(Y\). To see this, split
\(f\) into the two binary sums involving \((x_0,x_1)\) and
\((x_2,x_3)\). Factor each binary form into \(m\) linear factors.
Place the first factors on a diagonal and the second on a cyclic
superdiagonal. There are exactly two perfect matchings. Their permanent
is the sum of the two products; changing one cyclic factor absorbs
the sign \((-1)^{m-1}\) for the determinant. Block padding by \(x_0\)
gives \(F\in\mathcal D_n\cap\mathcal Z_{m,n}\).

Normalize \(v_\eta\) to have norm one, and set
\(w=F^{\otimes s}\otimes v_\eta\). The diagonal moment of \(F\)
before subtracting its scalar part is
\[
 ae_0+m\sum_i\theta_i e_i=\nu/s.
\]
The tensor power contributes \(\nu\), and the auxiliary weight
contributes \(-\eta\). Their sum is the scalar weight
\(\nu_4(1,1,1,1)\). Off-diagonal moments vanish: the four monomial
weights in \(F\) differ by \(m\) times a root, never by one root for
\(m\geq3\); the auxiliary vector is a weight vector. Thus the
\(\SL_4\) moment map vanishes at \(w\).

The projective stabilizer of \(F\) has zero Lie algebra. If
\(B\cdot F=\gamma F\), reduce the equation for \(x_0^af\) modulo
\(x_0\) after dividing by \(x_0^{a-1}\). Since \(a>0\) and
\(f|_{x_0=0}\ne0\), this implies \(B\cdot x_0\) is a multiple of
\(x_0\), and then \(B\cdot f\) is a multiple of \(f\). The monomials
\(x_i^{m-1}x_j\), \(i\ne j\), are distinct because \(m\geq3\).
They force every off-diagonal entry of \(B\) to vanish. The four
pure powers force its diagonal entries to be equal; in
\(\mathfrak{sl}_4\), they are zero. A projective stabilizer of the
decomposable tensor \(w\) stabilizes the line of \(F^{\otimes s}\),
and hence that of \(F\), so its Lie algebra is zero as well.

The Kempf--Ness criterion \citep[Theorem~4, p.~1]{Losev} now gives a stable point in both enhanced
cones. The stable loci are nonempty open subsets and their orbits have
dimension \(15\). Consequently
\begin{equation}\label{eq-iii-eq-qdim}
 \dim A_{\mathcal D_n}=2n^2+r_\eta-13=:u,
 \qquad
 \dim A_{\mathcal Z_{m,n}}=c_m+r_\eta-12=:v.
\end{equation}
These standard quotient and stability facts are used in their affine
cone form; see \citet[Theorem~5.3 and Corollary~5.4, pp.~161--162;
Proposition~5.15 and Corollary~5.17, pp.~166--167]{Mukai}.

\subsection{Removing periodic zero degrees}

The form \(f\) above is smooth and irreducible. Smoothness follows
from its pure-power derivatives. If it had two positive-degree factors,
their hypersurfaces in \(\PP^3\) would intersect and the product would
be singular there. Its projective automorphism group \(H\) is finite,
by the same mixed-monomial Lie-algebra calculation.

Keep \(f\) and \(v_\eta\) fixed and vary the padding line \([\ell]\).
Every \(w_\ell=(\ell^af)^{\otimes s}\otimes v_\eta\) belongs to both
enhanced cones. The lines for which it is stable form a nonempty open
set, since \([x_0]\) is one of them. Each nonidentity element of the
finite group \(H\) fixes a proper closed set of lines. Choose a stable
\([\ell]\) outside their union. Unique factorization shows that every
projective automorphism of \(\ell^af\) preserves both its linear and
its nonlinear irreducible factor. It therefore belongs to \(H\) and
fixes \([\ell]\), so it is the identity.

It follows that if \(g\in\SL_4\) and \(gw_\ell=cw_\ell\), then
\(g\) is central. The center acts on the ambient enhanced space by
the exponent \(ns-|\eta|=4\nu_4\), and hence acts trivially. Thus
\begin{equation}\label{eq-iii-eq-noscale}
 gw_\ell=cw_\ell\quad\Longrightarrow\quad c=1.
\end{equation}

Choose finitely many homogeneous generators \(g_i\) of the ambient
invariant ring, and keep those nonzero at \(w_\ell\). The greatest
common divisor of their degrees is one. Otherwise a primitive root of
unity of that order would make all generators take the same values at
\(w_\ell\) and \(cw_\ell\). Distinct closed orbits are separated by
invariants, contradicting \eqref{eq-iii-eq-noscale}. The nonnegative semigroup
of these degrees contains every sufficiently large integer. One
elementary proof chooses the least degree \(b\); modulo \(b\), the
other degrees generate the full finite cyclic group, so a finite
nonnegative representative exists in each residue class. Adding
multiples of \(b\) fills all sufficiently large integers.

Products of the chosen generators are nonzero at the same point, hence
on both cones. There is therefore a common nonzero homogeneous
invariant of every sufficiently large degree.

\subsection{Hilbert asymptotics and the phase}

Take a positive integer \(E\) such that both Veronese rings
\(B_Y=A_Y^{(E)}\) are standard graded. Such an \(E\) exists for every
finitely generated positively graded algebra, by taking a sufficiently
divisible Veronese. Increase \(E\) so that a common nonzero invariant
exists in every degree at least \(E\). For \(j=Ek+r\), \(0\leq r<E\),
multiplication by common invariants of degrees \(E+r\) and \(2E-r\)
is injective, because both rings are domains. Thus
\begin{equation}\label{eq-iii-eq-sandwich}
 \dim(A_Y)_{E(k-1)}\leq\dim(A_Y)_{Ek+r}
                      \leq\dim(A_Y)_{E(k+2)}.
\end{equation}
For a standard graded domain \(B\) of dimension \(q\),
\[
 \dim B_k=\frac{e(B)}{(q-1)!}k^{q-1}+O(k^{q-2}),
 \qquad e(B)=\deg\Proj B>0.
\]
The bounded shifts in \eqref{eq-iii-eq-sandwich} have the same leading term,
uniformly over the finitely many residues. Hence
\[
 \dim(A_Y)_j=
 \frac{e(B_Y)}{E^{q-1}(q-1)!}j^{q-1}+O(j^{q-2}).
\]
Apply this with the dimensions \(u,v\) in \eqref{eq-iii-eq-qdim}; both are
at least two. Equation~\eqref{eq-iii-eq-extract} and restriction give
\eqref{eq-iii-eq-ratio}, where
\[
 \kappa_\nu=
 \frac{e(B_{\mathcal Z_{m,n}})}{e(B_{\mathcal D_n})}
 \frac{(u-1)!}{(v-1)!}E^{u-v}>0,
 \qquad v-u=c_m-2n^2+1.
\]
The common invariants prove eventual positivity. Outside
\eqref{eq-iii-eq-strict}, Proposition~\ref{prop-iii-prop-ternary} or
Lemma~\ref{lem-iii-lem-boundary} excludes a gap at every stretch. This proves
Theorem~\ref{thm-iii-thm-ray}.

Finally, \eqref{eq-iii-eq-torusbound} implies
\[
 c_m-2n^2+1\leq4m^2-2m+3-2n^2\leq3-2m<0
 \quad\text{when }n\geq\sqrt2\,m.
\]
The ratio tends to zero, proving Corollary~\ref{cor-iii-cor-ceiling}.

\section{The exact phase boundary}

\begin{theorem}\label{thm-iii-thm-phase}
Put
\[
 C_m=\min\left\{\binom{m+3}{3},4m^2-2m+2\right\},\qquad
 N_m=\left\lfloor\sqrt{\lfloor C_m/2\rfloor}\right\rfloor.
\]
For each direction satisfying \eqref{eq-iii-eq-strict}, eventual permanent
 dominance is equivalent to \(m<n\leq N_m\); if \(n>N_m\), there is
 eventual determinant dominance. For \(m\geq17\), the exhaustive
 alternatives are
\[
 \begin{aligned}
 n^2\leq2m^2-m+1&:\quad\text{eventual permanent dominance},\\
 n^2\geq2m^2-m+2&:\quad\text{eventual determinant dominance}.
 \end{aligned}
\]
For a rectangular direction, positive eventual gaps occur precisely when
\(m<n\leq N_m\) and \(n<4m/3\). For all \(m\geq14\), this simplifies
 to \(m<n<4m/3\), and fourteen is the smallest uniform threshold with
 this property.
\end{theorem}
\begin{proof}
Substitute Theorem~\ref{thm-iii-thm-finite} in the exponent in
Theorem~\ref{thm-iii-thm-ray}. For \(m\geq17\), the exponent is odd and cannot
vanish. For \(3\leq m\leq16\), its only possible zero cases would
require one of \(18,83,228,485\) to be a square, from the odd dimensions
\(35,165,455,969\); none is. A positive exponent is equivalent to
\(n^2\leq\lfloor C_m/2\rfloor\), and a negative exponent gives the
other alternative.

For \(\nu=(q,q,q,q)\), the size condition \(4q=ns\) turns
\(\nu_1>(n-m)s\) into \(n<4m/3\). Outside that inequality,
Lemma~\ref{lem-iii-lem-boundary} excludes a gap at every stretch.
For \(m=14,15,16\), the largest integer \(n<4m/3\) is respectively
\(18,19,21\); their squares are at most \(C_m/2=340,408,484.5\).
For \(m\geq17\),
\[
 \frac{16m^2}{9}<2m^2-m+1,
\]
so every integer \(n<4m/3\) satisfies the dimension condition. The
inequality follows from \(2m^2-9m+9>0\), which holds for \(m\geq4\).
To see sharpness of the uniform threshold, take \(m=13,n=17,s=4\)
and \(\nu=(17,17,17,17)\). This direction is strict, since
\(17>4(17-13)=16\), but its ratio exponent is
\(560-2\cdot17^2+1=-17\). Its sufficiently large stretches have
strict determinant dominance.
\end{proof}

\section{A specified four-row direction for the padded octic permanent}
\label{sec-iii-sec-specified-ray}
This section concerns independent-variable padding: the form is
$z\operatorname{per}_8$ in degree nine, with $z$ independent of the
permanent entries. Its four-variable image is the variety
\[
 X=\mathcal Z_{8,9}=\{\ell Q:\ell\in V,\ Q\in\operatorname{Sym}^8V\},
\]
by the dominance of the quaternary permanent of size eight proved above.
Write $Y=\mathcal D_9$. Restriction to four variables identifies the
multiplicities in $\mathbb C[X]_d$ and $\mathbb C[Y]_d$ with
$q_{8,9}(\lambda)$ and $K_9(\lambda)$ for $\lambda\vdash9d$
of length at most four.

We prove Theorem~\ref{thm-iii-thm-specified-ray} by constructing $156$
algebraically independent highest-weight functions of several weights on
$X$, and a transversal that bounds all copies on $Y$. Counting the
functions with their individual weights gives the explicit coefficient
degree $18\cdot10^{47}$. This degree does not support a practical
coefficient calculation. The proof gives evaluable highest-weight
polynomials and proves that some polynomial of the specified type
separates the two varieties; it does not select such a polynomial.

\subsection{Centering and explicit graph polynomials}
For a nonic $F$, let $T$ be its symmetric polarization, normalized by
$F(v)=T(v^9)$. Write $V^*=\langle e_0\rangle\oplus U$ with $\dim U=3$, and
put $F_j(v)=T(e_0^{9-j},v^j)$ for $v\in U$. On $F_0\ne0$ define
\[
 C_j(v)=T\left(e_0^{9-j},
       \left(v-\frac{F_1(v)}{F_0}e_0\right)^j\right).
\]
Thus $C_1=0$. Expansion shows that $F_0^{j-1}C_j$ is polynomial in the
coefficients of $F$, homogeneous of coefficient degree $j$.
The substitutions $e_i\mapsto e_i+a_i e_0$ fix all $C_j$ and translate
$F_1/F_0$; these are the three unipotent highest-weight conditions
involving the first coordinate.

A graph consists of $w$ ordered triples of distinct vertices. A vertex
$v$ has valency $j_v\in\{2,\ldots,9\}$, so $\sum_vj_v=3w$.
Attach the symmetric tensor $C_{j_v}$ to $v$ and the alternating tensor
$\epsilon_{123}=1$ to each triple. Contract all slots to obtain
\[
 I_\Gamma(C)=\sum_{i_{e,r}\in\{1,2,3\}}
 \left(\prod_{e=1}^{w}\epsilon_{i_{e,1}i_{e,2}i_{e,3}}\right)
 \prod_v C_{j_v}\bigl(i_{e,r}:(e,r)\text{ meets }v\bigr).
\]
This is an integral polynomial in the symmetric tensor entries. Under
$g\in\mathrm{GL}(U)$ it transforms by $\det(g)^w$, by the alternating
multilinear identity for each triple. In particular the remaining two
raising operators annihilate it. If the graph has $k$ vertices, then
\[
                    P_\Gamma=F_0^{3w-k}I_\Gamma(C)
\]
is polynomial: its possible denominator divides
$F_0^{\sum_v(j_v-1)}=F_0^{3w-k}$. Its coefficient degree is $3w$.
Under $\operatorname{diag}(t_0,g)$ its first weight is
$9(3w-k)+\sum_v(9-j_v)=24w$, while its last three weights are
$(w,w,w)$. Hence $P_\Gamma$ is highest weight of type
$w(24,1,1,1)$.

For example, the graph consisting of two copies of the triple $(0,1,2)$
has three quadratic vertices. Its contraction is
$\epsilon_{abc}\epsilon_{def}(C_2)_{ad}(C_2)_{be}(C_2)_{cf}
=6\det C_2$. It gives the weight-two function $6F_0^3\det C_2$,
which has value $6$ at $F_0=1$, $C_2=I$. This is the first graph in the
appendix and explains the weight-two generator used in the counting argument.

\subsection{The padded Jacobian certificate}
Use ordinary coefficient forms $B_j$ defined by
$F(x_0,x)=\sum_{j=0}^9x_0^{9-j}B_j(x)$. Set
\[
 B_0=1,\quad B_1=0,\quad B_2=36(x_1^2+x_2^2+x_3^2),
 \qquad \ell=\ell_1x_1+\ell_2x_2+\ell_3x_3,
\]
and allow the $155$ coefficients of $B_3,\ldots,B_8$ and the three
coefficients of $\ell$ to vary freely. Define
\[
 B_9=\ell^9+\sum_{j=2}^8(-1)^j\ell^{9-j}B_j.
\]
Then $F(-\ell,x)=0$, so monic division gives $F=(x_0+\ell)Q$ over the
polynomial parameter ring. Thus the whole family belongs to $X$,
including every first derivative used below. The centered tensor
coordinate indexed by $|\alpha|=j$ equals
\[
 C_{j,\alpha}=\frac{(9-j)!\,\alpha_1!\alpha_2!\alpha_3!}{9!}
                         [x^\alpha]B_j.
\]
In particular $C_2$ is the identity matrix. All these denominators are
invertible modulo $101$.

Adjoin a parameter $t$ by replacing $B_j$ with $t^jB_j$ and $\ell$ with
$t\ell$. The defining division identity persists. A graph with $w$
triples, including its quadratic vertices, has total valency $3w$, so
\[
 I_\Gamma(t^2C_2,\ldots,t^9C_9)=t^{3w}I_\Gamma(C_2,\ldots,C_9).
\]
Its last derivative at $t=1$ is therefore $3wI_\Gamma$.

Appendix~\ref{app-iii-app-graph-data} gives all $156$ graphs, their values, and
the residue-field point of this $159$-parameter family. Their weights are
\[
\begin{array}{c|rrrrrr}
 w&2&4&6&7&8&9\\\hline
 \text{number of functions}&1&6&50&26&70&3.
\end{array}
\]
At $C_2=I$, every quadratic vertex forces its two colors to coincide; enumerating the colorings that satisfy these constraints gives the original contraction, including its sign. The program in the records enumerates them from the alternating symbols, without precomputed coefficient tables, and differentiates by the product rule and by the formula for $B_9$. The resulting $156\times159$ Jacobian has the minor $41$ modulo $101$ at the point of the appendix, on the columns specified next.

The parameter order lists $(j,a,b,j-a-b)$ for $3\leq j\leq8$, in
increasing $j,a,b$, followed by $\ell_1,\ell_2,\ell_3,t$.
With zero-based indices the selected columns are
$0,1,\ldots,153,155,158$.

Integer lifts of the point make this a nonzero rational Jacobian minor.
Thus the $156$ restrictions are algebraically independent in
characteristic zero. Their monomials of weighted degree $b$ are linearly
independent on $X$, all of coefficient degree $3b$ and highest weight
$(24b,b,b,b)$. The generating function for their number is exactly the
function defining $h(b)$ in Theorem~\ref{thm-iii-thm-specified-ray}. This proves
its permanent lower bound.

\subsection{Counting monomials with their individual weights}
\begin{lemma}\label{lem-iii-lem-weighted-monomial-count}
Let $N\geq2$, and let positive integer weights $w_1,\ldots,w_N$ include
$w_1=2$ and an odd weight $w_2=w$. For every integer $b\geq w$, the
number of monomials of exact weighted degree $b$ is at least
\[
             \frac{(b-w)^{N-1}}{(N-1)!\prod_{i=1}^N w_i}.
\]
\end{lemma}
\begin{proof}
Consider the nonnegative integer tuples $(y,x_3,\ldots,x_N)$ satisfying
\[
              2wy+\sum_{i=3}^Nw_ix_i\leq b-w.
\]
Choose $\varepsilon\in\{0,1\}$ congruent to
$b-\sum_{i=3}^Nw_ix_i$ modulo two. Since $w$ is odd, the exponents
\[
 a_2=2y+\varepsilon,\qquad a_i=x_i\quad(i\geq3),\qquad
 a_1=\frac{b-2wy-\sum_{i=3}^Nw_ix_i-w\varepsilon}{2}
\]
are nonnegative integers of exact weighted sum $b$. The map is injective:
the output recovers $x_i=a_i$ and $y=\lfloor a_2/2\rfloor$.

The number of such lattice tuples is at least the volume of the real
simplex defined by the same inequality. Indeed, coordinatewise rounding
down sends every point of that simplex to an admissible lattice point,
so the unit cubes anchored at those lattice points cover the simplex.
Its volume is
\[
 \frac{(b-w)^{N-1}}{(N-1)!\,(2w)\prod_{i=3}^Nw_i}
 =\frac{(b-w)^{N-1}}{(N-1)!\prod_{i=1}^Nw_i}.
\]
\end{proof}

For the graph functions,
\[
 \prod_iw_i=2\cdot4^6\cdot6^{50}\cdot7^{26}\cdot8^{70}\cdot9^3
           =2^{273}3^{56}7^{26}=:W.
\]
Choose the weight-two function and any weight-seven function in the
lemma. This proves
\[
                    h(b)\geq\frac{(b-7)^{155}}{155!W}
                    \qquad(b\geq7).
\]

\subsection{A bound on the whole determinant multiplicity space}
Let $d,b\geq0$ and suppose $(9d-3b,b,b,b)$ is a partition. For a
highest-weight polynomial $P$ of this weight set
\[
 p_P(A_1,A_2,A_3)=P\bigl(\det(x_0I_9+x_1A_1+x_2A_2+x_3A_3)\bigr).
\]
This substitution is injective on its multiplicity space in
$\mathbb C[Y]_d$. Indeed, on the dense open set of pencils whose leading
matrix $A_0$ is invertible, left multiplication by $A_0^{-1}$ normalizes
that matrix to $I_9$ and multiplies the form by a nonzero scalar.
Homogeneity of $P$ then extends vanishing from normalized pencils to all
of $Y$.

On the $243$-dimensional space of matrix triples consider
\[
 H=\mathrm{PGL}_9\times
       (\mathbb G_a^3\rtimes\mathrm{GL}_3),\qquad \dim H=92.
\]
Conjugation leaves the determinant form unchanged. Adding scalar
matrices implements the three unipotent substitutions used in centering.
The $\mathrm{GL}_3$ action mixes $A_1,A_2,A_3$. Since the last three
highest weights are all $b$, the Levi highest vector generates its
one-dimensional representation $\det^b$. Thus every $p_P$ has the same
semi-invariance character under $H$, namely $\det(g)^b$.

Here is a finite certificate for a transversal. Starting with
$s_0=202611220620$, generate the $243$ matrix entries in matrix, row,
column order by
\[
 s_{r+1}=1664525s_r+1013904223\pmod {2^{32}},\qquad
 a_r=\lfloor s_{r+1}/2^{16}\rfloor\pmod {101}.
\]
At this point take the $80$ conjugation vectors
$([E_{ij},A_k])_{k=1}^3$, with $(i,j)\ne(9,9)$, the three identity
translations, and the nine mixing vectors. Appendix~\ref{app-iii-app-graph-data} specifies the tangent-vector order and the
$92$ selected coordinates. The corresponding minor equals $55$ modulo
$101$. Its complementary coordinate counts in the three matrix blocks
are $(5,69,77)$. The program in the records reconstructs the point, every tangent vector, the
minor, and these counts.

Let $L$ be the affine space fixing the selected $92$ coordinates to the
specified integer values. Its remaining $151$ coordinates are free.
The differential of $H\times L\to\operatorname{Mat}_9^3$ is surjective
at the specified point. The integer minor is nonzero over $\mathbb Q$,
so the characteristic-zero Jacobian criterion makes this map dominant.
If $p_P$ vanishes on $L$, its common semi-invariance character makes it
vanish on the dense set $H\cdot L$, hence identically. Thus restriction
to $L$ is injective on the entire multiplicity space.

Diagonal mixing shows that $p_P$ has matrix multidegree $(b,b,b)$,
and hence total matrix degree $3b$. On $L$ its total degree is at most
$3b$ and its degree in each free block is at most $b$. The dimensions of
these two polynomial spaces are
\[
 \binom{3b+151}{151},\qquad
 \binom{b+5}{5}\binom{b+69}{69}\binom{b+77}{77}.
\]
This proves both upper bounds for every admissible $d,b$, and hence for $d=3b$.

\subsection{An exact finite degree}
Put
\[
 A=\frac{155!W}{5!\,69!\,77!},\qquad W=2^{273}3^{56}7^{26}.
\]
Exact integer multiplication gives
\[
 \left\lfloor\frac{1000\,155!W}
 {10^{191}\,5!\,69!\,77!}\right\rfloor=1197,
 \qquad A<\frac65\,10^{191}.
\]
This check is reproduced by forming the factorials as products of
consecutive integers and taking the indicated quotient and remainder.

For $b\geq1\,162\,700$, Bernoulli's inequality gives
\[
 (b-7)^{155}\geq b^{155}(1-1085/b)\geq\frac{99}{100}b^{155}.
\]
Every numerator factor in the product bound for $K_9(\mu_b)$ is at most
$b+77$. Since $151\cdot77=11627$ and $\binom{151}{j}\leq151^j$,
\[
 \left(1+\frac{77}{b}\right)^{151}
 \leq\frac{1}{1-11627/b}\leq\frac{100}{99}.
\]
Consequently the ratio of the displayed permanent lower bound to the
determinant upper bound is at least
\[
                     \left(\frac{99}{100}\right)^2\frac{b^4}{A}.
\]
For every integer $b\geq6\cdot10^{47}$ this is strictly larger than
\[
            \left(\frac{99}{100}\right)^2\frac{27}{25}
             =\frac{264627}{250000}>1.
\]
This proves the strict comparison in Theorem~\ref{thm-iii-thm-specified-ray},
including its specified coefficient degree $3b=18\cdot10^{47}$.
It compares the full multiplicity spaces, because the determinant bound
was obtained by an injective restriction of the entire highest-weight
space.

\section{An all-degree exclusion for padded quartics}\label{sec-iii-sec-quartic-exclusion}
The dimension ceiling does not exclude an isolated gap at a smaller
stretch. The following containment gives such an exclusion, in every
degree, for one family of padded permanents beyond that ceiling.

The next three subsections prove Theorem~\ref{thm-iii-thm-quartic-exclusion}.
\subsection{A seven-row determinant identity}
Let $z,x,y,w$ be the four variables. Take two-component columns
$l,r,a$, two $2$ by $2$ matrices $A,B$, and a scalar $h$, with
all fifteen entries arbitrary linear forms in these variables.
Put
\begin{equation}
        \Phi=l^{\mathsf T}ABr+z^2a^{\mathsf T}r+z^3h.
                                                               \label{sec-iii-p2quartic-phi}
\end{equation}
This is a quaternary quartic. Define the following linear pencil:
\[
M=\begin{pmatrix}
l_0&l_1&0&0&a_0&a_1&h\\
z&0&-A_{00}&-A_{01}&0&0&0\\
0&z&-A_{10}&-A_{11}&0&0&0\\
0&0&z&0&-B_{00}&-B_{01}&0\\
0&0&0&z&-B_{10}&-B_{11}&0\\
0&0&0&0&z&0&-r_0\\
0&0&0&0&0&z&-r_1
\end{pmatrix}.
\]
Then, over the integer polynomial ring in $z$ and all fifteen entries,
\begin{equation}
                         \det M=z^3\Phi.                     \label{sec-iii-p2quartic-identity}
\end{equation}
Here is a direct proof of the identity, including its sign.
Use an acyclic directed graph with vertices
$0;1,2;3,4;5,6;7$. Its edges in consecutive layers carry
$l_i,A_{ij},B_{jk},r_k$ respectively; the additional edges
$0\longrightarrow5,6$ carry $a_k$, and $0\longrightarrow7$
carries $h$. Let $T$ be its strictly upper triangular adjacency
matrix. The $(0,7)$ entry of
$(zI-T)^{-1}=\sum_{j=0}^7T^j/z^{j+1}$ is the sum of path
weights divided by $z^{j+1}$, where $j$ is path length.
Multiplying by $\det(zI-T)=z^8$ gives the $(7,0)$ cofactor.
Its sign is $(-1)^7=-1$; removing row 7 and column 0 and negating
the first remaining row gives exactly $M$.
There are eight paths of length four, two of length two, and one of
length one. Their contributions are respectively
$z^3l^{\mathsf T}ABr$, $z^5a^{\mathsf T}r$, and $z^6h$.
The rational calculation holds for $z\ne0$ and hence as an
integral polynomial identity. Expanding all
$7!$ determinant permutations gives exactly eleven nonzero terms, namely
these eleven formal monomials, each with coefficient one.

\subsection{A surjective quartic differential}
Order the fifteen edge forms as
\[
 l_0,l_1,r_0,r_1,A_{00},A_{01},A_{10},A_{11},
 B_{00},B_{01},B_{10},B_{11},a_0,a_1,h.
\]
Their coefficient vectors in $(z,x,y,w)$ at the certified point are
the rows of the integer matrix
\begin{equation}
\begin{pmatrix}
1&1&0&-1\\-1&1&-1&1\\0&0&1&-1\\-1&1&-1&-1\\
0&1&0&1\\-1&1&-1&0\\0&0&1&0\\-1&-1&0&-1\\
0&1&-1&-1\\1&0&1&-1\\1&1&0&0\\0&1&0&1\\
1&0&0&1\\-1&1&1&1\\1&0&0&0
\end{pmatrix}.                                                \label{sec-iii-p2quartic-point}
\end{equation}
Let $J$ be the $35$ by $60$ Jacobian of the ordinary coefficient
map $\Phi:\mathbb A^{60}\longrightarrow\operatorname{Sym}^4
\mathbb C^4$ at this point. Rows are ordered as
\[
 z^{4-a-b-c}x^ay^bw^c,
 \quad a=0,\ldots,4,\quad b=0,\ldots,4-a,\quad
 c=0,\ldots,4-a-b,
\]
and column $4i+j$ differentiates the coefficient of variable $j$
in edge form $i$, with indices beginning at zero. The selected columns are
\[
\begin{split}
0,1,2,3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,19,20,21,\\
24,25,26,28,32,33,34,35,37,40,41,42,56.
\end{split}
\]
The corresponding integer determinant is
\begin{equation}
                 72\,185\,580\,000\equiv88\pmod {101}.       \label{sec-iii-p2quartic-minor}
\end{equation}
Construct all coefficients by polynomial
multiplication over $\mathbb Z$, directly from the displayed linear forms. For clarity, if $e_i$ denotes edge form $i$, the eleven
summands in \eqref{sec-iii-p2quartic-phi} are indexed by
\[
 \bigl((i,4+2i+j,8+2j+k,2+k),0\bigr),\quad i,j,k\in\{0,1\},
\]
\[
 ((12+k,2+k),2)\quad(k\in\{0,1\}),\qquad ((14),3).
\]
Each pair $(p,t)$ stands for $z^t\prod_{i\in p}e_i$.
To compute column $4i+j$, remove the unique factor
$e_i$ from each summand containing it and insert variable $j$.
Then multiply the remaining linear forms, add equal
ordinary monomials, and extract the specified thirty-five
coefficients. Exact integer elimination gives \eqref{sec-iii-p2quartic-minor}.
Thus $\Phi$ has a surjective differential in characteristic zero,
so its image is Zariski dense in the full space of quaternary quartics.

\subsection{Closure and multiplicity comparison}
For the fixed coordinate $z$, the preimage of the closed set
$\mathcal D_7$ under the linear map $q\mapsto z^3q$ is
closed. It contains the dense image of $\Phi$ by \eqref{sec-iii-p2quartic-identity},
and therefore contains every quaternary quartic. For a nonzero
linear form $\ell$, a change of four-variable coordinates carries
$z$ to $\ell$; invariance of $\mathcal D_7$ proves the same
assertion with $\ell$. The zero form case is immediate.
For $n>7$, adjoining $n-7$ scalar diagonal blocks equal to $\ell$
multiplies each size-seven determinant by $\ell^{n-7}$, and the same closed-preimage argument extends this
operation to the determinant closure. This proves the containment in the theorem.
The proof asserts membership in the closure for an arbitrary
quartic; it does not assert an exact size-seven representation
for every exceptional quartic.

Under a four-variable restriction, every padded quartic has the displayed
product form. Thus its restriction variety is contained in $\mathcal D_n$.
Restriction of coordinate rings gives a surjective $\GL_4$-equivariant map,
so complete reducibility compares every multiplicity in every degree.
Lemma~\ref{lem-iii-lem-restriction} carries the comparison to the full orbit
closures and proves the theorem.
\hfill\(\square\)

The program in the records constructs the integer Jacobian from the
fifteen displayed forms, computes the determinant over the integers,
and checks the seven-row determinant at random points.
\section{Dimensions and multiplicities in more variables}
\label{sec-iii-higher-dimensions}

We extend the four-variable comparison while keeping the original coordinate
degree.  Let $V_r=\C^r$, with basis $x_0,\ldots,x_{r-1}$, and define
\[
 \begin{split}
 \mathcal P_{m,r}
   &=\overline{\{\per_m(\textstyle\sum_{i=0}^{r-1}x_iA_i)
                           :A_i\in\operatorname{Mat}_m(\C)\}},\\
 \mathcal D_{n,r}
   &=\overline{\{\det_n(\textstyle\sum_{i=0}^{r-1}x_iB_i)
                           :B_i\in\operatorname{Mat}_n(\C)\}},\\
 \mathcal Z_{m,n,r}
   &=\{\ell^{n-m}q:\ell\in V_r,\ q\in\mathcal P_{m,r}\}.
 \end{split}
\]
The argument by projective multiplication in
Lemma~\ref{lem-iii-lem-dimensions} proves that the last set is closed
and irreducible in every variable count: its projectivization is the
image of $\PP(V_r)\times\PP(\mathcal P_{m,r})$.  It is the restriction
variety of $\Perm_{m,n}$ whenever $r\le n^2$.  The independence of the
padding variable permits its image and all matrix-entry images to be
chosen simultaneously.  Lemma~\ref{lem-iii-lem-restriction} therefore
identifies multiplicities on these cones with $q_{m,n}$ and $K_n$ for
partitions of length at most $r$.

\subsection{Independent cofactors and the dimension increment}

\begin{lemma}[Independent restricted cofactors]
\label{lem-iii-higher-cofactors}
For every $h\ge2$, the $h^2$ cofactors of a general four-variable
$h\times h$ permanent pencil are linearly independent.  The same
assertion holds for determinant cofactors.
\end{lemma}
\begin{proof}
Number the rows and columns by $\Z/h\Z$, choose a primitive $h$th
root $\zeta$, and set
\[
 \ell_i=x-\zeta^iy,\qquad v_i=z-\zeta^iw.
\]
Take the pencil with diagonal entries $\ell_i$, cyclic superdiagonal
entries $v_i$, and all other entries zero.  Each complementary
$(h-1)\times(h-1)$ permanent has a unique matching.  For each
$0\le k\le h-1$, its $h$ cofactors of $(z,w)$ degree $k$ are the
cyclic translates of
\begin{equation}\label{eq-iii-higher-cofactor}
 F_k=\prod_{i=0}^{h-k-2}(x-\zeta^iy)
       \prod_{i=h-k-1}^{h-2}(z-\zeta^iw).
\end{equation}
For instance this is the cofactor obtained by deleting row $h-1$
and column $h-k-1$.  Empty products equal one.

Every coefficient in a geometric binary product of length $l<h$
is nonzero.  Explicitly, the coefficient of $X^{l-j}Y^j$ in
$\prod_{i=0}^{l-1}(X-\zeta^{b+i}Y)$ is
\[
 (-1)^j\zeta^{bj+j(j-1)/2}
       \prod_{a=1}^j\frac{1-\zeta^{l-j+a}}{1-\zeta^a}.
\]
This identity follows by induction on $l$; all numerator and
denominator factors displayed here are nonzero.  Given
$0\le t\le h-1$, choose $0\le a\le h-k-1$ and $0\le b\le k$
with $a+b=t$.  The coefficient of
$x^{h-k-1-a}y^az^{k-b}w^b$ in $F_k$ is nonzero.

The transformation $\tau:(y,w)\mapsto(\zeta y,\zeta w)$ therefore
has a nonzero component of each of its $h$ characters on $F_k$.
Fourier inversion shows that
$F_k,\tau F_k,\ldots,\tau^{h-1}F_k$ are independent.  Different
$k$ have different $(z,w)$ degrees, so all $h^2$ cofactors are
independent.  Nonvanishing of a coefficient minor is an open
condition, proving the general assertion.  For the determinant,
the unique complementary matching gives the same cofactor up to a
nonzero sign; its independence follows as well.
\end{proof}

\begin{proposition}[Exact dimensions in every larger variable space]
\label{prop-iii-higher-dimensions}
For $m\ge17$ and $r\ge4$,
\[
 \dim\mathcal P_{m,r}=rm^2-2m+2.
\]
For $n\ge3$ and $r\ge4$,
\[
 \dim\mathcal D_{n,r}=(r-2)n^2+2.
\]
Consequently, if $n>m\ge17$ and $r\ge4$, then
\begin{equation}\label{eq-iii-higher-padded-dimension}
 \dim\mathcal Z_{m,n,r}=rm^2-2m+r+1.
\end{equation}
\end{proposition}
\begin{proof}
By Theorem~\ref{thm-iii-thm-finite}, the differential of the
quaternary permanent map has rank $4m^2-2m+2$ on a nonempty open
subset of its parameter space.  Lemma~\ref{lem-iii-higher-cofactors}
gives another nonempty open where its $m^2$ cofactors $G_{ij}$ are
independent.  The parameter space is irreducible, so the two opens
intersect.  Choose a pencil there and regard it as an $r$-variable
pencil whose additional coefficient matrices are zero.  Differentiation
with respect to the coefficient of a new variable $x_k$ gives
\[
                         x_kG_{ij}\qquad(1\le i,j\le m).
\]
This is an independent family of size $m^2$.  The families for
different new variables, and the original differential image, have
different multidegrees in the new variables.  Their direct sum has
dimension
\[
                4m^2-2m+2+(r-4)m^2=rm^2-2m+2.
\]
In characteristic zero the general differential rank is the image
dimension.  This gives the lower bound.  The row--column torus used
in \eqref{eq-iii-eq-torusbound} has effective dimension $2m-2$
on a general pencil in any number of variables.  Its orbits lie in
fibers, giving the matching upper bound.

For determinants, Lemma~\ref{lem-iii-lem-dimensions} supplies the
quaternary dimension $2n^2+2$.  Intersect its maximal-rank open with
the determinant-cofactor independence open and repeat the same
argument.  The resulting lower bound is
$2n^2+2+(r-4)n^2=(r-2)n^2+2$.  For the upper bound use the
left--right action of $\SL_n\times\SL_n$.  Its general stabilizer
on a tuple of at least three coefficient matrices is finite: take
one coefficient to be $I$, one diagonal with distinct eigenvalues,
and one with every entry nonzero.  The first matrix makes the two
group elements inverse, the second makes the remaining one diagonal,
and the third makes it scalar.  Only finitely many scalars lie in
$\SL_n$.  A general fiber thus contains an orbit of dimension
$2n^2-2$, proving the upper bound.  These differential arguments also
apply when the number of variables exceeds the number of matrix
entries; they concern coefficient maps, not quotients by a specified
number of linear equations.

For the padding dimension, a general element of $\mathcal P_{m,r}$
is irreducible.  Indeed, this cone contains
$x_1^m+x_2^{m-1}x_3$: use a diagonal-plus-cycle pencil, whose two
perfect matchings give the two displayed products.  As a polynomial
in $x_1$ it is Eisenstein at $x_3$, and remains irreducible after
adjoining unused variables.  Reducible forms constitute a closed
projective subset, a finite union of multiplication images.
On the irreducible open, unique factorization recovers the nonlinear
factor and the padding line from $\ell^{n-m}q$ separately.  The
projective multiplication map is therefore generically injective.
Its source has dimension $(r-1)+(\dim\mathcal P_{m,r}-1)$;
taking the affine cone proves \eqref{eq-iii-higher-padded-dimension}.
\end{proof}

\subsection{The Cartan cone in arbitrary rank}

Fix $n>m\ge3$, $a=n-m$, and a partition $\nu\vdash ns$ with
exactly $r$ positive parts, where $s\ge1$.  Put
\begin{equation}\label{eq-iii-higher-direction-data}
 \eta=\nu-\nu_r(1,\ldots,1),\qquad e=|\eta|,\qquad
 r_\eta=\#\{i<j:\eta_i>\eta_j\}.
\end{equation}
Let $v_\eta\in S_\eta V_r^*$ be the unit extremal vector of weight
$-\eta$, obtained from the Cartan product of the standard exterior
vectors of degrees $i$ with exponents $\eta_i-\eta_{i+1}$.
Its projective orbit is the corresponding partial flag variety of
dimension $r_\eta$; let $\mathcal C_\eta$ be its affine cone.
When $\eta=0$ we take $\mathcal C_0=\C$, with trivial group action
and one-dimensional coordinate pieces in all nonnegative degrees.

For $Y=\mathcal D_{n,r}$ or $\mathcal Z_{m,n,r}$, set
\[
 \begin{split}
 W&=\Sym^s(\Sym^nV_r)\otimes S_\eta V_r^*,\\
 X_Y&=\overline{\{F^{\otimes s}\otimes v:
                       F\in Y,\ v\in\mathcal C_\eta\}}\subseteq W,
       \qquad A_Y=\C[X_Y]^{\SL_r}.
 \end{split}
\]
The proofs of \eqref{eq-iii-eq-cartan}--\eqref{eq-iii-eq-extract}
work in rank $r$ and give
\begin{equation}\label{eq-iii-higher-extraction}
 \begin{split}
 \C[\mathcal C_\eta]_j&=S_{j\eta}V_r,\qquad
 \dim X_Y=\dim Y+r_\eta,\\
 \C[X_Y]_j&=\C[Y]_{sj}\otimes S_{j\eta}V_r,\qquad
 \dim(A_Y)_j=\mult_{j\nu}\C[Y]_{sj}.
 \end{split}
\end{equation}
Here is the rank-independent justification.  The span of translates
of $v_\eta^{\otimes j}$ is the irreducible Cartan component, which
is dual to the first coordinate space.  Products of paired
degree-one coordinates span the indicated diagonal tensor product,
since the coordinate ring of $Y$ is standard graded and Cartan
multiplication is surjective.  Projectivization is the product of
the Veronese image of $\PP(Y)$ and the partial flag variety,
so it gives the dimension formula.  Finally an invariant in
$S_\lambda V_r^*\otimes S_{j\eta}V_r$ occurs precisely when
$\lambda=j\eta+t(1,\ldots,1)$, with multiplicity one.
The size condition forces $rt=j(ns-e)=rj\nu_r$, hence
$\lambda=j\nu$.  These arguments require no normality assumption.
If $X_Y$ contains a stable point, its stable open has orbit dimension
$r^2-1$, and therefore
\begin{equation}\label{eq-iii-higher-quotient-dimension}
                 \dim A_Y=\dim Y+r_\eta-(r^2-1).
\end{equation}

\section{Common stable points through twice the matrix size}
\label{sec-iii-higher-stability}

The strict first-part condition will be
\begin{equation}\label{eq-iii-higher-strict}
                         \nu_1>(n-m)s.
\end{equation}
We need both a common stable point and control of scalar multiples
of its orbit.  The latter property will ensure occurrence at all
sufficiently large integer stretches.

Use the Hermitian metrics induced from tensor powers.  For a nonzero
degree-$m$ form $P$ in $k$ variables, define its full normalized
moment matrix $M(P)$ by
\[
 \frac{\langle BP,P\rangle}{\langle P,P\rangle}
                       =\tr(BM(P))
 \quad\text{for Hermitian }B;\qquad \tr M(P)=m.
\]
Vanishing of the traceless moment means that $M(P)$ is scalar.
Moments add for tensor products.  We use Kempf--Ness in the form
of \citet[Theorem~4, p.~1]{Losev}, together with its stabilizer
consequence at moment zero: the compact stabilizer Lie algebra is
a real form of the complex one
\citep[proof of Theorem~1, p.~2, equations~(3)--(4)]{Losev}.

We also use the following elementary compatibility with
Hilbert--Mumford.  For any one-parameter subgroup $\lambda$ and
nonzero polynomials $P,Q$, let $\omega_\lambda$ be the smallest
occurring weight.  The polynomial ring is a domain, so its initial
forms satisfy
\begin{equation}\label{eq-iii-higher-minimum-weight}
 \omega_\lambda(PQ)=\omega_\lambda(P)+\omega_\lambda(Q).
\end{equation}
Smallest weights also add in tensor products and their pure symmetric
powers.  Thus replacing an ordered product of polynomial factors by
their product preserves the smallest weight for every subgroup.
In the representations below the scalar weight is positive.
Hilbert--Mumford identifies stability with strict negativity of
these smallest weights for every nontrivial subgroup
\citep[Theorem~7.4, p.~212, and (7.3), p.~213]{Mukai}.
Consequently this replacement preserves stability.  No assertion
that moments add under polynomial multiplication is needed.

\subsection{Products with a prescribed moment matrix}

\begin{lemma}\label{lem-iii-higher-product-moment}
Let $m\ge3$, $2\le k\le m$, and let $b_1,\ldots,b_k$ be positive
rational numbers with sum $m$.
If $k<m$, there is a unit product $P$ of $m$ distinct linear forms
such that $M(P)=\diag(b_1,\ldots,b_k)$ and $[P]$ has finite
projective stabilizer.  If $k=m$ and the $b_i$ are not all equal,
there is such a product of $m$ independent linear forms with finite
projective stabilizer in the unitary group.
\end{lemma}
\begin{proof}
Permute the coordinates so that $b_1\ge\cdots\ge b_k$, choose
$d\ge1$ with $\lambda=(db_1,\ldots,db_k)$ integral, and put
$\theta=\lambda-\lambda_k(1,\ldots,1)$.  With $\zeta$ a primitive
$m$th root, take
\[
 u_j=\sum_{i=0}^{k-1}\sqrt{b_{i+1}/m}\,\zeta^{ij}x_i,
                         \qquad 0\le j<m.
\]
These are unit vectors and
$\sum_j u_ju_j^*=\diag(b_1,\ldots,b_k)$ by Fourier orthogonality.
Every $k$ of them are independent, by the Vandermonde determinant.
The ordered tensor
\[
 \xi=(u_0\otimes\cdots\otimes u_{m-1})^{\otimes d}
                                      \otimes v_\theta
\]
has scalar full moment $\lambda_k I_k$, so its $\SL_k$ moment
vanishes.  When $k<m$, its factor lines contain a projective frame:
an operator fixing the first $k$ lines is diagonal in that basis,
and the next line, whose coordinates are all nonzero, makes the
operator scalar.  A projective symmetry of an ordered nonzero pure
tensor fixes each factor line.  Thus the projective stabilizer of
$\xi$ in $\SL_k$ is finite.

When $k=m$, the factors form a basis, and $\theta\ne0$ by
hypothesis.  Write its basis matrix as $DF$, with $D$ positive
diagonal and $F$ the Fourier matrix.  An operator fixing all these
ordered lines has the form
\[
                 g=DF\diag(t_0,\ldots,t_{m-1})F^{-1}D^{-1}.
\]
Preserving the auxiliary extremal line preserves a nonzero proper
standard dual flag subspace, and hence its annihilator, a proper
consecutive coordinate subspace in the original space.  Since $D$
preserves that subspace, so does the circulant matrix
$C=F\diag(t)F^{-1}$.  Write $C=\sum_{h=0}^{m-1}c_hS^h$, where
$S$ is the cyclic shift.  A proper nonempty consecutive interval
of $\Z/m\Z$ is not invariant under any nonzero translation: its
unique transition from its complement to itself would otherwise
have that translation as a period.  For each $h\ne0$ there is
therefore an interval index taken outside by $S^h$.  The associated
matrix entry of $C$ is $c_h$, which must vanish.  It follows that
$C$ and $g$ are scalar.  This again proves finiteness of the
projective stabilizer in $\SL_m$.

The scalar weight of this representation is $md-|\theta|=k\lambda_k>0$.
Kempf--Ness now makes $\xi$ stable.  Equation
\eqref{eq-iii-higher-minimum-weight} makes
$P_0^{\otimes d}\otimes v_\theta$ stable as well, where
$P_0=\prod_j u_j$.  Apply the reverse direction of Kempf--Ness:
some $g\in\SL_k$ carries this tensor to moment zero.  The line
$[gv_\theta]$ is a partial flag.  A unitary change of coordinates,
obtained from an orthonormal basis adapted to that flag, carries it
back to the standard flag.  Hence, after this unitary change and
unit normalization of the product, we obtain a product $P$ with
\[
                dM(P)-\diag(\theta)=cI_k.
\]
Taking traces gives $c=\lambda_k$, proving $M(P)=\diag(b)$.
Undo the initial permutation to restore the requested order.

If $k<m$, the factors still contain a projective frame and are
distinct.  The kernel of the permutation action of a projective
symmetry on those factors is scalar, so the projective group is
finite.  If $k=m$, a unitary projective symmetry $U$ of $P$
commutes with $M(P)=\diag(b)$ by moment equivariance.  It preserves
the eigenspace flag of $\theta$, and therefore the extremal line
$[v_\theta]$.  It is a projective symmetry of the stable tensor
$P^{\otimes d}\otimes v_\theta$.  Modulo scalar unitary matrices
this is a finite group.  This proves precisely the unitary
assertion at $k=m$; the complex projective stabilizer of that
product still contains a torus.
\end{proof}

\subsection{The common point and its scalar multiples}

\begin{proposition}\label{prop-iii-higher-common-point}
Let $n>m\ge3$ and $3\le r\le2m$.  For every partition
$\nu\vdash ns$ with exactly $r$ positive parts satisfying
\eqref{eq-iii-higher-strict}, the two cones $X_{\mathcal D_{n,r}}$
and $X_{\mathcal Z_{m,n,r}}$ have a common stable point $w$ such that
\begin{equation}\label{eq-iii-higher-no-scaling}
 gw=cw,\quad g\in\SL_r,\quad c\in\C^*
                         \quad\Longrightarrow\quad c=1.
\end{equation}
When $r\le2m-2$, the underlying padded form can be chosen to
have trivial projective stabilizer.  At the two endpoints the
assertion is about the enhanced tensor, including its flag.
\end{proposition}
\begin{proof}
Throughout the proof we use the family
\begin{equation}\label{eq-iii-higher-two-product-family}
 q=\prod_{i=1}^m L_i+\prod_{i=1}^m M_i,
                         \qquad F=\ell^a q,
\end{equation}
where all factors are linear forms.  It is parametrized by an
irreducible affine space.  Place the $L_i$ on a diagonal and the
$M_i$ on a cyclic superdiagonal.  The two perfect matchings give
$q$ as a permanent, and changing the sign of one cycle entry when
necessary gives it as a determinant.  Adding $a$ diagonal entries
$\ell$ produces a size-$n$ determinant for $F$.  Thus every member
belongs to both required degree-$n$ cones.  A product alone is also
in the family, by setting one $M_i$ to zero.

\paragraph{Stability when $r\le m$.}
Set
\[
 \mu_0=\nu_1/s-a,\qquad
 \mu_i=\nu_{i+1}/s\quad(1\le i<r).
\]
These are positive rational numbers with sum $m$.  With $\zeta$ a
primitive $m$th root, define
\[
 u_j=\sum_{i=0}^{r-1}\sqrt{\mu_i/m}\,\zeta^{ij}x_i
                         \qquad(0\le j<m).
\]
Fourier orthogonality gives $\sum_j u_ju_j^*=\diag(\mu)$, and
the Vandermonde determinant makes every $r$ of the $u_j$
independent.  The ordered tensor
\[
 \xi=\bigl(x_0^{\otimes a}\otimes u_0\otimes\cdots
                           \otimes u_{m-1}\bigr)^{\otimes s}
                                      \otimes v_\eta
\]
has scalar full moment
$sa e_0e_0^*+s\diag(\mu)-\diag(\eta)=\nu_r I_r$.
Its projective stabilizer is finite.  If $m>r$, the factor
lines contain a projective frame.  If $m=r$, the $u_j$ form
a basis and
\[
                        \sum_{j=0}^{m-1}u_j=\sqrt{m\mu_0}\,x_0.
\]
The padding line has all nonzero coordinates in this basis;
fixing it and the basis lines again forces a scalar.  Kempf--Ness
proves stability of $\xi$.  Equation
\eqref{eq-iii-higher-minimum-weight} then proves stability of
$(x_0^a\prod_j u_j)^{\otimes s}\otimes v_\eta$.

\paragraph{Moments for the additional rows.}
Suppose $m<r\le2m$.  We construct a unit padding line $\ell$ and a
positive Hermitian matrix $C$ of trace $m$ such that
\begin{equation}\label{eq-iii-higher-moment-target}
 a\ell\ell^*+C=\diag(\nu_1/s,\ldots,\nu_r/s).
\end{equation}
When $r\le2m-2$, simply take $\ell=x_0$ and $C=\diag(\mu)$.
Split its orthonormal eigenbasis into blocks of dimensions
$\lfloor r/2\rfloor,\lceil r/2\rceil$, both between two and
$m-1$.

For $r=2m-1$ or $2m$ we need nonconstant spectra in blocks of
dimension $m$.  Write $\delta_i=\nu_{i+1}/s$ for $0\le i<r$.
There is an index $j>0$ with $\delta_j<\delta_0$.  Otherwise the
partition would be rectangular, and $r>m$, $a\ge1$ would give
\[
 \delta_0=\frac{m+a}{r}\le\frac{m+a}{m+1}\le a,
\]
contrary to the strict hypothesis.  Put $A=\delta_0-a>0$ and
$B=\delta_j>0$.  Choose a sufficiently small positive rational
$\epsilon$ so that
\[
 \alpha=\max(A,B)+\epsilon,\qquad
 \gamma=\min(A,B)-\epsilon
\]
are positive and distinct from every $\delta_i$ with $i\ne0,j$.
Only finitely many values of $\epsilon$ are excluded.  Then
\[
 t=\frac{AB-\alpha\gamma}{a(\delta_0-\delta_j)}\in(0,1),
             \qquad \ell=\sqrt{1-t}\,x_0+\sqrt t\,x_j
\]
for sufficiently small $\epsilon$.  Define
\begin{equation}\label{eq-iii-higher-tilt}
                         C=\diag(\delta)-a\ell\ell^*.
\end{equation}
Its $(0,j)$ block has trace $A+B=\alpha+\gamma$ and determinant
$AB-a(\delta_0-\delta_j)t=\alpha\gamma$.  Thus its eigenvalues
are $\alpha,\gamma$ in this plane and $\delta_i$ elsewhere.
All are positive rational numbers, of total sum $m$.
Split an orthonormal eigenbasis into blocks of sizes
$\lfloor r/2\rfloor,\lceil r/2\rceil$, placing $\alpha$ and
$\gamma$ in different blocks.  Each block contains another
eigenvalue, so both spectra are nonconstant.

For either choice of $C$, let $w_b$ be the sum of its eigenvalues
in block $b$, divided by $m$.  These numbers are positive and
$w_1+w_2=1$.  Divide the eigenvalues in each block by $w_b$.
Lemma~\ref{lem-iii-higher-product-moment} supplies unit products
$P,Q$ of degree $m$ with those moment matrices.  Both have finite
unitary projective stabilizers; when $r\le2m-2$ the stronger
complex assertion holds.  Set
\begin{equation}\label{eq-iii-higher-block-sum}
                         q=\sqrt{w_1}P+\sqrt{w_2}Q.
\end{equation}
The two summands lie in orthogonal pure-block spaces and are unit,
so $q$ is unit.  A block-diagonal infinitesimal operator gives the
corresponding weighted sum of moments.  An off-diagonal operator
has bidegree $(m-1,1)$ or $(1,m-1)$, orthogonal to the pure blocks.
Consequently $M(q)=C$.

For later use, the constant directional derivatives of each of
$P,Q$ are independent.  If $D_vP=0$, restrict to the zero
hyperplane of one factor away from all other factors.  The
corresponding linear factor must vanish at $v$.  Repeating for
all factors, which span their block, gives $v=0$.
If an infinitesimal operator satisfies $Bq=cq$, the two distinct
mixed bidegrees force its off-diagonal blocks to vanish by this
derivative independence; they are distinct because $m\ge3$.
When both products have finite complex projective stabilizer,
the remaining two blocks are scalar, and their degree-$m$
actions force the same scalar.  Hence $q$ has finite complex
projective stabilizer for $r\le2m-2$.
At the endpoints apply the identical calculation to skew-Hermitian
$B$.  The two blocks are then scalar by the unitary stabilizer
assertion, with the same scalar in both blocks.  This proves that
$q$ has finite unitary projective stabilizer at the endpoints.

Now consider the full ordered tensor
\[
              \widetilde\xi=(\ell^{\otimes a}\otimes q)^{\otimes s}
                                           \otimes v_\eta.
\]
Its full moment is scalar by \eqref{eq-iii-higher-moment-target}:
\[
                  sa\ell\ell^*+sC-\diag(\eta)=\nu_r I_r.
\]
Its compact stabilizer is finite, since a projective symmetry of
this pure tensor preserves the line of its $q$ factor.  The
real-form stabilizer consequence of Kempf--Ness, applied here at
moment zero, makes its complex vector stabilizer finite.  Its
complex projective stabilizer has the same Lie algebra: if
$B\widetilde\xi=c\widetilde\xi$ for $B\in\mathfrak{sl}_r$,
zero moment and complex linearity give
$\langle B\widetilde\xi,\widetilde\xi\rangle=0$, and hence $c=0$.
Kempf--Ness proves stability.  Multiplication and
\eqref{eq-iii-higher-minimum-weight} give the common stable point
$(\ell^a q)^{\otimes s}\otimes v_\eta$ in the two enhanced cones.
Absorbing the square-root coefficients into individual factors
places $q$ in \eqref{eq-iii-higher-two-product-family}.

\paragraph{Removing scalar multiples for $r\le2m-2$.}
Keep the auxiliary vector fixed in the family
\eqref{eq-iii-higher-two-product-family}.  The enhanced stable
locus is a nonempty open subset by the constructions above.
The irreducible locus for $q$ is also a nonempty open subset:
the polynomial $x_1^m+x_2^{m-1}x_3$ used in
Proposition~\ref{prop-iii-higher-dimensions} is a witness.
Finiteness of the projective stabilizer of $q$ is an open
condition, expressed by maximal rank of the coefficient equations
$Bq=cq$.  For $m<r\le2m-2$, \eqref{eq-iii-higher-block-sum}
already provides a witness.  For $3\le r\le m$, use
\[
 P_*=x_1\cdots x_{r-1}x_r^{m-r+1},\qquad
 z=x_1+\cdots+x_r,\qquad q_*=P_*+\varepsilon z^m
                  \quad(\varepsilon\ne0).
\]
If $Bq_*=cq_*$, the pure monomials $x_i^m$ cannot occur in
$BP_*$: all $r\ge3$ variables occur in $P_*$, and one
infinitesimal replacement removes at most one.  Comparison of
these pure monomials in $m z^{m-1}Bz=c z^m$ therefore gives
$Bz=(c/m)z$.  The remaining equation is $BP_*=cP_*$.
Each off-diagonal entry contributes a distinct monomial
$P_*x_i/x_j$ with nonzero coefficient.  All off-diagonal
entries vanish, and the equation for $Bz$ makes all diagonal
entries equal.  Thus $B$ is scalar, proving finiteness.

These three nonempty open subsets intersect in the irreducible
parameter space.  Fix an irreducible $q$ with finite projective
automorphism group $H$ at a stable enhanced point.  Vary its
padding line in the nonempty stable open of this fiber.  Every
nonidentity element of $H$ fixes a proper closed set of projective
lines, so choose the padding line outside their finite union.
Unique factorization forces a projective automorphism of
$F=\ell^a q$ to preserve its nonlinear irreducible factor and
its linear factor separately, even when $a=1$.  It must belong
to $H$ and fix $[\ell]$, and is therefore the identity.
This gives the stated trivial projective stabilizer of $F$.

\paragraph{Removing scalar multiples at $r=2m-1,2m$.}
At these endpoints we first exhibit forms $F$ in the same family
with finite projective stabilizer.  For $r=2m$ take independent
blocks $x_1,\ldots,x_m$ and $y_1,\ldots,y_m$ and put
\[
 P=\prod_{i=1}^m x_i,\qquad Q=\prod_{i=1}^m y_i,
                        \qquad \ell=\sum_i x_i+\sum_i y_i.
\]
For $r=2m-1$ use $m-1$ variables in the first block and put
\[
 P=x_1\cdots x_{m-1}(x_1+\cdots+x_{m-1}),\qquad
 Q=\prod_{i=1}^m y_i,\qquad \ell=\sum_i x_i+\sum_i y_i.
\]
In both cases $q=P+Q$ is irreducible: as a polynomial in $y_1$
it is primitive linear, with coprime leading and constant
coefficients $y_2\cdots y_m$ and $P$.  Gauss's lemma applies.
An infinitesimal symmetry of $F=\ell^a q$ therefore preserves
both $[q]$ and $[\ell]$.  The mixed-bidegree argument makes its
two blocks diagonal with respect to the factor bases when
$r=2m$.  At $r=2m-1$, the first product has a projective frame,
so its block is scalar, while the other block is diagonal.
In each case preservation of the displayed padding line forces
one scalar on the entire space.  This proves finiteness of the
projective stabilizer of $F$.

Allow the auxiliary extremal line to vary in its partial flag
orbit.  This orbit and the factor parameter space are irreducible.
The stable enhanced locus is nonempty and open, and the
finite-projective-stabilizer locus for $F$ is nonempty and open.
Their intersection is nonempty.  Fix an $F$ in it and let $H$
be its finite projective automorphism group.  The partial flag
variety is nontrivial, because $\eta=0$ would make $\nu$
rectangular, already excluded when $r>m$ by the strict inequality.
The action of $\operatorname{PGL}_r$ on this flag variety is
faithful.  Indeed, an operator fixing every subspace of any one
proper nonzero dimension fixes every line, by taking intersections,
and is scalar.  Each nonidentity element of $H$ thus has a proper
closed fixed locus on the flag variety.  Choose a stable flag in
the fixed-$F$ fiber outside their finite union.

For the resulting point $w$, in every row range considered,
$gw=cw$ implies that $g$ preserves both the padded-form line and
the auxiliary line.  In the first range the padded form is
projectively free; at the endpoints the chosen flag eliminates
the remaining finite group.  Thus $g$ is central in $\SL_r$.
If $g=tI_r$ with $t^r=1$, its action on $W$ is
\[
                            t^{ns-e}=t^{r\nu_r}=1.
\]
This proves \eqref{eq-iii-higher-no-scaling}.
The openness and closed-orbit separation properties used here are
those of \citet[Theorem~5.3 and Corollary~5.4, pp.~161--162;
Proposition~5.15, p.~166]{Mukai}.
\end{proof}

\begin{lemma}[Every sufficiently large invariant degree]
\label{lem-iii-higher-degree-semigroup}
Let $\beta$ be a positive integer, and suppose homogeneous
generators of $\C[W]^{\SL_r}$ have positive degrees at most $\beta$.
A common stable point satisfying
\eqref{eq-iii-higher-no-scaling} supplies an invariant nonzero on
both cones in every degree $j\ge\beta^2$.  The same conclusion
holds for a single invariant coordinate ring whenever its ambient
representation has such a point.
\end{lemma}
\begin{proof}
Keep the generators whose values at the point are nonzero.  There
is at least one, since invariants separate this nonzero closed orbit
from zero.  Their degrees have greatest common divisor one.
Otherwise a primitive root $c$ of that divisor would leave the
values of all generators unchanged on $w,cw$, including generators
vanishing at $w$.  Their closed orbits would then coincide,
contrary to \eqref{eq-iii-higher-no-scaling}.

Let $b$ be the least retained degree.  The residues of the retained
degrees generate $\Z/b\Z$.  A shortest directed path from zero
to any residue, using these degrees as steps, visits no vertex
twice and has at most $b-1$ edges.  Its weight is at most
$(b-1)\beta<\beta^2$.  Adding multiples of $b$ shows that every
$j\ge\beta^2$ is a nonnegative sum of the retained degrees.
The corresponding product of generators is nonzero at $w$, so
its restrictions to both cones are nonzero.
\end{proof}

\section{The higher-row phase theorem with explicit bounds}
\label{sec-iii-higher-phase}

We first make the Hilbert-function comparison effective.  The argument
uses graded domains and does not assume Cohen--Macaulayness.

\begin{lemma}[Degree of a rational image]
\label{lem-iii-higher-image-degree}
Let $Z$ be an irreducible projective variety of dimension $d$.
If $Z$ is the dense image of a rational map from projective space
given by forms of a common degree $D\ge1$, then $\deg Z\le D^d$.
\end{lemma}
\begin{proof}
Choose $d$ general hyperplanes whose intersection with $Z$ consists
of $\deg Z$ distinct points in a dense open subset of the actual
image.  Such an open exists by constructibility of the dominant
image.  Each of these points has a nonempty fiber in the domain
of definition $U$ of the rational map.  The common zero set of
the pulled-back degree-$D$ equations meets $U$ in the disjoint
union of these fibers.  Each irreducible component meeting $U$
maps to just one target point.  At least $\deg Z$ components
are therefore required.  Repeated projective B\'ezout bounds the
sum of their degrees, including any components contained in the
base locus, by $D^d$.  One may apply B\'ezout at each step by
retaining components contained in the next hypersurface and
intersecting the others; either operation increases the degree
sum by at most a factor $D$.  Every required component has degree
at least one.  This proves the claimed bound with the base locus
included.
\end{proof}

\begin{lemma}[Effective comparison of two graded domains]
\label{lem-iii-higher-hilbert-comparison}
Let $\beta,T,p$ be positive integers, and let $A_1,A_2$ be finitely
generated positively graded domains over $\C$, with $(A_i)_0=\C$
and dimensions $d_i\ge2$.  Suppose each
is generated by at most $T$ elements of degrees between $1$ and
$\beta$, and has a nonzero element in every degree at least
$\beta^2$.  Choose a multiple $E$ of $\beta!$ with
$E\ge T\beta!$ and $E\ge\beta^2$.  Suppose further that
$\Proj A_i^{(E)}$ admits a dense rational parametrization by
forms of one common degree at most $pE$.  Then
\[
                  \dim(A_i)_j=c_i j^{d_i-1}+O(j^{d_i-2}),
                          \qquad c_i>0,
\]
through all integers.  If $d_1>d_2$, then
\begin{equation}\label{eq-iii-higher-hilbert-threshold}
 \dim(A_1)_j>\dim(A_2)_j
 \quad\text{for every }j\ge E\{4d_2(pE)^{d_2-1}+1\}.
\end{equation}
\end{lemma}
\begin{proof}
First the $E$th Veroneses are standard graded.  For a monomial
in the chosen generators of total degree $kE$, remove as many
pure blocks of degree $\beta!$ as possible from each generator.
The remaining exponent of a generator of degree $a_i$ is less
than $\beta!/a_i$, so the residual degree is less than
$T\beta!\le E$.  It is a multiple of $\beta!$, since the
total and every removed block have this property.  Complete the
residual monomial with pure blocks to one block of degree $E$;
the remaining pure blocks partition into $k-1$ further such
blocks.  There are enough blocks because the original degree
was $kE$.  Generator monomials span each graded piece, so this
proves standard generation also in the quotient domains.

Write $j=Ek+t$, $0\le t<E$.  For either $A=A_i$, nonzero
elements of degrees $E+t$ and $2E-t$ exist.  Multiplication
by them is injective, since $A$ is a domain, and gives
\begin{equation}\label{eq-iii-higher-hilbert-sandwich}
       \dim A_{E(k-1)}\le\dim A_j\le\dim A_{E(k+2)}
                                  \qquad(k\ge1).
\end{equation}
If $B=A^{(E)}$ has dimension $d$, its eventual Hilbert
polynomial has leading term
\[
                         \frac{\deg(\Proj B)}{(d-1)!}k^{d-1}.
\]
The two bounded shifts in
\eqref{eq-iii-higher-hilbert-sandwich} have that same leading
term, uniformly over the finitely many residues.  This proves
the stated all-integer asymptotic with positive coefficient
$c=\deg(\Proj B)/(E^{d-1}(d-1)!)$.

For the explicit comparison put $q=d_2$.  Linear Noether
normalization in the standard domain $A_1^{(E)}$ supplies at
least $q+1$ algebraically independent degree-one elements.
They give
\[
                 \dim(A_1)_{E(k-1)}\ge\binom{k+q-1}{q}.
\]
Lemma~\ref{lem-iii-higher-image-degree} bounds the projective
degree of $A_2^{(E)}$ by $(pE)^{q-1}$.  The all-degree
Hilbert bound of \citet[central theorem, p.~306]{Chardin1989}
applies to its homogeneous prime ideal over $\C$, and gives
\[
             \dim(A_2)_{E(k+2)}
                    \le(pE)^{q-1}\binom{k+q+1}{q-1}.
\]
The ratio of the two binomial factors is
\[
 \frac{\binom{k+q-1}{q}}{\binom{k+q+1}{q-1}}
   =\frac{k(k+1)(k+2)}{q(k+q)(k+q+1)}
   \ge\frac{k}{4q}\qquad(k\ge q+1).
\]
Thus $k\ge4q(pE)^{q-1}+1$ makes the first Hilbert value
strictly larger.  Equation
\eqref{eq-iii-higher-hilbert-sandwich} proves
\eqref{eq-iii-higher-hilbert-threshold} in every residue.
\end{proof}

\begin{theorem}[Exact comparison through $2m$ rows]
\label{thm-iii-higher-phase}
Let $n>m\ge17$, $4\le r\le2m$, and let $\nu\vdash ns$,
$s\ge1$, have exactly $r$ positive parts and satisfy
$\nu_1>(n-m)s$.  With the notation
\eqref{eq-iii-higher-direction-data}, define
\begin{equation}\label{eq-iii-higher-dimensions}
 \begin{split}
 u&=(r-2)n^2+r_\eta-r^2+3,\\
 v&=rm^2-2m+r+r_\eta-r^2+2,\\
 \Delta&=v-u=rm^2-(r-2)n^2-2m+r-1.
 \end{split}
\end{equation}
Then $\Delta\ne0$, both $q_{m,n}(j\nu)$ and $K_n(j\nu)$
are eventually positive through all positive integers $j$, and
\begin{equation}\label{eq-iii-higher-ratio}
 \frac{q_{m,n}(j\nu)}{K_n(j\nu)}
      =\kappa_\nu j^\Delta(1+O(j^{-1})),
                               \qquad\kappa_\nu>0.
\end{equation}
The original coordinate degree is $sj$.  Eventual permanent
dominance holds precisely for
\begin{equation}\label{eq-iii-higher-floor-boundary}
 n\le N_{m,r}:=
 \left\lfloor\sqrt{\left\lfloor
        \frac{rm^2-2m+r-1}{r-2}\right\rfloor}\right\rfloor.
\end{equation}
For $n>N_{m,r}$, there is eventual determinant dominance.

More explicitly, set
\begin{equation}\label{eq-iii-higher-effective-data}
 \begin{aligned}
 B_n&=\binom{n+r-1}{r-1},&
 b&=\binom{B_n+s-1}{s}\dim S_\eta\C^r,\\
 L&=ns+(r-1)e,&p&=ns+e,\\
 \beta&=\left\lceil\frac{3r^2b}{8}\right\rceil
                            L^{2(r^2-1)},&
 T&=\binom{b+\beta}{b}-1,\qquad E=rT(\beta!).
 \end{aligned}
\end{equation}
The Schur dimension here is
$\prod_{i<j}(\eta_i-\eta_j+j-i)/(j-i)$.
Both multiplicities are positive for every $j\ge\beta^2$.
If $\Delta>0$, then
\begin{equation}\label{eq-iii-higher-positive-threshold}
       q_{m,n}(j\nu)>K_n(j\nu)
       \quad\text{for every }j\ge E\{4u(pE)^{u-1}+1\}.
\end{equation}
If $\Delta<0$, then
\begin{equation}\label{eq-iii-higher-negative-threshold}
       K_n(j\nu)>q_{m,n}(j\nu)
       \quad\text{for every }j\ge E\{4v(pE)^{v-1}+1\}.
\end{equation}
\end{theorem}
\begin{proof}
Let $A_D=A_{\mathcal D_{n,r}}$ and $A_P=A_{\mathcal Z_{m,n,r}}$.
They are graded domains.  Propositions
\ref{prop-iii-higher-dimensions} and
\ref{prop-iii-higher-common-point}, together with
\eqref{eq-iii-higher-quotient-dimension}, give dimensions $u,v$.
Both exceed two.  Indeed $r-2\ge r/2$, $n\ge m+1$ and
$r\le2m$ imply
\[
 u\ge\frac r2(m-1)^2+3>2,
             \qquad v\ge r(m-1)^2-2m+2>2.
\]
By \eqref{eq-iii-higher-extraction} their degree-$j$ dimensions
are the indicated single-label multiplicities.  Restriction
preserves them, since $r\le2m<n^2$.

\paragraph{Generator degrees and occurrence.}
The ambient representation $W$ has dimension $b$.
On $\SL_r\subset\mathbb A^{r^2}$ its action coefficients have
degree at most $L$: the first factor contributes $ns$ and the
inverse-transpose entries on the dual Schur factor have degree
$r-1$, contributing at most $(r-1)e$.  Its kernel is finite
because it is contained in the finite stabilizer of the common
stable point.  The defining equation of $\SL_r$ has degree $r$
and the group dimension is $r^2-1$.  Thus
\citet[Proposition~1.2 and Theorem~1.1, p.~956]{Derksen2001}
give respectively
\[
 \sigma(W)\le rL^{r^2-1},\qquad
 \beta(W)\le\max\{2,\tfrac38 b\sigma(W)^2\}\le\beta.
\]
Here $\sigma$ is a degree bound for defining the nullcone and
$\beta(W)$ is a generator-degree bound; the displayed integer
$\beta$ is at least two in the present range.
Exactness of invariants makes $A_D,A_P$ quotients of this
ambient invariant ring.  At most $T$ positive-degree generators
are needed: the entire polynomial space on $W$ through degree
$\beta$, with its constants removed, has dimension $T$.
Proposition~\ref{prop-iii-higher-common-point} and
Lemma~\ref{lem-iii-higher-degree-semigroup} provide common
nonzero invariants in every degree $j\ge\beta^2$.
This proves the two occurrence assertions.

\paragraph{Parameter degrees and the Hilbert comparison.}
The integer $E=rT\beta!$ meets the grouping conditions in
Lemma~\ref{lem-iii-higher-hilbert-comparison}; in particular
$T\ge\beta$ and $\beta!\ge\beta$, so $E\ge\beta^2$.
The two enhanced cones have dense homogeneous polynomial
parametrizations of degree $p$.  In one case these are
\[
 (Z,B)\longmapsto
 \det_n\left(\sum_i x_iZ_i\right)^{\otimes s}
                                  \otimes S_\eta(B)v_\eta;
\]
in the other they are
\[
 (Z,H,B)\longmapsto
 \left(H^a\per_m\left(\sum_i x_iZ_i\right)\right)^{\otimes s}
                                  \otimes S_\eta(B)v_\eta.
\]
Here $H$ is an independent linear form, and $B$ is an independent
endomorphism of $V_r^*$ acting by the polynomial Schur functor.
Invertible $B$ have dense image in the extremal cone, up to scalar;
the scalar is also obtained by scaling parameters.  If $e=0$,
the auxiliary map is constant and $B$ is omitted.  The polynomial
parameter degree of each first factor is $ns$, and that of the
Schur factor is $e$, giving $p=ns+e$.  This parameter degree is
different from the action degree $L$.

Compose with a basis of the degree-$E$ invariant coordinates.
The induced rational maps to $\Proj A_D^{(E)}$ and
$\Proj A_P^{(E)}$ are dense and have homogeneous degree $pE$.
Lemma~\ref{lem-iii-higher-image-degree} bounds their projective
degrees by $(pE)^{u-1}$ and $(pE)^{v-1}$.  All the hypotheses
of Lemma~\ref{lem-iii-higher-hilbert-comparison} now hold.
It gives both explicit thresholds and the two all-integer
Hilbert asymptotics.  Their ratio is
\eqref{eq-iii-higher-ratio}; for example its positive leading
constant is
\[
 \kappa_\nu=
 \frac{\deg\Proj A_P^{(E)}}{\deg\Proj A_D^{(E)}}
                  \frac{(u-1)!}{(v-1)!}E^{u-v}.
\]

\paragraph{The dimensions never coincide.}
If $r$ is even, $\Delta$ is odd.  Suppose instead that $r$
is odd and $\Delta=0$.  Reduction modulo two forces $m,n$ to
have the same parity; reduction modulo four then gives
$0\equiv r-1\pmod4$.  Thus $r\equiv1\pmod4$.
Reducing the equation modulo $r-2$ gives
$2m^2-2m+1\equiv0$, hence
\[
                         (2m-1)^2\equiv-1\pmod{r-2}.
\]
But $r-2\equiv3\pmod4$ has a prime divisor $p\equiv3\pmod4$.
A square root of $-1$ modulo such a prime would have
$(p-1)$st power equal both to $1$ and to
$(-1)^{(p-1)/2}=-1$, a contradiction.  Hence $\Delta\ne0$.
Its sign and the integral value of $n^2$ give exactly
\eqref{eq-iii-higher-floor-boundary}.
\end{proof}

\begin{corollary}[The positive case above $m$ rows]
\label{cor-iii-higher-added-rows}
In Theorem~\ref{thm-iii-higher-phase}, if $m<r\le2m$, then
$\Delta>0$ if and only if $r=n=m+1$, and in that case
$\Delta=1$.  In particular, for every $m\ge17$, the direction
\[
       n=r=m+1,\qquad s=2,\qquad \nu=(3,2^{m-1},1)
\]
has $q_{m,m+1}(j\nu)>K_{m+1}(j\nu)$ at every sufficiently
large integer stretch, in coordinate degree $2j$, and its ratio
is $\kappa_\nu j(1+O(j^{-1}))$ with $\kappa_\nu>0$.
Every other pair of integer parameters in the added row range
has eventual determinant dominance in each fixed strict direction.
\end{corollary}
\begin{proof}
For fixed $m,r$, the exponent decreases strictly with $n\ge m+1$.
At $n=m+1$ it equals
\[
                         2m(m-r+1)+1.
\]
For $r\ge m+2$ this is at most $1-2m<0$.
For $r=m+1$ it is one, and increasing $n$ to $m+2$ subtracts
$(m-1)(2m+3)>1$.  This proves the classification.  The displayed
partition has $m+1$ positive parts, size $2m+2=ns$, and first
part $3>2=(n-m)s$, so the theorem applies.
\end{proof}

All comparisons in this section concern full multiplicities on the
actual orbit closures.  Both multiplicities in a strict direction
are positive at every sufficiently large stretch.  The theorem is
therefore a multiplicity comparison, and gives no occurrence
obstruction.  Its bounds hold for each fixed direction; they do
not assert the comparison at every smaller degree or while the
direction itself changes.

\section{The exact eventual rectangular range}
\label{sec-iii-higher-rectangles}

A rectangular label in coordinate degree $d$ is $(nd/r)^r$;
its admissible degrees are the positive integers with $r\mid nd$.
The strict-direction theorem determines the interior of its range.
At equality a restriction of invariant coordinate rings gives a
different, lower-dimensional comparison.

\begin{theorem}[Complete rectangular comparison]
\label{thm-iii-higher-rectangles}
Let $n>m\ge17$ and $4\le r\le\min\{2n-2,m^2\}$.
At every sufficiently large
admissible coordinate degree $d$, the inequality
\[
                   q_{m,n}((nd/r)^r)>K_n((nd/r)^r)
\]
holds if and only if
\begin{equation}\label{eq-iii-higher-rectangle-range}
                              m<n<\frac{rm}{r-1}.
\end{equation}
Above this range, namely when $(r-1)n>rm$, the permanent
multiplicity is zero at every positive admissible degree, while
the determinant multiplicity is eventually positive.  At the
equality boundary $(r-1)n=rm$, there is eventual strict
determinant dominance.

For an explicit equality-boundary threshold when $r\le m$, write
$a=n-m$, so that $n=ra$ and $m=(r-1)a$, and put
\begin{equation}\label{eq-iii-higher-rectangle-dimensions}
 \begin{split}
 u_0&=(r-2)n^2-r^2+3,\\
 v_0&=\begin{cases}
       \binom{m+2}{2}-8,&r=4,\\
       (r-1)m^2-2m-r^2+2r+2,&r\ge5.
      \end{cases}
 \end{split}
\end{equation}
Define
\begin{equation}\label{eq-iii-higher-rectangle-effective-data}
 b_0=\binom{n+r-1}{r-1},\quad
 \beta_0=\left\lceil\frac{3r^2b_0}{8}\right\rceil
                       n^{2(r^2-1)},\quad
 T_0=\binom{b_0+\beta_0}{b_0}-1,\quad
 E_0=rT_0(\beta_0!).
\end{equation}
Then $u_0>v_0\ge2$, and the reverse strict inequality holds at
every degree
\begin{equation}\label{eq-iii-higher-rectangle-threshold}
                    d\ge E_0\{4v_0(nE_0)^{v_0-1}+1\}.
\end{equation}
In the interior \eqref{eq-iii-higher-rectangle-range}, an explicit
threshold is obtained from \eqref{eq-iii-higher-positive-threshold}
using $s_0=r/\gcd(n,r)$ and $\nu=(ns_0/r)^r$: its right-hand
side, multiplied by $s_0$, is a coordinate-degree threshold over
all admissible degrees. If $r>m$, the interval is empty;
an explicit reverse-comparison threshold is furnished by
Theorem~\ref{thm-iii-higher-boundary}, using the same $s_0$ and $\nu$.
\end{theorem}
\begin{proof}
If $r>m$, then $n\ge m+1\ge rm/(r-1)$, so the strict
interval is empty. Theorem~\ref{thm-iii-higher-boundary}, whose
proof does not use this theorem, gives the reverse comparison and
the stated zero assertion. Its stretch bounds multiplied by
$s_0=r/\gcd(n,r)$ give degree bounds. It remains to prove the
more specialized formulas for $r\le m$.

The minimal admissible degree is $s_0=r/\gcd(n,r)$, and every
admissible degree is $d=s_0j$.  Its rectangular direction
$\nu=(ns_0/r)^r$ is strict precisely when
$n<rm/(r-1)$.  Throughout this interval the exponent in
Theorem~\ref{thm-iii-higher-phase} is positive, since
\[
 \begin{split}
 \Delta&>
       \frac{rm^2}{(r-1)^2}-2m+r-1\\
   &=\frac r{(r-1)^2}
        \left(m-\frac{(r-1)^2}{r}\right)^2+\frac{r-1}{r}>0.
 \end{split}
\]
That theorem proves the interior assertion and its explicit bound.

For the other cases take the padding line to $x_0$ by an element
of $\SL_r$ and use the one-parameter subgroup
\[
              \lambda(t)=\diag(t^{r-1},t^{-1},\ldots,t^{-1}).
\]
A monomial in $x_0^a q$ arising from the $x_0^j$ part of $q$
has weight
\[
                  (r-1)a-m+rj=ra-n+rj.
\]
When $(r-1)n>rm$, this is positive for every $j\ge0$.
The limit is zero, so every positive-degree invariant vanishes
on the padded cone.  The degree-$d$ invariant multiplicity is
exactly the rectangle $(nd/r)^r$, proving the zero assertion.
For eventual determinant occurrence apply
Proposition~\ref{prop-iii-higher-common-point} with degree $n$,
permanent size $n-1$, padding exponent one, and direction
$(ns_0/r)^r$ in degree $s_0$.  Here $r\le m\le n-1$ and
$n/r>1$, so the strict hypothesis holds.  Its common point lies
in the determinant enhanced cone.  Invariant separation and
Lemma~\ref{lem-iii-higher-degree-semigroup} give a nonzero
determinant invariant at every sufficiently large stretch.
Equation~\eqref{eq-iii-higher-extraction} yields the required
occurrence in all sufficiently large admissible degrees.

\paragraph{Restriction at equality.}
Suppose now that $(r-1)n=rm$.  Then $n=ra$, $m=(r-1)a$,
and the same limit becomes
\begin{equation}\label{eq-iii-higher-rectangle-limit}
 \lim_{t\to0}\lambda(t)x_0^a q
                   =x_0^a q(0,x_1,\ldots,x_{r-1}).
\end{equation}
Let $h=r-1$ and define
\[
 R_P=\C[\mathcal Z_{m,n,r}]^{\SL_r},\qquad
 C=\C[\mathcal P_{m,h}]^{\SL_h},\qquad
 R_D=\C[\mathcal D_{n,r}]^{\SL_r}.
\]
Substitution $q\mapsto x_0^a q$ gives a graded homomorphism
\begin{equation}\label{eq-iii-higher-rectangle-injection}
                              R_P\longrightarrow C.
\end{equation}
It is well defined because the substituted forms belong to the
padded cone and $\diag(1,\SL_h)$ fixes $x_0$.
The map preserves coordinate degree, since the coefficients of
$x_0^a q$ depend linearly on those of $q$.

This map is injective.  If an invariant restricts to zero, take
any nonzero padding line to $x_0$.  The invariant has the same
value on the form and on its limit
\eqref{eq-iii-higher-rectangle-limit}, by invariance and
regularity.  The residual form at that limit belongs to
$\mathcal P_{m,h}$: restriction of a permanent pencil has this
property, and it persists upon taking closures.  The invariant
therefore vanishes on the dense padded image, hence on its
closure.  This proves injectivity in every degree, including zero.

For $r\ge5$ set $B=C$.  For $r=4$ instead take
\[
                       B=\C[\Sym^m\C^3]^{\SL_3}.
\]
In this case exactness of invariants gives a graded surjection
$B\longrightarrow C$, from restriction of ambient ternary
coefficient functions.  Thus in either case
\begin{equation}\label{eq-iii-higher-rectangle-upper}
                           \dim(R_P)_d\le\dim B_d.
\end{equation}

\paragraph{Dimensions and absence of an invariant-degree period.}
The equality hypotheses and $r\le m$ imply $a\ge2$.
Apply Proposition~\ref{prop-iii-higher-common-point} first with
degree $n$, size $n-1$, $r$ variables, and direction $(a^r)$
in degree one.  Apply it a second time with degree $m$, size
$m-1$, $h$ variables, and direction $(a^h)$ in degree one.
Both strict conditions are $a>1$.  Their size and row conditions
hold: $r\le n-1$ and $3\le h\le m-1$.
The first application gives a stable point without nontrivial
scalar multiples in its orbit in the determinant cone.  The
second gives such a point in $\mathcal P_{m,h}$, since a
one-fold padded permanent of size $m-1$ is a size-$m$ permanent
by block-diagonal substitution.  When $r=4$ this is also a
stable point with the same scalar property in the ambient
ternary representation.  The enhanced auxiliary factor is
trivial in all these rectangular applications.

The invariant rings $R_D$ and $B$ therefore have nonempty
stable opens.  Their dimensions are exactly $u_0$ and $v_0$:
use Proposition~\ref{prop-iii-higher-dimensions} for the
determinant and, when $r\ge5$, for the permanent in $h\ge4$
variables, and subtract the corresponding group dimensions.
For $r=4$ the full ternary coefficient space has dimension
$\binom{m+2}{2}$ and a stable orbit has dimension eight.
This gives \eqref{eq-iii-higher-rectangle-dimensions}.
For $r\ge5$ their difference is
\[
 u_0-v_0=
       \frac{r^2-3r+1}{(r-1)^2}m^2+2m-2r+1>0,
\]
using $m\ge r$.  For $r=4$ it is
\[
                  u_0-v_0=\frac{55m^2-27m-108}{18}>0
                                      \qquad(m\ge17).
\]
The displayed dimensions also give $v_0\ge2$.

\paragraph{A common explicit bound for the two different rings.}
The Derksen estimate used in
\eqref{eq-iii-higher-effective-data}, with $s=1$ and $\eta=0$,
gives the bound $\beta_0$ for the degree-$n$ ambient representation
in $r$ variables.  It also bounds the degree-$m$ representation
in $h=r-1$ variables: its vector-space dimension, action degree,
and group-dimension exponent are all smaller.  The stable points
make the representation kernels finite, as before.  Exactness of
invariants passes these bounds to $R_D$ and $B$, and $T_0$
bounds both numbers of generators.  Apply
Lemma~\ref{lem-iii-higher-degree-semigroup} to the two stable
points separately.  Each ring has a nonzero element in every
degree at least $\beta_0^2$.  The argument does not require the
two rings, which come from different ambient spaces, to share an
invariant polynomial.

The integer $E_0=rT_0\beta_0!$ satisfies the conditions of
Lemma~\ref{lem-iii-higher-hilbert-comparison}.  The projective
invariant-Veronese image of $R_D$ has the determinant-pencil
parametrization of degree $nE_0$.  If $r\ge5$, the corresponding
map for $B$ is composed with the permanent-pencil parametrization
and has degree $mE_0\le nE_0$.  If $r=4$, use the identity
parametrization of the full ternary coefficient space; its
invariant-Veronese degree is $E_0\le nE_0$.
Thus the lemma applies with $A_1=R_D$, $A_2=B$, $p=n$, and
dimensions $u_0>v_0$.  It proves
\[
                    \dim(R_D)_d>\dim B_d\ge\dim(R_P)_d
\]
for every degree in \eqref{eq-iii-higher-rectangle-threshold}.
All degrees are admissible at equality since $r\mid n$.
Invariant extraction and restriction identify these dimensions
with the stated orbit-closure rectangular multiplicities.
This completes the proof.
\end{proof}

At the equality boundary, Lemma~\ref{lem-iii-lem-boundary}
already excludes every earlier positive four-row gap.  For $r\ge5$,
Theorem~\ref{thm-iii-higher-rectangles} asserts eventual strict
determinant dominance and makes no all-degree boundary comparison.
For $r>m$ and $n>m$ integers,
the strict rectangular interval is empty, because
$rm/(r-1)\le m+1$.  The nonrectangular family in
Corollary~\ref{cor-iii-higher-added-rows} is therefore a distinct
part of the higher-row phase theorem. The boundary theorem below
proves the rectangular reverse comparison through
$r\le\min\{2n-2,m^2\}$.

\section{The complete padding boundary}
\label{sec-iii-higher-boundary}

The first-part equality face admits a reduction to a tail partition
in one fewer variable.  For the upper estimate on this tail algebra,
neither stability nor occurrence in all large degrees is necessary.

\begin{proposition}[Pieri bound on the padding face]
\label{prop-iii-higher-pieri-boundary}
Let $n>m\ge2$, $a=n-m$, $d\ge1$, and $2\le r\le n^2$.
For $\lambda\vdash nd$ of length at most $r$, append zero parts
when needed.  Then
\begin{equation}\label{eq-iii-higher-pieri-boundary}
 \begin{cases}
 q_{m,n}(\lambda)=0,&\lambda_1<ad,\\[2pt]
 q_{m,n}(\lambda)\le
   \mult_{(\lambda_2,\ldots,\lambda_r)}
                           \C[\mathcal P_{m,r-1}]_d,
                                      &\lambda_1=ad.
 \end{cases}
\end{equation}
The second assertion is an upper bound and does not assert that
tail functions lift to the padded coordinate ring.
\end{proposition}
\begin{proof}
Pullback under the dense parameter map
$(\ell,F)\mapsto\ell^aF$ gives an equivariant injection
\[
 \C[\mathcal Z_{m,n,r}]_d\lhook\joinrel\longrightarrow
             \Sym^{ad}V_r^*\otimes\C[\mathcal P_{m,r}]_d.
\]
Its two parameter degrees are $(ad,d)$.  By Pieri's rule,
a constituent $S_\alpha V_r^*$ in the second factor contributes
one copy of $S_\lambda V_r^*$ exactly when $\lambda/\alpha$
is a horizontal strip of $ad$ boxes
\citep[\S2.1, equation~(12), preprint p.~5]{BumpGamburd2006}.
There are only $\lambda_1$ columns.  If $\lambda_1<ad$,
such a strip cannot exist.  If $\lambda_1=ad$, it must
have one box in every column, so
\[
 \alpha'_i=\lambda'_i-1\quad(1\le i\le\lambda_1),
                   \qquad \alpha=(\lambda_2,\ldots,\lambda_r).
\]
This is the unique possible tail and has size $md$.
Taking multiplicities proves the bound on the $r$-variable
permanent image.  Finally this tail has length at most $r-1$,
so the highest-weight restriction argument of
Lemma~\ref{lem-iii-lem-restriction} identifies its multiplicity
with the one in $r-1$ variables.  Concretely, the relevant
highest-weight polynomials use only coefficient variables not
involving the omitted original variable; their vanishing ideals
agree because restriction of every pencil is a smaller pencil,
and every smaller pencil occurs with the unused matrix coefficient
zero.  This argument uses the actual coordinate ideals throughout.
\end{proof}

\subsection{Unpadded stability and generic stabilizers}

\begin{lemma}[A common family with trivial projective stabilizer]
\label{lem-iii-higher-common-free}
Let $M\ge4$ and $6\le r\le2M-2$. In the common family
\[
 \mathcal C_{M,r}=\overline{\{P+Q:P,Q\text{ are products of }M
                                      \text{ linear forms in }r\text{ variables}\}},
\]
there is a nonempty open subset of forms with trivial projective
stabilizer. This open subset meets the stable locus for the ordinary
degree-$M$ linearization. Both the determinant and permanent image
contain this family.
\end{lemma}
\begin{proof}
Write the space of linear forms as $U\oplus V$, with dimensions
$k,l$ satisfying $3\le k,l\le M-1$. Such a split exists under the
stated bounds. Choose products $P\in\Sym^M U$, $Q\in\Sym^M V$
whose factor covectors are in linear general position. The Fourier
arrangements in Lemma~\ref{lem-iii-higher-product-moment} have this
property: each maximal minor is a Vandermonde determinant. That
lemma also permits positive scalar coefficients in
$g=P+Q$ such that its normalized moment is $(M/r)I_r$.
The products retain linear general position under the changes of
coordinates used there. A cyclic bidiagonal matrix has exactly its
diagonal and full-cycle perfect matchings. Consequently $g$, and
the whole family $\mathcal C_{M,r}$, belong to both images; a sign
change in one cycle entry gives the determinant representation.

The projective stabilizer of $g$ is finite. Indeed, an infinitesimal
change mixing the two blocks produces bidegrees $(M-1,1)$ and
$(1,M-1)$, which are distinct because $M\ge4$. Each vanishes
separately. The first derivatives of an essential product of
hyperplanes are independent, so both off-diagonal blocks of the
infinitesimal change vanish. Within either block, preservation of
the product permutes its distinct factor lines. Infinitesimally it
fixes every line. Since the arrangement contains a projective frame,
the corresponding endomorphism is scalar. The equation for $P+Q$
then equates the two scalars. Only the common scalar remains, which
is zero projectively. Together with the zero moment, finite isotropy
proves that $[g]$ is stable.

We identify its finite projective stabilizer more precisely. For a
form $F$ let
\[
 \mathcal Z(F)=\{A:\operatorname{Hess}(F)(x)A
                       =A^{\mathsf T}\operatorname{Hess}(F)(x)
                                      \text{ for every }x\}.
\]
For a product $P=\prod_{i=1}^M L_i$ in $k\ge3$ variables with the
stated general position, $\mathcal Z(P)=\mathbb C I_U$. At a general
intersection $L_i=L_j=0$, all other factors are nonzero and the
Hessian is a nonzero multiple of
$L_iL_j^{\mathsf T}+L_jL_i^{\mathsf T}$. Its kernel is
$\ker L_i\cap\ker L_j$, and the displayed self-adjointness relation
makes every $A\in\mathcal Z(P)$ preserve that kernel. Choose $k$
factors as coordinate covectors. Preservation of their pairwise
intersections forces $A$ to be diagonal. An additional factor has
every coordinate coefficient nonzero. Its intersections with the
coordinate hyperplanes force all these diagonal entries to agree.
This proves the assertion. The same argument applies to $Q$.

The Hessian of $g$ is block diagonal. In its self-adjointness relation,
the off-diagonal blocks equate positive-degree polynomials in disjoint
variable sets, and hence both sides vanish. A common constant kernel
vector of all Hessians would give an inessential direction: its
directional derivative has all first derivatives zero and is homogeneous
of degree $M-1>0$, so it is zero. Essentiality therefore makes those
off-diagonal blocks zero. We have proved
\[
                 \mathcal Z(g)=\mathbb C I_U\oplus\mathbb C I_V.
\]
A linear change preserving $[g]$ conjugates this algebra to itself.
It therefore preserves the two blocks or exchanges them when $k=l$.
Let $H$ be the resulting finite projective stabilizer.

There is a smooth analytic branch of the addition family through $g$.
To see this directly, the product map from distinct factor lines is
locally immersive: evaluating a first-order relation on a general
point of $L_i=0$ forces its $i$th factor variation to be proportional
to $L_i$, and these are precisely the scalar redundancies. Thus the
Chow cone is smooth at $P$, and similarly at $Q$. Their tangent
spaces in the full variable space have bidegrees
$(M,0),(M-1,1)$ and $(1,M-1),(0,M)$, respectively, and their
intersection is zero. Addition is locally immersive and supplies
the asserted branch $B$. Every member of $H$ preserves this branch,
possibly exchanging its two product summands, by the recovered block
decomposition. The orbit tangent is contained in $T_gB$.

Put $W_P=\langle P/L_i:1\le i\le M\rangle$. These $M$
polynomials are independent, again by evaluation on one factor
hyperplane. The gradient space $\langle\partial P\rangle$ has
dimension $k$. The normal tangent of $B$ modulo the orbit tangent
therefore contains the two direct summands
\[
 V\otimes\bigl(W_P/\langle\partial P\rangle\bigr),\qquad
 U\otimes\bigl(W_Q/\langle\partial Q\rangle\bigr),
\]
both nonzero, of auxiliary dimensions $M-k$ and $M-l$.
The action of $H$ on this normal tangent is faithful. A block exchange
exchanges the two nonzero summands and cannot be the identity. For
a block-preserving element, identity on each tensor summand forces
the action on $V$ and on $U$ to be scalar: if an invertible tensor
product is the identity, both its factors are scalar. Write those
scalars as $\beta,\alpha$. Since $[P+Q]$ is fixed, their $M$th
powers agree after a common normalization. On the first normal
summand the relative scalar is $\beta/\alpha$. Identity forces
$\alpha=\beta$, which is the identity projectively.

Apply the analytic slice theorem to the $\operatorname{PGL}_r$ action in an
invariant affine neighborhood of the stable orbit $[g]$. Such a
neighborhood is obtained by taking a homogeneous invariant nonzero
at $g$ and passing to its projective nonvanishing chart. Luna's
slice theorem and its smooth normal refinement identify the local
quotient with a finite-$H$ slice
\citep[\S III.1, theorem p.~97 and Remarks~1, 3--4, pp.~97--98]{Luna1973}.
Projecting the branch $B$ to this slice gives a smooth local branch
with tangent $T_gB/T_g(\operatorname{PGL}_r[g])$. For every nonidentity $h\in H$,
its fixed locus is proper on that branch, because its differential
is not the identity there. A finite union of these proper fixed
loci cannot cover the branch. A nearby point of the common family
has trivial projective stabilizer and remains stable. The slice
theorem also makes the trivial-isotropy locus open near such a point.
The common family is irreducible, being the closure of a polynomial
image of a product of vector spaces. Its nonempty stable free open
subset proves the assertion. No smoothness or normality of the
entire common image has been used.
\end{proof}

\begin{lemma}[Unpadded common stable points]
\label{lem-iii-higher-unpadded-stability}
Let $M\ge3$, $4\le r\le2M-2$, $s\ge1$, and let $\nu\vdash Ms$ have
$r$ positive parts.  The enhanced degree-$M$ determinant and
permanent cones have a common stable point.  If $\nu$ is
nonrectangular or $r\ge6$, they have such a point satisfying
\eqref{eq-iii-higher-no-scaling}.  Thus their single-label
multiplicities are positive for every $j\ge\beta^2$, for any
positive integer generator-degree bound $\beta$ on the ambient
invariants.  For a rectangular direction with $r=4$ or $r=5$, only the
stable-point assertion is made here.
\end{lemma}
\begin{proof}
Set $\mu_i=\nu_i/s$ and split the variables into orthogonal
blocks of dimensions $\lfloor r/2\rfloor,\lceil r/2\rceil$,
both between two and $M-1$.  Let $w_b$ be the sum of the
$\mu_i$ in block $b$, divided by $M$.  Lemma
\ref{lem-iii-higher-product-moment}, with polynomial degree $M$,
provides unit products $P,Q$ whose normalized block moments are
the corresponding lists $\mu_i/w_b$, and whose complex
projective stabilizers are finite.  The block calculation in
the proof of Proposition~\ref{prop-iii-higher-common-point}
gives, for $q=\sqrt{w_1}P+\sqrt{w_2}Q$,
\[
                             M(q)=\diag(\mu).
\]
The same distinct mixed bidegrees and independent derivatives
make its complex projective stabilizer finite.  The two-matching
cycle represents $q$ as both a size-$M$ permanent and determinant.
The tensor $q^{\otimes s}\otimes v_\eta$, with
$\eta=\nu-\nu_r\mathbf1_r$, has scalar full moment
$sM(q)-\diag(\eta)=\nu_r I_r$ and finite stabilizer.
Kempf--Ness proves stability, including when $\eta=0$.

If $\eta\ne0$, fix $q$ and vary its auxiliary flag in the
nonempty stable open.  Its finite projective automorphism group
acts faithfully on this nontrivial partial flag variety.
The argument at the end of
Proposition~\ref{prop-iii-higher-common-point} chooses a flag
fixed by no nonidentity member.  A projective symmetry of the
enhanced tensor is then central in $\SL_r$, whose action has
exponent $Ms-|\eta|=r\nu_r$ and is trivial.  This proves
the no-scaling property. If $\eta=0$ and $r\ge6$, use
Lemma~\ref{lem-iii-higher-common-free}. The enhanced common family
is irreducible; its stable open just constructed meets the inverse
image of the nonempty free open of that lemma. At a point of this
intersection, any projective symmetry of the enhanced tensor acts
centrally on the form. The same exponent $Ms-|\eta|=r\nu_r$
makes its action on the tensor trivial. This proves no scaling in
the rectangular case as well. Finally Lemma
\ref{lem-iii-higher-degree-semigroup} gives all the asserted degrees.
\end{proof}

\begin{lemma}[Generic finite projective stabilizer]
\label{lem-iii-higher-generic-stabilizer}
For $m\ge17$ and $4\le q<m^2$, a general point of
$\mathcal P_{m,q}$ has finite complex projective stabilizer.
For an enhanced cone $X$ formed from this image with outer
degree $s\ge1$ and auxiliary Cartan weight $\theta$, it follows
that
\begin{equation}\label{eq-iii-higher-quotient-upper}
 \dim\C[X]^{\SL_q}
       \le qm^2-2m-q^2+3+r_\theta.
\end{equation}
This is an upper bound; it does not assert that a general orbit
is closed or that the invariant degrees have greatest common
divisor one.
\end{lemma}
\begin{proof}
Put $N=m^2$.  The pencil coefficient map has parameter dimension
$qN$ and, by Proposition~\ref{prop-iii-higher-dimensions},
general differential rank $qN-2m+2$.  Its generic kernel thus
has dimension $2m-2$.  The variations
\begin{equation}\label{eq-iii-higher-gauge}
 \delta A_i=\diag(u)A_i+A_i\diag(v),\qquad
                         \sum_a u_a+\sum_bv_b=0
\end{equation}
always belong to this kernel.  When one coefficient matrix has
no zero entry, their only redundancy is $u_a=t$, $v_b=-t$,
so their span has dimension $2m-2$ and is the whole kernel
on the maximal-rank open.

Also require the matrices $A_1,\ldots,A_q$ to be independent
and their span $U\subset\operatorname{Mat}_m$ to have every
Pl\"ucker coordinate nonzero in the matrix-unit basis.  This
is a nonempty open condition: every individual minor has a
nonempty nonvanishing open on the irreducible Grassmannian,
their finite intersection is nonempty, and independent frames
surject onto that Grassmannian.  Intersect with the preceding
nonempty opens and with $\per(\sum_i x_iA_i)\ne0$.

For a pencil in this intersection, let $H\in\mathfrak{gl}_q$
satisfy $Hf=c f$ for its degree-$m$ permanent $f$.
Subtract $(c/m)I_q$ to obtain $H_0f=0$.
The associated coefficient variation is a linear combination
of the $A_i$ and lies in the differential kernel.  Therefore
it has the form \eqref{eq-iii-higher-gauge}.  The diagonal
operator on the matrix-unit space with weights
\[
                            D(E_{ab})=(u_a+v_b)E_{ab}
\]
preserves $U$.  Its induced action on $\bigwedge^q U$ is
scalar.  All Pl\"ucker coordinates are nonzero, so the sum of
the $D$-weights over every $q$-element subset of the $N$
matrix units is the same.  Since $q<N$, any two indices
can be exchanged while keeping $q-1$ others.  Their weights
are equal.  Thus $u_a+v_b=\tau$ for all $a,b$, and
\[
                    N\tau=m\left(\sum_a u_a+\sum_bv_b\right)=0.
\]
Hence $D=0$.  Independence of the $A_i$ now forces $H_0=0$.
Every projective infinitesimal symmetry is scalar, so the
projective algebraic stabilizer is finite in characteristic zero.
This condition is open in the form coefficients, being maximal
rank of the linear system $Hf=cf$; it therefore holds generally
on the permanent image.  The restriction $q<m^2$ is used in
the Pl\"ucker exchange and is essential to this proof.

A symmetry of a nonzero pure tensor $F^{\otimes s}\otimes v$
preserves $[F]$.  Over this generic form locus its stabilizer
in $\SL_q$ is finite, so the generic orbit in $X$ has dimension
$q^2-1$.  The quotient morphism is dominant.  Its generic
fiber meets the dense finite-stabilizer open and contains the
orbit through such a point.  The generic fiber dimension
formula, \citet[Lemma~33.20.4(2), Tag~0B2L]{StacksProject},
therefore gives
\[
                 \dim\C[X]^{\SL_q}\le\dim X-(q^2-1).
\]
The Cartan cone formula and
Proposition~\ref{prop-iii-higher-dimensions} give
$\dim X=qm^2-2m+2+r_\theta$, proving
\eqref{eq-iii-higher-quotient-upper}.
\end{proof}

\subsection{An upper estimate with an arbitrary degree period}

\begin{lemma}\label{lem-iii-higher-periodic-upper}
Let $\beta,T,p,v$ be positive integers with $v\ge2$, and let
$A,B$ be connected positively graded finitely generated domains
over $\C$, each generated by at most $T$ elements of degrees at
most $\beta$.  Suppose
\[
       \dim A\ge v+1,\qquad \dim B\le v,\qquad
       A_j\ne0\quad(j\ge\beta^2).
\]
Let $E$ be a multiple of $\beta!$ with $E\ge T\beta!$ and
$E\ge\beta^2$.  If $\dim B\ge1$, suppose that
$\Proj B^{(E)}$ admits a dense rational parametrization by
forms of one common degree at most $pE$.  Then
\begin{equation}\label{eq-iii-higher-periodic-upper-threshold}
         \dim A_j>\dim B_j
      \quad\text{for every }j\ge E\{4v(pE)^{v-1}+1\}.
\end{equation}
No assertion about the degree period or stable locus of $B$
is required.
\end{lemma}
\begin{proof}
The generator grouping in
Lemma~\ref{lem-iii-higher-hilbert-comparison} proves that both
$E$th Veroneses are standard graded.  If $\dim B=0$, the
connected graded domain $B$ is $\C$, so its positive pieces
vanish and occurrence in $A$ proves the assertion.
Otherwise choose nonzero homogeneous generators of $B$ and
let $g$ be the greatest common divisor of their positive
degrees.  Dividing the degrees by $g$ and applying the
residue argument in Lemma~\ref{lem-iii-higher-degree-semigroup}
shows that every multiple of $g$ at least $\beta^2$ is a
sum of these degrees.  Products of nonzero elements stay
nonzero in a domain, so $B_h\ne0$ at every such $h$.
Conversely, $B_j\ne0$ forces $g\mid j$ by homogeneity.

Write $j=Ek+t$, $0\le t<E$.  Since $g\le\beta$,
$g\mid\beta!\mid E$.  If $B_j\ne0$, then $g\mid t$ and
$2E-t\ge E\ge\beta^2$ is a multiple of $g$.  Multiplication
by a nonzero element of that degree embeds $B_j$ into
$B_{E(k+2)}$.  When $B_j=0$ the same upper inequality is
automatic.  The assumption on $A$ gives the lower injection
by an element of degree $E+t$.  Consequently
\[
                  \dim A_{E(k-1)}\le\dim A_j,
            \qquad\dim B_j\le\dim B_{E(k+2)}.
\]
If $w=\dim B\ge1$, the rational image-degree bound and
Chardin's estimate give
\[
 \dim B_{E(k+2)}
     \le(pE)^{w-1}\binom{k+w+1}{w-1}
     \le(pE)^{v-1}\binom{k+v+1}{v-1}.
\]
For $w=1$, the projective image is a reduced point of degree
one and the same formula holds.  Linear Noether normalization
gives $\dim A_{E(k-1)}\ge\binom{k+v-1}{v}$.
The binomial comparison from
Lemma~\ref{lem-iii-higher-hilbert-comparison} completes the
proof.  Only the ring used for the lower bound required
occurrence in every sufficiently large degree.
\end{proof}

\begin{theorem}[Comparison on and below the first-part face]
\label{thm-iii-higher-boundary}
Let $n>m\ge17$, $a=n-m$, $s\ge1$, and let $\nu\vdash ns$ have
exactly $r$ positive parts, where
\[
                        4\le r\le\min\{2n-2,m^2\}.
\]
Rectangular directions are included.
If $\nu_1\le as$, then
\[
                      K_n(j\nu)>q_{m,n}(j\nu)
\]
for every sufficiently large integer $j$.  If $\nu_1<as$,
the padded multiplicity is zero at every positive stretch,
and the determinant multiplicity is positive for every
$j\ge\beta_D^2$, where
\begin{equation}\label{eq-iii-higher-boundary-occurrence}
 \begin{split}
 \eta&=\nu-\nu_r\mathbf1_r,\qquad e=|\eta|,\\
 b_D&=\binom{\binom{n+r-1}{r-1}+s-1}{s}
                                  \dim S_\eta\C^r,\\
 \beta_D&=\left\lceil\frac{3r^2b_D}{8}\right\rceil
                    \bigl(ns+(r-1)e\bigr)^{2(r^2-1)}.
 \end{split}
\end{equation}

On the equality face $\nu_1=as$, put
\[
 q=r-1,\quad \mu=(\nu_2,\ldots,\nu_r),\quad
 \theta=\mu-\nu_r\mathbf1_q,\quad e'=|\theta|,
\]
and let $r_\eta,r_\theta$ count strict comparisons of parts.
Define
\begin{equation}\label{eq-iii-higher-boundary-dimensions}
 \begin{split}
 u&=(r-2)n^2-r^2+3+r_\eta,\\
 v&=\begin{cases}
       \binom{m+2}{2}-8+r_\theta,&r=4,\\
       q(m^2-q)-2m+3+r_\theta,&r\ge5,
     \end{cases}
 \end{split}
\end{equation}
and
\begin{equation}\label{eq-iii-higher-boundary-effective-data}
 \begin{aligned}
 b_B&=\binom{\binom{m+q-1}{q-1}+s-1}{s}\dim S_\theta\C^q,
       & b&=\max\{b_D,b_B\},\\
 L&=ns+(r-1)e,&p&=ns+e,\\
 \beta&=\left\lceil\frac{3r^2b}{8}\right\rceil
                           L^{2(r^2-1)},&
 T&=\binom{b+\beta}{b}-1,\qquad E=rT\beta!.
 \end{aligned}
\end{equation}
Then $u>v\ge2$, and the strict comparison holds for every
\begin{equation}\label{eq-iii-higher-boundary-threshold}
                       j\ge E\{4v(pE)^{v-1}+1\},
\end{equation}
in original coordinate degree $sj$.  Here $u$ is the exact
dimension of the determinant enhanced invariant algebra;
$v$ is an upper bound sufficient for the lower permanent
comparison algebra.
\end{theorem}
\begin{proof}
Let $A$ be the enhanced invariant algebra of $\mathcal D_{n,r}$
for the direction $\nu$.  It has a stable point satisfying
\eqref{eq-iii-higher-no-scaling} in both stated row ranges.
If $r\le m$, then
\[
                           \nu_1\ge ns/r>s.
\]
Apply Proposition~\ref{prop-iii-higher-common-point} with
degree $n$, size $n-1$, and padding exponent one.  The strict
condition is the displayed inequality, and $r\le n-1$.
If $m<r\le2n-2$, then $r\ge18$; apply
Lemma~\ref{lem-iii-higher-unpadded-stability} at degree $n$,
using its rectangular assertion when necessary.
In each case \eqref{eq-iii-higher-extraction} gives
$\dim A_j=K_n(j\nu)$, and the stable quotient has dimension
$u$ in \eqref{eq-iii-higher-boundary-dimensions}.
The same Derksen calculation as in
Theorem~\ref{thm-iii-higher-phase} gives $\beta_D$, and
Lemma~\ref{lem-iii-higher-degree-semigroup} proves determinant
occurrence at every $j\ge\beta_D^2$.
If $\nu_1<as$, Proposition~\ref{prop-iii-higher-pieri-boundary}
makes every padded multiplicity zero, proving this case.

Now suppose $\nu_1=as$.  The tail $\mu$ has size $ms$
and $q=r-1$ positive parts.  Let $B$ be the enhanced invariant
algebra for $\mathcal P_{m,q}$, with outer degree $s$ and flag
weight $\theta$, when $r\ge5$.  For $r=4$, use the full
ternary degree-$m$ coefficient space in place of the permanent
image.  In that case restriction gives a degreewise surjection
onto the enhanced permanent algebra, by exactness of invariants.
The Pieri bound therefore gives in both cases
\begin{equation}\label{eq-iii-higher-tail-upper}
                           q_{m,n}(j\nu)\le\dim B_j.
\end{equation}

For $r\ge5$ we have $4\le q<m^2$ in either row range.
Lemma~\ref{lem-iii-higher-generic-stabilizer} gives only the
bound $w:=\dim B\le v$, which is all that will be used.
For $r=4$ the same conclusion follows from a generic finite
projective stabilizer in the ambient ternary form space.
One witness is $x_0^m+x_1^m+x_2^m$: in the infinitesimal
equation $Hf=cf$, the distinct monomials $x_i^{m-1}x_j$
force every off-diagonal entry to be zero, and the pure powers
force equal diagonal entries.  Thus its projective stabilizer
is finite.  Applying the generic-orbit dimension argument of
Lemma~\ref{lem-iii-higher-generic-stabilizer} to the enhanced
ambient cone gives $w\le\binom{m+2}{2}-8+r_\theta$.

The determinant dimension exceeds this upper bound.  Deleting
the first part removes exactly its strict comparisons with the
others, so
\[
 r_\eta-r_\theta=\#\{j>1:\nu_1>\nu_j\}\ge0.
\]
If $r\le m$, the equality-face condition and maximality of
$\nu_1$ imply $ns\le ras$, and hence $n\ge rm/(r-1)$.
For $r\ge5$ this gives
\[
 \begin{split}
 u-v&=(r-2)n^2-(r-1)m^2+2m-2r+1+r_\eta-r_\theta\\
    &\ge\frac{r^2-3r+1}{(r-1)^2}m^2+2m-2r+1>0.
 \end{split}
\]
For $r=4$ it gives
\[
 u-v=2n^2-\binom{m+2}{2}-5+r_\eta-r_\theta
             \ge\frac{55m^2-27m-108}{18}>0.
\]
If $r>m$, use $n\ge m+1$ and $r\ge m+1$ instead:
\[
 \begin{split}
 u-v&\ge(2m-1)r-m^2-2m-1\\
    &\ge m^2-m-2>0.
 \end{split}
\]
For $r\ge5$, $1\le q\le m^2-1$ and
\[
 q(m^2-q)-(m^2-1)=(q-1)(m^2-q-1)\ge0,
\]
so $v\ge m^2-2m+2>2$.  The ternary formula also gives
$v\ge2$.  Thus $\dim A=u\ge v+1$ in all cases.

It remains to justify the uniform effective comparison.
The two ambient dimensions are $b_D,b_B$ and are at most
$b$.  Their action degrees are at most $L$, because the
smaller action degree is $ms+(q-1)e'$ and
$e-e'=\nu_1-\nu_r\ge0$.  The finite-kernel condition in
Derksen's bound holds for $A$ by its stable point.  For $B$
it follows from the generic finite projective stabilizer just
proved: any nonzero auxiliary tensor above such a form has
finite stabilizer in $\SL_q$, so the kernel of the entire
ambient representation is finite.  No stability of that point
is being inferred.  The group embedding degree and dimension
for $\SL_q$ are smaller than those for $\SL_r$.
Derksen's bounds and exactness of invariants therefore give
the displayed $\beta$ as a common generator-degree bound,
and $T$ as a bound for the number of generators.

The algebra $A$ has nonzero elements in every degree at least
$\beta^2$.  We impose no such condition on $B$, and allow
its actual dimension $w$ to be smaller than $v$, including
zero or one.  The integer $E=rT\beta!$ meets the hypotheses
of Lemma~\ref{lem-iii-higher-periodic-upper}.
When $r\ge5$, the lower enhanced cone has the homogeneous
parameter degree $ms+e'\le p$, by the permanent-pencil map
and the Schur parameter map.  For $r=4$, using the identity
map on the full ternary coefficient space gives degree
$s+e'\le p$.  Composing with degree-$E$ invariant coordinates
gives the required dense rational parametrization of
$\Proj B^{(E)}$ whenever $w\ge1$.
Lemma~\ref{lem-iii-higher-periodic-upper} now gives
$\dim A_j>\dim B_j$ at every stretch in
\eqref{eq-iii-higher-boundary-threshold}.  Together with
\eqref{eq-iii-higher-tail-upper}, this proves the equality-face
assertion in every integer residue.
\end{proof}

\begin{corollary}[Complete comparison in every fixed direction]
\label{cor-iii-higher-complete-comparison}
Let $n>m\ge17$, $4\le r\le2m$, and let $\nu\vdash ns$
be a partition with exactly $r$ positive parts.
Then the padded permanent multiplicity is eventually strictly
larger than the determinant multiplicity if and only if
\[
     \nu_1>(n-m)s,\qquad
     rm^2-(r-2)n^2-2m+r-1>0.
\]
In every other case the determinant multiplicity is eventually
strictly larger. The rectangular specialization has the exact range
in Theorem~\ref{thm-iii-higher-rectangles}.
\end{corollary}
\begin{proof}
The strict half-space is
Theorem~\ref{thm-iii-higher-phase}.  On and below its face,
Theorem~\ref{thm-iii-higher-boundary} applies, because
$r\le2m$ implies $r\le2n-2$ and $r\le m^2$.
That theorem includes rectangular labels throughout this range.
\end{proof}

The larger boundary range in Theorem~\ref{thm-iii-higher-boundary}
does not enlarge the strict-direction range of
Theorem~\ref{thm-iii-higher-phase}. Strict directions with more
than $2m$ rows are not covered by the complete classification above.
Nor does an eventual reverse comparison exclude an earlier
finite-degree multiplicity gap.

\section{A scalar obstruction for the next-row common family}
\label{sec-iii-higher-next-row}

The two-product family used to construct common points has a
specific obstruction at $2m+1$ rows.  It concerns that common
subcone rather than either full orbit closure.
The cycle and diagonal-padding constructions of
Proposition~\ref{prop-iii-higher-common-point} place it in both
$\mathcal Z_{m,n,r}$ and $\mathcal D_{n,r}$.

\begin{proposition}\label{prop-iii-higher-next-row-period}
Let $m\ge3$, $a\ge1$, $n=m+a$ and $r=2m+1$.  Define
\[
 \mathcal T_{m,n,r}=\overline{\left\{
       \ell^a\left(\prod_{i=1}^mL_i+\prod_{i=1}^mM_i\right)
                                 \right\}}\subseteq\Sym^n\C^r.
\]
Let $s,b$ be positive integers satisfying $ms=rb$ and put
$\nu=(as+b,b^{r-1})$.  If $b$ is odd, then for every positive
odd integer $j$,
\begin{equation}\label{eq-iii-higher-next-row-vanishing}
                    \mult_{j\nu}\C[\mathcal T_{m,n,r}]_{sj}=0.
\end{equation}
The enhanced cone for this direction has no nonzero closed orbit
satisfying \eqref{eq-iii-higher-no-scaling}.
For every odd $m\ge3$, the choices $s=2m+1$ and $b=m$
give such a direction with $\nu_r>0$ and $\nu_1>as$.
\end{proposition}
\begin{proof}
The $2m+1$ factors $L_i,M_i,\ell$ are independent on a
nonempty open subset of their parameter space.  This open has
dense image in the common cone.  After changing coordinates,
write its form as
\[
                  F=z^a(P+Q),\qquad
                  P=\prod_{i=1}^m x_i,\quad Q=\prod_{i=1}^m y_i.
\]
Here $\eta=\nu-\nu_r\mathbf1_r=(as,0^{r-1})$, so an
auxiliary extremal vector is $v^{as}$, with
\[
                     v=\sum_i c_ix_i^*+\sum_i d_iy_i^*+ez^*.
\]
It suffices to work on the further dense open $c_1c_2\ne0$.
Define an involution $h$ on the variable space by
\[
 h(x_1)=(c_1/c_2)x_2,\qquad
 h(x_2)=(c_2/c_1)x_1,
\]
and let it fix every other coordinate.  Then $\det h=-1$,
$hP=P$, $hQ=Q$, $hz=z$ and $v\circ h=v$.
Since $h=h^{-1}$, the dual action fixes $v$ as well.
Choose $\zeta$ with $\zeta^r=-1$ and set $g=\zeta h\in\SL_r$.
On $w=F^{\otimes s}\otimes v^{as}$ its action is
\[
                 gw=\zeta^{ns-as}w
                         =\zeta^{ms}w=(-1)^b w.
\]
When $b$ is odd, every odd-degree homogeneous invariant
vanishes at this point, and hence on the entire enhanced cone
by density.  The Cartan coordinate extraction
\eqref{eq-iii-higher-extraction}, which does not require
stability, proves \eqref{eq-iii-higher-next-row-vanishing}.

If $w\ne0$ has a closed orbit in this enhanced cone, every
invariant takes the same value at $w$ and $-w$, because all
its odd-degree homogeneous pieces vanish.  Their closed
orbits are therefore equal by invariant separation, so some
element of $\SL_r$ scales $w$ by $-1$.  This contradicts
\eqref{eq-iii-higher-no-scaling}.
Finally $\gcd(m,2m+1)=1$, and the displayed choices give
$ms=rb$, $b$ odd, $|\nu|=as+rb=ns$, and $\nu_1=as+b>as$.
\end{proof}

Restriction from either full orbit-closure coordinate ring to
this common subcone is surjective.  Vanishing of a multiplicity
on the subcone consequently proves no vanishing on either full
cone.  Proposition~\ref{prop-iii-higher-next-row-period} records
the precise limitation of this common-point construction at the
next row count; it asserts no asymptotic comparison there.
\section{The homological defect of four-variable restriction}
\label{sec-iii-homological}
The exact permanent-image dimension also measures the additional linear
relations created by a general four-variable restriction. This gives a
specific graded Tor calculation, while explaining why the full-variable
linear strand alone does not determine the restricted dimension.

\begin{proposition}[The degree-$m$ restriction defect]
\label{prop-iii-tor-defect}
Let $m\ge3$, let $R=\C[X_{ij}:1\le i,j\le m]$, and let $J_m$ be
the ideal generated by the $(m-1)\times(m-1)$ subpermanents.
For a general quotient by $m^2-4$ independent linear forms,
\[
 S=R/(L_1,\ldots,L_{m^2-4})\simeq\C[x_0,x_1,x_2,x_3],
\]
one has
\[
 \operatorname{Tor}_1^R(R/J_m,S)_d=0\quad(d<m),
\]
and
\begin{equation}\label{eq-iii-tor-defect}
 \dim\operatorname{Tor}_1^R(R/J_m,S)_m
 =\max\left\{0,\,4m^2-2m+2-\binom{m+3}{3}\right\}.
\end{equation}
In particular this graded piece vanishes for every $m\ge17$.
For $m=3,4,\ldots,16$ its dimensions, in order, are
\[
 12,23,36,50,64,77,88,96,100,99,92,78,56,25.
\]
The entire defining sequence of linear forms cannot be regular on
$R/J_m$, in any of these sizes or in the larger sizes.
\end{proposition}
\begin{proof}
Write $G_{ij}=\partial\per_m/\partial X_{ij}$. The linear-strand
calculation of \citet[Theorem~3.1, arXiv version~3, p.~3;
proof pp.~3--5]{ELSW2018} gives, at the beginning of a minimal free
resolution of $R/J_m$,
\[
 F_1=R(-(m-1))^{m^2},\qquad
 (F_2)_m=\C^{2m-2},\qquad (F_2)_d=0\ (d<m).
\]
The $2m-2$ linear syzygies are the differences of row Laplace
expansions and of column Laplace expansions. Their coefficient
vectors have the form
\[
 ((u_i+v_j)X_{ij})_{ij},\qquad \sum_i u_i=\sum_j v_j=0.
\]
They remain independent on an open set of restrictions. Indeed,
choose a restriction for which every entry is a nonzero linear
form. A zero coefficient vector then gives $u_i+v_j=0$ for all
$i,j$, so all $u_i$ equal one constant and all $v_j$ its negative;
the two zero sums force that constant to be zero.

Lemma~\ref{lem-iii-higher-cofactors} gives a second nonempty open
set on which the $m^2$ restricted $G_{ij}$ are linearly independent.
The affine space of restrictions is irreducible, so these two
open sets meet the open set where the differential of the
permanent-image parametrization has its generic rank $c_m$.
After tensoring the resolution with $S$ and taking degree $m$,
the relevant complex is
\[
 \C^{2m-2}\longrightarrow S_1^{m^2}
          \longrightarrow S_m,
 \qquad (f_{ij})\longmapsto\sum_{i,j}f_{ij}G_{ij}|_S.
\]
The first map is injective, and the second is the differential of
the permanent parametrization. In characteristic zero its generic
rank equals the image dimension. Therefore
\[
 \dim\operatorname{Tor}_1^R(R/J_m,S)_m
       =4m^2-c_m-(2m-2).
\]
The exact dimension in Theorem~\ref{thm-iii-thm-finite} gives
\eqref{eq-iii-tor-defect} and the displayed values. Below degree
$m-1$ the first free module contributes nothing. In degree $m-1$
its map is injective by the independent-cofactor property. This
proves the asserted lower-degree vanishing.

Finally, \citet[Corollary~1.2, p.~2]{Xie2026} gives the exact
height $\operatorname{ht}J_m=2m$. Hence
\[
 \operatorname{depth}(R/J_m)\le\dim(R/J_m)
       =m^2-2m<m^2-4.
\]
A regular sequence on this module cannot have length $m^2-4$.
This does not contradict the vanishing of the one graded Tor
piece in large size; it makes no assertion that higher-degree
Tor groups vanish.
\end{proof}
\section{A missing copy beyond the proper ternary Hessian algebra}
\begin{theorem}\label{thm-iii-ternary-pair-deficit}
Let $F$ range over ternary cubic forms, and let $\mathcal B$ be the algebra generated by the coefficients of the binary restrictions of $F$ and its ternary Hessian. At coefficient degree eight and highest weight $(14,6,4)$, the multiplicity in $\mathcal B$ is three, whereas the ambient and determinant multiplicities are both four. Three explicit pair covariants and one Aronhold covariant form a basis of the complete ambient highest-weight space. At degree four and weight $(7,3,2)$, both multiplicities are one.
\end{theorem}
\begin{proof}
Take \(n=r=3\), so the partial bracket has
\[
                    \lambda=(7,3,2),\qquad D_r=4.
\]
Here the Hessian is the three-variable Hessian of a
ternary cubic, of coefficient degree three and
variable degree three. It is not the full
nine-variable Hessian of the \(3\)-by-\(3\) determinant.
Let \(\mathcal B\) be the subalgebra generated by the
binary coefficients of \(F(x,y,0)\) and
\(H_3(F)(x,y,0)\). Then
\begin{equation}\label{eq-iii-ternary-pair-1}
 \boxed{\quad
 \dim\mathcal B_{8}^{\,U}[(14,6,4)]=3
       <a_{(14,6,4)}(8,3)=4.
 \quad}
\end{equation}
At the first stretch both dimensions are one.
Thus the whole ambient highest-weight ray is not
contained in this binary-pair algebra. This is an
exact first deficit, not a conclusion drawn from
agreement in finitely many degrees.
By Proposition~\ref{prop-iii-prop-ternary}, the determinant retains all ternary
highest-weight copies, so in this example
\begin{equation}\label{eq-iii-ternary-pair-2}
                         K_3(14,6,4)=4.
\end{equation}
The missing fourth copy therefore also survives
on the actual determinant closure.

\paragraph{The complete ambient multiplicity by exact weight extraction.}
Let \(w_d(a,b,c)\) be the weight multiplicity of
\((a,b,c)\) in \(\operatorname{Sym}^d(\operatorname{Sym}^3\mathbb C^3)\).
Since \(a+b+c=3d\), it is equivalently
\begin{equation}\label{eq-iii-ternary-pair-3}
 w_d(a,b,c)=[t^d u^b v^c]
          \prod_{\substack{i,j\geq0\\i+j\leq3}}
                            (1-tu^iv^j)^{-1}.
\end{equation}
This counts multisets of the ten ternary cubic
monomials. With \(\rho=(2,1,0)\), multiplication
by the Weyl denominator gives the exact Schur
coefficient
\begin{equation}\label{eq-iii-ternary-pair-4}
 a_\mu(d,3)
       =\sum_{\sigma\in S_3}
                      \operatorname{sgn}(\sigma)\,
                             w_d(\mu+\rho-\sigma\rho).
\end{equation}
The following are all six terms, in one fixed order:
\begin{equation}\label{eq-iii-ternary-pair-5}
 \begin{array}{c|rrrrrr|r}
 (d,\mu)&+&-&-&+&+&-&a_\mu\\ \hline
 (4,(7,3,2))&12&8&8&4&4&3&1\\
 (8,(14,6,4))&107&82&78&46&48&37&4.
 \end{array}
\end{equation}
For the second line, the corresponding weights are
\[
 \begin{split}
 &(14,6,4),\ (14,7,3),\ (15,5,4),\\
 &(15,7,2),\ (16,5,3),\ (16,6,2).
 \end{split}
\]
For the first line they are
\((7,3,2),(7,4,1),(8,2,2),(8,4,0),(9,2,1),(9,3,0)\).
Equation \eqref{eq-iii-ternary-pair-3}, or the recurrence obtained by
adjoining its ten geometric-series factors in
order, is a finite exact specification of every
entry. Equivalently, enumerate the $715$ weak compositions of four and the $24310$ weak compositions of eight into ten parts, sum the indicated monomial weights, and count the six target weights in each degree. This gives the same twelve integers.

\paragraph{The entire pair-algebra slice has at most three copies.}
Write the two normalized binary cubics as
\[
 f(x,y)=\sum_{i=0}^3\binom3i F_i x^{3-i}y^i,\qquad
 h(x,y)=\sum_{i=0}^3\binom3i H_i x^{3-i}y^i.
\]
Assign formal bidegree \((1,0)\) to each \(F_i\)
and \((0,1)\) to each \(H_i\).
Their coefficient degrees as functions of the
ternary cubic are one and three, respectively.
An \(H_i\) also has the determinant-square factor
from three-variable Hessian covariance.

Consequently coefficient degree eight and third
diagonal weight four force
\begin{equation}\label{eq-iii-ternary-pair-6}
                       a+3b=8,\qquad 2b=4,
             \qquad\text{hence }a=b=2.
\end{equation}
Thus the complete pair-algebra highest-weight
space in \eqref{eq-iii-ternary-pair-1} is a quotient of the corresponding
space in
\[
 \operatorname{Sym}^2(\operatorname{Sym}^3\mathbb C^2)
          \otimes
 \operatorname{Sym}^2(\operatorname{Sym}^3\mathbb C^2).
 \]
Removing the \(H\)-factor determinant character
\((4,4,4)\) leaves the binary highest weight
\((10,2)\).
In either factor the weight counts at binary
second weights \(0,1,2\) are \(1,1,2\).
In their product the counts at second weights
one and two are \(2\) and \(5\).
The \(\operatorname{GL}_2\) highest-weight
multiplicity is therefore \(5-2=3\).
Characteristic-zero semisimplicity makes this
an upper bound for every quotient, including
the actual pair image.

More generally the analogous free-pair upper count
at bidegree \((s,s)\) and core weight \((5s,s)\) is
\[
 B_s=[z^s]\frac{1-z}{\prod_{i=1}^3(1-z^i)^2}.
 \]
It is only a free-pair bound unless the relations
of the actual pair image have been accounted for.
No dominance onto the eight independent binary
coefficients is assumed here.

\paragraph{The bound three is attained.}
The three usual highest-weight functions are
\begin{equation}\label{eq-iii-ternary-pair-7}
 \begin{split}
 W_1&=(F_0F_2-F_1^2)H_0^2,\\
 W_2&=F_0^2(H_0H_2-H_1^2),\\
 W_3&=(F_0H_1-F_1H_0)^2.
 \end{split}
\end{equation}
Their characters give weight \((14,6,4)\) and
coefficient degree eight.
Use the ternary family
\[
 F=x^3+3xy^2+\alpha y^2z+(\delta x+\epsilon y)z^2.
 \]
Here \(F_0=1,F_1=0,F_2=1\).
A direct three-by-three Hessian determinant along
\(z=0\) gives
\begin{equation}\label{eq-iii-ternary-pair-8}
 H_0=72\delta,\qquad H_1=24\epsilon,\qquad
                     H_2=-24\delta-8\alpha^2.
\end{equation}
These three quantities range dominantly over
\(\mathbb A^3\) over \(\mathbb C\).
The functions \eqref{eq-iii-ternary-pair-7} become
\[
                     H_0^2,\qquad H_0H_2-H_1^2,\qquad H_1^2,
 \]
which are linearly independent. This proves the
equality three on the left side of \eqref{eq-iii-ternary-pair-1}.
At the first stretch the bracket $F_0H_1-F_1H_0$ is nonzero: in the displayed family take $\epsilon=1$. The ambient multiplicity is one by the displayed weight count, so the second stretch is the first deficit.

\paragraph{The omitted coefficient and an explicit missing Aronhold copy.}
For a general ternary cubic, write
\[
                   F=f(x,y)+zq_2(x,y)+z^2\ell_1(x,y)+c z^3.
 \]
Its binary Hessian restriction is
\begin{equation}\label{eq-iii-ternary-pair-9}
 H_3(F)(x,y,0)
   =2\ell_1(f_{xx}f_{yy}-f_{xy}^2)
       -\bigl(f_{yy}q_x^2-2f_{xy}q_xq_y+f_{xx}q_y^2\bigr).
\end{equation}
In particular every function in \(\mathcal B\)
is independent of the coefficient \(c\).

Let \(S(F)\) be the classical degree-four
Aronhold invariant, normalized as in \citet[p.~98, equation~(4.1)]{Isaev2017}.
That source supplies the known invariant and its
explicit polynomial formula; no new invariant
or historical priority is claimed.
Its \(\operatorname{SL}_3\)-invariance and degree
four give
\[
                         S(F\circ g)=\det(g)^4S(F).
 \]
The function
\begin{equation}\label{eq-iii-ternary-pair-10}
                            V=S(F)F_0^2 I_2,
       \qquad I_2=F_0F_2-F_1^2,
\end{equation}
has coefficient degree \(4+2+2=8\), and weight
\[
                         (4,4,4)+(10,2,0)=(14,6,4).
 \]
It is outside the entire binary-pair algebra,
as witnessed by the explicit family
\[
                  F_c=2x^3+6xy^2+6(x^2-y^2)z+c z^3.
 \]
Its pair \((f,h)\) is independent of \(c\), whereas
the cited Aronhold formula and the normalized
binary coefficients give
\begin{equation}\label{eq-iii-ternary-pair-11}
        S(F_c)=16(c-1),\qquad F_0=2,\qquad I_2=4,
                    \qquad V(F_c)=256(c-1).
\end{equation}
For clarity, in Isaev's normalized coefficient
notation this substitutes
\(a=2,b=d=h=i=j=0,e=f=2,g=-2\), with \(c\)
remaining free. The only surviving terms of his
formula are \(-cafg+cef^2-e^2g^2=16c-16\).
This is an exact symbolic witness of the missing
dependence, not a numerical dimension inference.

Thus \(V,W_1,W_2,W_3\) are four independent
highest-weight functions. By the ambient count,
they form the complete multiplicity basis at
this one degree and type.
No description of the whole stretched ambient
ray algebra is inferred from this basis.

\end{proof}
\section{Canonical maps and low-degree determinant equations}
\label{sec-iii-sec-det-low-degree}

Let $W=\C^r$ and let $\mathcal D_{n,r}\subseteq\Sym^n W^*$ be the
closure of the degree-$n$ forms that are determinants of $n\times n$
matrices of linear forms on $W$. Thus $\mathcal D_{n,4}=\mathcal D_n$.
All degrees in the following statement are degrees in the coefficients
of the form.

\begin{theorem}[No equations through degree ten]
\label{thm-iii-thm-det-low-degree}
For every $n\geq6$, every $r\geq1$, and every $0\leq d\leq10$,
\[
                    I(\mathcal D_{n,r})_d=0.
\]
Consequently, for every partition $\lambda\vdash nd$ with at most four
rows and $d\leq10$, the determinant multiplicity $K_n(\lambda)$ equals
the ambient plethysm multiplicity. In particular,
\[
                   q_{m,n}(\lambda)\leq K_n(\lambda)
\]
whenever the padded multiplicity $q_{m,n}(\lambda)$ is defined.
\end{theorem}

\begin{proof}
We give the canonical-map input first and then prove the two elementary
steps that pass from the Chow cone to the determinant cone.

Write
\[
 \mathcal C_n(W)=\{\ell_1\cdots\ell_n:\ell_i\in W^*\}
       \subseteq E_n:=\Sym^n W^*
\]
for the affine cone of completely split forms. Pullback by its product
parametrization takes a degree-$k$ polynomial on $E_n$ to a polynomial
that has degree $k$ in each of the $n$ factors and is invariant under
permuting those factors. It therefore defines
\begin{equation}\label{eq-iii-eq-low-degree-canonical-map}
 h_{k,n}:\Sym^k(\Sym^n W)
             \longrightarrow\Sym^n(\Sym^k W).
\end{equation}
Expanding symmetric tensors identifies this pullback with the canonical
Foulkes--Howe map: include into $W^{\otimes kn}$, transpose the $k$ by $n$
array of tensor positions, and symmetrize in the new blocks and among
those blocks. Normalizing the symmetrizations only introduces nonzero
scalars. In particular,
\begin{equation}\label{eq-iii-eq-low-degree-chow-kernel}
                \ker h_{k,n}=I(\mathcal C_n(W))_k.
\end{equation}

Cheung, Ikenmeyer, and Mkrtchyan prove injectivity of the specified
canonical map $h_{5,6}$, not merely an abstract plethysm inequality
\citep[Theorem~6(a), p.~3]{CIM2015}. McKay's propagation theorem, in the
form proved by Ikenmeyer, states that injectivity of $h_{a,b-1}$ implies
injectivity of $h_{a,c}$ for every $c\geq b$
\citep[Theorem~1.3, p.~2; equivalently Theorem~2.3, p.~4]{Ikenmeyer2015}.
Taking $a=5$ and $b=7$, and retaining the seed $n=6$, gives
\begin{equation}\label{eq-iii-eq-low-degree-chow-five}
                 I(\mathcal C_n(W))_5=0\qquad(n\geq6).
\end{equation}
The cited results are stated in a sufficiently large vector space. They
imply the assertion in every smaller dimension because the maps
\eqref{eq-iii-eq-low-degree-canonical-map} are natural in $W$: embed $W$ into a
sufficiently large space and use the commuting square of canonical maps
and the injective symmetric-power maps on its vertical sides. This also
proves the assertion for every $r$.

Next let $X$ be any nonempty affine cone in a nonzero vector space $E$
such that $I(X)_k=0$. We claim that
\begin{equation}\label{eq-iii-eq-low-degree-doubling}
            I(\overline{X+X})_d=0\qquad(0\leq d\leq2k).
\end{equation}
For degree $2k$, suppose that $P\in\Sym^{2k}E^*$ vanishes on $X+X$.
Because $X$ is a cone, the coefficient of $s^kt^k$ in $P(sx+ty)$ vanishes
for every $x,y\in X$. This coefficient is the restriction of the
polarization
\[
 \Delta_{k,k}P\in\Sym^kE^*\otimes\Sym^kE^*.
\]
Restriction to $X$ is injective in degree $k$, so its tensor square is
injective. Consequently $\Delta_{k,k}P=0$. Multiplication $\mu$ in the
ambient polynomial ring satisfies
\[
          \mu\circ\Delta_{k,k}
                    =\binom{2k}{k}\operatorname{id},
\]
as follows by setting $x=y$ in the polarized expression. The scalar is
nonzero over $\C$, so $P=0$. If there were a nonzero equation of degree
$d<2k$, multiplication by a nonzero ambient linear polynomial to the
power $2k-d$ would give a nonzero equation of degree $2k$, since the
ambient polynomial ring is an integral domain. This proves
\eqref{eq-iii-eq-low-degree-doubling}.

Finally, the sum of any two completely split degree-$n$ forms is a
size-$n$ determinant. For arbitrary linear forms $\ell_i,m_i$, take the
matrix with diagonal entries $\ell_i$, cyclic superdiagonal entries
$m_i$ in positions $(i,i+1)$ for $1\leq i<n$, and entry
$(-1)^{n-1}m_n$ in position $(n,1)$; put zero in every other position.
In a nonzero determinant term, choosing one cyclic edge forces the
entire cyclic matching. Thus the diagonal matching and the full cycle
are the only terms, and the chosen last-entry sign gives
\[
                     \det M=\prod_{i=1}^n\ell_i+
                                      \prod_{i=1}^nm_i.
\]
It follows that
\[
              \overline{\mathcal C_n(W)+\mathcal C_n(W)}
                              \subseteq\mathcal D_{n,r}.
\]
Apply \eqref{eq-iii-eq-low-degree-doubling} with $k=5$ and use
\eqref{eq-iii-eq-low-degree-chow-five}. This proves the ideal assertion.
For $r=4$, the degree-$d$ determinant coordinate space is therefore the
entire ambient space. Its irreducible multiplicities equal the ambient
plethysm multiplicities, while every padded coordinate space is a
quotient of that same ambient space. The stated multiplicity inequality
follows for every copy of every irreducible representation.
\end{proof}

The dimension-independent stabilization theorem of
\citet[Theorem~1.1 and the map convention in equation~(1.2)]{OpenAI2026Foulkes}
proves surjectivity of the opposite canonical map for $b\ge a(a-1)$.
Taking duals, or using the invariant tensor pairing with averaged
symmetrizations, gives injectivity of $h_{a,b}$ in that range.
For $a=6$ this bound starts at $b=30$. The four-variable calculation
below addresses the smaller seed $h_{6,7}$ and then propagates in that
fixed dimension. The finite seed is a distinct assertion from
stabilization in all dimensions.

The companion theorem of \citet[Theorem~1.1, p.~1; the distinction
between canonical injectivity and multiplicity comparison on
pp.~1--3]{OpenAI2026Sixth} proves Foulkes' sixth multiplicity comparison
for every $b\ge6$ and every finite-dimensional complex vector space:
there exists an equivariant embedding
$\Sym^6(\Sym^b V)\hookrightarrow\Sym^b(\Sym^6 V)$.
That statement does not assert injectivity of a prescribed canonical
map. The calculations below concern the canonical maps themselves:
injectivity of $h_{6,7}$ in four variables and the possible irreducible
components of $\ker h_{6,6}$ in four variables. These assertions are
used to bound the equations of the determinant orbit closure.

\subsection{Canonical-map propagation in a fixed dimension}

The propagation argument can be made directly in the chosen vector
space. This form of McKay's argument also clarifies why a computation
with four rows need not establish injectivity in every dimension.

\begin{proposition}\label{prop-iii-prop-fixed-row-mckay}
Let $V$ be a finite-dimensional complex vector space and let $a\ge1$.
Use the averaged symmetrizations in the canonical maps
\[
 h_{a,b}:\Sym^a(\Sym^b V)\longrightarrow\Sym^b(\Sym^a V).
\]
If $h_{a,b_0}$ is injective for some $b_0\ge a-1$, then
$h_{a,c}$ is injective for every $c\ge b_0$.
\end{proposition}

\begin{proof}
We give the polynomial version of the positive-weight polarization
argument in \citet[Sections~2--5]{Ikenmeyer2015}, including the
normalization and the fixed-dimensional conclusion.
Put $r=\dim V$, and introduce rows of variables
$x_i=(x_{i1},\ldots,x_{ir})$ for $1\le i\le a$, together with
$y=(y_1,\ldots,y_r)$. The polynomials of multidegree
$(B,\ldots,B,0)$ realize $(\Sym^B V)^{\otimes a}$; the subspace
invariant under permutations of the first $a$ rows is
$\Sym^a(\Sym^B V)$.

For each row define
\[
 F_i=\sum_j y_j\frac{\partial}{\partial x_{ij}},\qquad
 E_i=\sum_j x_{ij}\frac{\partial}{\partial y_j},\qquad
 H_i=\sum_jx_{ij}\frac{\partial}{\partial x_{ij}}
       -\sum_jy_j\frac{\partial}{\partial y_j}.
\]
Direct differentiation gives $E_iF_i-F_iE_i=H_i$.
Give the polynomial ring the positive Hermitian inner product for
which distinct monomials are orthogonal and the squared norm of
$z^\alpha$ is $\alpha!$. Multiplication by a variable is then
adjoint to differentiation by that variable, so $F_i^*=E_i$.
If $P$ has $x_i$-degree $p$ and $y$-degree $q$, the commutator gives
\begin{equation}\label{eq-iii-eq-fixed-mckay-norm}
       \|F_iP\|^2-\|E_iP\|^2=(p-q)\|P\|^2.
\end{equation}
Thus $F_i$ is injective whenever $p>q$.

Start in multidegree $(B,\ldots,B,0)$ with $B\ge a$, and apply
$F_1,\ldots,F_a$ in that order. Before step $i$, the two degrees
are $B$ and $i-1$, so every step is injective. More precisely,
\[
 \|F_a\cdots F_1P\|^2
       \ge B(B-1)\cdots(B-a+1)\|P\|^2.
\]
The $F_i$ commute, and their product commutes with row permutations.
Consequently the map
\[
 \delta_B=B^{-a}F_a\cdots F_1:
 \Sym^a(\Sym^B V)\longrightarrow
 \Sym^a(\Sym^{B-1}V)\otimes\Sym^aV
\]
is injective.

Put $W=\Sym^a V$, and let
$\Delta_B:\Sym^B W\to\Sym^{B-1}W\otimes W$ be the normalized
comultiplication defined by $\Delta_B(w^B)=w^{B-1}\otimes w$.
The following identity of linear maps is exact:
\begin{equation}\label{eq-iii-eq-fixed-mckay-diagram}
 (h_{a,B-1}\otimes\operatorname{id}_W)\delta_B
                      =\Delta_Bh_{a,B}.
\end{equation}
Indeed, the products $v_1^B\cdots v_a^B$ span the source because
pure powers span each symmetric power. Put $w=v_1\cdots v_a$.
Canonical reshuffling sends this product to $w^B$.
Differentiating once in each row gives $B^a$ times
$(v_1^{B-1}\cdots v_a^{B-1})\otimes w$; the scalar in $\delta_B$
cancels $B^a$. Both sides of \eqref{eq-iii-eq-fixed-mckay-diagram}
therefore send the displayed spanning element to
$w^{B-1}\otimes w$.

If $h_{a,B-1}$ is injective and $h_{a,B}(z)=0$, then
\eqref{eq-iii-eq-fixed-mckay-diagram} gives $\delta_B(z)=0$, because
tensoring an injective map of vector spaces with $W$ preserves
injectivity. The injectivity of $\delta_B$ gives $z=0$.
Starting with $B=b_0+1\ge a$ and iterating proves the proposition.
When $a=1$ and $b_0=0$, the seed map is the identity between the
one-dimensional zeroth symmetric powers, with the same conclusion.
\end{proof}

For the sixth outer degree, this proposition reduces injectivity in larger
form degrees to a single seed in the same four-dimensional space. The
diagonal seed $h_{6,6}$ is not injective: Section~\ref{sec-iii-sec-exact-sixth-kernel}
constructs an exact kernel vector. The next form degree is controlled by the
four-type bound and Pieri reduction below.

\subsection{A finite highest-weight test for the diagonal sixth Foulkes map}
\label{sec-iii-sec-diagonal-six-method}

This subsection gives a reconstruction procedure for componentwise tests of
the canonical map
\[
 h_{6,6}:\operatorname{Sym}^{6}(\operatorname{Sym}^{6}V)
 \longrightarrow\operatorname{Sym}^{6}(\operatorname{Sym}^{6}V),
 \qquad \dim V=4.
\]
The procedure is an implementation of the Young-column contraction method
of Cheung, Ikenmeyer, and Mkrtchyan \citep[Sections~3--4]{CIM2015}, with the contractions evaluated directly
as tensor networks.  Their stable-dimensional calculation of the diagonal
sixth map concerns specified six-row multiplicity-one types; it does not
assert injectivity on the four-variable space considered here.  The finite
tests below concern the prescribed canonical map, rather than an abstract
comparison of plethysm characters.

\paragraph{The complete ambient inventory.}
Let $\mathcal A=\{\alpha\in\mathbb Z_{\geq0}^{4}:|\alpha|=6\}$ and put
\[
 c(\gamma)=[t^6x^\gamma]
       \prod_{\alpha\in\mathcal A}(1-tx^\alpha)^{-1}.
\]
For a partition $\lambda\vdash36$ with at most four parts, the exact
highest-weight multiplicity is
\[
 m_\lambda=\sum_{\sigma\in S_4}\operatorname{sgn}(\sigma)
                 c(\lambda+\delta-\sigma\delta),\qquad
 \delta=(3,2,1,0),
\]
with coefficients of negative exponent vectors understood to be zero.
There are $457$ positive multiplicities; their sum is $11996$, and the
largest is $105$, at $(18,10,6,2)$.  Of these labels, $336$ have four nonzero
parts.  As a separate completeness check, the Weyl dimension formula gives
\[
 \sum_{\lambda}m_\lambda
       \prod_{1\leq i<j\leq4}
          \frac{\lambda_i-\lambda_j+j-i}{j-i}
       =\binom{89}{6}.
\]
All these are exact integer computations.  They do not establish any map
rank by themselves.

\paragraph{Integral highest tensors.}
Let $T$ be a semistandard tableau of shape $\lambda$ and content
$(6,6,6,6,6,6)$, with letters $0,\ldots,5$.  For each column of height $k$,
place the principal alternating tensor
\[
 \epsilon_k=\sum_{\pi\in S_k}\operatorname{sgn}(\pi)
                 e_{\pi(0)}\otimes\cdots\otimes e_{\pi(k-1)}
\]
in its boxes.  Reorder the $36$ tensor positions by their tableau letters,
and symmetrize within each block of six and among the six blocks.  Call
the resulting element $P_T$ of
$\operatorname{Sym}^{6}(\operatorname{Sym}^{6}V)$.
Each principal alternating tensor is highest, so $P_T$ is either zero or
a highest vector of weight $\lambda$.  This assertion is an identity over
$\mathbb Z$ before the harmless symmetrization denominators are introduced.
If $F\in\operatorname{Sym}^{6}V^*$, the tensor $F^{\otimes6}$ is already
invariant under all these symmetrizations.  Consequently
\begin{equation}\label{eq-iii-eq-diagonal-six-contraction}
 P_T(F)=\operatorname{contract}\left(
       \bigotimes_{\text{columns }C}\epsilon_{|C|},\,
       \bigotimes_{v=0}^{5}F\right),
\end{equation}
where a box carrying letter $v$ joins its column tensor to the corresponding
slot of the $v$th copy of $F$.

For completeness, the tableaux used by a finite certificate can be
specified by their integer indices.  A tableau is equivalent to the chain
of shapes formed by entries at most each successive letter.  If the
current shape is $\nu$ and the next smaller shape has size $6k$, enumerate
all tuples $\mu$ in lexicographic order satisfying
\[
 \nu_i\geq\mu_i\geq\nu_{i+1}\quad(1\leq i\leq4),\qquad
 |\mu|=6k,\qquad \nu_5=0.
\]
The boxes $\nu\setminus\mu$ receive letter $k$.  Starting at $\lambda$,
recursively order tableaux by these choices.  The number of completions
below $\mu$ is the sum of the completion counts for its possible
predecessors, with the empty shape assigned count one.  This defines an
unambiguous zero-based unranking algorithm using integers only.

\paragraph{The test points and their normalization.}
A point consists of six integral vectors $v_1,\ldots,v_6\in\mathbb Z^4$.
Write the ordinary product of their linear forms as
$F(x)=\prod_{i=1}^{6}(v_i\cdot x)=\sum_{|\alpha|=6}f_\alpha x^\alpha$.
The integral tensor used in \eqref{eq-iii-eq-diagonal-six-contraction} has entries
\[
 \widetilde F_{j_1\cdots j_6}
   =\alpha!\,f_\alpha,\qquad
 \alpha_r=\#\{i:j_i=r\}.
\]
Thus $\widetilde F=6!\operatorname{sym}(v_1\otimes\cdots\otimes v_6)$;
the scalar factor in every degree-six evaluation is $(6!)^6$.
An independent reconstruction can instead use the integral polarization
identity
\begin{equation}\label{eq-iii-eq-diagonal-six-polarization}
 \widetilde F=\sum_{I\subseteq\{1,\ldots,6\}}
       (-1)^{6-|I|}\left(\sum_{i\in I}v_i\right)^{\otimes6}.
\end{equation}
This checks the complete tensors without using the coefficient-multiplication
recurrence.

For each component and each tested prime, the point generator starts with
$s=2026112308$ and, before every scalar output, replaces
\[
 s\longleftarrow1664525s+1013904223\pmod{2^{32}}.
\]
For a prime $p$, the scalar output is $(s\mathbin{\mathrm{div}}256)\bmod p$.
For a component of multiplicity $m$, generate $m+4$ points, each in the
order of six vectors followed by their four coordinates.  Selected point
indices in a certificate refer to this zero-based list. The two tested
primes are $103$ and $107$. For each prime and each label, the full finite
matrix has a row for every semistandard tableau of the specified shape
and content, and a column for every one of its $m+4$ generated points.
Thus these two matrices are defined without any selected-row data;
nonzero selected minors give shorter certificates.

\begin{lemma}[A complete component from one finite image minor]
\label{lem-iii-lem-diagonal-six-image-minor}
Fix $\lambda$ and its exact ambient multiplicity $m_\lambda=m$.
Choose $m$ tableaux $T_1,\ldots,T_m$ of the content above and $m$ points
of six integral vectors.  Form the integer matrix
\[
 M_{ij}=P_{T_i}(\widetilde F_j).
\]
If $\det M\not\equiv0\pmod p$ for a prime $p>6$, then the canonical
$h_{6,6}$ is injective on the entire $\lambda$-isotypic component.
\end{lemma}

\begin{proof}
The pullback of a coefficient polynomial under multiplication of six
linear forms is its canonical Foulkes image: inserting symmetric tensors,
transposing the $6$-by-$6$ array of tensor positions, and symmetrizing the
new rows gives exactly this substitution.  This identity follows by
expanding a pure tensor and then by linearity.  It is unaffected by the
nonzero common factor $(6!)^6$ in the test evaluations.

Every row of $M$ is therefore an evaluation row of an image of a
highest-weight vector of weight $\lambda$.  A nonzero determinant modulo
$p$ is a nonzero integer determinant, so these $m$ images are linearly
independent over $\mathbb Q$.  The characteristic-zero source
highest-weight space has dimension exactly $m$.  Its map to the target
highest-weight space is consequently injective.  Semisimplicity over
characteristic zero identifies the rank on this multiplicity space with
the number of copies of $S_\lambda V$ on which the equivariant map is
injective.  This proves the entire-isotypic assertion.  No assertion
about semisimplicity in characteristic $p$ is needed.
\end{proof}

\paragraph{Exact contractions.}
Each box not in a height-one column is an edge index with range
$0,\ldots,k-1$ for a column of height $k$.  A height-one column fixes its
incident index to zero.  Each remaining edge occurs in precisely two
tensors.  A contraction of two tensors eliminates their common indices;
after permuting axes, it is a matrix product.  The listed contraction
path is only an evaluation order and changes no polynomial.
All intermediate entries are reduced to $0,\ldots,p-1$.
If a matrix product has inner dimension $q$, every unreduced entry lies
between zero and $q(p-1)^2$.  The constructor checks
$q(p-1)^2<2^{53}$ before performing a binary64 matrix product.
All products, sums, and fused multiply-add operations are then exact
integers, and reduction modulo $p$ is exact. The independent checker
reconstructs the tensors by \eqref{eq-iii-eq-diagonal-six-polarization} and
contracts them with a separate axis implementation. Its complete replay
also uses binary64 inner products with the checked bound $2^{53}$; an
optional signed-integer implementation instead checks the bound $2^{63}$.
No floating-point rank threshold is used.

Only a full image minor is a positive certificate.  A deficient matrix
is a sampled lower rank; it does not prove a characteristic-zero kernel
or an upper bound on the complete image.  

\subsection{Four possible kernel types for the sixth canonical map}
\label{sec-iii-sec-sixth-map-four-type-gate}

\begin{theorem}[A finite restriction of the possible diagonal-six kernel]
\label{thm-iii-thm-diagonal-six-four-types}
Let $V=\mathbb C^4$ and let $h_{6,6}$ be the canonical Foulkes--Howe map.
Its kernel is isomorphic to a submodule of
\[
 S_{(19,12,4,1)}V\ \oplus\ S_{(24,6,3,3)}V\ \oplus\
 S_{(24,6,6)}V\ \oplus\ S_{(25,5,5,1)}V.
\]
In particular, each of these four types has kernel multiplicity at most
one, and all other types with at most four rows have kernel multiplicity
zero.  This is an upper bound on the kernel; it does not assert that all
four summands occur.
\end{theorem}

\begin{proof}
Use the highest tensors, point generator, and image matrices defined in
Section~\ref{sec-iii-sec-diagonal-six-method}.  The complete character calculation
has $457$ positive labels.  The finite certificates give the full ambient
image rank for $453$ labels.  For the remaining four, the exact data are
\[
\begin{array}{c|r|r|r|r}
\lambda&m_\lambda&\text{certified image rank}&p&\text{selected minor}\\\hline
(19,12,4,1)&54&53&107&6\\
(24,6,3,3)&3&2&107&43\\
(24,6,6,0)&11&10&107&73\\
(25,5,5,1)&2&1&107&47
\end{array}
\]
Each displayed minor is nonzero.  Thus the kernel multiplicity is bounded
by the ambient multiplicity minus the certified image rank.  This gives
zero on the $453$ complete components and at most one on each displayed
component.  This reasoning uses only positive image minors, not an
interpretation of a deficient sampled matrix as an upper image rank.
\end{proof}

\begin{corollary}[The remaining seventh-form-degree tests]
\label{cor-iii-cor-seventh-degree-pieri-gate}
To prove injectivity of $h_{6,7}$ on $\mathbb C^4$, it suffices to prove
injectivity on the $140$ positive ambient labels $\mu\vdash42$ obtained
from at least one of the four labels in
Theorem~\ref{thm-iii-thm-diagonal-six-four-types} by adding a horizontal strip of
six boxes.  At such a label, its possible kernel multiplicity is at most
the number of these four horizontal-strip containments.  The sum of
the ambient multiplicities of the $140$ labels is $14913$, their maximum
is $272$, and the sum of their squares is $2393625$.
\end{corollary}

\begin{proof}
The canonical-map propagation factorization embeds the next kernel into
the previous kernel tensored with $\operatorname{Sym}^6V$.
Pieri's rule therefore gives
\[
 \operatorname{mult}_{\mu}(\ker h_{6,7})
 \leq\sum_{\substack{\lambda:\ \mu/\lambda\text{ is a horizontal}\\
                                  \text{strip of six boxes}}}
                  \operatorname{mult}_{\lambda}(\ker h_{6,6}).
\]
For four-part partitions the horizontal-strip condition is the elementary
interlacing condition
$\mu_i\geq\lambda_i\geq\mu_{i+1}$ for $i<4$, together with
$\mu_4\geq\lambda_4$ and $|\mu|-|\lambda|=6$.
Apply the theorem and enumerate these inequalities.  The positive
multiplicities are calculated by the same $24$-term character formula,
replacing the inner degree $6$ by $7$ and keeping the outer degree $6$.
This gives the stated $140$ labels and totals.
\end{proof}

The \emph{Sixth Canonical Map Certificate} in the
\href{\workbenchurl}{workbench} reconstructs all $557934$ selected
matrix entries by integral polarization and checks every nonzero minor.

\subsection{An exact kernel of the diagonal sixth map}
\label{sec-iii-sec-exact-sixth-kernel}

Let \(V=\mathbb{C}^4\), with ordered basis \(x_1,x_2,x_3,x_4\). We use ordinary
commutative symmetric powers. The embedding of \(\Sym^d W\) into \(W^{\otimes d}\)
is the averaging map
\[
 \iota_W(w_1\cdots w_d)=\frac1{d!}\sum_{\sigma\in\mathfrak S_d}
 w_{\sigma(1)}\otimes\cdots\otimes w_{\sigma(d)}.
\]
The inverse on invariant tensors is the ordinary symmetric quotient map.
The map \(h_{6,6}\) embeds the two symmetric powers into a six-by-six tensor
array, transposes the array, and applies the symmetric quotient in each new
block and among the six blocks. Equivalently, one can average the target
blocks and identify the resulting invariants with symmetric powers.

\begin{theorem}\label{thm-iii-sixkernel-thm-main}
The canonical map \(h_{6,6}\) has a nonzero kernel for \(\dim V=4\).
The irreducible representation \(S_{(25,5,5,1)}V\) occurs in its kernel with
multiplicity exactly one. In particular,
\[
 \dim\ker h_{6,6}\ \geq\ \dim S_{(25,5,5,1)}\mathbb{C}^4=31,185.
\]
An explicit highest-weight vector is specified by the finite construction in
Section~\ref{sec-iii-sixkernel-sec-construction}. The corresponding equation of the
sextic Chow cone is given in Proposition~\ref{prop-iii-sixkernel-prop-Phi}.
\end{theorem}

The construction uses a complete monomial weight space. It complements the
highest-weight tableau method of \citet[Sections~3--4]{CIM2015}.
Equality of the two diagonal plethysms alone does not determine the rank of
the specified endomorphism.

\subsubsection{The exact integer orbit matrix}\label{sec-iii-sixkernel-sec-matrix}
Put
\[
 \mathcal{A}=\{\alpha\in\mathbb{Z}_{\geq0}^4:|\alpha|=6\},\qquad
 x^\alpha=x_1^{\alpha_1}\cdots x_4^{\alpha_4}.
\]
For a multiset \(A=(\alpha_1,\ldots,\alpha_6)\) from \(\mathcal{A}\), write
\(b_A=(x^{\alpha_1})\cdots(x^{\alpha_6})\).
The six factors multiply in the \emph{outer} symmetric algebra, while each
\(x^{\alpha_i}\) is an inner sextic monomial.
For the weight \(\mu=(25,5,5,1)\), define the complete basis
\[
 \mathcal{B}_\mu=\left\{A:\sum_{i=1}^6\alpha_i=\mu\right\}.
\]
Its ordering is specified below. Set
\begin{equation}\label{eq-iii-sixkernel-eq-D}
 D_A=\prod_{i=1}^6\frac{6!}{\alpha_{i,1}!\alpha_{i,2}!
                         \alpha_{i,3}!\alpha_{i,4}!}.
\end{equation}
Choose an ordering of the six rows of \(A\). A row word of type \(\alpha_i\)
is a word of length six in the four basis letters with multiplicities
\(\alpha_i\). Define \(N_{B,A}\) to be the number of choices of one distinct
row word in each row whose resulting unordered column-profile multiset is
\(B\). This count is independent of the chosen ordering of the input rows.

\begin{lemma}[Canonical normalization]\label{lem-iii-sixkernel-lem-normalization}
In the basis \(\mathcal{B}_\mu\), the matrix of \(h_{6,6}\) is
\begin{equation}\label{eq-iii-sixkernel-eq-H}
 H=N\diag(D_A)^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
The averaged tensor representative of \(x^{\alpha_i}\) is the uniform sum of
its distinct row words; each has coefficient
\(\alpha_{i,1}!\cdots\alpha_{i,4}!/6!\). Thus a chosen array has coefficient
\(D_A^{-1}\). Averaging whole input rows does not change the answer after
target quotient: a permutation of these rows permutes the positions inside
every transposed target block. The inner target symmetric quotient identifies
all these permutations. Each resulting column word becomes its commutative
sextic monomial, and the outer quotient makes the unordered product of those
six column monomials. Each counted array contributes one copy of \(b_B\),
with coefficient \(D_A^{-1}\). There is no target orbit-size divisor in this
quotient convention. This gives~\eqref{eq-iii-sixkernel-eq-H}.
\end{proof}

Two useful integer checks follow from the same definition. If
\(o_A=6!/\prod_{\alpha\in\mathcal{A}}m_\alpha(A)!\), where \(m_\alpha(A)\) is the
multiplicity of a row profile, then
\begin{equation}\label{eq-iii-sixkernel-eq-checks}
 \sum_BN_{B,A}=D_A,\qquad o_A N_{B,A}=o_B N_{A,B}.
\end{equation}
The second identity counts fully labelled arrays and then transposes them.
Neither identity assumes invertibility.

\subsubsection{A complete finite specification of the vector}\label{sec-iii-sixkernel-sec-construction}
Encode a degree-six row profile by
\[
 c(\alpha)=\alpha_2+8\alpha_3+64\alpha_4,\qquad
 \alpha_1=6-\alpha_2-\alpha_3-\alpha_4.
\]
All digits are at most six. Encode \(A\) by the sorted six-tuple of its row
codes, and order \(\mathcal{B}_\mu\) lexicographically by these six-tuples. This is a
complete, unambiguous enumeration of 1,145 basis elements. Indices in the
following construction begin at zero.

\begin{enumerate}
\item Construct the integer matrix \(N\) by the array count in
Section~\ref{sec-iii-sixkernel-sec-matrix}. Set \(p=1,000,003\), \(j=1,141\), and let
\(I=\{0,\ldots,1,144\}\setminus\{j\}\), in increasing order.
\item Set \(M=N_{I,I}\) and \(b=N_{I,j}\). The finite calculation below gives
\(\det M\equiv44,700\pmod p\). Solve
\[
 Mz=-b\quad\text{over }\mathbb{F}_p.
\]
\item Define \(v_j=1\). For \(i\in I\), let \(v_i\) be the unique integer in
\([-(p-1)/2,(p-1)/2]\) representing the corresponding coordinate of \(z\).
\item Define
\begin{equation}\label{eq-iii-sixkernel-eq-w}
 w_A=\frac{D_Av_A}{1,296,000},\qquad w=\sum_{A\in\mathcal{B}_\mu}w_A b_A.
\end{equation}
\end{enumerate}

This specifies every coefficient by fixed finite operations. It does not
require a random seed, a stored kernel vector, a rank heuristic, or a choice
made during execution. The modular solution merely proposes the integer
vector; the following exact identities are verified after the lift.

\begin{proposition}[Finite certificate]\label{prop-iii-sixkernel-prop-certificate}
The preceding construction satisfies
\begin{align}
 |\mathcal{B}_\mu|&=1,145,& \det M&\equiv44,700\pmod{1,000,003},\label{eq-iii-sixkernel-eq-minor}\\
 Nv&=0\quad\text{over }\mathbb{Z},& v_j&=1.\label{eq-iii-sixkernel-eq-integerzero}
\end{align}
The vector \(v\) has 582 nonzero coordinates and
\(\max_A|v_A|=480\). Every \(w_A\) in~\eqref{eq-iii-sixkernel-eq-w} is integral,
\(\gcd_A w_A=1\), and \(\max_A|w_A|=180\). For \(i=1,2,3\),
\begin{equation}\label{eq-iii-sixkernel-eq-raising}
 \left(x_i\frac{\partial}{\partial x_{i+1}}\right)w=0.
\end{equation}
For the specific row-code tuple \(A_0=(0,0,0,2,11,96)\),
\begin{equation}\label{eq-iii-sixkernel-eq-special}
 v_{A_0}=48,\qquad w_{A_0}=1.
\end{equation}
\end{proposition}
\begin{proof}[Exact computation and its counting justification]
Appendix~\ref{app-iii-app-exact-sixth-verifier} contains complete executable source for the calculation,
including basis generation and all assertions in the proposition. It reads no
matrix, coefficient list, or external data. Its counting recurrence is as
follows. After some rows have been assigned, the state is the sorted multiset
of the six current column tails. Group equal profiles. If a group has size
\(m\), allocate the next row's four colors among those columns in numbers
\(d_1,\ldots,d_4\), with total \(m\). The allocation represents exactly
\(m!/(d_1!\cdots d_4!)\) distinct assignments. Recurse through the groups,
using the remaining row-color multiplicities, and collect equal new states.
Every row word appears exactly once in this enumeration. States related by a
column permutation have identical transition counts to output orbits, which
justifies collecting equal states after each row. Starting with six zero
tails and processing all six rows therefore gives precisely \(N_{B,A}\).

The code then builds the stated minor and solves its system modulo the prime
\(p\); primality is checked by trial division through \(\lfloor\sqrt p\rfloor\).
It verifies \emph{every} coordinate of \(Nv\) by integer multiplication,
after the centered lift. The greatest-common-divisor, coefficient, and support
claims are direct integer checks. Finally, for each of the six inner factors,
the derivation \(x_i\partial_{x_{i+1}}\) replaces one
\(\alpha\) by \(\alpha+e_i-e_{i+1}\) with coefficient
\(\alpha_{i+1}\). The resulting outer monomials are collected and every
coefficient is verified to vanish. Repeated factors are counted separately
before collection, as required by the derivation rule. These are finite exact
computations; a modular rank deficiency is not used to infer
characteristic-zero vanishing.
\end{proof}

\subsubsection{Consequences for the canonical map}
\begin{proof}[Proof of Theorem~\ref{thm-iii-sixkernel-thm-main}]
Equations~\eqref{eq-iii-sixkernel-eq-H}, \eqref{eq-iii-sixkernel-eq-w}, and~\eqref{eq-iii-sixkernel-eq-integerzero} give
\[
 Hw=\frac1{1,296,000}Nv=0.
\]
Equation~\eqref{eq-iii-sixkernel-eq-special} shows that \(w\ne0\). Thus the canonical map is
not injective. Because the reduction of \(M\) has nonzero determinant,
\(\rank_{\mathbb Q}N\geq1,144\). The exact nonzero integer null vector gives
the reverse bound. Hence the kernel in the complete weight space of weight
\(\mu\) has dimension exactly one.

The vector \(w\) has torus weight \(\mu\), and~\eqref{eq-iii-sixkernel-eq-raising} makes it a
highest-weight vector. The map is \(\GL(V)\)-equivariant. Complete
reducibility therefore gives an irreducible submodule isomorphic to
\(S_\mu V\) in its kernel. Every copy of \(S_\mu V\) contributes a line of
highest-weight vectors of weight \(\mu\). The entire kernel weight space has
dimension one, so the kernel multiplicity of this irreducible type is exactly
one. Weyl's dimension formula gives
\[
 \dim S_{(25,5,5,1)}\mathbb{C}^4
 =\prod_{1\leq i<k\leq4}\frac{\mu_i-\mu_k+k-i}{k-i}
 =21\cdot11\cdot9\cdot1\cdot3\cdot5=31,185.
\]
This does not assert a complete decomposition of the full kernel.
\end{proof}

\subsubsection{An evaluable equation and a concrete nonzero value}\label{sec-iii-sixkernel-sec-polynomial}
Let \(y_1,\ldots,y_4\) be the dual variables. Write a sextic as
\(F(y)=\sum_{\alpha\in\mathcal{A}} f_\alpha y^\alpha\), using ordinary monomial
coefficients, and put \(\alpha!=\prod_{r=1}^4\alpha_r!\). Define
\begin{equation}\label{eq-iii-sixkernel-eq-Phi}
 \Phi(F)=\sum_{A=(\alpha_1,\ldots,\alpha_6)\in\mathcal{B}_\mu}
 w_A\prod_{i=1}^6\bigl(\alpha_i!\,f_{\alpha_i}\bigr).
\end{equation}
This is a completely specified homogeneous polynomial of degree six in the
84 ordinary coefficients of a quaternary sextic. Its coefficients are fixed
integers determined by Section~\ref{sec-iii-sixkernel-sec-construction}. Once they have been
constructed, evaluation is a sum of 582 products of six input coefficients;
the matrix construction is not repeated for each evaluation.

\begin{proposition}\label{prop-iii-sixkernel-prop-Phi}
The polynomial \(\Phi\) vanishes on every product of six linear forms.
For
\[
 F_0=y_1^6+y_1^4y_2^2+y_1^2y_2^3y_3+y_1y_3^4y_4,
\]
one has
\[
 \Phi(F_0)=720^3\cdot48\cdot12\cdot24
          =5,159,780,352,000\ne0,
 \qquad \frac{\Phi(F_0)}{720^6}=\frac1{27,000}.
\]
\end{proposition}
\begin{proof}
By~\eqref{eq-iii-sixkernel-eq-D} and~\eqref{eq-iii-sixkernel-eq-w},
\[
 \Phi(F)=\frac{720^6}{1,296,000}
          \sum_Av_A\prod_{i=1}^6 f_{\alpha_i}.
\]
Substitute \(F=\prod_{s=1}^6\sum_{r=1}^4 z_{sr}y_r\).
Expanding the product of coefficient functions is exactly the row-word
array enumeration. For an ordered output column profile whose multiset is
\(B\), its coefficient is \(\sum_A N_{B,A}v_A/o_B\).
The divisor \(o_B\) occurs here because the auxiliary variables distinguish
the six linear forms, whereas \(N\) collects all output-column permutations.
It is a nonzero integer divisor and the numerator is the corresponding
coordinate of \(Nv\). Thus every coefficient of the pullback is zero.

For \(F_0\), the only available row codes are \(0,2,11,96\). The weight
condition forces exactly one row of code 96, one of code 11, one of code 2,
and three zero rows. Thus only \(A_0\) contributes. Equation~\eqref{eq-iii-sixkernel-eq-special}
gives its coefficient one. The four relevant row factorials are
\(720,48,12,24\), respectively, giving the displayed value.
\end{proof}

\begin{remark}\label{eq-iii-rem-sixkernel-normalization}
The target orbit divisor in the coefficient-pullback proof belongs to that
auxiliary ordered-variable expansion. It does not alter the canonical
symmetric-power matrix normalization~\eqref{eq-iii-sixkernel-eq-H}. Both statements arise
from the same labelled-array count with explicitly specified bases.
\end{remark}

\subsection{A seventh-form-degree seed and a degree-twelve lower bound}
\label{sec-iii-sec-seventh-form-degree-method}

The $140$-label list in Corollary~\ref{cor-iii-cor-seventh-degree-pieri-gate}
can be tested by the same highest-tensor construction, now with six
tableau letters each occurring seven times.  Thus $|\lambda|=42$,
each of the six form tensors has order seven, and each point consists
of seven linear forms.  No change is made to the alternating tensor
attached to a column or to the semistandard-tableau unranking rule;
the sizes of its successive horizontal strips are seven instead of six.

The ambient multiplicity formula is
\[
 m_\lambda=\sum_{\sigma\in S_4}\operatorname{sgn}(\sigma)
 [t^6x^{\lambda+\delta-\sigma\delta}]
 \prod_{\substack{\alpha\in\mathbb Z_{\geq0}^4\\|\alpha|=7}}
       (1-tx^\alpha)^{-1},\qquad\delta=(3,2,1,0).
\]
An independent complete calculation gives $699$ positive source labels,
total multiplicity $47963$, and the Weyl-dimension sum $\binom{125}{6}$.
Enumerating all nonnegative four-part increments of sum six from the
four possible diagonal kernel labels, retaining exactly the horizontal
strips and positive source multiplicities, independently reproduces
the $140$-label list.

For these tests the point generator has initial state $2026112310$,
uses the same multiplier, increment, modulus, and shift as in
Section~\ref{sec-iii-sec-diagonal-six-method}, and initially uses prime $107$.
For a label of ambient multiplicity $m$, it produces $m+8$ points of
seven four-coordinate vectors.  A certificate records its prime and
selected point indices.  The ordinary coefficient tensor is multiplied
by $7!$, so its entry at an index tuple of content $\alpha$ is
$\alpha!f_\alpha$.  Independently it is reconstructed by
\[
 7!\operatorname{sym}(v_1\otimes\cdots\otimes v_7)
 =\sum_{I\subseteq\{1,\ldots,7\}}(-1)^{7-|I|}
                  \left(\sum_{i\in I}v_i\right)^{\otimes7}.
\]
The common scalar in an outer-degree-six evaluation is $(7!)^6$,
which is nonzero both over $\mathbb Q$ and at every recorded prime.

More explicitly, the finite matrix associated with a label
$\lambda$ has one row for \emph{every} semistandard tableau of shape
$\lambda$ and content $(7,7,7,7,7,7)$, in the zero-based order already
defined, and one column for each of its $m_\lambda+8$ generated points.
Its entry is the complete Young-column contraction with six copies of
the scaled seventh-form tensor.  This defines the entire finite matrix
from the formulas in the paper.  A selected full-rank square submatrix
is an efficiency certificate; it is not needed to define the finite
rank assertion or to reconstruct the complete matrix.

For efficiency a full source basis may first be selected by evaluation
at sums of six seventh powers.  If $v_1,\ldots,v_6$ are the six vectors,
the value of a column tensor is the sum over assignments
$c:\{0,\ldots,5\}\to\{1,\ldots,6\}$ of
\[
 \prod_{\text{columns }C=(i_1,\ldots,i_k)}
     \det\bigl((v_{c(i_a),b})_{1\leq a\leq k,\ 0\leq b<k}\bigr).
\]
Assignments that repeat a color in a column contribute zero and may be
discarded.  The ordinary determinant is evaluated once for each
unordered row subset, and its other orderings follow by antisymmetry.
This preliminary basis selection is an efficiency step: the proof of
injectivity uses only a full image minor on products of seven linear
forms.  The complete-component argument in
Lemma~\ref{lem-iii-lem-diagonal-six-image-minor} applies verbatim, with the
canonical map now $h_{6,7}$.

\begin{theorem}[The sixth canonical map in four variables]
\label{thm-iii-thm-sixth-four-variable}
The canonical map $h_{6,b}$ is injective on $\mathbb C^4$ for every
$b\geq7$.  For every $n\geq7$, the variety of quaternary linear
$n$-by-$n$ determinants has no nonzero coefficient equations in
degrees at most twelve.  In particular this holds for determinantal nonics.
\end{theorem}

\begin{proof}
All $140$ finite matrices defined above have rank $m_\lambda$.
Table~\ref{tab-iii-tab-seventh-gate-minors} records their ambient multiplicities,
primes, and nonzero selected minors.  The independent reconstruction
regenerates the tensors by the $128$-term polarization identity,
rebuilds all $2393625$ entries of the selected square matrices, and
checks their exact modular determinants.  The largest ambient
multiplicity is $272$.  The finite matrix definition, rather than
a choice of tableau-search heuristic, specifies the assertion being checked.

The four-type diagonal kernel bound and the kernel propagation
embedding show that every possible kernel type of $h_{6,7}$ is among
the $140$ tested labels.  Full image rank on all of them gives
injectivity of $h_{6,7}$.  The fixed-dimensional propagation theorem
then gives injectivity of $h_{6,b}$ for every $b\geq7$; in particular,
the degree-six ideal of every quaternary Chow variety $C_n$, $n\geq7$,
is zero.
Every smaller homogeneous degree of its ideal is also zero, because a
nonzero smaller equation could be multiplied by a nonzero coefficient
coordinate to give a nonzero equation of degree six.

Fix $n\geq7$, let $W=\operatorname{Sym}^n(\mathbb C^4)^*$, and let $P$ be
a homogeneous coefficient polynomial of degree $d\leq12$ vanishing on
$C_n+C_n$.
Choose $i+j=d$ with $0\leq i,j\leq6$.  The coefficient of $s^it^j$ in
$P(sF+tG)$ is the bihomogeneous comultiplication
\[
 \Delta_{i,j}P\in\operatorname{Sym}^iW^*\otimes
                         \operatorname{Sym}^jW^*.
\]
It vanishes on $C_n\times C_n$.  The two restriction maps in degrees
$i$ and $j$ are injective, so their tensor product is injective; hence
$\Delta_{i,j}P=0$.  Multiplying its two tensor factors gives
$\binom di P$, so $P=0$ in characteristic zero.

Finally, the sum of any two products of $n$ linear forms is an
$n$-by-$n$ linear determinant.  Place the first $n$ forms on the diagonal
and the second $n$ on the cyclic superdiagonal, multiplying its last
entry by $(-1)^{n-1}$.  The only contributing permutations are the
identity and the full $n$-cycle, whose sign is $(-1)^{n-1}$.
The determinant is therefore the sum of the two products.
Thus $C_n+C_n$ is contained in the quaternary determinantal image,
and every coefficient equation of that image of degree at most twelve
is zero.  Taking $n=9$ gives the nonic assertion.
\end{proof}

The \emph{Seventh Canonical Map Certificate} in the
\href{\workbenchurl}{workbench} reconstructs the complete selected matrices
and their exact minors.

\paragraph{The first degree not excluded.}
For $(m,n)=(8,9)$, coefficient degree $13$ is the first degree not excluded
by Theorem~\ref{thm-iii-thm-sixth-four-variable}. Together with
Theorems~\ref{thm-iii-thm-last-row-thirteen} and~\ref{thm-iii-thm-padded-row15}, this leaves $1987$ positive ambient
four-row types in degree $13$. The smallest ambient multiplicity is
\[
 a_{(30,29,29,29)}(13,9)=10955161.
\]
The next smallest is
$a_{(69,16,16,16)}(13,9)=11691859$.
These integers follow from the same Weyl alternant used above, now
extracting outer degree $13$ and inner degree $9$; the complete
Weyl-dimension sum is
$\binom{232}{13}=643213925916136282400$.
The bounds do not assert that a determinant equation or a separating
isotypic component exists in degree $13$. These are separate
existence questions.
\section{Full multiplicity on an equal-tail family after one linear factor}
\begin{theorem}[A full multiplicity family after one linear factor]\label{thm-iii-thm-next-padding-tail}
Let $W$ be four-dimensional, let $m\geq6$ be even, and let
$X_m=\{\ell Q:\ell\in W^*,\ Q\in\Sym^mW^*\}\subset\Sym^{m+1}W^*$.
For every $d$ for which
$\lambda_d=((m+1)d-3(m+2),m+2,m+2,m+2)$ is a partition,
restriction to $X_m$ is injective on the entire $\lambda_d$ highest-weight
space. Its multiplicity equals the ambient multiplicity in
$\Sym^d(\Sym^{m+1}W)$.
For $(m,n)=(8,9)$ this gives
$q_{8,9}(9d-30,10,10,10)=a_{(9d-30,10,10,10)}(d,9)$,
where $a$ denotes ambient multiplicity. The common value is $13289$
for $d\geq20$, with $20$ the first stable degree.
\end{theorem}
\label{sec-iii-sec-next-padding-tail}

Let $W$ be a four-dimensional complex vector space.  For $m\geq2$, let
$X_m\subset\operatorname{Sym}^{m+1}W^*$ be the variety of forms $\ell Q$,
where $\ell\in W^*$ and $Q\in\operatorname{Sym}^mW^*$ vary independently.
The multiplication map is proper after projectivizing, so this set is
already closed.  We write $a_\lambda(d[m+1])$ for the multiplicity of
$S_\lambda W$ in the degree-$d$ polynomial functions on
$\operatorname{Sym}^{m+1}W^*$.

Kadish and Landsberg describe the ideal of a variety of padded forms as
the kernel of an explicit equivariant map \citep[Theorem~1.7 and
\S3, pp.~3 and 6--7 of the arXiv version]{KL}.
The following assertion concerns injectivity on a particular entire
isotypic component.  Its proof uses centered coefficients and three
small symbolic contractions.

We prove Theorem~\ref{thm-iii-thm-next-padding-tail}.

\begin{proof}
Put $s=m+1$ and split the variables as $(x_0,v)$, with $v$ a triple.
Write
\[
 F(x_0,v)=\sum_{j=0}^{s}\binom{s}{j}x_0^{s-j}F_j(v),
 \qquad
 C_j=\sum_{i=0}^{j}(-1)^{j-i}\binom ji
                  F_i(F_1/F_0)^{j-i}.
\]
Here $F_0$ is a scalar, $F_1$ a linear form, and $C_j$ a symmetric
$j$-tensor on $\mathbb C^3$.  Work first on the open set $F_0\ne0$.
The substitution $x_0\mapsto x_0-F_1/F_0$ gives $C_1=0$ and
identifies the invariants of the translations $x_0\mapsto x_0+h(v)$
with
$\mathbb C[F_0^{\pm1},C_2,\ldots,C_s]$.
Every highest-weight polynomial of weight $\lambda_d$ is invariant
under these translations.  After setting $F_0=1$, it becomes a
$\mathrm{GL}_3$ relative invariant $I(C_2,\ldots,C_s)$ of character
$\det^{m+2}$, hence of weighted degree $3m+6$ when $C_j$ has weight $j$.
This operation is injective in fixed coefficient degree $d$: a centered
monomial with $k$ tensor factors has the uniquely determined accompanying
power $F_0^{d-k}$, even when this power is negative in the localization.
It suffices to prove that no such nonzero $I$ vanishes on $X_m$.

Choose $C_2,\ldots,C_m$ and a linear form $l$ arbitrarily.  There is a
centered form in $X_m$ with these coefficients and
\begin{equation}\label{eq-iii-eq-next-tail-substitution}
 C_s=l^s+\sum_{j=2}^{m}(-1)^j\binom{s}{j}l^{s-j}C_j.
\end{equation}
Indeed, divide the monic polynomial whose first $m$ coefficients are
$\binom{s}{j}C_j$ by $1+lt$, truncate its quotient at degree $m$, and
multiply back by $1+lt$.  The constant and linear coefficients are
$1$ and $0$, and comparison of the coefficient of $t^s$ gives
\eqref{eq-iii-eq-next-tail-substitution}.  Thus we may assume that substituting
\eqref{eq-iii-eq-next-tail-substitution} makes $I$ identically zero.

\paragraph{The cubic term.}
Since $4s>3m+6$, write $I=I_0+I_1+I_2+I_3$, where $I_j$ has degree $j$
in $C_s$.  The coefficient of $I_3$ has weight three and is therefore
linear in $C_3$.  This sector is one-dimensional.  To see this directly,
polarize its three copies of $C_s$ and its one copy of $C_3$ into vector
letters $a,b,c,d$.  Write $[abc]=\det(a,b,c)$.  The first fundamental
theorem for $\mathrm{SL}_3$ says that invariant symbols are generated by
the four three-letter brackets.  Multidegrees $(s,s,s,3)$ force the
unique monomial
\begin{equation}\label{eq-iii-eq-next-tail-cubic}
        [abc]^{m-1}[abd][acd][bcd].
\end{equation}
It is symmetric in $a,b,c$ because $m$ is even, and it is nonzero.
Pure powers span each symmetric tensor space, so polarization identifies
this symbol with a nonzero generator of the sector.

Set every lower tensor except $C_3,C_m$ to zero.  A coefficient of $I_2$
then has weight $m+4$.  It cannot contain $C_m$: the remaining weight
four is not a multiple of three, and $m+4<2m$.  A coefficient of $I_1$
has weight $2m+5$ and cannot contain $C_m^2$, since its remaining weight
five is not a multiple of three.  The $I_0$ term contains no $l$.
Consequently the term of degree one in $C_3$, degree three in $C_m$,
and degree three in $l$ comes only from $I_3$, by using the final term
$s\,lC_m$ in all three copies of $C_s$.

The restriction of \eqref{eq-iii-eq-next-tail-cubic} to $C_s=lC_m$ is nonzero.
Here is a uniform numerical verification that is also a short exact
calculation.  Take
\[
 l=(1,0,0),\quad a=(0,1,0),\quad b=(0,0,1),\quad
 c=(1,1,1),\quad d=(1,2,3).
\]
Replacing $a,b,c$ by $a+ul,b+vl,c+wl$ in
\eqref{eq-iii-eq-next-tail-cubic}, the coefficient of $uvw$ is the coefficient
of $uvw$ in
\[
 (1-u-v+w)^{m-1}(1-2u-3v)(-2+u-3w)(1+v+2w).
\]
Expanding only terms with exponent at most one in each of $u,v,w$ gives
\[
 -2(m-1)\bigl((m-1)^2+5(m-1)+10\bigr)
 =-2(m-1)(m^2+3m+6),
\]
which is nonzero.  Division by $s^3$ converts this directional
polarization to the ordinary symmetric tensors $la^m,lb^m,lc^m$.
The symmetry of the trilinear form implies that its diagonal on $lC_m$
is nonzero as well.  The isolated coefficient therefore gives $I_3=0$.

\paragraph{The quadratic term and its dependence on the final lower tensor.}
The familiar symmetric-square decomposition is
\[
 \operatorname{Sym}^2(\operatorname{Sym}^{m+1}E)
   =\bigoplus_{i=0}^{m/2}S_{(2m+2-2i,2i)}E,
 \qquad E=\mathbb C^3.
\]
It follows by Pieri's rule for the tensor square; interchange of its
two factors acts by $(-1)^k$ on the summand with second row $k$.
Only $S_{(m+2,m)}E$ can pair with a polynomial representation to give
$\det^{m+2}$.  The required complementary representation is
$S_{(m+2,2)}E$.  Thus the coefficient of $I_2$ has weight $m+4$.
It is at most linear in $C_m$, and its $C_m$-linear part has a remaining
coefficient of weight four:
\[
 R_4=\operatorname{Sym}^4E\oplus
       \operatorname{Sym}^2(\operatorname{Sym}^2E)
     =2S_{(4)}E\oplus S_{(2,2)}E.
\]
Pieri's rule shows that $S_{(m+2,2)}E$ occurs once in each of
$\operatorname{Sym}^mE\otimes S_{(4)}E$ and
$\operatorname{Sym}^mE\otimes S_{(2,2)}E$.  Hence there are precisely
three scalar invariant copies in this part, one involving $C_4$ and
two involving $C_2^2$.

Extract the coefficient of degree two in $C_m$ and degree $m+2$ in
$l$ after \eqref{eq-iii-eq-next-tail-substitution}.  It can only arise from the
$C_m$-linear coefficient of $I_2$, with its two $C_s$ arguments equal
to $l^s$ and $s\,lC_m$.  The other $C_s$ terms have smaller $l$-degree;
the $C_m$-independent coefficient can give $C_m^2$ only with $l$-degree
two; and $I_1$ has $l$-degree at most $s<m+2$.

The extraction is injective on all three copies.  For the $C_4$ copy,
use the symbol with multidegrees $(s,s,m,4)$
\[
 T_4=[abc]^{m-2}[abd]^2[acd][bcd].
\]
Set its first tensor to $l^s$ and its second to $lb^m$.  Only the
single $b$-slot in $[bcd]$ can receive $l$ without making a bracket
zero.  Apart from the nonzero factor $1/s$, the resulting symbol is
\begin{equation}\label{eq-iii-eq-next-tail-T4}
 [lbc]^{m-2}[lbd]^2[lcd]^2.
\end{equation}
It is symmetric in $b,c$, and is nonzero at
$b=(0,1,0),c=(0,0,1),d=(0,1,1)$, with $l=(1,0,0)$.
Therefore it remains nonzero when the two degree-$m$ arguments are
equal.

For the $S_{(4)}E$ part of $C_2^2$, pull $T_4$ back under
$C_4=C_2^2$.  Formula \eqref{eq-iii-eq-next-tail-T4} is still nonzero at
$C_2=d^2$.  For the $S_{(2,2)}E$ part, use instead
\[
 T_{22}=[abc]^m[ade][bde],
\]
where $d,e$ each have degree two.  Its extracted symbol, apart from
$1/s$, is
\begin{equation}\label{eq-iii-eq-next-tail-T22}
                    [lbc]^m[lde]^2.
\end{equation}
It is symmetric in $b,c$ and in $d,e$.  It vanishes when $C_2$ is a
pure square, but it is nonzero on the mixed coefficient with
$b=d=(0,1,0)$ and $c=e=(0,0,1)$.  Thus the two $C_2^2$ copies have
independent images: first specialize $C_2$ to a pure square to remove
the $S_{(4)}E$ coefficient, then use \eqref{eq-iii-eq-next-tail-T22}.
The separate $C_4$ profile gives the third independent image.
All three coefficients vanish, so the coefficient of $I_2$ is
independent of $C_m$.

\paragraph{The remaining quadratic and linear terms.}
Now the coefficient linear in $C_m$ and of degree $m+2$ in $l$ is a
nonzero scalar multiple of the evaluation of the quadratic coefficient
on $(l^s,lC_m)$.  No other term can contribute.  The equivariant map
\[
 S_{(m+2,m)}E\longrightarrow
        \operatorname{Sym}^{m+2}E\otimes\operatorname{Sym}^mE
\]
defined by this polarization is injective.  Indeed its domain is
irreducible, and it is nonzero: in two coordinates its highest symbol
is $(a_0b_1-a_1b_0)^m a_0b_0$; setting $a=l=(1,0)$ and replacing one
$b$ slot by $l$ gives $b_1^m/s$.  Hence $I_2=0$.

We are left with $I=I_0+A[C_s]$, affine linear in $C_s$.  Its highest
$l$-degree after \eqref{eq-iii-eq-next-tail-substitution} is $s$, with
coefficient $A[l^s]$.  Pure powers span $\operatorname{Sym}^sE$, so
$A=0$ for every value of the freely chosen lower tensors, and then
$I_0=0$.  This proves injectivity.  In characteristic zero, decomposition
into irreducible representations is exact, so injectivity on the whole
highest-weight space is equality of the complete multiplicities.
\end{proof}

\begin{corollary}\label{cor-iii-cor-nonic-tail-ten}
For the permanent of size eight padded by one independent linear
variable, and for every partition $\lambda_d=(9d-30,10,10,10)$,
\[
 q_{8,9}(\lambda_d)=a_{\lambda_d}(d,9).
\]
The common multiplicity is $13289$ for $d\geq20$, and $20$ is the first
stable degree.  In particular the stable weight at degree $20$ is
$(150,10,10,10)$.
\end{corollary}

\begin{proof}
The quaternary permanent-image theorem identifies the quaternary
restriction of this padded permanent closure with $X_8$.
Apply Theorem~\ref{thm-iii-thm-next-padding-tail}.
For completeness, the stable ambient dimension can be computed by the
six-term Weyl alternant of
\[
 \prod_{j=2}^{9}\ \prod_{a+b+c=j}
                  (1-x^ay^bz^c)^{-1}.
\]
At the six weights $(10,10,10),(10,11,9),(11,9,10),(11,11,8),
(12,9,9),(12,10,8)$, its coefficients are respectively
\[
 102394538,\quad98226600,\quad98226600,\quad89853078,
 \quad90872730,\quad86653857.
\]
Their signed sum, with signs $+,-,-,+,+,-$, is $13289$.
Replacing the upper limit nine by eight gives $12460$.
The finite-degree four-variable character calculation gives, for
$d=5,\ldots,20$, respectively,
\[
\begin{split}
&2,38,266,1040,2645,5001,7580,9856,\\
&11503,12510,13009,13209,13270,13285,13288,13289.
\end{split}
\]
Here is the complete coefficient rule for this calculation.  Expand
\[
 \prod_{1\leq a+b+c\leq9}(1-tx^ay^bz^c)^{-1}.
\]
For a weight $(9d-b-c-e,b,c,e)$, sum its coefficients of
$t^kx^by^cz^e$ for $0\leq k\leq d$, and then apply the twenty-four-term
Weyl alternant with $\rho=(3,2,1,0)$.  Each factor may be truncated at
the largest exponent queried.  This gives an exact integer recurrence
and specifies every input to the displayed computation.  The program
\emph{Small Padding Contractions and Characters}, available through
\url{\workbenchurl}, implements this recurrence and the three contractions.
Finally multiplication by $F_0$ is injective in the ambient polynomial
ring, whereas centering bounds every multiplicity on this ray by
$13289$.  Equality at degree $20$ therefore persists in all larger
degrees.
\end{proof}

This corollary computes full padded multiplicity on an explicit family. Theorem~\ref{thm-iii-thm-last-row-thirteen} also gives full determinant multiplicity on this family, so $K=q=a$ and it yields no separation. The general theorem concerns a freely varying degree-$m$
form; it applies to a padded permanent only when the requisite
quaternary permanent image is dense.

\section{An asymmetric family with full padded multiplicity}
\begin{theorem}[An asymmetric family with equal full multiplicities]\label{thm-iii-thm-asymmetric-padding}
Let $X\subset\operatorname{Sym}^9(\mathbb C^4)^*$ be the variety of
nonic forms with a linear factor.  For every $d\geq5$, put
\[
                   \lambda_d=(9d-28,17,7,4).
\]
Restriction to $X$ is injective on the entire $\lambda_d$
highest-weight space.  Thus its multiplicity in $\mathbb C[X]_d$ equals
the ambient plethysm multiplicity.  The same is true for the permanent
of size eight padded by one independent variable.
In degree eleven, this says
\[
              q_{8,9}(71,17,7,4)=a_{(71,17,7,4)}(11,9)=142248.
\]
The determinant multiplicity equals the same ambient multiplicity for
every $d\geq5$. In particular, both sides have multiplicity $142248$
at $(71,17,7,4)$, so this entire family is excluded as a source of
multiplicity obstructions.
\end{theorem}
\label{sec-iii-sec-asymmetric-padding}

The following direction admits a complete padded-side comparison without constructing its large highest-weight space.

We prove Theorem~\ref{thm-iii-thm-asymmetric-padding}.

This section proves the padded equality. The determinant equality
follows from the uniform exclusion in Theorem~\ref{thm-iii-thm-last-row-thirteen},
proved in Section~\ref{sec-iii-sec-last-row-thirteen}.

\begin{proof}
Write
\[
 F(x_0,v)=\sum_{j=0}^9\binom9j x_0^{9-j}F_j(v),\qquad
 C_j=\sum_{i=0}^{j}(-1)^{j-i}\binom ji F_i(F_1/F_0)^{j-i},
\]
where $v$ has three coordinates.  On $F_0\ne0$, these are the
coefficients obtained by the substitution $x_0\mapsto x_0-F_1/F_0$.
A highest-weight polynomial is invariant under these translations.
After setting $F_0=1$, it therefore gives a $\mathrm{GL}_3$
highest-weight polynomial $I(C_2,\ldots,C_9)$ of weight $(17,7,4)$.
It has weighted degree $28$, with $\deg C_j=j$.
This centering operation is injective in every fixed coefficient
degree: a centered monomial with $k$ factors is accompanied by the
uniquely determined power $F_0^{d-k}$ in the localized ring.

Choose $C_2,\ldots,C_8$ and a linear form $l$ freely.  Monic division
by $1+lt$ constructs a centered form with a linear factor and
\begin{equation}\label{eq-iii-eq-asymmetric-substitution}
 C_9=l^9+\sum_{j=2}^8(-1)^j\binom9j l^{9-j}C_j.
\end{equation}
In particular the final term is $9lC_8$.  We will show that a polynomial
$I$ of the stated weight cannot vanish identically under this substitution.

\paragraph{The sole possible obstruction to extracting a quadratic term.}
There is no generator of weight one.  Hence $I$ has no term cubic in
$C_9$, since such a term would have a coefficient of weight one.
Write
\[
                 I=I_0+A[C_9]+B[C_9,C_9],
\]
with $B$ symmetric in its two displayed arguments.  Its coefficients
have weight ten.  They are at most linear in $C_8$, and their
$C_8$-linear part is also linear in $C_2$.

Suppose that \eqref{eq-iii-eq-asymmetric-substitution} makes $I$ zero.
Extract terms of degree two in $C_8$ and degree ten in $l$.
Only the $C_8$-linear part of $B$ contributes: one displayed argument
must be $l^9$ and the other $9lC_8$.  The $C_8$-independent part of $B$
can have two $C_8$ factors only with $l$-degree two.  The term linear
in $C_9$ has $l$-degree at most nine, and $I_0$ has no $l$.

Put $E=\mathbb C^3$.  The extracted map, apart from a nonzero scalar,
is $\tau\otimes\operatorname{id}_{\operatorname{Sym}^2E}$ on the
$(17,7,4)$ isotypic component, where
\begin{equation}\label{eq-iii-eq-asymmetric-tau}
 \tau:\operatorname{Sym}^2(\operatorname{Sym}^9E)
            \otimes\operatorname{Sym}^8E
 \longrightarrow
       \operatorname{Sym}^{10}E
            \otimes\operatorname{Sym}^2(\operatorname{Sym}^8E)
\end{equation}
substitutes $(l^9,lC_8,C_8)$ and polarizes the two $C_8$ factors.
By Pieri's rule, only the following intermediate partitions can
contribute to $(17,7,4)$ after tensoring with $\operatorname{Sym}^2E$:
\[
 (15,7,4),\ (16,6,4),\ (16,7,3),\ (17,5,4),\ (17,6,3),\ (17,7,2).
\]
The next calculation proves that $\tau$ is injective on all their
complete isotypic components.  It follows that the $C_8$-linear part
of $B$ is zero.

\paragraph{A complete twelve-vector calculation.}
The decomposition
\[
 \operatorname{Sym}^2(\operatorname{Sym}^9E)
       =\bigoplus_{k=0,2,4,6,8}S_{(18-k,k)}E
\]
and Pieri's rule give the multiplicity of
$\nu=(\nu_1,\nu_2,\nu_3)$ in the source of \eqref{eq-iii-eq-asymmetric-tau}
by counting the even integers $k$ satisfying
\[
             \nu_1\geq18-k\geq\nu_2\geq k\geq\nu_3.
\]
Thus the complete multiplicities, not only lower bounds, are
\[
\begin{array}{c|c|c}
 \nu&k& r_\nu\\\hline
 (15,7,4)&4,6&2\\
 (16,6,4)&4,6&2\\
 (16,7,3)&4,6&2\\
 (17,5,4)&4&1\\
 (17,6,3)&4,6&2\\
 (17,7,2)&2,4,6&3
\end{array}
\]
We give $r_\nu$ vectors with independent images for each row.

For vector letters $a,b,c$, use the notation
$[abc]=\det(a,b,c)$ and $[ab]=a_0b_1-a_1b_0$.
Put $h=\nu_3$, $s=\nu_2$, and, for $0\leq j<r_\nu$, define
\[
\begin{split}
 M_{\nu,j}(a,b,c)
   &=[abc]^h[ac]^j[bc]^{s-h-j}
       a_0^{9-h-j}b_0^{9-s+j}c_0^{8-s},\\
 P_{\nu,j}(a,b,c)
   &=M_{\nu,j}(a,b,c)+M_{\nu,j}(b,a,c).
\end{split}
\]
Every exponent is nonnegative for the listed indices.  The three letter
degrees are $(9,9,8)$ and the flag weight is $\nu$.  Products of these
flag minors are killed by the raising operators.  Symmetry in $a,b$
therefore makes $P_{\nu,j}$ a highest vector in the source of
\eqref{eq-iii-eq-asymmetric-tau}.

Let $D_{b,l}$ differentiate the second vector argument in direction $l$.
The polarized image of $P_{\nu,j}$, multiplied by the harmless factor
nine, is
\[
 R_{\nu,j}(l,b,c)
      =D_{b,l}P_{\nu,j}(l,b,c)
             +D_{b,l}P_{\nu,j}(l,c,b),
\]
where in the second summand the derivative again acts on the second
argument, before its value is set to $c$.  This follows by differentiating
the pure tensor $b^9$, which gives $9lb^8$.

All entries needed below are obtained at
\[
             l=(1,0,0),\qquad b=(1,1,0),\qquad c=(t,1,1).
\]
For an explicit scalar formula set
\[
 r=s-h-j,\quad u=9-h-j,\quad v=9-s+j,\quad w=8-s.
\]
Then $R_{\nu,j}(t)$ is the coefficient of $z$ in
\begin{equation}\label{eq-iii-eq-asymmetric-scalar-formula}
\begin{split}
 &t^w\bigl((1+z-t)^r(1+z)^v
              +(-1)^h(1+z-t)^j(1+z)^u\bigr)\\
 &\quad+(-1)^h(t+z-1)^r(t+z)^v
                    +(t+z-1)^j(t+z)^u.
\end{split}
\end{equation}
The rows indexed by $j$ and columns $t=2,\ldots,r_\nu+1$ give the
following complete square matrices:
\[
\begin{array}{c|c|r}
\nu&\text{evaluation matrix}&\text{determinant}\\\hline
(15,7,4)&\begin{pmatrix}108&564\\72&516\end{pmatrix}&15120\\[5pt]
(16,6,4)&\begin{pmatrix}132&738\\72&468\end{pmatrix}&8640\\[5pt]
(16,7,3)&\begin{pmatrix}156&1056\\84&504\end{pmatrix}&-10080\\[5pt]
(17,5,4)&\begin{pmatrix}144\end{pmatrix}&144\\[5pt]
(17,6,3)&\begin{pmatrix}132&756\\72&486\end{pmatrix}&9720\\[5pt]
(17,7,2)&\begin{pmatrix}
492&6084&36800\\288&4956&33800\\228&4416&31320
\end{pmatrix}&159667200
\end{array}
\]
Every determinant is nonzero over $\mathbb Q$.  The independent images
therefore reach the full multiplicity bounds in all six rows.
Since $\tau$ is equivariant and representations in characteristic zero
are semisimple, this proves the required injectivity on every copy.
The two independent integer implementations, \emph{Asymmetric Padding
Contractions} and \emph{Asymmetric Padding Reconstruction}, are available
through \url{\workbenchurl}.  The first differentiates general vector brackets;
the second expands \eqref{eq-iii-eq-asymmetric-scalar-formula} by integer
coefficient convolution.  The proof and all numerical inputs are above.

\paragraph{Finishing the extraction.}
The coefficient $B$ is now independent of $C_8$.  Extracting the term
linear in $C_8$ and of degree ten in $l$ shows that $B$ vanishes under
the equivariant polarization
\[
 \sigma:\operatorname{Sym}^2(\operatorname{Sym}^9E)
              \longrightarrow\operatorname{Sym}^{10}E
                                   \otimes\operatorname{Sym}^8E,
 \qquad B\longmapsto B[l^9,lC_8].
\]
This map is injective on its whole source.  Each of the five summands
$S_{(18-k,k)}E$, $k=0,2,4,6,8$, occurs once in its target.  On the
two-coordinate highest symbol
\[
               (a_0b_1-a_1b_0)^k a_0^{9-k}b_0^{9-k},
\]
setting $a=l=(1,0)$ and differentiating $b$ along $l$ gives
$(9-k)b_1^k b_0^{8-k}$, which is nonzero.  Schur's lemma proves
injectivity on every summand.  The coefficient tensor in the other
freely varying jets is unaffected, so $B=0$.

Finally $I=I_0+A[C_9]$.  Its term of highest $l$-degree is $A[l^9]$.
Pure ninth powers span $\operatorname{Sym}^9E$, giving $A=0$ and
then $I_0=0$.  Centering was injective, so no original highest-weight
polynomial vanishes on $X$.

The dense quaternary image of the permanent of size eight identifies
its padded quaternary variety with $X$.  Restriction stability for Schur
functors then gives the asserted equality for the four-row multiplicities
of the padded permanent.  The ambient number $142248$ follows from the
twenty-four-term Weyl alternant at $(71,17,7,4)$ of the degree-eleven
part of
\[
       \prod_{a+b+c+e=9}(1-tx_0^ax_1^bx_2^cx_3^e)^{-1}.
\]
Equivalently, omit the factor for $x_0^9$, expand the other factors,
sum coefficients of $t^kx_1^bx_2^cx_3^e$ for $k\leq11$, and apply the
alternant with $\rho=(3,2,1,0)$.  For completeness, let $D_j(k,b,c,e)$ count monomials after the first
$j$ factors, excluding $x_0^9$, in lexicographic order of $(b,c,e)$.
For the factor with transverse exponent $\gamma_j$, use
\[
 D_j(k,\eta)=D_{j-1}(k,\eta)+D_j(k-1,\eta-\gamma_j),
 \qquad D_0(0,0)=1,
\]
with negative arguments zero. Sum $D_j(k,b,c,e)$ over $0\leq k\leq11$;
the omitted factor fills the remaining coefficient degree. The
alternant needs the following twenty-four coefficients. The sign column
is the sign with which each enters the sum.
\begin{center}
\small
\begin{tabular}{crr@{\qquad}crr}
\toprule
Weight & Sign & Coefficient & Weight & Sign & Coefficient\\
\midrule
$(71,17,7,4)$ & $+$ & $31683160$ & $(73,16,6,4)$ & $+$ & $11228895$\\
$(71,17,8,3)$ & $-$ & $21766222$ & $(73,16,8,2)$ & $-$ & $4813889$\\
$(71,18,6,4)$ & $-$ & $21499490$ & $(73,17,5,4)$ & $-$ & $7247103$\\
$(71,18,8,2)$ & $+$ & $9095112$ & $(73,17,8,1)$ & $+$ & $1593342$\\
$(71,19,6,3)$ & $+$ & $10564335$ & $(73,19,5,2)$ & $+$ & $1559977$\\
$(71,19,7,2)$ & $-$ & $6507785$ & $(73,19,6,1)$ & $-$ & $801191$\\
$(72,16,7,4)$ & $-$ & $22594078$ & $(74,16,6,3)$ & $-$ & $4173769$\\
$(72,16,8,3)$ & $+$ & $15567042$ & $(74,16,7,2)$ & $+$ & $2600200$\\
$(72,18,5,4)$ & $+$ & $9891012$ & $(74,17,5,3)$ & $+$ & $2717200$\\
$(72,18,8,1)$ & $-$ & $2150118$ & $(74,17,7,1)$ & $-$ & $872967$\\
$(72,19,5,3)$ & $-$ & $4912708$ & $(74,18,5,2)$ & $-$ & $1179102$\\
$(72,19,7,1)$ & $+$ & $1551995$ & $(74,18,6,1)$ & $+$ & $608400$\\
\bottomrule
\end{tabular}
\end{center}
Their signed sum is $142248$; all entries follow from the recurrence,
whose factor exponents satisfy $1\leq|\gamma_j|\leq9$.
Theorem~\ref{thm-iii-thm-last-row-thirteen} proves that the determinant
restriction is also injective in this family. Thus both complete
multiplicity spaces equal the ambient space, as asserted.
\end{proof}

\section{Full padded multiplicity at equal tail thirteen}
\label{sec-iii-sec-tail13-injectivity}

The linear-factor restriction preserves every copy at this equal tail.
The proof works on the entire centered class, so it applies uniformly in
coefficient degree. Together with Theorem~\ref{thm-iii-thm-last-row-thirteen}, it gives equality
of both full multiplicities at $(78,13,13,13)$ and throughout this family.

\subsection{Centered forms and the complete source}

Put $E=\mathbb C^3$, $V_j=\Sym^jE$, and
\[
 \mathcal A=\Sym\!\left(\bigoplus_{j=2}^{9}V_j\right),\qquad
 \mathcal U=\Sym\!\left(\bigoplus_{j=2}^{7}V_j\right).
\]
Generators in $V_j$ have weight $j$. Let $\mathcal A_{13}$ denote the
$\det^{13}$ isotypic space; its weighted degree is $39$.
Define the $\GL(E)$-equivariant algebra map $\Phi$ by fixing $C_2,\ldots,C_8$
and substituting
\begin{equation}\label{eq-iii-eq-tail13-sub}
 C_9=l^9+\sum_{j=2}^{8}(-1)^j\binom9j l^{9-j}C_j.
\end{equation}

\begin{theorem}\label{thm-iii-thm-tail13-injectivity}
The restriction of $\Phi$ to the entire $884\,960$-dimensional space
$\mathcal A_{13}$ is injective. In fact, its composition with truncation to
$l$-degree at most $3$ is injective.
Consequently, for every integer $d\geq6$ and
$\lambda_d=(9d-39,13,13,13)$, the independently padded permanent satisfies
\[
 q_{8,9}(\lambda_d)=a_{\lambda_d}(d,9).
\]
In particular,
$q_{8,9}(78,13,13,13)=a_{(78,13,13,13)}(13,9)=472378$.
\end{theorem}

The proof uses the coefficients through cubic order in the new linear form.
The linear coefficient leaves eight possible directions. Three small
second-order maps eliminate them, and the third coefficient eliminates
the remaining cubic part. The complete monomial algorithm and the tables
below specify every finite calculation.

For $\alpha=(a,b,c)$, $|\alpha|=j$, use the monomial basis
$C_{j,\alpha}=e_1^ae_2^be_3^c$ of $V_j$. Equivalently, the generic
tensor has divided-coefficient expression
$\sum_{|\alpha|=j}\binom j\alpha C_{j,\alpha}x^\alpha$.
In these integral bases, \eqref{eq-iii-eq-tail13-sub} reads
\begin{equation}\label{eq-iii-eq-tail13-integer-sub}
 \Phi(C_{9,\alpha})=l^\alpha+
 \sum_{j=2}^{8}(-1)^j
 \sum_{\substack{\beta\leq\alpha\\|\beta|=j}}
 \binom\alpha\beta C_{j,\beta}l^{\alpha-\beta}.
\end{equation}
Thus its $l$-linear term is
$C_{9,\alpha}\mapsto\sum_i\alpha_i C_{8,\alpha-e_i}l_i$.
Its $l$-quadratic term is
$-\sum_{|\gamma|=2,\gamma\leq\alpha}\binom\alpha\gamma
C_{7,\alpha-\gamma}l^\gamma$.

For a symmetric polynomial character $h$, Weyl's denominator gives
\begin{equation}\label{eq-iii-eq-tail13-weyl}
 \mult_{(13,13,13)}h
 =h_{13,13,13}-2h_{14,13,12}-h_{15,13,11}
   +h_{14,14,11}+h_{15,12,12}.
\end{equation}
The full source character is
\[
 \prod_{j=2}^{9}\prod_{a+b+c=j}(1-tx^ay^bz^c)^{-1}.
\]
Coefficient extraction from this product, keeping all coordinate weights
through $15$, gives the following ordinary-degree distribution:
\begin{center}\small
\begin{tabular}{c|rrrrrrr}
degree&5&6&7&8&9&10&11\\\hline
dimension&23&2132&24208&99229&202468&240926&182268\\
\end{tabular}
\smallskip

\begin{tabular}{c|rrrrrr}
degree&12&13&14&15&16&17\\\hline
dimension&92218&32150&7853&1332&146&7
\end{tabular}
\end{center}
All other possible ordinary degrees $0,\ldots,19$ contribute zero.
The sum is $884\,960$. The sum through ordinary degree $13$ is $875\,622$;
these are counts in the centered polynomial algebra. Its ordinary degree
is different from coefficient degree before centering, so these counts
do not replace the homogeneous degree-thirteen multiplicity $472\,378$.

\subsection{The leading maps and their complete scope}

Write $p=\deg(C_8)$ and $q=\deg(C_9)$. The lowest $l$-degree term of
\eqref{eq-iii-eq-tail13-sub} on this block is induced by
\begin{equation}\label{eq-iii-eq-tail13-mu}
 \mu_{p,q}:\Sym^p(V_8)\otimes\Sym^q(V_9)
 \longrightarrow \Sym^{p+q}(V_8)\otimes\Sym^q(E),
 \qquad C_9\longmapsto 9lC_8,
\end{equation}
tensored with the relevant graded part of $\mathcal U$. The factor $9$ is already
encoded by the integral polarization coefficients in \eqref{eq-iii-eq-tail13-integer-sub}.
The $q=0$ source has dimension $743\,076$ and is recovered at $l=0$.
For $q\geq1$, the following is the complete list of source blocks:

\begin{center}\small
\begin{tabular}{rr|rr}
\toprule
$p$&$q$&source $\det^{13}$ dimension&leading target dimension\\\midrule
0&1&104796&347980\\
1&1&27229&41968\\
2&1&1909&1909\\
3&1&27&19\\
0&2&6807&44612\\
1&2&967&1845\\
2&2&15&15\\
0&3&132&1447\\
1&3&2&9\\
0&4&0&4\\\bottomrule
\end{tabular}
\end{center}
The source column sums to $141\,884$, which together with the $q=0$ block
accounts for all $884\,960$ dimensions. Powers $q\geq5$ have weight at
least $45$ and cannot occur. The $q=4$ block is zero by the exact character
calculation; no untested source directions are omitted.

Only a constituent $S_\lambda E$ of the high-jet source with
$\lambda\subseteq(13,13,13)$ can contribute. Its unique complementary
polynomial representation is
\[
 S_{\lambda^c}E,\qquad
 \lambda^c=(13-\lambda_3,13-\lambda_2,13-\lambda_1).
\]
It is necessary to test it only when $S_{\lambda^c}E$ occurs in the
appropriate weighted part of $\mathcal U$. This criterion produces exactly the
51 rows in Table~\ref{tab-iii-tab-tail13-leading}, in addition to the following elementary
unrestricted blocks.

\begin{lemma}\label{lem-iii-lem-tail13-elementary}
The maps $\mu_{0,1}$, $\mu_{1,1}$, and $\mu_{0,2}$ are injective.
\end{lemma}
\begin{proof}
The first is the nonzero polarization embedding
$V_9\hookrightarrow {V}_8\otimes E$.
For the second, more generally consider
$V_n\otimes {V}_{n+1}\to\Sym^2(V_n)\otimes E$.
By the Pieri rule the source is multiplicity free, with constituents
$S_{(2n+1-k,k)}E$, $0\leq k\leq n$. Put
$A_i=x^{n-i}y^i$ and $B_i=x^{n+1-i}y^i$. A highest-weight vector is
\[
 v_k=\sum_{i=0}^k(-1)^i\binom ki A_iB_{k-i}.
\]
Under $B_j\mapsto(n+1-j)A_jl_x+jA_{j-1}l_y$, the coefficient of
$A_0A_kl_x$ for $k>0$ is
$(n+1-k)+(-1)^k(n+1)$, which is nonzero: it is $2n+2-k$ for even $k$
and $-k$ for odd $k$. For $k=0$ the image is
$(n+1)A_0^2l_x$. The map is nonzero on every source constituent.

Finally, $\Sym^2(V_9)$ contains only two-row constituents. On a
two-dimensional space every binary nonic has a linear factor over
$\mathbb C$, so the pullback along $(l,A)\mapsto lA$ is injective on
polynomial functions of every degree. A nonzero kernel constituent in
dimension three would have at most two rows and would restrict nontrivially
to dimension two, a contradiction.
\end{proof}

\subsection{What the modular certificates prove}

All computations use the prime $\mathfrak p=1\,000\,003$. Its primality is checked
by trial division through its square root. For a dominant weight $\lambda$,
enumerate the entire monomial weight space of the stated source module.
The two raising operators act integrally by
\[
 E_{12}C_{j,(a,b,c)}=bC_{j,(a+1,b-1,c)},\qquad
 E_{23}C_{j,(a,b,c)}=cC_{j,(a,b+1,c-1)},
\]
extended by the Leibniz rule. Let $H_\lambda$ be their vertically stacked
matrix. Its characteristic-zero kernel dimension is the exact character
multiplicity $s_\lambda$.

\begin{lemma}\label{lem-iii-lem-tail13-localization}
If $\rank_{\mathbb F_{\mathfrak p}}H_\lambda=n-s_\lambda$, where $n$ is the complete source
weight-space dimension, then reduction identifies
\[
 \ker(H_\lambda:\mathbb Z_{(\mathfrak p)}^n\to\mathbb Z_{(\mathfrak p)}^r)\otimes\mathbb F_{\mathfrak p}
 \simeq\ker(H_\lambda\bmod\mathfrak p).
\]
Consequently every chosen modular highest-weight basis lifts to a basis
over $\mathbb Z_{(\mathfrak p)}$, and a nonzero minor of a restriction matrix on that
basis proves the corresponding characteristic-zero lower rank bound.
\end{lemma}
\begin{proof}
Choose a unit minor of size $n-s_\lambda$ in $H_\lambda$. Row and column
operations over $\mathbb Z_{(\mathfrak p)}$ isolate an identity block of this size.
Since the characteristic-zero rank is also $n-s_\lambda$, the remaining
Schur-complement block is zero. The kernel is therefore a free direct
summand of rank $s_\lambda$, and its reduction is exactly the modular
kernel. Any change of basis modulo $\mathfrak p$ lifts to an invertible matrix over
$\mathbb Z_{(\mathfrak p)}$. Nonzero determinant residues lift to units, hence to
nonzero characteristic-zero minors.
\end{proof}

For every row of Table~\ref{tab-iii-tab-tail13-leading}, the raising-matrix rank is
$n-s$. Form its monomial matrix by the displayed raising formulas and
use the exact elimination order below. The complete source cardinality
agrees with the character weight coefficient. The resulting nullspace
basis satisfies every raising equation and is normalized to the identity
on its free source coordinates. Applying the restriction map to this basis
and selecting its pivots gives the listed nonzero minor.

Every listed restriction rank reaches $\min(s,t)$, where $t$ is the exact
characteristic-zero target multiplicity. Thus the modular minor lower
bound and the character upper bound coincide. In particular, the only
nonzero leading kernel relevant to $\det^{13}$ lies in $(p,q)=(3,1)$:
\begin{center}
\begin{tabular}{c|rrrr}
\toprule
$\lambda$&source&target&kernel multiplicity&lower complement multiplicity\\\midrule
$(13,13,7)$&3&2&1&4\\
$(13,12,8)$&6&5&1&1\\
$(13,11,9)$&3&2&1&3\\\bottomrule
\end{tabular}
\end{center}
Its total dimension is $4+1+3=8$. This is a kernel of the leading map,
not a universal relation for \eqref{eq-iii-eq-tail13-sub}.

\subsection{The second-order obstruction kills all eight directions}

Write a potential relation as $F=\sum_{q=0}^4F_q$, homogeneous in $C_9$.
The constant term in $l$ gives $F_0=0$. The linear term and the complete
leading calculations imply
\[
 F_1\in\ker(\mu_{3,1})\otimes\mathcal U_6.
\]
All other $C_8$ degrees of $F_1$ vanish. Here
\begin{align*}
 \mathcal U_6&=V_6\oplus(V_4\otimes {V}_2)\oplus\Sym^2(V_3)
                         \oplus\Sym^3(V_2)\\
     &\simeq4S_{(6)}E\oplus S_{(5,1)}E
                    \oplus3S_{(4,2)}E\oplus S_{(2,2,2)}E.
\end{align*}

The $l$-quadratic term of $F_1$ has jet profile $C_8^3C_7\mathcal U_6$.
The leading terms of the $q=2$ source blocks have $C_8$ degrees $2,3,4$,
respectively, and their leading maps are injective. It follows by
separating these degrees and then the lower-jet multidegrees that any
quadratic correction must lie in
\[
 F_2\in {V}_7\otimes {V}_8\otimes\Sym^2(V_9)\otimes\mathcal U_6.
\]
The variable $C_7$ is independent of all variables in $\mathcal U_6$, so this is
an honest tensor product, with no unidentified multiplication quotient.

Put
\[
 M=\Sym^3(V_8)\otimes {V}_9,\qquad
 N=V_7\otimes {V}_8\otimes\Sym^2(V_9).
\]
Let $u$ be the $l$-linear map on $M$, let $v$ be its $l$-quadratic map,
and let $w$ be the leading $l$-quadratic map on $N$. The relevant finite
linear map is
\begin{equation}\label{eq-iii-eq-tail13-psi}
 \Psi:M\oplus N\longrightarrow
  [\Sym^4(V_8)\otimes E]\oplus
  [V_7\otimes\Sym^3(V_8)\otimes\Sym^2(E)],
 \qquad (a,b)\longmapsto(u(a),v(a)+w(b)).
\end{equation}
The only relevant highest weights are $(13,13,7)$, $(13,12,8)$,
$(13,11,9)$. For completeness, the complementary $S_{(2,2,2)}E$ would
require $(11,11,11)$, whose multiplicity is zero in both $M$ and $N$.

The following three full-column minors prove injectivity. Their displayed
residues follow by modular elimination; integer determinants of the selected
square matrices give the same residues.
\begin{center}\small
\begin{tabular}{c|rr|rr|r|r}
\toprule
$\lambda$&$\dim M_\lambda$&$\dim N_\lambda$&$\mult_M$&$\mult_N$&rank&minor residue\\\midrule
$(13,13,7)$&5024&14188&3&9&12&328562\\
$(13,12,8)$&5852&16512&6&16&22&121503\\
$(13,11,9)$&6393&18059&3&12&15&322925\\
\bottomrule
\end{tabular}
\end{center}
Here $M_\lambda,N_\lambda$ denote full torus weight spaces; the two
multiplicity columns are the highest-weight dimensions. The respective
minor sizes are $12$, $22$, and $15$. By Lemma~\ref{lem-iii-lem-tail13-localization},
$\Psi$ is injective on each relevant highest-weight space in characteristic
zero. Tensoring with $\mathcal U_6$ gives $F_1=F_2=0$.

Now inspect $l$-degree three. Only the leading term of $F_3$ remains.
Both possible $q=3$ leading blocks are injective by the complete finite
rank calculations; therefore $F_3=0$. The $q=4$ source is zero. This proves
Theorem~\ref{thm-iii-thm-tail13-injectivity}, including the assertion about truncation through
$l$-degree three.

For the homogeneous consequence, restrict a degree-$d$ highest-weight
polynomial of weight $(9d-39,13,13,13)$ to the centered monic chart.
The centering construction used in Theorem~\ref{thm-iii-thm-asymmetric-padding}
is injective and gives a polynomial of $\mathrm{GL}_3$ character
$\det^{13}$. If the original polynomial vanishes on nonics with a linear
factor, its centered restriction lies in $\ker\Phi$, hence is zero.
It follows that restriction to that cone is injective on the complete
highest-weight space. Quaternary permanent dominance in degree eight
identifies this cone with the four-variable restriction of the permanent
of size eight padded by one independent variable. This proves the
multiplicity equality. Only injective centering is used; arbitrary
centered polynomials need not homogenize regularly in a prescribed degree.

\subsection{A complete finite reconstruction}

The basis of $V_j$ is ordered by increasing $a$, then increasing $b$,
with $c=j-a-b$. A basis of $\Sym^d(V_j)$ consists of nondecreasing
tuples of these basis indices, initially in the order produced by
combinations with replacement. These tuples are then grouped by weight:
the weight groups retain their first-appearance order, and the tuples
within each group retain their initial order. This grouping is part of
the ordering convention; the final source basis is not globally
lexicographic. Tensor factors are ordered by increasing jet order. For
each nonfinal factor, iterate its weight groups in first-appearance order
and then its tuples in within-group order, recursively subtracting its
weight from the required total. For the final factor, take the tuples in
the required remaining weight group, in their within-group order. In the
two-factor leading calculation this says: iterate the $V_8$ weight
groups, then their tuples, and finally the matching $V_9$ tuples.
All source tuples of the specified total weight are thereby enumerated;
their counts agree with independent exact character coefficients.

Raising rows are keyed by the raising operator ($E_{12}$ before $E_{23}$)
and its output monomial. Rows are sorted first by support size and then
lexicographically by their source-column support, with stable ordering
for ties. Before sorting, the rows occur in order of first appearance when
the source basis is traversed, then the two operators, then the increasing
jet orders, then the distinct source indices in increasing order. Sparse elimination records the selected original row indices,
pivot columns in their selection order, and the product of the unnormalized
pivots. With the recorded row and column orders that product is the
determinant residue of the selected square minor. The nullspace basis is
normalized to the identity on the increasing list of free source columns.

Restriction rows are coefficient rows of the indicated output monomial,
with the $l$-exponent included in the key. Their order is determined as
follows. Traverse the source monomial list, omitting a monomial only when
its row in the entire highest-weight basis is zero. For a leading map,
traverse its $C_9$ indices in tuple order and replace each by the three
possible linear terms in increasing coordinate-index order. Accumulate
equal output keys and keep the keys in order of first appearance.
For the quadratic term of one $C_9$ factor, enumerate the degree-seven
multi-indices in the same increasing-coordinate order used for the
source basis and apply \eqref{eq-iii-eq-tail13-integer-sub}. For two $C_9$
factors use their linear terms in the order just specified.
For \eqref{eq-iii-eq-tail13-psi}, first create the $l$-linear rows from $M$,
then the $l$-quadratic rows from $M$, and finally append any new quadratic
row keys from $N$; the $M$ highest-weight columns precede the $N$ columns.

To select a square minor, process these rows in order. Reduce a row by
its first nonzero column using the existing normalized pivot row whenever
one exists. At the first new pivot, keep the original row and that column,
normalize the pivot, and proceed to the next row. The selected rows and
columns, in their selection orders, define the minor. The product of the
unnormalized pivots is its determinant residue. Applying exactly these
rules to the raising matrices and the restriction matrices gives all
ranks and residues in the tables. Thus the finite inputs are the displayed
profiles, weights, substitution formulas, and ordering rules.

The Equal-Tail Thirteen Restriction Certificate, available through
\href{\workbenchurl}{the workbench}, implements these definitions.
A separate reconstruction uses dictionary elimination for the raising
matrices, direct one- and two-index polarization formulas for the selected
restriction rows, and exact integer determinants. It verifies all
fifty-four systems, including complete source counts and every raising
identity.

\subsection{Ranks of all leading coefficient maps}

In the table, $n$ is the complete source torus weight-space dimension;
$s,t$ are the exact characteristic-zero source and target highest-weight
multiplicities; $r$ is the proved restriction rank; and $\Delta$ is a
nonzero selected minor residue modulo $1\,000\,003$. Each raising-matrix
rank is $n-s$. Elementary unrestricted blocks are proved in
Lemma~\ref{lem-iii-lem-tail13-elementary}; all other relevant source constituents appear
below, with no sampling or random evaluation.

\small
\begin{longtable}{rrcrrrrr}
\caption{All 51 leading coefficient maps.}\label{tab-iii-tab-tail13-leading}\\
\toprule
$p$&$q$&$\lambda$&$n$&$s$&$t$&$r$&$\Delta$\\\midrule
\endfirsthead
\toprule
$p$&$q$&$\lambda$&$n$&$s$&$t$&$r$&$\Delta$\\\midrule
\endhead
\midrule\multicolumn{8}{r}{Continued on next page}\\
\endfoot
\bottomrule
\endlastfoot
2&1&$(13,12,0)$&35&1&1&1&5\\
2&1&$(13,11,1)$&91&1&1&1&1000001\\
2&1&$(13,10,2)$&164&2&2&2&1000002\\
2&1&$(13,9,3)$&236&2&2&2&750001\\
2&1&$(13,8,4)$&301&3&3&3&28571\\
2&1&$(13,7,5)$&340&1&1&1&250001\\
2&1&$(13,6,6)$&356&1&1&1&500000\\
2&1&$(12,12,1)$&93&1&1&1&666669\\
2&1&$(12,11,2)$&170&1&1&1&1000001\\
2&1&$(12,10,3)$&252&2&2&2&700001\\
2&1&$(12,9,4)$&331&2&2&2&333334\\
2&1&$(12,8,5)$&391&2&2&2&400001\\
2&1&$(12,7,6)$&423&1&1&1&200001\\
2&1&$(11,10,4)$&346&1&1&1&99999\\
2&1&$(11,9,5)$&421&1&1&1&500002\\
2&1&$(11,8,6)$&476&2&2&2&645716\\
2&1&$(10,10,5)$&433&1&1&1&500001\\
2&1&$(10,9,6)$&504&1&1&1&500002\\
2&1&$(10,8,7)$&544&1&1&1&600002\\
2&1&$(9,8,8)$&585&1&1&1&371430\\
3&1&$(13,13,7)$&5024&3&2&2&535716\\
3&1&$(13,12,8)$&5852&6&5&5&579261\\
3&1&$(13,11,9)$&6393&3&2&2&340001\\
1&2&$(13,12,1)$&99&1&2&1&699988\\
1&2&$(13,11,2)$&180&1&2&1&24\\
1&2&$(13,10,3)$&266&2&4&2&999598\\
1&2&$(13,9,4)$&347&2&4&2&1920\\
1&2&$(13,8,5)$&407&2&4&2&1755\\
1&2&$(13,7,6)$&439&1&2&1&999973\\
1&2&$(12,12,2)$&184&1&2&1&999996\\
1&2&$(12,11,3)$&276&1&2&1&999991\\
1&2&$(12,10,4)$&371&2&4&2&310\\
1&2&$(12,9,5)$&449&2&3&2&997603\\
1&2&$(12,8,6)$&504&2&4&2&999967\\
1&2&$(11,10,5)$&470&1&2&1&5\\
1&2&$(11,9,6)$&544&1&2&1&20\\
1&2&$(11,8,7)$&584&1&2&1&999996\\
1&2&$(10,10,6)$&560&1&2&1&400002\\
1&2&$(10,9,7)$&620&1&1&1&140\\
1&2&$(10,8,8)$&645&1&2&1&914289\\
2&2&$(13,13,8)$&9713&3&3&3&997303\\
2&2&$(13,12,9)$&10862&6&6&6&712800\\
2&2&$(13,11,10)$&11480&3&3&3&998287\\
0&3&$(13,10,4)$&136&1&7&1&900000\\
0&3&$(13,8,6)$&182&1&6&1&242858\\
0&3&$(12,12,3)$&104&1&3&1&400001\\
0&3&$(12,10,5)$&174&1&5&1&360001\\
0&3&$(12,9,6)$&201&1&5&1&670002\\
0&3&$(11,8,8)$&240&1&3&1&280358\\
0&3&$(10,10,7)$&238&1&2&1&933336\\
1&3&$(13,13,9)$&8307&1&4&1&999995\\
\end{longtable}
\normalsize

\subsection{A finite test for a bounded set of tails}

The distinction between a centered polynomial and its homogeneous
realization admits a uniform bound when all three tail parts are bounded.

\begin{lemma}\label{lem-iii-lem-bounded-tail-finite-test}
Let $b\geq0$. Full determinant multiplicity for every degree and every
four-row partition with second part at most $b$ is equivalent to full
multiplicity at the finite set of weights
\[
 (8|\mu|,\mu_1,\mu_2,\mu_3),\qquad
 0\leq\mu_3\leq\mu_2\leq\mu_1\leq b,
\]
in coefficient degree $d=|\mu|$. In particular, a failure for second
part at most fourteen has a failure in coefficient degree at most $42$.
\end{lemma}
\begin{proof}
Write a nonic as
$f(x_0,x)=\sum_{j=0}^9\binom9j a_j(x)x_0^{9-j}$.
On $a_0\ne0$, put $m=a_1/a_0$ and
\[
 c_j=\sum_{k=0}^j\binom jk(-m)^{j-k}\frac{a_k}{a_0}.
\]
Then $c_0=1,c_1=0$, and the inverse triangular formula is
$a_j/a_0=\sum_{k=0}^j\binom jk m^{j-k}c_k$.
The localized algebra is therefore polynomial in the three coordinates
of $m$ and the centered coefficients, with $a_0$ invertible. Translations
of $x_0$ translate $m$ and fix the centered coefficients.

A weighted-degree-$w$ centered polynomial has pole order at most $w$
along $a_0=0$, because each $c_j$ has pole order at most $j$.
For a centered highest-weight polynomial $F$ of tail $\mu$ and
$w=|\mu|$, the expression $a_0^wF(c)$ is thus a regular homogeneous
polynomial of coefficient degree $w$. It is fixed by the parabolic
unipotent radical, is highest for the remaining $\mathrm{GL}_3$ action,
and has weight $(8w,\mu)$ for $\mathrm{GL}_4$.
Conversely, dividing an ordinary degree-$d$ highest-weight polynomial
of tail $\mu$ by $a_0^d$ on this chart gives a centered highest-weight
polynomial of weight $\mu$.

The determinant image is irreducible, and $a_0$ is nonzero on a dense
open subset. Thus vanishing on its centered chart is equivalent to
vanishing of the cleared polynomial on the entire image closure.
Any failure in a tail $\mu$ therefore gives one in degree $|\mu|$;
the converse is immediate. Finally $|\mu|\leq3b$.
\end{proof}

\begin{proposition}[A common degree for the rectangle of side fifteen]
\label{prop-iii-prop-rectangle-fifteen-degree29}
For each partition $\mu=(\mu_1,\mu_2,\mu_3)$ with
$15\ge\mu_1\ge\mu_2\ge\mu_3\ge0$, let $H_\mu$ be the highest-weight
multiplicity space of type $\mu$ in
$\operatorname{Sym}(\bigoplus_{j=2}^9\operatorname{Sym}^j\mathbb C^3)$.
The degree-$29$ highest-weight space of weight
$(261-|\mu|,\mu)$ maps isomorphically onto $H_\mu$ by centering.
Consequently full determinant multiplicity in every degree for all
$\lambda_2\le15$ is equivalent to full multiplicity at these $816$
degree-$29$ weights. For degree $28$, the centered image is full for
all these tails except $(15,14,14)$, where its codimension is one.
This exception concerns the ambient centered image and asserts no
failure of determinant restriction.
\end{proposition}

\begin{proof}
The centering construction in Lemma~\ref{lem-iii-lem-bounded-tail-finite-test}
identifies the degree-$d$ highest space with a subspace $H_{d,\mu}$
of $H_\mu$. Multiplication by the leading coefficient gives
$H_{d,\mu}\subseteq H_{d+1,\mu}$. The pole-order argument in that lemma
also shows that their union is $H_\mu$. It therefore suffices to
compare the ambient and centered characters.

Here are the complete coefficient formulas and finite limits for that
comparison. For $\alpha=(\alpha_1,\alpha_2,\alpha_3)\in\mathbb N^3$,
write $z^\alpha=z_1^{\alpha_1}z_2^{\alpha_2}z_3^{\alpha_3}$, and set
\[
 C(z)=\prod_{2\le|\alpha|\le9}(1-z^\alpha)^{-1},\qquad
 A(q,z)=\prod_{0\le|\alpha|\le9}(1-qz^\alpha)^{-1}.
\]
With $\rho_3=(2,1,0)$ and $\rho_4=(3,2,1,0)$, Weyl alternation gives
\begin{align*}
 h_\mu&=\sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)
 [z^{\mu+\rho_3-\sigma\rho_3}]C(z),\\
 a_{d,\mu}&=\sum_{\sigma\in S_4}\operatorname{sgn}(\sigma)
 [q^d z^{\mu+(\rho_4-\sigma\rho_4)_{2,3,4}}]A(q,z).
\end{align*}
An exponent with a negative coordinate contributes zero. The first
coordinate of the four-variable weight is determined by total degree
$9d$, so it is correctly omitted in the second coefficient extraction.
For $d\ge7$ all the weights under consideration are dominant.

Both products can be evaluated by the following integer recurrence.
Start with coefficient one at the zero exponent and zero elsewhere.
Process each allowed $\alpha$ once, in increasing lexicographic order.
For $C$, update $c_\beta\leftarrow c_\beta+c_{\beta-\alpha}$ in ascending
coordinate order. For $A$, update
$a_{r,\beta}\leftarrow a_{r,\beta}+a_{r-1,\beta-\alpha}$, first in
ascending $r$ and then in ascending coordinate order. Invalid indices
are zero. These updates multiply by the corresponding geometric
series, including the generator $\alpha=0$ in $A$. Keep exactly the box
\[
 0\le\beta_1\le17,\quad0\le\beta_2\le16,\quad0\le\beta_3\le15,
 \qquad 0\le r\le29.
\]
No discarded exponent can contribute to a later coefficient in the box,
because all generator exponents are nonnegative. Every Weyl-shifted
weight in the displayed formulas lies in this box.

Enumerate $\mu_1=0,\ldots,15$, then
$\mu_2=0,\ldots,\mu_1$, then $\mu_3=0,\ldots,\mu_2$.
For these $\binom{18}{3}=816$ tails the recurrence gives
\[
 \begin{array}{c|r}
 \#\{\mu:h_\mu>0\}&798\\
 \sum_\mu h_\mu&734417021\\
 \#\{\mu:a_{28,\mu}\ne h_\mu\}&1\\
 \#\{\mu:a_{29,\mu}\ne h_\mu\}&0.
 \end{array}
\]
The sole exception at degree $28$ is recorded in full by
\[
 \begin{array}{c|rrrr}
 \mu&h_\mu&a_{27,\mu}&a_{28,\mu}&a_{29,\mu}\\\hline
 (15,14,14)&16851685&16851681&16851684&16851685.
 \end{array}
\]
The largest intermediate coefficients are $1837452489675$ for $C$ and
$24552472553493$ for $A$. Thus the recurrence and all $24$-term
alternants are exact within signed $64$-bit integer range; checking
addition before each update gives an additional overflow guard.
The sums above count highest multiplicity spaces, rather than full
irreducible representation dimensions.

It follows that $H_{29,\mu}=H_\mu$ for every tail in the rectangle.
Every other original highest space injects into the same $H_\mu$,
and vanishing on the determinant is equivalent to vanishing on its
dense centered chart. Injectivity in degree $29$ therefore implies
injectivity in every degree. The reverse implication is immediate.
The degree-$28$ codimension is the difference $h_\mu-a_{28,\mu}$.
\end{proof}
\section{Complete padded restriction at equal tail fifteen}
\label{sec-iii-sec-tail-fifteen-small-leading}

Let $X=\{LQ:L\in(\mathbb C^4)^*,\ Q\in\operatorname{Sym}^8(\mathbb C^4)^*\}$.
The quaternary permanent projection is dominant for size eight, so the
coordinate multiplicities of $X$ are $q_{8,9}(\lambda)$.
The next theorem proves injectivity of the whole highest-weight
restriction map at this tail.

\begin{theorem}\label{thm-iii-thm-tail-fifteen-bound}
For every integer $d\ge7$, put $\lambda_d=(9d-45,15,15,15)$.
Restriction to $X$ satisfies
\[
 \dim\ker\bigl(\operatorname{HW}_{\lambda_d}
 (\operatorname{Sym}^d\operatorname{Sym}^9\mathbb C^4)
 \longrightarrow\mathbb C[X]_d\bigr)=0.
\]
Consequently
\[
 q_{8,9}(\lambda_d)=a_{\lambda_d}(d,9).
\]
At degree thirteen,
\[
 a_{(72,15,15,15)}(13,9)=4314980,
 \qquad q_{8,9}(72,15,15,15)=4314980.
\]
The ambient multiplicities stabilize at $14397982$ from $d=28$ onward.
The complete centered restriction is injective on this entire
$14397982$-dimensional space.
\end{theorem}

\subsection{The complete centered class}

Write $E=\mathbb C^3$, $V_j=\operatorname{Sym}^jE$, and
$\mathcal A=\operatorname{Sym}(V_2\oplus\cdots\oplus V_9)$.
For clarity, start with literal coefficient forms
$f(x_0,x)=\sum_{j=0}^9x_0^{9-j}a_j(x)$, where $a_0$ is scalar.
On $a_0\ne0$, put $c=a_1/(9a_0)$ and define the centered form
\[
 F(x_0,x)=a_0^{-1}f(x_0-c,x)
 =x_0^9+\sum_{j=2}^9\binom9j x_0^{9-j}C_j(x).
\]
Thus $C_0=1$, $C_1=0$, and explicitly
\[
 C_j=\frac1{a_0\binom9j}
 \sum_{k=0}^j\binom{9-k}{j-k}(-c)^{j-k}a_k.
\]
Within each ternary coefficient form use tensor coordinates
$C_j(x)=\sum_{|\alpha|=j}\binom j\alpha c_{j,\alpha}x^\alpha$.
The equation $F(-\ell,x)=0$ is equivalent to the substitution
\begin{align*}
 \Phi(C_9)={}&\ell^9+36\ell^7C_2-84\ell^6C_3
 +126\ell^5C_4-126\ell^4C_5\\
 &+84\ell^3C_6-36\ell^2C_7+9\ell C_8,
\end{align*}
which fixes $C_2,\ldots,C_8$.  Centering injects every original homogeneous
highest-weight space of weight $\lambda_d$ into the multiplicity space
$H=\operatorname{Hom}_{\mathrm{GL}(E)}(\det^{15},\mathcal A)$.
Indeed, normalize the leading coefficient $a_0$ to one and translate
$x_0$ by $-a_1/(9a_0)$.  The highest-weight equations make the result independent
of the three translation coordinates, and homogeneity reconstructs the
original polynomial on $a_0\ne0$.  Thus a bound on $\ker(\Phi|_H)$ bounds
every original restriction kernel.

Give $V_j$ weight $j$.  The space $H$ has weight $45$.
Its exact character, refined by $p=\deg C_8$ and $q=\deg C_9$, is
\[
\begin{array}{c|rrrrrr|r}
q\backslash p&0&1&2&3&4&5&\text{total}\\\hline
0&6856404&3574770&670560&54329&1654&10&11157727\\
1&2091330&774018&90281&3483&28&0&2959140\\
2&219479&49424&2543&18&0&0&271464\\
3&8753&801&10&0&0&0&9564\\
4&87&0&0&0&0&0&87\\
5&0&0&0&0&0&0&0
\end{array}
\]
and hence $\dim H=14397982$.  Here entries beyond the weight bound are zero.
For a complete coefficient rule, extract the $(15,15,15)$ highest
multiplicity, using $\rho=(2,1,0)$ and the six-term Weyl alternant, from
\[
 \prod_{j=2}^7\prod_{|\alpha|=j}(1-x^\alpha)^{-1}
 \prod_{|\alpha|=8}(1-sx^\alpha)^{-1}
 \prod_{|\alpha|=9}(1-tx^\alpha)^{-1}.
\]
The coefficient of $s^pt^q$ is the displayed entry.  Each variable exponent
can be truncated at seventeen.  Refinement by the ordinary number of
centered factors gives the same sum.

For the original coefficient degree, instead use
\[
 G(t,x_1,x_2,x_3)=\prod_{a+b+c\le9}
 (1-tx_1^ax_2^bx_3^c)^{-1}.
\]
For $\rho_4=(3,2,1,0)$, the full twenty-four-term alternant is
\[
 a_{\lambda_d}(d,9)=
 \sum_{\sigma\in\mathfrak S_4}\operatorname{sgn}(\sigma)
 [t^dx_1^{\beta_1}x_2^{\beta_2}x_3^{\beta_3}]G,
 \quad \beta_i=(\lambda_d+\rho_4-\sigma\rho_4)_{i+1}\quad(1\le i\le3).
\]
It gives $4314980$ at $d=13$.  This is an original homogeneous-degree
calculation; truncating the ordinary centered degree at thirteen gives a
different number.
The same coefficient rule gives $14397979$ at $d=27$ and $14397982$ at
$d=28$.  Multiplication by $a_0$ makes the centered images of the original
highest-weight spaces nested.  The image at degree28 has the full
dimension $\dim H$, so it equals $H$; every later image also equals $H$.
This proves stabilization for all $d\ge28$ and the asserted equivalence
of the all-degree injectivity question with the degree28 question.

\subsection{The leading maps and their complete finite certificates}

The lowest $\ell$-degree part on the $(p,q)$ profile is, up to a nonzero
scalar,
\[
 \mu_{p,q}:\operatorname{Sym}^pV_8\otimes\operatorname{Sym}^qV_9
 \longrightarrow\operatorname{Sym}^{p+q}V_8\otimes\operatorname{Sym}^qE,
 \qquad C_9\longmapsto\ell C_8.
\]
The integral normalization used below is
\[
 x^\alpha\longmapsto\sum_{i=0}^2\alpha_i
 x^{\alpha-e_i}\otimes e_i\qquad(|\alpha|=9),
\]
extended multiplicatively.  Its difference from averaged polarization is
the unit $9^q$, so it preserves the required ranks over $\mathbb Q$ and
modulo $101$.
In the specified tensor coordinates it is exactly the lowest coefficient
of $9\ell C_8$, since
$c_{9,\alpha}\mapsto\sum_i\alpha_i\ell_i c_{8,\alpha-e_i}$.

Put $\mathcal C=\operatorname{Sym}(V_2\oplus\cdots\oplus V_7)$.
A local source summand $S_\nu E$ contributes to $H$ only when $\nu_1\le15$;
its unique lower partner is
\[
 \nu^c=(15-\nu_3,15-\nu_2,15-\nu_1).
\]
Let $m_\nu,t_\nu$ be the local source and target multiplicities and
$b_\nu=[\mathcal C:S_{\nu^c}E]$.
For $(p,q)=(2,1)$ there are thirty-one relevant labels, with
$\sum m_\nu=56$ and $\sum t_\nu=54$.
For $(1,2)$ there are thirty relevant labels, with sums $52$ and $95$.
All of them are included in the tables below.

Here is a finite specification of every matrix and minor in those tables.
Order the basis of $V_j$ by triples $(a,b,j-a-b)$, increasing first $a$ and
then $b$.  A monomial is a weakly increasing list of these indices in each
factor group, and the lists are ordered lexicographically.  The source
group order is $(V_8,V_9)$ and the target group order is $(V_8,E)$.
At weight $\nu$, form the complete source and target monomial bases.
Stack the two raising matrices for $E_{12}$ and $E_{23}$, in that order,
with their full target weight bases at
$\nu+(1,-1,0)$ and $\nu+(0,1,-1)$.  Their entries follow from
\[
 E_{12}x^\alpha=\alpha_1x^{\alpha+e_0-e_1},\qquad
 E_{23}x^\alpha=\alpha_2x^{\alpha+e_1-e_2}
\]
and the product rule.  Denote the source and target raising matrices by
$A$ and $B$.

All minor selections use the same rule modulo $101$: retain the first
independent columns, then the first independent rows of that column
matrix, each in increasing order.  These are the pivot columns of the
reduced row echelon form of the matrix and of the transpose of the
selected-column matrix, respectively.  The selected raising squares
have sizes $n_s-m_\nu$ and $n_t-t_\nu$ and the nonzero residues
$\Delta_s,\Delta_t$ in the tables.

These squares define integral highest bases without an unspecified
nullspace choice.  For the free columns $J$, solve
$MX=-A_{\text{selected rows},J}$ over $\mathbb Q$, append the corresponding
standard free coordinates, clear denominators, divide by the gcd, and
make the first nonzero coordinate positive.  Apply the same rule to $B$.
The exact character dimensions, together with the selected nonzero
raising minors, prove these are complete highest bases.  Moreover,
$\det M$ is a unit in $\mathbb Z_{(101)}$, so every denominator is a unit
there.  The primitive bases have diagonal free-coordinate minors that
are nonzero modulo $101$.  Their reductions therefore span the full
modular raising kernels.  This justifies passage between the integral,
rational, and finite-field highest spaces.

Construct the full polarization matrix from the integral formula above.
Apply it to every integral source highest vector.  Its coordinates in the
target highest basis are determined by the target free coordinates.
Clear denominators in each column separately, and select the first
independent columns and rows of the resulting small matrix.  The
residue $\Delta_\mu$ is nonzero at size
$r=\min(m_\nu,t_\nu)$ for every row of the tables.  Thus the rational
highest-space rank is exactly $r$.

All formulas in this construction can be checked directly: raising
entries can also be obtained by replacing a factor of each output
monomial by its predecessor; polarization entries can be obtained by
removing the old $C_8$ submultiset from each output and assigning its
remaining factors to the $C_9$ inputs.  Both constructions agree entry by
entry.  The integer highest bases are annihilated by every raising row,
and their image expressions agree in every target monomial coordinate.
The selected determinants are checked both by ordinary modular
elimination and by fraction-free modular condensation
\[
 A_{ij}\longmapsto
 (pA_{ij}-A_{ik}A_{kj})p_{\mathrm{previous}}^{-1}\pmod{101},
\]
with row pivoting and initial previous pivot one.  There are
$11950986+18627229+8328657=38906872$ complete raising and polarization
entries in these sixty-one calculations.  The largest source and target
weight dimensions are $645$ and $986$.

It follows that $\mu_{1,2}$ is injective on every relevant summand.
The only kernels of $\mu_{2,1}$ in the relevant range are one copy each
of $S_{(15,10,0)}E$ and $S_{(14,11,0)}E$.  Their lower multiplicities are
$839$ and $1168$.  Thus their total contribution to the leading-kernel
bound is $2007$.  Primitive integral leading-kernel vectors are also
obtained by solving the two small highest matrices and lifting back to
the source monomial spaces; the full polarization and both raising
operators annihilate them.  They are not equations of the full padding
substitution.

The \emph{Small Tail-Fifteen Leading Certificate} and its independent
reconstruction, available through the workbench, implement this complete
finite specification.  The tables and the rules above specify the
mathematical inputs without relying on stored character or basis data.

\subsection{Eliminating the whole mixed kernel module}

The two leading kernels need not be equations of the complete
substitution.  Its next coefficient tests them against the entire space
of possible quadratic cancellations.  Set
\[
 K=S_{(15,10,0)}E\oplus S_{(14,11,0)}E,
 \qquad T=\operatorname{Sym}^2V_8\otimes\operatorname{Sym}^2E,
 \qquad J=\operatorname{image}\mu_{0,2},\quad Q=T/J.
\]
Thus $\dim K=561+384=945$, $\dim T=6210$, $\dim J=1540$, and
$\dim Q=4670$.  The elementary polarization argument below proves the
asserted dimension of $J$ independently of the finite calculation.

The coefficient of $\ell^2$ in the centered substitution is
\[
 c_{9,\alpha}\longmapsto
 -\sum_{|\beta|=2}\binom\alpha\beta
 c_{7,\alpha-\beta}\ell^\beta .
\]
Apply this to the $V_9$ factor of $K\subset\operatorname{Sym}^2V_8\otimes V_9$
and project the remaining factors to $Q$.  The resulting map
$\overline\delta:K\longrightarrow V_7\otimes Q$ defines a linear
matrix over the polynomial algebra $S=\operatorname{Sym}(V_7)$:
\[
 M:K\otimes S\longrightarrow Q\otimes S.
\]
The common minus sign may be omitted throughout this matrix calculation.

\begin{lemma}\label{lem-iii-lem-tail-fifteen-module}
The $S$-linear map $M$ is injective.  Consequently no component of the
leading kernel $K$, with any lower coefficient partners, occurs in a
relation for the complete centered substitution.
\end{lemma}

\begin{proof}
First specify a complete rational matrix whose nonzero minor proves
injectivity.  Use the ordered monomial bases already defined.  Encode a
source monomial with two $V_8$ indices $i\le j$ and a $V_9$ index $k$ by
$(45i+j)55+k$.  Encode a $T$ monomial by $(45i+j)6+a$, where $a$ is the
lexicographic index of an unordered pair from $\{0,1,2\}$.  All indices
start at zero.  These encodings order monomials; gaps between their
integer values introduce no additional monomials.

For each of the two kernel types, take its primitive integral highest
vector, with its first nonzero coefficient positive, from the preceding
highest-space construction.  Its full raising and first-polarization
images are zero over the integers.  Apply the integral lowering operators
$E_{21}$ and $E_{32}$ by the product rule, always keeping the original
lowered vectors rather than normalizing them.  To select a basis, process
weights $(a,b,25-a-b)$ in decreasing $a$, then decreasing $b$.  For a type
with first part $h$, the ranges are $h\ge a,b\ge0$, with
$0\le25-a-b\le h$.  At each weight process pending vectors in their
order of arrival.  Select a vector precisely when it is independent of
the previously selected vectors modulo $101$.  Append its $E_{21}$
descendant before its $E_{32}$ descendant to the corresponding pending
lists.  Start with the highest vector alone, and process the
$(15,10,0)$ type before the $(14,11,0)$ type.

Independence selection means sparse elimination against the previously
selected columns in their order: use the least nonzero monomial index
of each reduced column as its pivot and normalize that column only for
subsequent elimination.  The Gelfand--Tsetlin character gives respectively
$561$ and $384$ selected vectors.  It can be computed by the triples
\[
 h_1\ge r\ge h_2\ge s\ge h_3,
 \qquad r\ge t\ge s,
 \qquad (t,r+s-t,|h|-r-s).
\]
Every selected vector is an integral lowering word in the corresponding
characteristic-zero irreducible representation.  Nonzero modular weight
minors prove independence; the exact character dimensions prove that
these $945$ columns exhaust $K$.

Construct $J$ from every monomial in $\operatorname{Sym}^2V_9$, in
lexicographic order.  For input indices $u\le v$, its column is the
product of
\[
 \sum_i\alpha_i c_{8,\alpha-e_i}\ell_i
 \quad\hbox{and}\quad
 \sum_j\gamma_j c_{8,\gamma-e_j}\ell_j,
\]
where $\alpha,\gamma$ label $u,v$.  In each weight use the same sparse
elimination rule to select one pivot row per source column.
There are $1540$ source columns in total, and every selected square is
nonsingular modulo $101$.  If $J_P$ is that square and $J_F$ consists of
the remaining rows, quotient coordinates are
\[
 v\longmapsto v_F-J_FJ_P^{-1}v_P.
\]
This formula kills the whole image of $J$.  Its constant denominators
are units in $\mathbb Z_{(101)}$, so it defines the rational quotient
and its reduction with the same free row coordinates.  Order all
quotient rows by their monomial encodings.

In the specified order $(a,b,7-a-b)$ of the $36$ coefficient generators
of $V_7$, evaluate them at the following integer point:
\[
\begin{gathered}
89,90,48,8,93,23,8,92,77,77,98,54,\\
42,45,78,44,24,0,9,92,26,10,92,51,\\
13,90,6,22,29,28,34,56,96,67,5,97.
\end{gathered}
\]
The resulting $4670\times945$ matrix has rank $945$ modulo $101$.
More precisely, choose the first independent columns of its transpose
by reduced row echelon form, in increasing pivot order.  They select
$945$ rows of the original matrix; all $945$ source columns are used.
The determinant of this square is $28$ modulo $101$.

Here the matrix is specified by formulas and deterministic basis rules,
so the rank assertion is a finite integer calculation.  A separate
reconstruction checks the $945$ lowering polynomials, containing
$317833$ nonzero terms, all $74640$ entries of the weight blocks of $J$,
and all $4413150$ entries of the final matrix.  It groups equal input
factors when applying the lowering operators, constructs $J$ from
output predecessors, and evaluates the second coefficient before
applying the quotient projections.  The inverse identities and complete
annihilation equations for those projections are checked.  Modular
fraction-free condensation again gives determinant $28$.  These rules
are implemented by the \emph{Generic Tail-Fifteen Coupling Certificate}
and its independent reconstruction through the workbench.

The selected minor is therefore a nonzero polynomial over $\mathbb Q$
in the $36$ independent $V_7$ generators.  It follows that $M$ has
full column rank over the fraction field of $S$.  Since $K\otimes S$
is a free module over the domain $S$, its map to that localization is
injective; hence $\ker M=0$.  Tensoring with
$\operatorname{Sym}(V_2\oplus\cdots\oplus V_6)$ preserves injectivity.

Finally consider a relation in $H$.  Its constant $\ell$ coefficient
first kills its $C_9$-free part.  In its $\ell^2$ coefficient of $C_8$
degree exactly two, the part linear in $C_9$ is the second coefficient
of the $(2,1)$ leading kernel, with arbitrary lower partners.  The
quadratic part in $C_9$ contributes exactly the complete image $J$,
again with arbitrary lower partners.  Terms of $C_9$ degree at least
three have higher $\ell$ degree, and the other linear profiles have
different $C_8$ degree.  Projecting to $Q$ thus imposes $MF=0$ on the
entire mixed-kernel component.  The proved injectivity forces that
component to be zero, in every $C_7$ degree and with every lower partner.
\end{proof}

\subsection{Highest flags for four high-degree factors}

\begin{lemma}\label{lem-iii-lem-tail-fifteen-flags}
For each of the profiles $(p,q)=(3,1),(2,2),(1,3)$ and every
$S_\nu E$ having a nonzero lower partner in $\mathcal C$, the map
$\mu_{p,q}$ has highest-space rank $\min(m_\nu,t_\nu)$.
The complete contributions of these three profiles to the leading
kernel allowance are, respectively, $1014$, $241$, and $0$.
\end{lemma}

\begin{proof}
The relevant highest spaces have explicit integral bases obtained from
products of minors. This gives a finite proof without constructing a
large raising-operator matrix. Introduce $p+q$ labelled vectors
$z_1,\ldots,z_{p+q}$ in $E$. For a strictly increasing list
$I=(i_1,\ldots,i_h)$, where $1\le h\le3$, put
\[
 D_I=\det\bigl((z_{i_b})_a\bigr)_{1\le a,b\le h}.
\]
Each simple raising derivation annihilates $D_I$: it either differentiates
a coordinate absent from the determinant or replaces a row by an already
present row. A product of these minors is therefore a highest vector
over $\mathbb Z$. Require its degree in the first $p$ labelled vectors to
be eight and its degree in the last $q$ vectors to be nine. Expand the
product, then identify the first $p$ tensor factors with commuting
$V_8$ generators and the last $q$ factors with commuting $V_9$ generators.
This identification is an integral equivariant map. Its image is a
highest vector in the required source, with weight given by the three
row degrees of the minor product.

Here is a complete deterministic rule for choosing the products.
Set $c=(8^p,9^q)$ and enumerate all chains of partitions
\[
 0=\eta^{(0)}\subset\eta^{(1)}\subset\cdots
 \subset\eta^{(p+q)}=\nu
\]
with at most three rows, with
$|\eta^{(j)}|-|\eta^{(j-1)}|=c_j$, and with each difference a
horizontal strip. Equivalently,
$\eta^{(j)}_i\ge\eta^{(j-1)}_i\ge\eta^{(j)}_{i+1}$.
Fill that difference by the label $j$. The columns give the lists $I$
of a product $\prod_I D_I$; sort the lists lexicographically.
Relabel the first $p$ labels and the last $q$ labels independently.
After each relabelling, sort the entries within a column, recording the
determinant sign, and sort the columns. Discard a product if the same
column list occurs with opposite signs; its projection to the symmetric
factors is zero. Otherwise choose the lexicographically smallest column
list in this orbit. Deduplicate these lists and order them
lexicographically, with a shorter proper prefix first.
Expand the corresponding products in this order and select the first
linearly independent projected vectors modulo $101$, stopping when
$m_\nu$ vectors have been selected.
The positive source minors below prove that this rule reaches
$m_\nu$ vectors in every case. Their exact highest identities and the
character dimension then prove that they are a full highest basis over
$\mathbb Q$. No spanning theorem about the candidate products is needed.

For complete coordinate conventions, index the monomial basis of $V_j$
by $(a,b,j-a-b)$, increasing $a$ and then $b$. A source monomial has its
$p$ degree-eight indices sorted, followed by its $q$ degree-nine indices
sorted. Encode this list as $\sum_i k_i64^i$, beginning with $i=0$.
Every index is less than $64$. An image monomial sorts all $p+q$ octic
indices and appends the ternary $\ell$-index
\[
 j(a,b)=a(q+1)-\frac{a(a-1)}2+b,
 \qquad \ell^\beta=\ell_0^a\ell_1^b\ell_2^{q-a-b}.
\]
Its code is $\sum_i k_i64^i+j(a,b)64^{p+q}$.
Rows are increasing codes with a nonzero residue in at least one column.
Omitting other zero rows does not affect a selected minor.
Columns are the selected flags in their construction order.
Choose the first independent columns and then the first independent rows,
as in the preceding leading-map tables.

The source coefficient is the signed sum of the indicated determinant
expansions after factor identification. The image coefficient follows by
replacing every nonic factor $x^\alpha$ with
$\sum_i\alpha_i c_{8,\alpha-e_i}\ell_i$ and multiplying.
These rules specify every entry of the matrices, not only their ranks.
The two nonzero minor columns in Table~\ref{tab-iii-tab-tail-fifteen-flags} certify
source independence and the stated image rank. Source minors have size
$m$ and image minors size $r$. In every row $r=\min(m,t)$; the exact
target character supplies the matching upper bound on the image rank.

For completeness of the label list, extract source and target
multiplicities with the six-term Weyl alternant from
$\operatorname{Sym}^pV_8\otimes\operatorname{Sym}^qV_9$ and
$\operatorname{Sym}^{p+q}V_8\otimes\operatorname{Sym}^qE$.
For each partition $\nu$ of $8p+9q$ with $\nu_1\le15$, extract the
multiplicity of $\nu^c$ from $\mathcal C$. The table contains precisely
the cases with $m b>0$. Only ordinary degree at most six in
$V_2\oplus\cdots\oplus V_7$ is needed, since the residual weighted
degree is at most twelve. As a separate completeness check,
$\sum_\nu m_\nu b_\nu$ equals direct extraction of $\det^{15}$
from the product of the complete local and lower characters.

There are $368$ source vectors. Expanding their literal flags with
integer coefficients gives $1992770$ nonzero terms. Direct application
of both raising derivations gives zero over $\mathbb Z$ for every
vector, including terms that vanish only after reduction modulo $101$.
A separate expansion groups repeated nonic factors and uses multinomial
coefficients for their images. It reconstructs all $4569321$ source and
image matrix entries and all ninety selected nonzero determinants.
The two constructions use individual-slot polarization and grouped
polarization, respectively; the determinant recurrences are Gaussian
elimination and fraction-free condensation. The integral source vectors
and positive modular minors give the characteristic-zero conclusion.
These finite constructions are implemented by the
\emph{Tail-Fifteen Highest-Flag Certificate} in the workbench.

Finally, summing $(m-r)b$ in the three profiles gives
$1014$, $241$, and $0$. These are bounds on leading kernels; further
coefficients of the padding substitution may reduce them.
\end{proof}

\begingroup\small
\begin{longtable}{rrlrrrrrr}
\caption{Complete highest-flag minors for four high-degree factors.}
\label{tab-iii-tab-tail-fifteen-flags}\\
$p$&$q$&$\nu$&$m$&$t$&$b$&$r$&$\Delta_s$&$\Delta_\mu$\\\hline
\endfirsthead
$p$&$q$&$\nu$&$m$&$t$&$b$&$r$&$\Delta_s$&$\Delta_\mu$\\\hline
\endhead
1 & 3 & $(13,12,10)$ & 3 & 7 & 5 & 3 & 78 & 55\\
1 & 3 & $(13,13,9)$ & 1 & 4 & 10 & 1 & 95 & 94\\
1 & 3 & $(14,11,10)$ & 4 & 9 & 6 & 4 & 51 & 44\\
1 & 3 & $(14,12,9)$ & 8 & 16 & 7 & 8 & 97 & 21\\
1 & 3 & $(14,13,8)$ & 7 & 15 & 8 & 7 & 47 & 1\\
1 & 3 & $(14,14,7)$ & 5 & 10 & 1 & 5 & 98 & 9\\
1 & 3 & $(15,10,10)$ & 5 & 10 & 1 & 5 & 68 & 85\\
1 & 3 & $(15,11,9)$ & 8 & 18 & 15 & 8 & 52 & 61\\
1 & 3 & $(15,12,8)$ & 14 & 29 & 13 & 14 & 36 & 81\\
1 & 3 & $(15,13,7)$ & 11 & 24 & 18 & 11 & 10 & 14\\
1 & 3 & $(15,14,6)$ & 10 & 20 & 9 & 10 & 51 & 86\\
1 & 3 & $(15,15,5)$ & 4 & 8 & 10 & 4 & 1 & 91\\
2 & 2 & $(12,12,10)$ & 3 & 3 & 1 & 3 & 89 & 68\\
2 & 2 & $(13,11,10)$ & 3 & 3 & 12 & 3 & 13 & 48\\
2 & 2 & $(13,12,9)$ & 6 & 6 & 14 & 6 & 10 & 38\\
2 & 2 & $(13,13,8)$ & 3 & 3 & 15 & 3 & 39 & 42\\
2 & 2 & $(14,10,10)$ & 6 & 6 & 3 & 6 & 44 & 83\\
2 & 2 & $(14,11,9)$ & 9 & 8 & 16 & 8 & 55 & 23\\
2 & 2 & $(14,12,8)$ & 16 & 15 & 15 & 15 & 1 & 34\\
2 & 2 & $(14,13,7)$ & 11 & 10 & 14 & 10 & 98 & 56\\
2 & 2 & $(14,14,6)$ & 9 & 8 & 3 & 8 & 18 & 68\\
2 & 2 & $(15,10,9)$ & 12 & 11 & 12 & 11 & 8 & 50\\
2 & 2 & $(15,11,8)$ & 19 & 17 & 23 & 17 & 52 & 31\\
2 & 2 & $(15,12,7)$ & 22 & 20 & 24 & 20 & 73 & 92\\
2 & 2 & $(15,13,6)$ & 18 & 16 & 24 & 16 & 1 & 13\\
2 & 2 & $(15,14,5)$ & 14 & 12 & 14 & 12 & 25 & 74\\
2 & 2 & $(15,15,4)$ & 5 & 4 & 11 & 4 & 34 & 16\\
3 & 1 & $(12,11,10)$ & 1 & 1 & 9 & 1 & 81 & 51\\
3 & 1 & $(12,12,9)$ & 3 & 2 & 5 & 2 & 62 & 68\\
3 & 1 & $(13,10,10)$ & 3 & 2 & 6 & 2 & 88 & 62\\
3 & 1 & $(13,11,9)$ & 3 & 2 & 33 & 2 & 70 & 13\\
3 & 1 & $(13,12,8)$ & 6 & 5 & 26 & 5 & 33 & 82\\
3 & 1 & $(13,13,7)$ & 3 & 2 & 27 & 2 & 52 & 53\\
3 & 1 & $(14,10,9)$ & 6 & 5 & 16 & 5 & 46 & 79\\
3 & 1 & $(14,11,8)$ & 10 & 7 & 32 & 7 & 94 & 42\\
3 & 1 & $(14,12,7)$ & 11 & 8 & 27 & 8 & 91 & 19\\
3 & 1 & $(14,13,6)$ & 8 & 6 & 22 & 6 & 82 & 58\\
3 & 1 & $(14,14,5)$ & 5 & 4 & 5 & 4 & 90 & 63\\
3 & 1 & $(15,9,9)$ & 3 & 2 & 17 & 2 & 69 & 49\\
3 & 1 & $(15,10,8)$ & 14 & 10 & 22 & 10 & 7 & 3\\
3 & 1 & $(15,11,7)$ & 14 & 10 & 42 & 10 & 37 & 45\\
3 & 1 & $(15,12,6)$ & 17 & 12 & 35 & 12 & 79 & 69\\
3 & 1 & $(15,13,5)$ & 12 & 8 & 36 & 8 & 45 & 84\\
3 & 1 & $(15,14,4)$ & 9 & 6 & 17 & 6 & 59 & 17\\
3 & 1 & $(15,15,3)$ & 4 & 2 & 16 & 2 & 47 & 10\\
\end{longtable}
\endgroup

\subsection{The second coefficient on the cubic-octic profile}

Write $E=\mathbb C^3$, $V_j=\operatorname{Sym}^jE$, and
\[
 U_6=\operatorname{Sym}(V_2\oplus\cdots\oplus V_6),\qquad
 B=U_6\otimes\operatorname{Sym}(V_7).
\]
Let $H$ be the complete $\det^{15}$ highest-weight space in
$\operatorname{Sym}(V_2\oplus\cdots\oplus V_9)$, with
$\operatorname{wt}(V_j)=j$. Thus $H$ has transverse weight $45$.
The centered restriction $\Phi$ fixes the lower jets and substitutes
\[
 \Phi(C_9)=\ell^9+36\ell^7C_2-84\ell^6C_3+126\ell^5C_4
 -126\ell^4C_5+84\ell^3C_6-36\ell^2C_7+9\ell C_8.
\]

\begin{lemma}\label{lem-iii-lem-tail-fifteen-mu31}
For every $F\in H$ with $\Phi(F)=0$, the component of bidegree
$(3,1)$ in $(C_8,C_9)$ and degree zero in $C_7$ vanishes.
The projection of the restriction kernel to this entire $(3,1)$
profile has dimension at most $85$.
\end{lemma}

\begin{proof}
The complete leading-map calculation leaves a $1014$-dimensional
allowance in this profile. We remove its $929$ directions of
$C_7$ degree zero.

\paragraph{The complete leading-kernel source.}
Consider
\[
 \mu_{3,1}:\operatorname{Sym}^3(V_8)\otimes V_9
 \longrightarrow \operatorname{Sym}^4(V_8)\otimes E .
\]
Its monomial substitution is
\[
 x^\alpha\longmapsto
 \sum_{i=0}^2\alpha_i C_{8,\alpha-e_i}\ell_i .
\]
The complete relevant source has $132$ highest copies; the certified
leading ranks sum to $94$. Let $K$ be the sum of its relevant kernel
isotypic components. It has $38$ highest copies in $17$ nonzero types,
and dimension $3\,676$. The one additional relevant source type
$(12,11,10)$ has zero kernel. A type $\nu$ with $\nu_1>15$ cannot pair
with a polynomial lower representation to $\det^{15}$. For
$\nu_1\le15$, its unique possible partner is
\[
 \nu^c=(15-\nu_3,15-\nu_2,15-\nu_1).
\]
The complete source, target, and lower-partner character calculation
therefore excludes every omitted type.

For clarity, the highest bases used here have literal characteristic-zero
definitions. Introduce four vector variables $z_1,\ldots,z_4$.
For $i_1<\cdots<i_h$, $h\le3$, put
\[
 [i_1\cdots i_h]
 =\det\bigl(z_{r,i_s}\bigr)_{\substack{0\le r<h\\1\le s\le h}} .
\]
Products of these initial-row minors of multidegree $(8,8,8,9)$ are
integral highest vectors: either simple raising derivation kills each
minor, by a repeated-row determinant identity. Identifying the first
three degree-eight tensor factors with commuting $C_8$ factors is an
integral equivariant projection.

One deterministic enumeration of the products is obtained from chains
of partitions
\[
 \varnothing=\nu^{(0)}\subset\nu^{(1)}\subset\cdots
 \subset\nu^{(4)}=\nu
\]
whose successive horizontal strips have sizes $8,8,8,9$. Fill the
$j$th strip with $j$, take the resulting tableau columns as the minor
labels, and sort these columns lexicographically. Permute the first
three vector labels, retaining the least sorted column list in each
orbit; a list with an odd-sign stabilizer projects to zero and is
discarded. Sort the remaining lists lexicographically and retain
successive products whenever their projected coefficient columns
increase rank modulo $101$, stopping at the exact source multiplicity.
The resulting full source minors are units at $101$. Every selected
vector is consequently an integral highest vector, and the
exact character dimension proves that the selected vectors form the
entire rational highest space. No modular semisimplicity assertion is
needed.

In each leading block, let $r$ be its known characteristic-zero rank.
Choose the pivot columns of the reduced row-echelon matrix, then choose
pivot target coordinates from the reduced row-echelon matrix of the
transpose of those columns. These choices give a unit $r$-square
minor. In increasing nonpivot-column order, set one free coordinate
to $1$ and the other free coordinates to $0$, solve the selected square
over $\mathbb Q$, clear denominators by the positive least common
multiple, and divide by the positive greatest common divisor.
This defines the kernel highest basis without a normalization ambiguity.
Its diagonal free coordinates are units at $101$. All its complete
leading images and both raising derivatives vanish over $\mathbb Z$.
Thus the resulting $38$ vectors form the whole characteristic-zero
highest space of $K$.

The lower residual weight is $45-33=12$. Therefore the coefficients
in $B$ have $C_7$ degree only $0$ or $1$. Write
\[
 b_0(\nu)=[U_6:S_{\nu^c}E],\qquad
 b_1(\nu)=[B:S_{\nu^c}E]-b_0(\nu).
\]
Ordinary monomial generating products and the six-term Weyl alternant
give
\[
 \sum_\nu k_\nu b_0(\nu)=929,\qquad
 \sum_\nu k_\nu b_1(\nu)=85,
 \qquad k_\nu=[K:S_\nu E].
\]
The complete values are displayed below.

\paragraph{Every quadratic cancellation.}
Set
\[
 T=\operatorname{Sym}^3(V_8)\otimes\operatorname{Sym}^2E,\qquad
 J=\operatorname{im}\!\left(
 \mu_{1,2}:V_8\otimes\operatorname{Sym}^2(V_9)\longrightarrow T
 \right),\qquad Q=T/J .
\]
The source of this map has $69\,300$ monomials and $T$ has
$97\,290$ monomials. Apply the same first-polarization formula to both
$V_9$ factors and retain the $V_8$ factor. This defines the complete
image $J$, an equivariant characteristic-zero subspace.

The second centered coefficient, with its harmless common minus sign
removed, is
\[
 x^\alpha\longmapsto
 \sum_{\substack{\beta\le\alpha\\|\beta|=2}}
 \binom{\alpha}{\beta}C_{7,\alpha-\beta}\ell^\beta .
\]
It induces
\[
 \delta:K\longrightarrow V_7\otimes T,\qquad
 \bar\delta:K\longrightarrow V_7\otimes Q .
\]
For each highest source weight $\nu$, every possible component has
$V_7$ weight $\gamma$ and $T$ weight $\nu-\gamma$. Taking all $36$
septic monomial weights and all $17$ source types gives exactly the
$91$ nonnegative $T$ weights in the cancellation table below.
All $33\,900$ source columns in these weights are included.
Columns in other weights cannot contribute to these coefficients.

For a used weight $w$, let $A_w$ be the complete target-by-source
matrix of $\mu_{1,2}$. Its selected minor uses every source column
and has nonzero determinant modulo $101$. Hence its rational rank
equals its number $N_w$ of source columns. Let $R_w$ be the ordered
pivot target coordinates obtained from the reduced row-echelon matrix
of $A_w^{\mathsf t}$, and let $F_w$ be all remaining target coordinates.
The complete quotient is represented over $\mathbb Z_{(101)}$ by
\begin{equation}
 \pi_w(v)=v_{F_w}
 -(A_w)_{F_w}\bigl((A_w)_{R_w}\bigr)^{-1}v_{R_w}.
 \label{eq-iii-eq-tail15-mu31-projection}
\end{equation}
The inverse exists over $\mathbb Z_{(101)}$ because its determinant
is a unit. Formula~\eqref{eq-iii-eq-tail15-mu31-projection} kills every source column and is the identity
on the complementary coordinates. Thus it is the full
characteristic-zero quotient in each needed weight. No deficient
modular rank is used to infer a rational image or quotient.

\paragraph{Separation of profiles and septic degrees.}
Let $F\in H$ satisfy $\Phi(F)=0$. The coefficient of $\ell^0$ first
sets its entire $C_9$-degree-zero part to zero. The coefficient of
$\ell^1$ places its $(p,q)=(3,1)$ part in $K\otimes B$.
Now inspect the coefficient of
\[
 \ell\text{-degree }2,\qquad C_8\text{-degree }3,\qquad
 C_7\text{-degree }1 .
\]
Its $q=1$ contribution is exactly $\delta$ on the $C_7$-degree-zero
part of $K\otimes B$, with its $U_6$ coefficient unchanged.
Its $q=2$ contribution has $p=1$ and lies in the complete space
$V_7\otimes U_6\otimes J$. Projecting to $Q$ removes every such
quadratic cancellation.

There are no further contributions. A term with $q\ge3$ starts in
$\ell$ degree at least $3$. A different $p$ at $q=1$ has a different
$C_8$ degree. The $q=0$ part already vanished. Finally, the
$C_7$-degree-one part of the $K\otimes B$ input contributes to
$C_7$ degree $2$ after this second substitution, so it cannot cancel
the coefficient under consideration. Consequently its
$C_7$-degree-zero coefficient $F_{3,1,0}$ satisfies
\begin{equation}
 (\bar\delta\otimes\operatorname{id}_{U_6})(F_{3,1,0})=0 .
 \label{eq-iii-eq-tail15-mu31-vanishing}
\end{equation}

\paragraph{The complete highest-multiplicity tests.}
On each entire $k_\nu$-dimensional highest space of $K$, assemble
$\bar\delta$ using every allowed $\gamma$ and every complementary
coordinate in~\eqref{eq-iii-eq-tail15-mu31-projection}. Each has a nonzero $k_\nu$-square minor modulo
$101$, as follows. The last column is the determinant for the positive
second-coefficient convention above.
\begin{equation}
\begin{array}{c|rrrrr}
 \nu&k_\nu&b_0(\nu)&b_1(\nu)&\operatorname{rank}&\det\bmod101\\ \hline
(12,12,9)&1&5&0&1&24\\
(13,10,10)&1&6&0&1&34\\
(13,11,9)&1&33&0&1&82\\
(13,12,8)&1&25&1&1&49\\
(13,13,7)&1&26&1&1&30\\
(14,10,9)&1&16&0&1&52\\
(14,11,8)&3&31&1&3&69\\
(14,12,7)&3&25&2&3&73\\
(14,13,6)&2&20&2&2&37\\
(14,14,5)&1&4&1&1&19\\
(15,9,9)&1&17&0&1&69\\
(15,10,8)&4&20&2&4&56\\
(15,11,7)&4&39&3&4&50\\
(15,12,6)&5&31&4&5&11\\
(15,13,5)&4&32&4&4&22\\
(15,14,4)&3&14&3&3&71\\
(15,15,3)&2&14&2&2&86\\
\end{array}
\label{eq-iii-eq-tail15-mu31-ranks}
\end{equation}
Every displayed determinant is nonzero. All source vectors are integral highest vectors and all quotient denominators are units at
$101$, so these are reductions of nonzero characteristic-zero minors.
The kernel of $\bar\delta$ is a characteristic-zero subrepresentation
of $K$. If nonzero, it would contain a highest vector in one of the
entire multiplicity spaces just tested. Therefore $\bar\delta$ is
injective on all of $K$.

Tensoring with $U_6$ preserves injectivity. Equation~\eqref{eq-iii-eq-tail15-mu31-vanishing}
forces the entire $929$-dimensional $C_7$-degree-zero allowance to vanish.
Only the $85$-dimensional $C_7$-degree-one allowance can occur in this
profile, proving the lemma.
\end{proof}

\paragraph{Deterministic coordinate orders and exact arithmetic.}
For $V_j$, order labels $\alpha=(a,b,j-a-b)$ by increasing $a$, then
$b$. Sort indices within every equal-degree factor group.
Use base-$64$ codes, with the first index in the lowest place:
a cancellation source code is $i_8+64i_9+64^2j_9$, and a target code
is $i_8+64j_8+64^2k_8+64^3e$, where $e$ is the degree-two
monomial index for $\ell$. All weight-group code lists are sorted
numerically. Final quotient rows are ordered first by septic index,
then by increasing complementary target code. Their combined code
is $2^{24}$ times the septic index plus the target code; the latter
is below $2^{21}$, so this encoding is injective.

For the coupling minors, choose pivot columns from the reduced
row-echelon matrix and then pivot rows from the reduced row-echelon
matrix of the transpose of those columns. All row and column choices
therefore have a finite deterministic definition. The highest source
columns use the increasing free-column order specified above.

The complete cancellation matrices contain $23\,237\,268$ entries.
The coupled quotient matrices contain $209\,126$ entries.
All $91$ complete source minors, both selected-square inverse
identities, every full cancellation-annihilation identity, and all
$17$ coupling minors are verified by exact arithmetic. In particular,
the quotient calculation includes all source columns, not only a
chosen set of highest vectors. The $38$ kernel polynomials have
$161\,092$ nonzero integer terms; their full first-polarization images
and both raising derivatives vanish over $\mathbb Z$.

The entry formulas admit separate forward and inverse checks.
A cancellation entry can be obtained by polarizing its two source
$C_9$ factors, or by retaining one octic in the target row and matching
the two $\ell$ variables with the other octics to recover every
predecessor. The second coefficient can be computed from a source
label $\alpha$, or from a target pair $(\gamma,\beta)$ using the unique
predecessor $\alpha=\gamma+\beta$ and the coefficient
$\binom{\alpha}{\beta}$. Repeated equal factors are counted with their
ordinary polynomial multiplicities. These constructions give the
same complete matrices; fraction-free modular condensation gives
the determinant residues in the tables.

\paragraph{Complete cancellation minors.}
In the following table $N_w$ is the complete source-column count,
$M_w$ the complete target-row count, and $M_w-N_w$ the quotient
dimension. The determinant is that of the selected square on all
$N_w$ source columns, in the coordinate order just specified.
\begin{longtable}{c|rrrr}
 $w$&$N_w$&$M_w$&$M_w-N_w$&$\det\bmod101$\\ \hline
 \endfirsthead
 $w$&$N_w$&$M_w$&$M_w-N_w$&$\det\bmod101$\\ \hline
 \endhead
(5,12,9)&449&660&211&60\\
(6,10,10)&560&844&284&71\\
(6,11,9)&544&817&273&63\\
(6,12,8)&504&753&249&65\\
(6,13,7)&439&648&209&44\\
(7,9,10)&620&943&323&64\\
(7,10,9)&620&943&323&14\\
(7,11,8)&584&885&301&57\\
(7,12,7)&520&780&260&15\\
(7,13,6)&439&648&209&99\\
(7,14,5)&350&504&154&65\\
(8,8,10)&645&986&341&52\\
(8,9,9)&665&1017&352&14\\
(8,10,8)&645&986&341&97\\
(8,11,7)&584&885&301&39\\
(8,12,6)&504&753&249&20\\
(8,13,5)&407&594&187&66\\
(8,14,4)&311&440&129&29\\
(8,15,3)&216&292&76&79\\
(9,7,10)&620&943&323&58\\
(9,8,9)&665&1017&352&36\\
(9,9,8)&665&1017&352&14\\
(9,10,7)&620&943&323&3\\
(9,11,6)&544&817&273&8\\
(9,12,5)&449&660&211&62\\
(9,13,4)&347&495&148&45\\
(9,14,3)&246&335&89&76\\
(9,15,2)&156&199&43&73\\
(10,6,10)&560&844&284&64\\
(10,7,9)&620&943&323&55\\
(10,8,8)&645&986&341&43\\
(10,9,7)&620&943&323&100\\
(10,10,6)&560&844&284&92\\
(10,11,5)&470&694&224&7\\
(10,12,4)&371&533&162&8\\
(10,13,3)&266&365&99&28\\
(10,14,2)&172&221&49&94\\
(10,15,1)&90&103&13&63\\
(11,5,10)&470&694&224&74\\
(11,6,9)&544&817&273&83\\
(11,7,8)&584&885&301&88\\
(11,8,7)&584&885&301&6\\
(11,9,6)&544&817&273&31\\
(11,10,5)&470&694&224&59\\
(11,11,4)&377&542&165&83\\
(11,12,3)&276&380&104&8\\
(11,13,2)&180&232&52&86\\
(11,14,1)&96&110&14&55\\
(11,15,0)&35&35&0&64\\
(12,4,10)&371&533&162&31\\
(12,5,9)&449&660&211&55\\
(12,6,8)&504&753&249&77\\
(12,7,7)&520&780&260&87\\
(12,8,6)&504&753&249&2\\
(12,9,5)&449&660&211&9\\
(12,10,4)&371&533&162&27\\
(12,11,3)&276&380&104&55\\
(12,12,2)&184&238&54&76\\
(12,13,1)&99&114&15&53\\
(12,14,0)&37&37&0&2\\
(13,3,10)&266&365&99&87\\
(13,4,9)&347&495&148&85\\
(13,5,8)&407&594&187&45\\
(13,6,7)&439&648&209&20\\
(13,7,6)&439&648&209&75\\
(13,8,5)&407&594&187&32\\
(13,9,4)&347&495&148&66\\
(13,10,3)&266&365&99&53\\
(13,11,2)&180&232&52&63\\
(13,12,1)&99&114&15&75\\
(13,13,0)&37&37&0&97\\
(14,3,9)&246&335&89&95\\
(14,4,8)&311&440&129&63\\
(14,5,7)&350&504&154&19\\
(14,6,6)&366&531&165&49\\
(14,7,5)&350&504&154&76\\
(14,8,4)&311&440&129&29\\
(14,9,3)&246&335&89&89\\
(14,10,2)&172&221&49&13\\
(14,11,1)&96&110&14&3\\
(14,12,0)&37&37&0&99\\
(15,2,9)&156&199&43&24\\
(15,3,8)&216&292&76&37\\
(15,4,7)&262&366&104&86\\
(15,5,6)&286&405&119&76\\
(15,6,5)&286&405&119&50\\
(15,7,4)&262&366&104&20\\
(15,8,3)&216&292&76&94\\
(15,9,2)&156&199&43&4\\
(15,10,1)&90&103&13&38\\
(15,11,0)&35&35&0&64\\
\end{longtable}

\subsection{Eliminating the septic-degree-one part of the cubic-octic profile}

Use $K$, $U_6$, $T$, $J$, and $Q=T/J$ from
Lemma~\ref{lem-iii-lem-tail-fifteen-mu31}. Thus $K$ is the complete relevant
kernel of $\mu_{3,1}$, and
\[
 T=\operatorname{Sym}^3(V_8)\otimes\operatorname{Sym}^2E,\qquad
 J=\operatorname{im}\!\left(
 V_8\otimes\operatorname{Sym}^2(V_9)\longrightarrow T\right).
\]
The preceding lemma removes the $C_7$-degree-zero part of this profile.
We now remove its entire remaining allowance.

\begin{lemma}\label{lem-iii-lem-tail-fifteen-mu31-septic}
Every universal centered $\det^{15}$ restriction relation has zero
component of $C_8$ degree $3$, $C_9$ degree $1$, and $C_7$ degree $1$.
Consequently the entire remaining $85$-dimensional allowance of
the $\mu_{3,1}$ profile is eliminated.
\end{lemma}

\begin{proof}
We determine the complete highest spaces and the next centered
coefficient on each of them.

\paragraph{The entire source scope.}
The local kernel $K$ has transverse weight $33$. With one septic
factor, its lower $U_6$ coefficient has weight $45-33-7=5$.
The complete weight-five component is
\begin{equation}
(U_6)_5
 =V_5\oplus(V_2\otimes V_3)
 \cong 2S_{(5,0,0)}E\oplus S_{(4,1,0)}E\oplus S_{(3,2,0)}E.
\label{eq-iii-eq-tail15-septic-1}
\end{equation}
Thus only three highest weights in $K\otimes V_7$ can pair to
$\det^{15}$:
\begin{equation}
\begin{array}{c|rr}
 \nu &[K\otimes V_7:S_\nu E]&
 [(U_6)_5:S_{\nu^c}E]\\ \hline
 (15,15,10)&22&2\\
 (15,14,11)&25&1\\
 (15,13,12)&16&1 .
\end{array}
\label{eq-iii-eq-tail15-septic-2}
\end{equation}
These are the entire $85=2\cdot22+25+16$ directions.

To verify completeness directly, enumerate every one of the $17$
nonzero source types $\lambda$ in $K$. The Pieri rule gives one
copy of $S_\nu E$ in $S_\lambda E\otimes V_7$ exactly when
\begin{equation}
\nu_1\ge\lambda_1\ge\nu_2\ge\lambda_2
 \ge\nu_3\ge\lambda_3,\qquad |\nu|-|\lambda|=7.
\label{eq-iii-eq-tail15-septic-3}
\end{equation}
This produces exactly $20$ eligible pairs in $12$ source types.
Multiplying their multiplicity-one Pieri copies by the complete
$K$ multiplicities gives \eqref{eq-iii-eq-tail15-septic-2}. The other partitions of five,
$(3,1,1)$ and $(2,2,1)$, have zero multiplicity in \eqref{eq-iii-eq-tail15-septic-1}.
Hence no additional source type can contribute.

\paragraph{Exact polynomial models and complete Pieri vectors.}
For $\lambda=(a,b,c)$, let $u=a-b$, $v=b-c$, and introduce vector
variables $x_0,x_1,x_2$ and contragredient variables $y_0,y_1,y_2$.
Use the operators
\begin{equation}
E_{ij}=x_i\frac{\partial}{\partial x_j}
        -y_j\frac{\partial}{\partial y_i}.
\label{eq-iii-eq-tail15-septic-4}
\end{equation}
The vector $h_\lambda=x_0^u y_2^v$, with determinant twist
$\det^b$, is highest of weight $\lambda$. Its generated
characteristic-zero module is $S_\lambda E$ and has dimension
\[
 d_\lambda=
 \frac{(a-b+1)(b-c+1)(a-c+2)}2 .
\]
Indeed a highest vector in a finite-dimensional completely reducible
representation generates its irreducible highest-weight module.
The weight of $x^\alpha y^\beta$ after this twist is
$(b,b,b)+\alpha-\beta$.

Define a finite basis without any tableau-projection convention.
Starting at $h_\lambda$, enumerate chronological lowering words
breadth first, testing
\[
 F_1=x_1\partial_{x_0}-y_0\partial_{y_1},
 \qquad F_2=x_2\partial_{x_1}-y_1\partial_{y_2}
\]
in this order. In each weight retain a word exactly when its integral
coefficient vector increases rank modulo $101$. All selected weight
minors are nonzero modulo $101$, and exactly $d_\lambda$ words are
retained. These integral vectors are therefore a complete
rational basis, with selected coordinate minors invertible over
$\mathbb Z_{(101)}$.

For a pair in \eqref{eq-iii-eq-tail15-septic-3}, form the entire weight-$\nu$ tensor basis from
these words and the $36$ ordinary monomials of $V_7$. Order it by
word index, then septic index. Stack the two simple raising equations,
with each target tensor basis ordered in the same way.
Their exact rational common kernel has dimension one by Pieri.
Choose pivot columns by reduced row echelon form and pivot rows from
the transpose of those columns. The resulting minor has rank one
less than the entire source weight-space dimension and is a unit
modulo $101$. Set the unique free coordinate to $1$, solve over
$\mathbb Q$, clear the positive common denominator, and divide by
the positive greatest common divisor.

This defines a primitive integral combination of lowering words
times septic monomials. Both raising derivatives vanish exactly
over $\mathbb Z$ in the polynomial model \eqref{eq-iii-eq-tail15-septic-4}, and every
monomial has the specified weight $\nu$. The following table
lists all $20$ systems. Here $k_\lambda$ is the complete
multiplicity of $\lambda$ in $K$, $n$ is the entire tensor
weight-space dimension, and the last column is the selected
raising determinant modulo $101$.
\begin{longtable}{c c|rrrr}
 $\lambda$&$\nu$&$k_\lambda$&$n$&$\operatorname{rank}$&
 $\det\bmod101$\\ \hline
 \endfirsthead
 $\lambda$&$\nu$&$k_\lambda$&$n$&$\operatorname{rank}$&
 $\det\bmod101$\\ \hline
 \endhead
(13,12,8)&(15,13,12)&1&30&29&85\\
(13,13,7)&(15,13,12)&1&21&20&39\\
(14,11,8)&(15,14,11)&3&40&39&66\\
(14,12,7)&(15,14,11)&3&45&44&11\\
(14,12,7)&(15,13,12)&3&57&56&15\\
(14,13,6)&(15,14,11)&2&42&41&36\\
(14,13,6)&(15,13,12)&2&49&48&8\\
(14,14,5)&(15,14,11)&1&28&27&89\\
(15,10,8)&(15,15,10)&4&36&35&9\\
(15,11,7)&(15,15,10)&4&50&49&49\\
(15,11,7)&(15,14,11)&4&70&69&34\\
(15,12,6)&(15,15,10)&5&60&59&11\\
(15,12,6)&(15,14,11)&5&78&77&67\\
(15,12,6)&(15,13,12)&5&92&91&27\\
(15,13,5)&(15,15,10)&4&63&62&91\\
(15,13,5)&(15,14,11)&4&77&76&23\\
(15,13,5)&(15,13,12)&4&85&84&65\\
(15,14,4)&(15,15,10)&3&56&55&2\\
(15,14,4)&(15,14,11)&3&64&63&81\\
(15,15,3)&(15,15,10)&2&36&35&32\\
\end{longtable}
The largest such source space has only $92$ coordinates.

Map $h_\lambda$ to each of the previously certified integral
highest vectors of its multiplicity space in $K$. This is an
equivariant isomorphism on each generated irreducible copy.
Applying the same lowering words and integer Pieri coefficients
therefore gives characteristic-zero highest vectors in
$K\otimes V_7$. The complete multiplicities in \eqref{eq-iii-eq-tail15-septic-2} prove
that these are precisely the entire relevant highest spaces.
The finite argument uses integral vectors and unit
coordinate minors; it does not assume modular semisimplicity.

\paragraph{The symmetric septic map and every cancellation.}
With the harmless common minus sign removed, let
\begin{equation}
x^\alpha\longmapsto
 \sum_{\substack{\beta\le\alpha\\|\beta|=2}}
 \binom{\alpha}{\beta} C_{7,\alpha-\beta}\ell^\beta
\label{eq-iii-eq-tail15-septic-5}
\end{equation}
be the second centered coefficient. Apply it to the sole $C_9$
factor in $K$ and multiply the new septic with the existing septic.
After passage to $Q$, this defines
\begin{equation}
D:K\otimes V_7\longrightarrow \operatorname{Sym}^2(V_7)\otimes Q .
\label{eq-iii-eq-tail15-septic-6}
\end{equation}

There are $666$ unordered septic pairs. For each source weight
$\nu$ in \eqref{eq-iii-eq-tail15-septic-2}, take all pairs with nonnegative residual
$T$ weight. Their union consists of $139$ complete weight blocks
of the quadratic-cancellation map defining $J$.
Every one of their $48\,438$ ordinary source columns is included.
The previous $91$ blocks, including their coordinate orders,
pivot choices, full matrices, and determinant residues, have the same entries. The $48$ additional blocks appear in the table below.

For every used weight $w$, its complete matrix $A_w$ has a unit
minor on all source columns. With its selected pivot rows $R_w$
and complementary rows $F_w$, use the full quotient projection
\begin{equation}
\pi_w(z)=z_{F_w}-
 (A_w)_{F_w}\bigl((A_w)_{R_w}\bigr)^{-1}z_{R_w}.
\label{eq-iii-eq-tail15-septic-7}
\end{equation}
It is defined over $\mathbb Z_{(101)}$, kills every source column,
and gives the characteristic-zero quotient. Both inverse
identities and the full annihilation identity hold in every block.

Now take a universal centered relation and inspect the coefficient
of $\ell$ degree $2$, $C_8$ degree $3$, and $C_7$ degree $2$.
Its $q=1$ contribution is exactly \eqref{eq-iii-eq-tail15-septic-6} on the septic-degree-one
part of $K$, with its $U_6$ coefficient unchanged.
Its $q=2$ contribution has $p=1$ and is the entire space
\[
 \operatorname{Sym}^2(V_7)\otimes (U_6)_5\otimes J .
\]
Projection to $Q$ removes all such cancellations.

There are no other contributions. Terms with $q\ge3$ start in
$\ell$ degree at least $3$; the $q=0$ part is already zero; a
different $p$ at $q=1$ has a different $C_8$ degree.
The septic-degree-zero part of $K$ produces septic degree $1$,
rather than $2$, and was already eliminated separately.
No septic degree at least $2$ is possible in the $K$ input,
because its lower residual weight is only $12$.
Thus its remaining coefficient $F_{3,1,1}$ satisfies
\begin{equation}
(D\otimes\operatorname{id}_{(U_6)_5})(F_{3,1,1})=0 .
\label{eq-iii-eq-tail15-septic-8}
\end{equation}

\paragraph{The three complete rank witnesses.}
Assemble every ordinary output coefficient of \eqref{eq-iii-eq-tail15-septic-5}, then apply
every full quotient projection \eqref{eq-iii-eq-tail15-septic-7}. The resulting matrices
give the following nonzero selected minors:
\begin{equation}
\begin{array}{c|rrrrrr}
 \nu&\text{source}&\text{lower}&
 \text{raw rows}&\text{quotient rows}&\operatorname{rank}&
 \det\bmod101\\ \hline
(15,15,10)&22&2&379029&120614&22&15\\
(15,14,11)&25&1&421539&136128&25&66\\
(15,13,12)&16&1&444333&144524&16&59\\
\end{array}
\label{eq-iii-eq-tail15-septic-9}
\end{equation}
All entries are reductions of characteristic-zero maps
with denominators prime to $101$. Hence the selected determinants
are nonzero over $\mathbb Q$. The map $D$ is therefore injective
on each of the three entire highest multiplicity spaces that
can pair with \eqref{eq-iii-eq-tail15-septic-1}. Equation \eqref{eq-iii-eq-tail15-septic-8} forces their complete
$2\cdot22+25+16=85$-dimensional multiplicity contribution to vanish.
This proves the lemma.
\end{proof}

\paragraph{Coordinate order and complete exact checks.}
Use the monomial order $\alpha=(a,b,j-a-b)$, increasing in $a$
then $b$, and the ordinary factor codes from the preceding lemma.
For an unordered septic pair $i\le j$, set $s=i+64j$ and sort
pairs by this numeric code. Within each pair sort all $T$ codes
numerically. The combined output code is $2^{24}s$ plus the
$T$ code. The latter is below $2^{21}$, so the encoding is injective.

For each target $\nu$, order source columns by increasing
$\lambda$, then by its complete highest-copy order. The unique
primitive Pieri vector for $(\lambda,\nu)$ has the normalization
specified above. Choose pivot output rows from the transposed
reduced row-echelon matrix, then pivot source columns from the
selected rows. These rules specify every square in \eqref{eq-iii-eq-tail15-septic-9}.

All source word bases and all primitive highest identities are
checked exactly in \eqref{eq-iii-eq-tail15-septic-4}. They generate the same selected words
under independent breadth-first coefficient selection.
The source polynomials are reconstructed modulo $101$
from the specified integral words; all $63$ complete columns
are checked. Their nonzero residue terms total $10\,721\,721$.
The characteristic-zero highest identities follow from the exact
polynomial model and the equivariant isomorphisms to the kernel copies, not from modular vanishing.

The complete finite matrices contain $31\,247\,228$ cancellation
entries, $25\,986\,441$ raw coupled entries, and
$8\,369\,092$ quotient entries. Every entry is reconstructed,
all $139$ full-source-column minors and quotient identities are
verified, and fraction-free condensation independently gives
all three determinant residues in \eqref{eq-iii-eq-tail15-septic-9}.
For a raw output row, a separate predecessor formula retains
one of the two septics and recovers the other nonic as
$\alpha=\gamma+\beta$. It sums both possibilities when the
septics differ and uses one when they coincide. This agrees
with forward expansion of \eqref{eq-iii-eq-tail15-septic-5}, including all ordinary
polynomial multiplicities.

\paragraph{The additional cancellation blocks.}
Together with the $91$ blocks of the preceding lemma,
these $48$ rows are the full $139$-weight scope. Here $N_w$
is the complete source-column count, $M_w$ the complete target-row
count, and the final column the selected determinant on all
$N_w$ source columns.
\begin{longtable}{c|rrrr}
 $w$&$N_w$&$M_w$&$M_w-N_w$&$\det\bmod101$\\ \hline
 \endfirsthead
 $w$&$N_w$&$M_w$&$M_w-N_w$&$\det\bmod101$\\ \hline
 \endhead
(1,13,12)&99&114&15&87\\
(1,14,11)&96&110&14&20\\
(1,15,10)&90&103&13&1\\
(2,12,12)&184&238&54&31\\
(2,13,11)&180&232&52&77\\
(2,14,10)&172&221&49&80\\
(2,15,9)&156&199&43&21\\
(3,11,12)&276&380&104&78\\
(3,12,11)&276&380&104&45\\
(3,13,10)&266&365&99&77\\
(3,14,9)&246&335&89&16\\
(3,15,8)&216&292&76&29\\
(4,10,12)&371&533&162&84\\
(4,11,11)&377&542&165&2\\
(4,12,10)&371&533&162&29\\
(4,13,9)&347&495&148&4\\
(4,14,8)&311&440&129&86\\
(4,15,7)&262&366&104&87\\
(5,9,12)&449&660&211&74\\
(5,10,11)&470&694&224&64\\
(5,11,10)&470&694&224&49\\
(5,13,8)&407&594&187&100\\
(5,14,7)&350&504&154&53\\
(5,15,6)&286&405&119&18\\
(6,8,12)&504&753&249&73\\
(6,9,11)&544&817&273&47\\
(6,14,6)&366&531&165&99\\
(6,15,5)&286&405&119&10\\
(7,7,12)&520&780&260&59\\
(7,8,11)&584&885&301&48\\
(7,15,4)&262&366&104&53\\
(8,6,12)&504&753&249&66\\
(8,7,11)&584&885&301&98\\
(9,5,12)&449&660&211&93\\
(9,6,11)&544&817&273&85\\
(10,4,12)&371&533&162&89\\
(10,5,11)&470&694&224&71\\
(11,3,12)&276&380&104&15\\
(11,4,11)&377&542&165&13\\
(12,2,12)&184&238&54&45\\
(12,3,11)&276&380&104&17\\
(13,1,12)&99&114&15&75\\
(13,2,11)&180&232&52&13\\
(14,0,12)&37&37&0&99\\
(14,1,11)&96&110&14&51\\
(14,2,10)&172&221&49&27\\
(15,0,11)&35&35&0&64\\
(15,1,10)&90&103&13&67\\
\end{longtable}

\subsection{Four leading maps with five high-degree factors}
\label{sec-iii-subsec-tail-fifteen-five-factor}

Put $V_j=\operatorname{Sym}^j E$, where $\dim E=3$, and put
$B=\operatorname{Sym}(V_2\oplus\cdots\oplus V_7)$.  We use the tensor coefficient coordinates fixed above, indexed by the ordinary
monomial basis with exponents triples $\alpha\in\mathbb Z_{\geq0}^3$ with
$|\alpha|=j$.  In this basis the first nonic coefficient is the map
\[
 C_{9,\alpha}\longmapsto
 \sum_{i=0}^2\alpha_i C_{8,\alpha-e_i}\ell_i.
\]
Applying it to every nonic factor defines
\[
 \mu_{p,q}:\operatorname{Sym}^p(V_8)\otimes\operatorname{Sym}^q(V_9)
 \longrightarrow
 \operatorname{Sym}^{p+q}(V_8)\otimes\operatorname{Sym}^q(E).
\]
For a partition $\nu$ with $\nu_1\leq15$, write
$\nu^c=(15-\nu_3,15-\nu_2,15-\nu_1)$.  Let $m$, $t$, and $b$ denote,
respectively, the multiplicities of $S_\nu E$ in the source and target of
$\mu_{p,q}$ and of $S_{\nu^c}E$ in $B$.

\begin{lemma}\label{lem-iii-lem-tail-fifteen-five-factors}
For $p+q=5$, $p,q>0$, the entire list of source types with $b>0$ is the
four-row table below.  On each listed highest-weight space the rank of
$\mu_{p,q}$ is $\min(m,t)$.  Consequently these four types contribute at
most $26$ to the leading-kernel allowance for character $\det^{15}$,
reducing their full source allowance $56$ by $30$.
\[
\begin{array}{cc|c|rrr|r|rr|r}
 p&q&\nu&m&t&b&r&\Delta_S&\Delta_I&b(m-r)\\ \hline
 2&3&(15,15,13)&10&8&1&8&49&26&2\\
 3&2&(15,15,12)&18&8&1&8&86&85&10\\
 4&1&(15,13,13)&4&2&1&2&72&34&2\\
 4&1&(15,15,11)&12&6&2&6&60&40&12
\end{array}
\]
Here $\Delta_S$ and $\Delta_I$ are nonzero determinants modulo $101$ of
source evaluation minors of order $m$ and image evaluation minors of
order $r$, respectively.
\end{lemma}

\begin{proof}
We first justify a finite evaluation construction that avoids expanding
the coefficient polynomials.  For any $n$ and $e\leq r$, evaluation on
the assignments
\[
 C_{n,\alpha}=\sum_{s=1}^r b_s v_s^\alpha
 \qquad (v_s\in E^*,\ b_s\in\mathbb C)
\]
is injective on homogeneous coefficient polynomials of degree $e$.
Indeed, the coefficient of $b_1\cdots b_e$ in a vanishing restriction
is $e!$ times the symmetric polarization of that polynomial evaluated
on the $e$ pure powers.  Pure powers span the symmetric power, so
multilinearity forces the polarization, and hence the polynomial, to
vanish.  Applying this argument separately to two independent sets of
variables proves the corresponding statement for any fixed bidegree.
Thus five weighted powers suffice both for the source bidegrees here
and, coefficientwise in $\ell$, for the octic degree five in the
target.  The ranks below follow from explicit nonzero minors; no
generic-rank assumption is required.

For completeness, the character calculation uses the products
\[
 H_j(z;x)=\prod_{|\alpha|=j}(1-zx^\alpha)^{-1},
 \qquad
 H_B(x)=\prod_{j=2}^7\prod_{|\alpha|=j}(1-x^\alpha)^{-1}.
\]
The source and target characters are the coefficients of $z^p w^q$ in
$H_8(z;x)H_9(w;x)$ and of $z^5 w^q$ in
$H_8(z;x)H_1(w;x)$, respectively.  For a character $f$ the multiplicity
of $S_\nu E$ is
\[
 \sum_{\sigma\in\mathfrak S_3}\operatorname{sgn}(\sigma)
 [x^{\nu+\rho-\sigma\rho}]f(x),\qquad \rho=(2,1,0).
\]
Applying this same formula to $H_B$ at $\nu^c$ gives the four rows
displayed above.  All partitions of the required source weight with
$\nu_1\leq15$ are included.  The profile $(1,4)$ has weight $44$ and
therefore a lower partner of weight one, absent from $B$; the other
three profile source allowances are $10$, $18$, and $28$.

We next describe integral highest vectors.  Let
$z_1,\ldots,z_5$ be three-component vector variables.  For
$1\leq h\leq3$ and $i_1<\cdots<i_h$, set
\[
 [i_1\cdots i_h]
 =\det\big((z_{i_s})_{r-1}\big)_{1\leq r,s\leq h}.
\]
A product $F$ of these initial-row minors, of content
$(8^p,9^q)$ and row weight $\nu$, is an integral highest vector.
Both simple raising derivations annihilate each factor by the
repeated-row determinant identity.  The integral equivariant map
that identifies the first $p$ tensor factors with commuting octic
generators and the last $q$ with commuting nonic generators sends
$F$ to a highest vector in the required source.  This map identifies
ordinary tensor monomials directly, without an averaging factor.

The candidate products are enumerated from semistandard tableaux of
shape $\nu$ and content $(8^p,9^q)$, equivalently from their horizontal
strip chains.  Sort the entries within each column and sort the list
of columns lexicographically.  Under permutations of the first $p$
labels and of the last $q$ labels retain the least resulting column
list, with the determinant signs included; discard a list with an
odd-sign stabilizer.  Order the retained lists lexicographically.
Only their highest-vector property is needed: a positive evaluation
minor together with the exact character $m$ proves completeness,
independently of a spanning assertion about these candidates.

Each sample consists of five vectors $v_s$ and five weights $b_s$,
five independent vectors $w_s$ and five weights $c_s$, and $\ell$.
Substitution of
\[
 C_{8,\alpha}=\sum_{s=1}^5 b_s v_s^\alpha,
 \qquad C_{9,\alpha}=\sum_{s=1}^5 c_s w_s^\alpha
\]
evaluates the projected source vector as
\[
 \sum_{\sigma\in\{1,\ldots,5\}^5}
 \left(\prod_{i=1}^p b_{\sigma_i}\right)
 \left(\prod_{i=p+1}^5 c_{\sigma_i}\right)
 F(v_{\sigma_1},\ldots,v_{\sigma_p},
   w_{\sigma_{p+1}},\ldots,w_{\sigma_5}).
\]
The evaluation of its leading image is the coefficient of
$\epsilon_1\cdots\epsilon_q$ in
\[
 \sum_{\sigma\in\{1,\ldots,5\}^5}
 \left(\prod_{i=1}^5 b_{\sigma_i}\right)
 F(v_{\sigma_1},\ldots,v_{\sigma_p},
   v_{\sigma_{p+1}}+\epsilon_1\ell,\ldots,
   v_{\sigma_5}+\epsilon_q\ell).
\]
For a single nonic monomial the coefficient of $\epsilon$ is
$\sum_i\alpha_i v^{\alpha-e_i}\ell_i$, exactly the stipulated first
nonic coefficient.  The separate epsilon variables therefore give
the formula on every tensor monomial, including those whose nonic
factors become equal after projection.  There is no missing
factorial.  In an initial-row determinant a term replacing two
columns by the same $\ell$ is zero.  Each such determinant consequently
has only a constant term and individual linear epsilon terms, and
the indicated coefficient can be calculated in
\[
 \mathbb F_{101}[\epsilon_1,\ldots,\epsilon_q]
 /(\epsilon_1^2,\ldots,\epsilon_q^2).
\]

Here is a deterministic specification of the finite samples and
minor choices.  Starting at the integer $s=2026112308$, replace $s$
by $1664525s+1013904223\pmod{2^{32}}$ before each draw.  A coordinate
draw is $s\bmod101$, and a weight draw is $1+(s\bmod100)$.
For each point draw the fifteen octic coordinates in vector order,
then the five octic weights, then the fifteen nonic coordinates, the
five nonic weights, and finally the three coordinates of $\ell$.
Process the four rows in increasing $(p,\nu)$ order and use $m+5$
successive points per row.  Form the source evaluation matrix with
point rows and the ordered candidate columns.  Use the first
independent columns in reduced row elimination modulo $101$, and
then the first independent rows of those columns, in the same
order.  The resulting $m$ columns are the source basis.  Apply the
same rule to their complete image evaluation matrix to select its
rank minor.

The four source matrices have respectively $1305$, $4048$, $549$,
and $3298$ entries; the four image matrices have $150$, $414$, $36$,
and $204$ entries.  Their complete $10004$ entries give the eight
nonzero minors in the table.  These are reductions of integral
polynomial evaluations at the displayed integer assignments.  A
nonzero minor modulo $101$ is therefore nonzero over $\mathbb Q$.
The source minors, together with the exact characters, prove that
the selected vectors are bases of the entire characteristic-zero
highest spaces.  The image minors give rank at least $r$; the exact
target character gives rank at most $\min(m,t)=r$.  No inference
from a modular rank deficiency is used.

Finally the weighted residual is
\[
 (10-8)+(18-8)+(4-2)+2(12-6)=26.
\]
It bounds the indicated leading-kernel contribution, without
identifying any of these residual directions as a universal
relation.  The decrease from the full allowance $56$ is $30$.
\end{proof}

\subsection{A filtered cubic coupling for the quadratic nonic component}
\label{sec-iii-subsec-tail-fifteen-mu22}

Let $H$ be the complete centered space of character $\det^{15}$ and
weighted degree $45$, and put $R=\ker(\Phi|_H)$.  Decompose an element of
$H$ by its coefficient degree $q$ in $C_9$, and define
\[
 R_2=\{F\in R:F_{q=1}=0\}.
\]
The degree-zero component already vanishes on $R$, by setting
$\ell=0$.  The condition defining $R_2$ means that the entire degree-one
component vanishes.  It is stronger than a restriction on one octic
profile.

Write $V_j=\operatorname{Sym}^j E$, $U=\operatorname{Sym}(V_2\oplus
\cdots\oplus V_6)$, and $B=U\otimes\operatorname{Sym}(V_7)$.  Let
$K_{22}$ be the sum of those isotypic summands of
\[
 \ker\bigl(\mu_{2,2}:\operatorname{Sym}^2(V_8)\otimes
 \operatorname{Sym}^2(V_9)\longrightarrow
 \operatorname{Sym}^4(V_8)\otimes\operatorname{Sym}^2(E)\bigr)
\]
that can pair with $B$ to character $\det^{15}$.  Thus $K_{22}$ denotes
this eligible summand, rather than the unrestricted kernel of the map.

\begin{lemma}\label{lem-iii-lem-tail-fifteen-mu22}
For every $F\in R_2$, the component of $F$ of octic degree two, nonic
degree two, and septic degree zero vanishes.  This eliminates the
entire $220$-dimensional allowance of septic degree zero in $K_{22}$.
The allowance of septic degree one in this component is $21$.
\end{lemma}

\begin{proof}
The coefficient of $\ell$-degree two in a relation in $R_2$ forces
its quadratic nonic component into the leading kernel.  The octic
profiles separate at this degree.  The complete eligible source
characters of $\mu_{2,2}$ are as follows; $m$ and $t$ are the source
and target multiplicities of $S_\nu E$, and $b$ is the multiplicity
of $S_{\nu^c}E$ in $B$, where
$\nu^c=(15-\nu_3,15-\nu_2,15-\nu_1)$.
\[
\begin{array}{c|rrrr}
 \nu&m&t&b&m-t\\\hline
 (12,12,10)&3&3&1&0\\
 (13,11,10)&3&3&12&0\\
 (13,12,9)&6&6&14&0\\
 (13,13,8)&3&3&15&0\\
 (14,10,10)&6&6&3&0\\
 (14,11,9)&9&8&16&1\\
 (14,12,8)&16&15&15&1\\
 (14,13,7)&11&10&14&1\\
 (14,14,6)&9&8&3&1\\
 (15,10,9)&12&11&12&1\\
 (15,11,8)&19&17&23&2\\
 (15,12,7)&22&20&24&2\\
 (15,13,6)&18&16&24&2\\
 (15,14,5)&14&12&14&2\\
 (15,15,4)&5&4&11&1\\
\end{array}
\]
The previously established leading minors attain rank $t$ in every
row.  Hence $K_{22}$ has fourteen highest copies in ten types, and
its full dimension is $1260$.  Its lower coefficients have weight
$45-2\cdot8-2\cdot9=11$, so only septic degrees zero and one occur.
These counts are obtained from the exact symmetric-power generating
products and the six-term Weyl character formula, including every
partition of weight $34$ with first part at most $15$ and nonzero
lower multiplicity.

Define the complete cancellation space
\[
 T=\operatorname{Sym}^3(V_8)\otimes\operatorname{Sym}^3(E),\qquad
 J=\operatorname{im}(\mu_{0,3}:\operatorname{Sym}^3(V_9)\to T),
 \qquad Q=T/J.
\]
The source of $\mu_{0,3}$ has dimension $29260$ and $T$ has dimension
$162150$.  The elementary pure-profile polarization argument proves
that $\mu_{0,3}$ is injective.  In the finite calculation below,
full-column minors also prove injectivity on every weight block used.

In the tensor coefficient coordinates, the first two nonic coefficients,
with the common sign of the second one suppressed, are
\[
 D_1(C_{9,\alpha})=\sum_{i=0}^2\alpha_i C_{8,\alpha-e_i}\ell_i,
 \qquad
 D_2(C_{9,\alpha})=\sum_{|\beta|=2}\binom{\alpha}{\beta}
 C_{7,\alpha-\beta}\ell^\beta.
\]
Terms with negative exponents are zero.  The positive convention for
its cubic coefficient sends $C_{9,\alpha}C_{9,\eta}$ to
\[
 D_1(C_{9,\alpha})D_2(C_{9,\eta})+
 D_2(C_{9,\alpha})D_1(C_{9,\eta}).
\]
In particular, both choices occur when the factors are equal.
Multiplying by the unchanged two octic factors gives an equivariant
map
\[
 \delta:K_{22}\longrightarrow V_7\otimes T,
 \qquad \bar\delta:K_{22}\longrightarrow V_7\otimes Q.
\]

For $F\in R_2$, examine the coefficient of $\ell$-degree three,
octic degree three, and septic degree one.  Its contribution from
the quadratic nonic component of septic degree zero is
$-\delta\otimes\operatorname{id}_U$.  The cubic nonic component of
octic degree zero contributes the entire space $V_7\otimes U\otimes
J$, so passing to $Q$ removes all its possible cancellations.  A
quadratic nonic term of octic degree three produces octic degree
four.  A quadratic nonic term already containing one septic produces
two septics.  All linear nonic terms vanish by the definition of
$R_2$, and nonic degree at least four starts in $\ell$-degree at
least four.  The other quadratic profiles have zero leading kernel
by the preceding leading-map results.  These are all possible
sources of the selected coefficient.  It follows that
$\bar\delta\otimes\operatorname{id}_U$ annihilates the component
specified in the lemma.

Here are the complete highest-space maps for $\bar\delta$.  The
columns $n_0$ and $n_1$ are the multiplicities of $S_{\nu^c}E$ in
$U$ and in $V_7\otimes U_4$, respectively.  The integer $N$ counts
all quotient coordinates of the indicated weight, including zero
rows; $k=m-t$ is the complete source multiplicity.
\[
\begin{array}{c|rrrrrrr}
 \nu&k&n_0&n_1&N&\operatorname{rank}&\Delta&kn_0\\\hline
 (14,11,9)&1&16&0&34700&1&17&16\\
 (14,12,8)&1&15&0&31339&1&80&15\\
 (14,13,7)&1&13&1&26373&1&47&13\\
 (14,14,6)&1&3&0&20610&1&28&3\\
 (15,10,9)&1&12&0&31392&1&9&12\\
 (15,11,8)&2&21&2&29200&2&39&42\\
 (15,12,7)&2&22&2&25225&2&97&44\\
 (15,13,6)&2&21&3&20179&2&87&42\\
 (15,14,5)&2&12&2&14822&2&97&24\\
 (15,15,4)&1&9&2&9850&1&89&9\\
\end{array}
\]
All determinants $\Delta$ are modulo $101$.  Their interpretation
over characteristic zero is given next.

Use the previously specified integral flag bases of the complete
source highest spaces.  Their unit coordinate minors and exact
characters make them bases of the highest lattices over
$\mathbb Z_{(101)}$: the inverse of a unit coordinate minor expresses
any integral highest vector in the rational span with coefficients
in this local ring.  In each row solve the selected rank-$t$ leading
minor over $\mathbb Q$, taking nonpivot source columns in increasing
order as free coordinates.  Clear denominators and divide each
resulting coordinate vector by its gcd.  Each vector has a unit
in its own free coordinate and zero in every other free coordinate.
Every full leading image and both simple raising operators vanish
on these polynomials over $\mathbb Z$.  Together with the exact
kernel dimension $m-t$, this proves that the fourteen vectors are
bases of the complete localized kernel highest spaces.  Their
integer polynomials have $103102$ nonzero terms in total.

For a weight $w$ of $T$, let $A_w$ be the complete matrix of
$\mu_{0,3}$, and let $A_R$ be its selected full-source minor.
The table below gives a nonzero determinant for every used $A_R$.
Let $F$ index the remaining target rows.  The quotient map
in the local ring is
\[
 \pi_w(x)=x_F-A_F A_R^{-1}x_R.
\]
It annihilates the whole image $J_w$, and its target is free over
$\mathbb Z_{(101)}$.  The matrix identities
$A_R^{-1}A_R=A_RA_R^{-1}=I$ and
$(A_FA_R^{-1})A_R=A_F$ hold with all columns present.  Reducing the
integral $\delta$ columns by these quotient coordinates gives the
matrices in the ten-row table.  Their positive minors give rank
$k$ over $\mathbb Q$.  Since $k$ is the entire kernel highest
multiplicity, $\bar\delta$ is injective on every eligible isotypic
summand.  Complete reducibility gives injectivity on all of
$K_{22}$, and tensoring with $U$ preserves it.

We specify the finite matrices and their orders explicitly.  For
degree $d$, order triples $(a,b,d-a-b)$ by increasing $a$, then
increasing $b$, and number them from zero.  Sort indices within an
ordinary symmetric monomial and encode $(i_0,\ldots,i_s)$ by
$\sum_j i_j64^j$.  The cubic source consists of all sorted triples
of the $55$ nonic labels.  The target consists of all sorted triples
of the $45$ octic labels, followed by a degree-three $\ell$ label
at position $64^3$.  Group by total triple weight and sort each
block by its numerical code.  Applying $D_1$ to each of the three
source factors defines every entry of $A_w$.  Its pivot rows are
the first pivots in reduced row elimination of $A_w^{\mathsf T}$,
with these orders fixed.  The quotient rows retain the unused
target rows in order.

The kernel columns retain the increasing free-source-column order.
For each kernel type, run through the $36$ septic labels $\gamma$
in their preceding order, retaining every nonnegative residual
weight $w=\nu-\gamma$.  Include every free target row in this block,
even when all its entries are zero, and concatenate the blocks in
septic order.  A joint row has code
$2^{24}\operatorname{index}(\gamma)+\operatorname{code}(T)$.
The selected coupling columns and rows are the first independent
ones in reduced elimination in this order.

There are $74$ distinct cancellation blocks, with $10680$ source
columns in total and $11508689$ entries.  The largest block has
$1671$ rows and $262$ columns.  The complete raw coupling matrices
have $401642$ entries, and their quotient matrices have $333116$.
For clarity, the full-column determinants and dimensions of all
cancellation blocks are displayed here; $s$, $t$, and $t-s$ are
respectively their complete source, target, and quotient dimensions.
\begin{longtable}{c|rrrr}
 $w$&$s$&$t$&$t-s$&$\det(A_R)\pmod{101}$\\\hline
\endfirsthead
 $w$&$s$&$t$&$t-s$&$\det(A_R)\pmod{101}$\\\hline
\endhead
 (7,11,9)&230&1453&1223&81\\
 (7,12,8)&214&1332&1118&96\\
 (7,13,7)&186&1144&958&77\\
 (7,14,6)&157&930&773&74\\
 (8,10,9)&255&1617&1362&25\\
 (8,11,8)&240&1516&1276&82\\
 (8,12,7)&214&1332&1118&79\\
 (8,13,6)&182&1101&919&22\\
 (8,14,5)&146&850&704&46\\
 (8,15,4)&111&609&498&37\\
 (9,9,9)&262&1671&1409&42\\
 (9,10,8)&255&1617&1362&89\\
 (9,11,7)&230&1453&1223&18\\
 (9,12,6)&201&1229&1028&57\\
 (9,13,5)&162&964&802&68\\
 (9,14,4)&126&703&577&26\\
 (9,15,3)&88&459&371&12\\
 (10,8,9)&255&1617&1362&41\\
 (10,9,8)&255&1617&1362&49\\
 (10,10,7)&238&1500&1262&38\\
 (10,11,6)&210&1297&1087&10\\
 (10,12,5)&174&1041&867&54\\
 (10,13,4)&136&771&635&80\\
 (10,14,3)&97&512&415&33\\
 (10,15,2)&63&295&232&66\\
 (11,7,9)&230&1453&1223&37\\
 (11,8,8)&240&1516&1276&65\\
 (11,9,7)&230&1453&1223&35\\
 (11,10,6)&210&1297&1087&24\\
 (11,11,5)&176&1064&888&23\\
 (11,12,4)&141&806&665&29\\
 (11,13,3)&101&543&442&5\\
 (11,14,2)&67&318&251&29\\
 (11,15,1)&35&145&110&64\\
 (12,6,9)&201&1229&1028&82\\
 (12,7,8)&214&1332&1118&35\\
 (12,8,7)&214&1332&1118&46\\
 (12,9,6)&201&1229&1028&9\\
 (12,10,5)&174&1041&867&70\\
 (12,11,4)&141&806&665&95\\
 (12,12,3)&104&556&452&35\\
 (12,13,2)&69&330&261&16\\
 (12,14,1)&37&153&116&87\\
 (12,15,0)&15&48&33&36\\
 (13,5,9)&162&964&802&34\\
 (13,6,8)&182&1101&919&99\\
 (13,7,7)&186&1144&958&68\\
 (13,8,6)&182&1101&919&92\\
 (13,9,5)&162&964&802&37\\
 (13,10,4)&136&771&635&69\\
 (13,11,3)&101&543&442&76\\
 (13,12,2)&69&330&261&87\\
 (13,13,1)&37&155&118&13\\
 (13,14,0)&15&49&34&14\\
 (14,4,9)&126&703&577&28\\
 (14,5,8)&146&850&704&44\\
 (14,6,7)&157&930&773&33\\
 (14,7,6)&157&930&773&45\\
 (14,8,5)&146&850&704&64\\
 (14,9,4)&126&703&577&23\\
 (14,10,3)&97&512&415&43\\
 (14,11,2)&67&318&251&85\\
 (14,12,1)&37&153&116&84\\
 (14,13,0)&15&49&34&76\\
 (15,3,9)&88&459&371&84\\
 (15,4,8)&111&609&498&19\\
 (15,5,7)&123&705&582&95\\
 (15,6,6)&130&743&613&68\\
 (15,7,5)&123&705&582&56\\
 (15,8,4)&111&609&498&7\\
 (15,9,3)&88&459&371&83\\
 (15,10,2)&63&295&232&35\\
 (15,11,1)&35&145&110&54\\
 (15,12,0)&15&48&33&52\\
\end{longtable}

For an independent coefficient reconstruction, start from an output
row with octic triple, cubic $\ell$ exponent $\beta$, and septic
exponent $\gamma$. Choose each distinct possible extra octic $r$
after deleting the unchanged octic pair. For every $i$ with
$\beta_i>0$, the two nonic predecessors are
$\alpha=r+e_i$ and $\eta=\gamma+\beta-e_i$, with coefficient
$\alpha_i\binom{\eta}{\beta-e_i}$. Double this coefficient
exactly when the two nonics coincide. Summing these predecessors
reconstructs the same complete map as forward expansion. Similarly,
distributing the three $\ell$ axes over the output octics
reconstructs every cancellation matrix. These two methods agree on
all displayed entries, quotient projections, and determinant residues.

The count from the ten kernel types is
\[
 \sum_\nu k_\nu n_{0,\nu}=220,\qquad
 \sum_\nu k_\nu n_{1,\nu}=21.
\]
The injectivity just proved forces the first entire summand to
vanish for elements of $R_2$, proving the lemma.  The filtration
hypothesis is essential: outside $R_2$ a quadratic nonic component
can be a correction forced by a nonzero linear nonic component,
and no assertion of its vanishing has been made.
\end{proof}

\subsection{Complete correction systems with five high-jet factors}
\label{sec-iii-subsec-tail-fifteen-complete-corrections}

Put $V_j=\operatorname{Sym}^jE$, with $\dim E=3$, and
$U=\operatorname{Sym}(V_2\oplus\cdots\oplus V_6)$.  For $h=1,2,3$ set
$q_h=\lfloor(5+h)/2\rfloor$ and define
\[
 S_{h,q}=\operatorname{Sym}^{q-h}(V_7)\otimes
 \operatorname{Sym}^{5+h-2q}(V_8)\otimes\operatorname{Sym}^q(V_9),
 \qquad h\leq q\leq q_h,
\]
\[
 T_{h,k}=\operatorname{Sym}^{k-h}(V_7)\otimes
 \operatorname{Sym}^{5+h-k}(V_8)\otimes\operatorname{Sym}^k(E),
 \qquad h\leq k\leq q_h.
\]
Each source has five high-jet factors and weight $40+h$; its lower
factor has weight $5-h$.  The selected target coefficient has degrees
$k$ in $\ell$, $k-h$ in $C_7$, and $5+h-k$ in $C_8$.

Use the ordinary monomial convention
\[
 D_1(C_{9,\alpha})=\sum_{i=0}^2\alpha_iC_{8,\alpha-e_i}\ell_i,
 \qquad
 D_2(C_{9,\alpha})=\sum_{|\beta|=2}\binom{\alpha}{\beta}
 C_{7,\alpha-\beta}\ell^\beta.
\]
To compare this convention with the normalized coefficient forms,
write
\[
 C_j(x)=\sum_{|\alpha|=j}\binom j\alpha C_{j,\alpha}x^\alpha.
\]
For $|\alpha|=9$ and $|\beta|=k$, the factorial identity
\[
 \binom9k\binom k\beta
 \frac{\binom{9-k}{\alpha-\beta}}{\binom9\alpha}
 =\binom\alpha\beta
\]
shows explicitly why the form coefficients $9$ and $36$ become
$D_1$ and $D_2$ on ordinary generators; the second term has negative sign.

The first two nonic coefficients in the centered substitution are
$D_1$ and $-D_2$.  From a source with $q$ nonics, the $k$-th target
coefficient is the sum over all choices of $k-q$ slots receiving
$D_2$, with the other slots receiving $D_1$, and with common sign
$(-1)^{k-q}$.  It is zero unless $q\leq k\leq2q$.  These coefficients
define an equivariant triangular map
\[
 M_h:\bigoplus_{q=h}^{q_h}S_{h,q}
       \longrightarrow\bigoplus_{k=h}^{q_h}T_{h,k}.
\]
Every ordered-slot choice is included, also when nonic factors are
subsequently identified as equal commuting generators.

\begin{lemma}\label{lem-iii-lem-tail-fifteen-complete-corrections}
The map $M_h$ is injective on every isotypic summand that can pair
with $U_{5-h}$ to character $\det^{15}$.  The entire source and
target highest multiplicities, and full-source minors modulo $101$,
are given in the following table.  Entries in parentheses are in
increasing $q$ or $k$ order.
\[
\begin{array}{c|c|c|c|r|r|r}
 h&\nu&\mathbf m&\mathbf t
 &M&\text{rank}&\Delta\\\hline
1&(15,13,13)&(4,32,8)&(2,29,92)&44&44&78\\
1&(15,15,11)&(12,78,22)&(6,69,213)&112&112&99\\
2&(15,15,12)&(18,39)&(8,81)&57&57&78\\
3&(15,15,13)&(10,5)&(8,69)&15&15&29\\
\end{array}
\]
\end{lemma}

\begin{proof}
We first establish that these are complete correction systems for
actual relations.  Fix a lower monomial in $U_{5-h}$ and one of the
selected target degrees.  Since $k\leq4$, the constant nonic term
$\ell^9$ cannot occur.  If a nonic receives its third or later
coefficient, its output jet has degree at least $9-k$.  In every
selected row,
\[
 9-k>5-h.
\]
Such a jet is neither $C_7$ nor $C_8$ and cannot occur in the fixed
lower monomial of weight $5-h$.  Therefore every contributing
nonic receives $D_1$ or $-D_2$.  Each replacement preserves the
number of high-jet factors, so every source has five.  If its
numbers of septics, octics, and nonics are $r,p,q$, they satisfy
\[
 r+p+q=5,\qquad 7r+8p+9q=40+h.
\]
Their complete nonnegative solution set is
$r=q-h$, $p=5+h-2q$, $h\leq q\leq q_h$.  The lower variables are
unchanged and independent.  Thus every possible correction source
has been retained.

For $h=1$, these sources are
\[
 \begin{aligned}
 A&=\operatorname{Sym}^4(V_8)\otimes V_9,\\
 B&=V_7\otimes\operatorname{Sym}^2(V_8)\otimes\operatorname{Sym}^2(V_9),\\
 C&=\operatorname{Sym}^2(V_7)\otimes\operatorname{Sym}^3(V_9).
 \end{aligned}
\]
Their selected degrees $(\deg_\ell,\deg_{C_8},\deg_{C_7})$ are
$(1,5,0),(2,4,1),(3,3,2)$.  In particular, the full $78$- or
$32$-dimensional highest space of $B$ is present, including every
quadratic correction forced by $A$; $C$ contains every cubic
correction forced by $B$.  For $h=2$ the sources are
$\operatorname{Sym}^3(V_8)\otimes\operatorname{Sym}^2(V_9)$ and
$V_7\otimes V_8\otimes\operatorname{Sym}^3(V_9)$, with selected
degrees $(2,5,0),(3,4,1)$.  For $h=3$ they are
$\operatorname{Sym}^2(V_8)\otimes\operatorname{Sym}^3(V_9)$ and
$V_7\otimes\operatorname{Sym}^4(V_9)$, with selected degrees
$(3,5,0),(4,4,1)$.

The exact lower characters are
\[
 U_4=2S_{(4)}E\oplus S_{(2,2)}E,\qquad
 U_3=S_{(3)}E,\qquad U_2=S_{(2)}E.
\]
The partner of a source type $\nu$ is
$\nu^c=(15-\nu_3,15-\nu_2,15-\nu_1)$; hence these lower characters
leave exactly the four rows in the lemma.  All source and target
multiplicities follow from the symmetric-power products
\[
 H_j(z;x)=\prod_{|\alpha|=j}(1-zx^\alpha)^{-1}
\]
and the full six-term Weyl extraction
\[
 \sum_{\sigma\in\mathfrak S_3}\operatorname{sgn}(\sigma)
 [x^{\nu+\rho-\sigma\rho}]f(x),\qquad \rho=(2,1,0).
\]
Every partition of weight $40+h$ with first part at most $15$ and
nonzero lower partner is included.  Coordinate truncation at $17$
preserves all required coefficients, since all generating-product
weights are nonnegative.

We describe integral highest vectors and exact finite evaluations.
Use five vector variables $z_0,\ldots,z_4$.  For
$0\leq i_1<\cdots<i_t\leq4$, $1\leq t\leq3$, let
\[
 [i_1\cdots i_t]=\det\bigl((z_{i_s})_{r-1}\bigr)_{1\leq r,s\leq t}.
\]
A product $F$ of these initial-row minors is an integral highest
vector.  Both simple raising derivations kill each factor by the
repeated-row determinant identity.  The equivariant projection
that replaces a tensor monomial in slot $i$ by the corresponding
jet generator of degree $d_i$ gives an actual highest vector in
$S_{h,q}$.  This is ordinary multiplication of generators, with
no averaging factor.

The candidate products are specified by horizontal-strip chains
from the empty shape to $\nu$, of successive strip sizes equal
to the ordered slot degrees $(7^{q-h},8^{5+h-2q},9^q)$.  Read their
tableau columns as initial-row minors.  Sort entries in each column
and sort the column list lexicographically.  Under permutations
within each equal-degree slot group retain the least column list,
including determinant signs; discard a list with an odd-sign
stabilizer.  Order the remaining lists lexicographically.  Their
highest-vector property is intrinsic.  Completeness will follow
from positive source minors of the exact character sizes, so no
spanning claim about candidate enumeration is required.

Here is the complete source-basis table.  The ordered slot degrees
are shown; $m$ is the full highest multiplicity, $b$ its lower
partner multiplicity, $c$ the number of candidate products, $n$
the number of evaluation points, and $\Delta_S$ the source minor
modulo $101$.
\[
\begin{array}{cc|c|c|rrrrr}
 h&q&(d_0,d_1,d_2,d_3,d_4)&\nu&m&b&c&n&\Delta_S\\\hline
1&1&(8,8,8,8,9)&(15,13,13)&4&1&61&9&48\\
1&2&(7,8,8,9,9)&(15,13,13)&32&1&112&37&30\\
1&3&(7,7,9,9,9)&(15,13,13)&8&1&69&13&72\\
1&1&(8,8,8,8,9)&(15,15,11)&12&2&194&17&75\\
1&2&(7,8,8,9,9)&(15,15,11)&78&2&278&83&51\\
1&3&(7,7,9,9,9)&(15,15,11)&22&2&176&27&41\\
2&2&(8,8,8,9,9)&(15,15,12)&18&1&176&23&77\\
2&3&(7,8,9,9,9)&(15,15,12)&39&1&187&44&13\\
3&3&(8,8,9,9,9)&(15,15,13)&10&1&87&15&64\\
3&4&(7,9,9,9,9)&(15,15,13)&5&1&94&10&67\\
\end{array}
\]

For $j=7,8,9$ take five independent vectors $v_{j,s}$ and scalar
weights $b_{j,s}$, and assign
\[
 C_{j,\alpha}=\sum_{s=1}^5 b_{j,s}v_{j,s}^{\alpha}.
\]
The projected value of $F$ is exactly the sum over all $5^5$ slot
assignments of its value on the assigned vectors, multiplied by
the five slot weights.  For a nonic replacement pattern
$(c_1,\ldots,c_q)\in\{1,2\}^q$, a nonic slot uses a vector from
the degree $9-c_i$ set, replaces it in $F$ by
$v+\epsilon_i\ell$, and takes the coefficient of
$\epsilon_i^{c_i}$.  Taking the coefficient of
$\prod_i\epsilon_i^{c_i}$ in the whole product gives exactly its
$D_1,D_2$ contribution, including all repeated-factor
multiplicities.  Sum the patterns of total $k$ with sign
$(-1)^{k-q}$ to obtain the selected coefficient of $\Phi$.

For a single monomial this identity is the ordinary binomial
expansion, so no factorial is omitted.  Each initial-row minor is
jointly affine in the epsilon variables: replacing two columns
by the same $\ell$ gives zero.  Its constant and individual linear
terms therefore suffice; products are calculated modulo
$\epsilon_i^{c_i+1}$.  At most sixteen epsilon states and $3125$
slot assignments are needed.  These are finite exact evaluations
of integral highest vectors.

Weighted five-power assignments are faithful on coefficient degree
at most five.  Indeed, if a degree-$e$ coefficient polynomial
vanishes on every $\sum_s b_sv_s^j$, with $e\leq5$, its coefficient
of $b_1\cdots b_e$ is $e!$ times its symmetric polarization on
pure powers.  Pure powers span, so the polynomial vanishes.
Apply this separately to the independent jet spaces.  The ranks
here are established by explicit minors, without a generic-rank
inference from this faithfulness statement.

For an exact specification of the samples, start at the integer
state $2026112310$ and replace the state, before each draw, by
$1664525\,\mathrm{state}+1013904223\pmod{2^{32}}$.  A coordinate
is the state modulo $101$, and a weight is one plus the state
modulo $100$.  Each point draws, for degree $7$ and then $8$ and
$9$, the fifteen vector coordinates in vector order and then the
five weights, followed by the three coordinates of $\ell$.
Process the source profiles in increasing $(h,\nu,q)$ order,
using $m+5$ successive points per source.  Retain the pivot columns
of their full candidate evaluation matrix in reduced row
elimination modulo $101$, then the pivot rows of the transpose
of these columns.  This gives the $m$ basis vectors and the
source minors displayed above.

Continue the same state stream for the coupled systems in
increasing $(h,\nu)$ order.  In each system concatenate the source
bases in increasing $q$ order.  For each $k$ in increasing order,
use $M+5$ further points, where $M$ is the full direct-sum source
multiplicity, and concatenate their rows.  Select the coupled
minor by the same column-then-row rule.  The resulting evaluation
row counts for the four systems in the lemma are respectively
$147,351,124,40$.  They are sampling dimensions; the actual target
highest multiplicities are those already given in the table.

All $51235$ candidate-source entries and all $53448$ coupled
entries, including zero blocks, are determined by these formulas.
They give the ten source minors and four full-source coupled
minors displayed above.  Determinants can be evaluated by Leibniz
sums, epsilon derivatives by cofactors, and their products by
balanced convolution of exponent tuples with explicit truncation.
All arithmetic is integral before reduction.  Each initial-row determinant has
order at most three, and
the weighted evaluation sum contains $3125$ terms.  The products
are reduced modulo $101$ after each multiplication or summation.

A nonzero determinant modulo $101$ is a nonzero rational
polynomial evaluation determinant.  Each source minor therefore
proves independence of $m$ actual characteristic-zero highest
vectors; the exact character proves completeness.  Each coupled
minor has the entire direct-sum source size, proving injectivity
on that highest space.  Equivariance and characteristic-zero
complete reducibility prove injectivity on its full isotypic
summand.  Tensoring with the lower partner multiplicity preserves
this conclusion.  This establishes the lemma without a modular
highest-space or modular-semisimplicity assumption.
\end{proof}

\subsection{The septic part of the quadratic kernel}
\begin{corollary}\label{lem-iii-lem-tail-fifteen-mu22-septic}
For every relation in $R_2$, the component of octic degree two,
nonic degree two, and septic degree one vanishes. This eliminates
its entire $21$-dimensional relative-invariant allowance.
\end{corollary}
\begin{proof}
This is the full $B$ component of $M_1$ in
Lemma~\ref{lem-iii-lem-tail-fifteen-complete-corrections}. The selected
coefficient equations of any relation include the entire $A,B,C$
system, so its injectivity forces $B=0$. Equivalently, on the
leading kernel $K_{22}\otimes V_7$, the cubic coefficient modulo
the complete cubic-nonic image is injective: if that coefficient
could be canceled, a choice of the full $C$ source would give
$M_1(0,B,C)=0$, and hence $B=0$. Its two relevant highest weights
are $(15,15,11)$ and $(15,13,13)$, of multiplicities nine and three;
the lower multiplicities two and one give $2\cdot9+3=21$.
\end{proof}

\subsection{From leading ranks to the complete kernel}

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-tail-fifteen-bound}]
Write $F=F_0+\cdots+F_5\in H$ by degree in $C_9$.
The constant $\ell$ coefficient of $\Phi(F)$ is $F_0$, so $F_0=0$ in
the restriction kernel.  The equations in $\ell$ degrees one through
four are block lower triangular, with diagonal blocks $D_q$ equal to
the direct sums of $\mu_{p,q}$ tensored with their lower coefficient
spaces.  Different $p$ values have different output $C_8$ degrees.
The kernel dimension of a block lower triangular system is at most the
sum of its diagonal kernel dimensions: after earlier source blocks are
fixed, two lifts differ by a vector in the next diagonal kernel.
Additional $\ell$ coefficients can only decrease the kernel.

For completeness, the elementary diagonal injections have direct tensor
proofs. Realize an element of $\operatorname{Sym}^q(\operatorname{Sym}^nE)$
as a polynomial in vector variables $x_1,\ldots,x_q$, separately of degree
$n$ and symmetric in the $q$ blocks. Introduce $y$ and put
\[
 D_i=\sum_a y_a\partial_{x_{i,a}},\qquad
 E_i=\sum_a x_{i,a}\partial_{y_a}.
\]
In the Fischer Hermitian inner product, in which a monomial $z^\alpha$
has squared norm $\alpha!$, one has $D_i^*=E_i$ and
$[E_i,D_i]=N_{x_i}-N_y$. Thus for bidegree $(a,b)$,
\[
 \|D_iG\|^2=\|E_iG\|^2+(a-b)\|G\|^2.
\]
Each $D_i$ is injective when $a>b$. Before applying the $i$th operator,
the degrees in $x_i,y$ are $n,i-1$. Consequently $D_q\cdots D_1$ is
injective when $q\le n$. Its output remains symmetric in the $x_i$ and
is exactly the natural map to
$\operatorname{Sym}^q(\operatorname{Sym}^{n-1}E)\otimes\operatorname{Sym}^qE$,
up to a nonzero normalization. Taking $n=9$ proves all the required
$\mu_{0,q}$ injections. This is the polynomial polarization mechanism
in \citet[Section~5]{Ikenmeyer2015}, here with its complete argument.

For $\mu_{1,1}$, embed $\operatorname{Sym}^8E\otimes\operatorname{Sym}^9E$
in $E^{\otimes17}$. Split the slots into blocks $I,J',\{r\}$ of sizes
$8,8,1$, and write $J=J'\cup\{r\}$. A source tensor $T$ is invariant
under permutations of $I$ and $J$. If its image is zero, then
$\tau T=-T$, where $\tau$ exchanges $I,J'$ and fixes $r$.
Conjugating permutations of $J$ by $\tau$ shows that $T$ is also
invariant under permutations of $I\cup\{r\}$. Those two symmetric
groups generate the full symmetric group on all seventeen slots:
they contain every transposition joining $r$ to another slot.
It follows that $\tau T=T$, hence $T=0$. Both injections remain
injective after tensoring with the lower coefficient algebra.

The finite rank tables replace the complete $(2,1)$ allowance $90281$ by
$2007$, and the $(1,2)$ allowance $49424$ by zero.
Lemma~\ref{lem-iii-lem-tail-fifteen-module} eliminates all $2007$ remaining
directions of the first profile. Lemma~\ref{lem-iii-lem-tail-fifteen-flags}
bounds the $(3,1)$ and $(2,2)$ profiles by $1014$ and $241$ and
annihilates the $(1,3)$ allowance. Lemma~\ref{lem-iii-lem-tail-fifteen-mu31}
reduces the first allowance from $1014$ to $85$, and
Lemma~\ref{lem-iii-lem-tail-fifteen-mu31-septic} eliminates those $85$ remaining
directions. Let $R$ be the kernel of the centered restriction on the full
weight-$45$, character-$\det^{15}$ space.  Its degree-zero nonic
component vanishes by setting $\ell=0$.  The preceding complete
leading and coupled calculations eliminate all linear nonic
profiles except $C_8^4C_9$.

Apply $M_1$ to an arbitrary relation, with its $U_4$ coefficients.
The exhaustive separation in the lemma includes the entire
quadratic correction space $B$ and cubic correction space $C$.
Injectivity forces $A,B,C$ to vanish.  Thus the entire linear
nonic component vanishes, and the relation belongs to $R_2$.
Its quadratic profile $C_8^2C_9^2$ has only septic degrees zero
and one.  The degree-zero part vanishes by
Lemma~\ref{lem-iii-lem-tail-fifteen-mu22}; its degree-one part is $B$ and
is already zero.  The quadratic profiles with zero or one octic
vanish by their injective leading maps.  The remaining quadratic
profile $C_8^3C_9^2$ vanishes by $M_2$, with all cubic corrections
retained.  Hence the entire quadratic nonic component is zero.

The cubic profiles with zero or one octic then vanish by their
injective leading maps.  The remaining cubic profile
$C_8^2C_9^3$ vanishes by $M_3$, including its complete quartic
nonic correction source.  The pure quartic nonic leading map is
injective, and its only other possible profile has zero source
character.  Finally the pure quintic nonic leading map is
injective; higher nonic degree cannot have weight $45$.
Therefore the relation is zero.

The centered restriction is consequently injective on the entire
$\det^{15}$ space.  The established centering injection for the
original highest spaces gives full padded multiplicity for every
$(9d-45,15,15,15)$ with $d\geq7$.  This conclusion requires no
surjectivity assertion for regular homogenization in a fixed
degree.
\end{proof}

In the following tables $n_s,n_t$ are complete weight-space dimensions;
$m,t$ are complete highest multiplicities; $r$ is the exact image rank;
and $b$ is the lower-complement multiplicity.  The three determinant
residues are modulo $101$.

\begingroup\scriptsize
\begin{longtable}{lrrrrrrrrr}
\caption{Complete leading-map minors for $(p,q)=(2,1)$.}\\
$\nu$ & $n_s$ & $n_t$ & $m$ & $t$ & $r$ & $b$ & $\Delta_s$ & $\Delta_t$ & $\Delta_\mu$\\\hline
\endfirsthead
$\nu$ & $n_s$ & $n_t$ & $m$ & $t$ & $r$ & $b$ & $\Delta_s$ & $\Delta_t$ & $\Delta_\mu$\\\hline
\endhead
$(15,10,0)$ & 32 & 23 & 3 & 2 & 2 & 839 & 97 & 9 & 96\\
$(15,9,1)$ & 79 & 62 & 3 & 3 & 3 & 1023 & 21 & 89 & 57\\
$(15,8,2)$ & 134 & 110 & 4 & 4 & 4 & 978 & 62 & 40 & 83\\
$(15,7,3)$ & 178 & 150 & 2 & 2 & 2 & 903 & 15 & 50 & 61\\
$(15,6,4)$ & 210 & 179 & 2 & 2 & 2 & 562 & 7 & 57 & 27\\
$(14,11,0)$ & 34 & 24 & 2 & 1 & 1 & 1168 & 34 & 77 & 3\\
$(14,10,1)$ & 87 & 68 & 3 & 3 & 3 & 1553 & 88 & 18 & 82\\
$(14,9,2)$ & 152 & 125 & 3 & 3 & 3 & 1877 & 79 & 44 & 92\\
$(14,8,3)$ & 212 & 179 & 3 & 3 & 3 & 1841 & 39 & 65 & 51\\
$(14,7,4)$ & 258 & 221 & 2 & 2 & 2 & 1513 & 79 & 13 & 85\\
$(14,6,5)$ & 282 & 243 & 1 & 1 & 1 & 846 & 17 & 20 & 5\\
$(13,12,0)$ & 35 & 25 & 1 & 1 & 1 & 986 & 84 & 84 & 15\\
$(13,11,1)$ & 91 & 71 & 1 & 1 & 1 & 1857 & 80 & 66 & 12\\
$(13,10,2)$ & 164 & 135 & 2 & 2 & 2 & 2458 & 6 & 64 & 41\\
$(13,9,3)$ & 236 & 200 & 2 & 2 & 2 & 2960 & 23 & 98 & 15\\
$(13,8,4)$ & 301 & 259 & 3 & 3 & 3 & 2689 & 61 & 7 & 88\\
$(13,7,5)$ & 340 & 295 & 1 & 1 & 1 & 2033 & 40 & 48 & 5\\
$(13,6,6)$ & 356 & 310 & 1 & 1 & 1 & 659 & 14 & 72 & 15\\
$(12,12,1)$ & 93 & 73 & 1 & 1 & 1 & 612 & 83 & 32 & 1\\
$(12,11,2)$ & 170 & 140 & 1 & 1 & 1 & 1682 & 48 & 83 & 12\\
$(12,10,3)$ & 252 & 214 & 2 & 2 & 2 & 2441 & 12 & 34 & 22\\
$(12,9,4)$ & 331 & 286 & 2 & 2 & 2 & 2959 & 68 & 85 & 61\\
$(12,8,5)$ & 391 & 341 & 2 & 2 & 2 & 2582 & 74 & 59 & 15\\
$(12,7,6)$ & 423 & 371 & 1 & 1 & 1 & 1550 & 24 & 65 & 8\\
$(11,10,4)$ & 346 & 299 & 1 & 1 & 1 & 1998 & 88 & 27 & 13\\
$(11,9,5)$ & 421 & 368 & 1 & 1 & 1 & 2539 & 34 & 24 & 10\\
$(11,8,6)$ & 476 & 419 & 2 & 2 & 2 & 1911 & 67 & 25 & 16\\
$(10,10,5)$ & 433 & 379 & 1 & 1 & 1 & 810 & 60 & 47 & 5\\
$(10,9,6)$ & 504 & 445 & 1 & 1 & 1 & 1326 & 14 & 28 & 10\\
$(10,8,7)$ & 544 & 482 & 1 & 1 & 1 & 890 & 98 & 63 & 7\\
$(9,8,8)$ & 585 & 520 & 1 & 1 & 1 & 201 & 17 & 37 & 11\\
\end{longtable}
\endgroup

\begingroup\scriptsize
\begin{longtable}{lrrrrrrrrr}
\caption{Complete leading-map minors for $(p,q)=(1,2)$.}\\
$\nu$ & $n_s$ & $n_t$ & $m$ & $t$ & $r$ & $b$ & $\Delta_s$ & $\Delta_t$ & $\Delta_\mu$\\\hline
\endfirsthead
$\nu$ & $n_s$ & $n_t$ & $m$ & $t$ & $r$ & $b$ & $\Delta_s$ & $\Delta_t$ & $\Delta_\mu$\\\hline
\endhead
$(15,11,0)$ & 35 & 35 & 2 & 2 & 2 & 514 & 84 & 28 & 5\\
$(15,10,1)$ & 90 & 103 & 3 & 5 & 3 & 619 & 67 & 3 & 72\\
$(15,9,2)$ & 156 & 199 & 3 & 6 & 3 & 704 & 24 & 36 & 27\\
$(15,8,3)$ & 216 & 292 & 3 & 6 & 3 & 654 & 69 & 48 & 97\\
$(15,7,4)$ & 262 & 366 & 2 & 4 & 2 & 524 & 88 & 53 & 41\\
$(15,6,5)$ & 286 & 405 & 1 & 2 & 1 & 287 & 49 & 80 & 37\\
$(14,12,0)$ & 37 & 37 & 2 & 2 & 2 & 498 & 39 & 59 & 2\\
$(14,11,1)$ & 96 & 110 & 2 & 3 & 2 & 838 & 40 & 24 & 89\\
$(14,10,2)$ & 172 & 221 & 3 & 6 & 3 & 1059 & 59 & 31 & 23\\
$(14,9,3)$ & 246 & 335 & 3 & 5 & 3 & 1222 & 73 & 85 & 42\\
$(14,8,4)$ & 311 & 440 & 3 & 6 & 3 & 1095 & 68 & 53 & 71\\
$(14,7,5)$ & 350 & 504 & 1 & 2 & 1 & 806 & 88 & 89 & 26\\
$(14,6,6)$ & 366 & 531 & 1 & 2 & 1 & 267 & 9 & 24 & 75\\
$(13,12,1)$ & 99 & 114 & 1 & 2 & 1 & 708 & 39 & 21 & 5\\
$(13,11,2)$ & 180 & 232 & 1 & 2 & 1 & 1267 & 51 & 82 & 30\\
$(13,10,3)$ & 266 & 365 & 2 & 4 & 2 & 1608 & 28 & 28 & 30\\
$(13,9,4)$ & 347 & 495 & 2 & 4 & 2 & 1788 & 44 & 27 & 67\\
$(13,8,5)$ & 407 & 594 & 2 & 4 & 2 & 1495 & 86 & 16 & 22\\
$(13,7,6)$ & 439 & 648 & 1 & 2 & 1 & 877 & 50 & 87 & 40\\
$(12,12,2)$ & 184 & 238 & 1 & 2 & 1 & 414 & 31 & 26 & 36\\
$(12,11,3)$ & 276 & 380 & 1 & 2 & 1 & 1094 & 1 & 97 & 36\\
$(12,10,4)$ & 371 & 533 & 2 & 4 & 2 & 1471 & 94 & 54 & 53\\
$(12,9,5)$ & 449 & 660 & 2 & 3 & 2 & 1672 & 29 & 45 & 33\\
$(12,8,6)$ & 504 & 753 & 2 & 4 & 2 & 1219 & 67 & 47 & 30\\
$(11,10,5)$ & 470 & 694 & 1 & 2 & 1 & 1140 & 43 & 55 & 65\\
$(11,9,6)$ & 544 & 817 & 1 & 2 & 1 & 1274 & 49 & 10 & 79\\
$(11,8,7)$ & 584 & 885 & 1 & 2 & 1 & 783 & 49 & 75 & 76\\
$(10,10,6)$ & 560 & 844 & 1 & 2 & 1 & 395 & 26 & 100 & 99\\
$(10,9,7)$ & 620 & 943 & 1 & 1 & 1 & 591 & 81 & 59 & 31\\
$(10,8,8)$ & 645 & 986 & 1 & 2 & 1 & 208 & 82 & 51 & 40\\
\end{longtable}
\endgroup
\section{A uniform padding bound at equal tail sixteen}
\label{sec-iii-sec-tail-sixteen-padding}

Let $X=\{LQ:L\in(\mathbb C^4)^*,\ Q\in\operatorname{Sym}^8(\mathbb C^4)^*\}$,
and write $a_\lambda(d,9)$ for the ambient multiplicity.
The restriction calculations in Section~\ref{sec-iii-sec-tail-fifteen-small-leading}
are maps of fixed ternary modules.  Their ranks can therefore be used with
other lower partners.  At tail sixteen, ten additional small maps give the
following bound.

\begin{theorem}\label{thm-iii-thm-tail-sixteen-bound}
For every integer $d\ge8$ and $\lambda_d=(9d-48,16,16,16)$,
\[
 \dim\operatorname{HW}_{\lambda_d}I(X)_d\le8311,
 \qquad q_{8,9}(\lambda_d)\ge
 \max\{0,a_{\lambda_d}(d,9)-8311\}.
\]
In particular,
\[
 a_{(69,16,16,16)}(13,9)=11691859,
 \qquad q_{8,9}(69,16,16,16)\ge11683548.
\]
Thus $8312$ linearly independent highest-weight equations of the
size-nine determinant in this degree and type would imply a strict
multiplicity obstruction.
\end{theorem}

\subsection{Exact ambient and parameterization characters}

\begin{proposition}\label{prop-iii-prop-next-two-padding-capacities}
In coefficient degree thirteen, the two indicated source multiplicities
and complete multiplication-parameter target multiplicities are
\[
\begin{array}{l|r|r}
\lambda&a_\lambda(13,9)&\text{target capacity}\\\hline
(30,29,29,29)&10955161&196625115\\
(69,16,16,16)&11691859&167956255
\end{array}
\]
These target dimensions are capacities for the restriction map, and do
not assert its rank.
\end{proposition}

\begin{proof}
The pullback of multiplication $(L,Q)\mapsto LQ$ is
\[
 \operatorname{Sym}^{13}(\operatorname{Sym}^9V)
 \longrightarrow\operatorname{Sym}^{13}V\otimes
 \operatorname{Sym}^{13}(\operatorname{Sym}^8V),\qquad V=\mathbb C^4.
\]
Pieri's rule expresses the target multiplicity as
$\sum_\mu a_\mu(13,8)$, where
$\lambda_i\ge\mu_i\ge\lambda_{i+1}$ for $1\le i\le4$,
$\lambda_5=0$, and $|\mu|=104$.
For $(30,29,29,29)$, this forces $\mu_2=\mu_3=29$ and
$\mu_1\in\{29,30\}$, giving exactly the first two rows below.
For $(69,16,16,16)$, it forces $\mu_2=\mu_3=16$ and
$\mu_1+\mu_4=72$, with $3\le\mu_4\le16$.
Thus the following list is exhaustive:
\[
\begin{array}{l|r@{\qquad}l|r}
 \mu&a_\mu(13,8)&\mu&a_\mu(13,8)\\\hline
 (29,29,29,17)&48169680&(30,29,29,16)&148455435\\\hline
 (56,16,16,16)&6638133&(57,16,16,15)&14600403\\
 (58,16,16,14)&20862829&(59,16,16,13)&24035778\\
 (60,16,16,12)&24139842&(61,16,16,11)&21804748\\
 (62,16,16,10)&18068967&(63,16,16,9)&13819373\\
 (64,16,16,8)&9818611&(65,16,16,7)&6456476\\
 (66,16,16,6)&3930821&(67,16,16,5)&2185754\\
 (68,16,16,4)&1104563&(69,16,16,3)&489957
\end{array}
\]
Here is an exact coefficient specification for all eighteen plethysm
multiplicities in the proposition and table.  Define
\[
 G_j(z,x_1,x_2,x_3)=
 \prod_{a+b+c\le j}(1-zx_1^ax_2^bx_3^c)^{-1},\qquad j\in\{8,9\}.
\]
This includes every $165$ octic or $220$ nonic monomial weight, with the
first weight coordinate recovered from total degree.
For $\rho_4=(3,2,1,0)$ and a partition $\eta$ of $13j$,
\[
 a_\eta(13,j)=
 \sum_{\sigma\in\mathfrak S_4}\operatorname{sgn}(\sigma)
 [z^{13}x_1^{\beta_1}x_2^{\beta_2}x_3^{\beta_3}]G_j,
 \qquad \beta_i=(\eta+\rho_4-\sigma\rho_4)_{i+1}.
\]
Multiplying the generating factors by the ascending-degree unbounded
knapsack recurrence gives the displayed integers.  For an independent
coefficient recurrence, put $h_d=[z^d]G_j$ and
\[
 P_k=\sum_{a+b+c\le j}x_1^{ka}x_2^{kb}x_3^{kc}.
 \qquad d h_d=\sum_{k=1}^dP_kh_{d-k},\quad h_0=1.
\]
This follows by logarithmic differentiation of the same finite generating
product.  It reconstructs $h_d$ from already completed lower degrees and
uses exact division by $d$ in the integer coefficient ring.
For the octic table one may truncate $(x_1,x_2,x_3)$ at $(31,30,17)$;
for the two nonic shapes the bound is $(31,30,29)$.  Nonnegative
weights make these truncations exact.  Both recurrences give the same
$432$ individual Weyl coefficients, not only their alternating sums.
Summing the two complete Pieri lists gives the stated capacities.
\end{proof}

Both capacities exceed their corresponding ambient multiplicities.
Thus the elementary parameterization-dimension bound by itself improves
neither candidate.  The theorem uses actual restriction-map ranks
for the tail-sixteen candidate.

\subsection{The entire centered source and its filtration}

Put $E=\mathbb C^3$, $V_j=\operatorname{Sym}^jE$,
$\mathcal A=\operatorname{Sym}(V_2\oplus\cdots\oplus V_9)$, and
\[
 H_{16}=\operatorname{Hom}_{\mathrm{GL}(E)}(\det^{16},\mathcal A),
 \qquad B=\operatorname{Sym}(V_2\oplus\cdots\oplus V_7).
\]
Give $V_j$ weight $j$, so $H_{16}$ has weight $48$.
In binomial jet coordinates the centered substitution is
\begin{align*}
 \Phi(C_9)={}&\ell^9+36\ell^7C_2-84\ell^6C_3+126\ell^5C_4
 -126\ell^4C_5\\
 &+84\ell^3C_6-36\ell^2C_7+9\ell C_8,
\end{align*}
and it fixes the lower jets. Within each ternary form use the tensor coordinates
\[
 C_j(x)=\sum_{|\alpha|=j}\binom j\alpha c_{j,\alpha}x^\alpha.
\]
In these coordinates the first two coefficients are exactly
\[
 D_1(c_{9,\alpha})=\sum_i\alpha_i c_{8,\alpha-e_i}\ell_i,
 \qquad
 -D_2(c_{9,\alpha})=-\sum_{|\beta|=2}\binom\alpha\beta
 c_{7,\alpha-\beta}\ell^\beta.
\]

For completeness, centering controls every original coefficient degree.
Write
\[
 f=\sum_j\binom9j a_jx_0^{9-j}.
\]
On the open set $a_0\ne0$, put
\[
 m=a_1/a_0,
 \qquad C_j=\sum_{k=0}^j\binom jk(-m)^{j-k}a_k/a_0.
\]
Then $C_0=1$, $C_1=0$, and binomial inversion gives the inverse change of
coordinates.  The unipotent radical of the parabolic fixing the first
coordinate translates $m$ and fixes the $C_j$.  Its invariant localized
ring is $\mathbb C[a_0,a_0^{-1}]\otimes\mathcal A$ because a polynomial
in $m$ fixed by every translation is constant in $m$.  A homogeneous
highest-weight polynomial of weight $\lambda_d$ consequently has the
unique form $a_0^dF(C_2,\ldots,C_9)$ with $F\in H_{16}$.
Localization is injective.  Substitution $x_0=-\ell$ in the centered monic
nonic gives the displayed formula for $\Phi$; conversely polynomial
division supplies an octic quotient for every choice of the independent
lower jets and $\ell$.  Therefore every homogeneous equation of $X$
injects into $\ker(\Phi|_{H_{16}})$.  Regular homogenization of every
centered invariant at a specified $d$ is not needed for this implication.

Split $\mathcal A$ by $p=\deg C_8$ and $q=\deg C_9$.  Its lowest
$\ell$-degree map on this profile is
\[
 \mu_{p,q}:\operatorname{Sym}^pV_8\otimes\operatorname{Sym}^qV_9
 \longrightarrow\operatorname{Sym}^{p+q}V_8\otimes\operatorname{Sym}^qE,
 \qquad x^\alpha\longmapsto
 \sum_i\alpha_i x^{\alpha-e_i}\otimes e_i.
\]
This convention is extended multiplicatively to all nonic factors.
Let $R=\ker(\Phi|_{H_{16}})$ and filter $R$ by requiring all
$C_9$-degrees below $q$ to vanish.  The degree-$q$ projection of an
associated graded piece embeds into the kernel of the leading map.
Different $p$ have different output $C_8$-degrees.  Hence
\begin{equation}\label{eq-iii-eq-tail16-leading-bound}
 \dim R\le\sum_{p,q}
 \dim\ker\bigl((1_B\otimes\mu_{p,q})_{\det^{16}}\bigr).
\end{equation}
The $q=0$ map is the identity, and weight $48$ gives exactly
$1\le q\le5$, $0\le p\le\lfloor(48-9q)/8\rfloor$.

All pure profiles $p=0$ are injective.  One elementary proof realizes the
source as polynomials symmetric in $q$ vector variables $x_i$, separately
of degree $9$.  Introduce $y$ and set
$D_i=y\cdot\partial_{x_i}$ and $E_i=x_i\cdot\partial_y$.
For the Fischer inner product, $D_i^*=E_i$ and
$[E_i,D_i]=N_{x_i}-N_y$.  At bidegree $(a,b)$,
\[
 \|D_iG\|^2=\|E_iG\|^2+(a-b)\|G\|^2.
\]
Before the $i$th extraction, $a=9$ and $b=i-1$, so the product of the
$q\le5$ extractions is injective.  This product is the required map up
to a nonzero scalar.  The mixed map $\mu_{1,1}$ is also injective:
in $E^{\otimes17}$ a source tensor is invariant on blocks of sizes eight
and nine.  If symmetrizing the two eight-slot blocks gives zero, their
exchange acts by $-1$.  Conjugating the nine-slot invariance by this
exchange gives invariance on the other eight-slot block together with
the shared final slot.  The two nine-slot symmetric groups generate
$\mathfrak S_{17}$, so the exchange also acts by $+1$ and the tensor is zero.

The complete character counts are
\[
\begin{array}{rr|r|r}
 p&q&\text{complete source multiplicity}
 &\text{elementary kernel allowance}\\\hline
0&1&8723144&0\\
1&1&3761466&0\\
2&1&542149&542149\\
3&1&29085&29085\\
4&1&478&478\\
0&2&1128657&0\\
1&2&309246&309246\\
2&2&23093&23093\\
3&2&469&469\\
0&3&59640&0\\
1&3&7903&7903\\
2&3&177&177\\
0&4&1117&0\\
1&4&49&49\\
0&5&4&0\\
\end{array}
\]
The $q=0$ multiplicity is $42184746$, and $\dim H_{16}=56771423$.
These are centered multiplicities across all ordinary degrees.
The elementary allowances sum to $912649$.

Here and below every character is defined by a complete coefficient
formula.  For $\rho=(2,1,0)$,
\[
 [H:S_\nu E]=\sum_{\sigma\in\mathfrak S_3}\operatorname{sgn}(\sigma)
 [x^{\nu+\rho-\sigma\rho}]H.
\]
The lower character is
$\prod_{j=2}^7\prod_{|\alpha|=j}(1-x^\alpha)^{-1}$, and the
high-profile character is obtained by extracting $s^pt^q$ from
\[
 \prod_{|\alpha|=8}(1-sx^\alpha)^{-1}
 \prod_{|\alpha|=9}(1-tx^\alpha)^{-1}.
\]
The target uses the $s^{p+q}$ octic coefficient times
$\sum_{|\beta|=q}x^\beta$.
All required coordinates are at most eighteen.  Nonnegative generator
weights justify truncation at eighteen, and weight $48$ bounds the
ordinary centered degree by twenty-four.
The complete source counts can equivalently be reconstructed by a scalar
ungraded generating recurrence and direct six-term lower-character
coupling.  The degree-thirteen ambient number in the theorem instead
uses the full twenty-four-term $\mathrm{GL}_4$ alternant in
$\prod_{|\alpha|=9}(1-zx^\alpha)^{-1}$ at $z^{13}$; the same coefficients
follow from the independent Newton recurrence
$d h_d=\sum_{k=1}^d p_k h_{d-k}$, with
$p_k=\sum_{|\alpha|=9}x^{k\alpha}$.

\subsection{Universal ranks and lower partners}

A local source summand $S_\nu E$ can pair to $\det^{16}$ only if
$\nu_1\le16$.  Its unique lower partner is
\[
 \nu^{c,16}=(16-\nu_3,16-\nu_2,16-\nu_1),
 \qquad b_\nu=[B:S_{\nu^{c,16}}E].
\]
Write $m_\nu,t_\nu$ for the complete local source and target highest
multiplicities.  A proved rank lower bound $r_\nu$ for the actual
$\mu_{p,q}$ contributes $(m_\nu-r_\nu)b_\nu$ to
\eqref{eq-iii-eq-tail16-leading-bound}.  These maps do not depend on the tail,
so their characteristic-zero rank certificates are reusable individually
at the same triple $(p,q,\nu)$.

The following complete table covers the $155$ types outside the elementary
profiles.  Together with those profiles it exhausts all $207$ local types
with $m_\nu b_\nu>0$.  The columns $m,t,b,r$ mean exactly the quantities
just defined.  A dash in the determinant column means that $r=0$ is the trivial
rank lower bound, leaving the whole source dimension in the allowance.
The reference $\mathsf S$ identifies the same $(p,q,\nu)$ row of the
small leading-map tables in Section~\ref{sec-iii-sec-tail-fifteen-small-leading};
$\mathsf F$ identifies the same row of Lemma~\ref{lem-iii-lem-tail-fifteen-flags};
$\mathsf N$ identifies the new table below.  The residue $\Delta$ is the
corresponding nonzero highest-map minor modulo $101$.
The $b$ column uses the complete $\det^{16}$ lower partners.

\begingroup\small
\begin{longtable}{rrlrrrrrl}
$p$&$q$&$\nu$&$m$&$t$&$b$&$r$&$\Delta$&reference\\\hline
\endfirsthead
$p$&$q$&$\nu$&$m$&$t$&$b$&$r$&$\Delta$&reference\\\hline
\endhead
2&1&$(9,8,8)$&1&1&1069&1&11&$\mathsf S$\\
2&1&$(10,8,7)$&1&1&4290&1&7&$\mathsf S$\\
2&1&$(10,9,6)$&1&1&6014&1&10&$\mathsf S$\\
2&1&$(10,10,5)$&1&1&4690&1&5&$\mathsf S$\\
2&1&$(11,8,6)$&2&2&8794&2&16&$\mathsf S$\\
2&1&$(11,9,5)$&1&1&10566&1&10&$\mathsf S$\\
2&1&$(11,10,4)$&1&1&9245&1&13&$\mathsf S$\\
2&1&$(12,7,6)$&1&1&7504&1&8&$\mathsf S$\\
2&1&$(12,8,5)$&2&2&12921&2&15&$\mathsf S$\\
2&1&$(12,9,4)$&2&2&14527&2&61&$\mathsf S$\\
2&1&$(12,10,3)$&2&2&12986&2&22&$\mathsf S$\\
2&1&$(12,11,2)$&1&1&8538&1&12&$\mathsf S$\\
2&1&$(12,12,1)$&1&1&4149&1&1&$\mathsf S$\\
2&1&$(13,6,6)$&1&1&3680&1&15&$\mathsf S$\\
2&1&$(13,7,5)$&1&1&9657&1&5&$\mathsf S$\\
2&1&$(13,8,4)$&3&3&13737&3&88&$\mathsf S$\\
2&1&$(13,9,3)$&2&2&14353&2&15&$\mathsf S$\\
2&1&$(13,10,2)$&2&2&12712&2&41&$\mathsf S$\\
2&1&$(13,11,1)$&1&1&8893&1&12&$\mathsf S$\\
2&1&$(13,12,0)$&1&1&5239&1&15&$\mathsf S$\\
2&1&$(14,6,5)$&1&1&5303&1&5&$\mathsf S$\\
2&1&$(14,7,4)$&2&2&9415&2&85&$\mathsf S$\\
2&1&$(14,8,3)$&3&3&11778&3&51&$\mathsf S$\\
2&1&$(14,9,2)$&3&3&11845&3&92&$\mathsf S$\\
2&1&$(14,10,1)$&3&3&10396&3&82&$\mathsf S$\\
2&1&$(14,11,0)$&2&1&7625&1&3&$\mathsf S$\\
2&1&$(15,6,4)$&2&2&4169&2&27&$\mathsf S$\\
2&1&$(15,7,3)$&2&2&5978&2&61&$\mathsf S$\\
2&1&$(15,8,2)$&4&4&6922&4&83&$\mathsf S$\\
2&1&$(15,9,1)$&3&3&6667&3&57&$\mathsf S$\\
2&1&$(15,10,0)$&3&2&5772&2&96&$\mathsf S$\\
2&1&$(16,5,4)$&1&1&1164&1&6&$\mathsf N$\\
2&1&$(16,6,3)$&2&2&2166&2&66&$\mathsf N$\\
2&1&$(16,7,2)$&3&3&2801&3&70&$\mathsf N$\\
2&1&$(16,8,1)$&4&4&3096&4&60&$\mathsf N$\\
2&1&$(16,9,0)$&4&3&2949&3&51&$\mathsf N$\\
3&1&$(12,11,10)$&1&1&44&1&51&$\mathsf F$\\
3&1&$(12,12,9)$&3&2&71&2&68&$\mathsf F$\\
3&1&$(13,10,10)$&3&2&56&2&62&$\mathsf F$\\
3&1&$(13,11,9)$&3&2&97&2&13&$\mathsf F$\\
3&1&$(13,12,8)$&6&5&127&5&82&$\mathsf F$\\
3&1&$(13,13,7)$&3&2&56&2&53&$\mathsf F$\\
3&1&$(14,10,9)$&6&5&118&5&79&$\mathsf F$\\
3&1&$(14,11,8)$&10&7&182&7&42&$\mathsf F$\\
3&1&$(14,12,7)$&11&8&207&8&19&$\mathsf F$\\
3&1&$(14,13,6)$&8&6&142&6&58&$\mathsf F$\\
3&1&$(14,14,5)$&5&4&88&4&63&$\mathsf F$\\
3&1&$(15,9,9)$&3&2&42&2&49&$\mathsf F$\\
3&1&$(15,10,8)$&14&10&131&10&3&$\mathsf F$\\
3&1&$(15,11,7)$&14&10&156&10&45&$\mathsf F$\\
3&1&$(15,12,6)$&17&12&170&12&69&$\mathsf F$\\
3&1&$(15,13,5)$&12&8&118&8&84&$\mathsf F$\\
3&1&$(15,14,4)$&9&6&75&6&17&$\mathsf F$\\
3&1&$(15,15,3)$&4&2&18&2&10&$\mathsf F$\\
3&1&$(16,9,8)$&12&9&62&0&--&--\\
3&1&$(16,10,7)$&19&14&118&0&--&--\\
3&1&$(16,11,6)$&21&15&135&0&--&--\\
3&1&$(16,12,5)$&20&15&139&0&--&--\\
3&1&$(16,13,4)$&17&12&111&0&--&--\\
3&1&$(16,14,3)$&12&9&84&0&--&--\\
3&1&$(16,15,2)$&7&5&41&0&--&--\\
3&1&$(16,16,1)$&3&3&26&0&--&--\\
4&1&$(14,14,13)$&4&3&1&0&--&--\\
4&1&$(15,14,12)$&16&9&1&0&--&--\\
4&1&$(16,13,12)$&24&14&2&0&--&--\\
4&1&$(16,14,11)$&40&23&4&0&--&--\\
4&1&$(16,15,10)$&42&24&3&0&--&--\\
4&1&$(16,16,9)$&31&19&4&0&--&--\\
1&2&$(10,8,8)$&1&2&1264&1&40&$\mathsf S$\\
1&2&$(10,9,7)$&1&1&2558&1&31&$\mathsf S$\\
1&2&$(10,10,6)$&1&2&2486&1&99&$\mathsf S$\\
1&2&$(11,8,7)$&1&2&3453&1&76&$\mathsf S$\\
1&2&$(11,9,6)$&1&2&5291&1&79&$\mathsf S$\\
1&2&$(11,10,5)$&1&2&5173&1&65&$\mathsf S$\\
1&2&$(12,8,6)$&2&4&6328&2&30&$\mathsf S$\\
1&2&$(12,9,5)$&2&3&8005&2&33&$\mathsf S$\\
1&2&$(12,10,4)$&2&4&7924&2&53&$\mathsf S$\\
1&2&$(12,11,3)$&1&2&5453&1&36&$\mathsf S$\\
1&2&$(12,12,2)$&1&2&2847&1&36&$\mathsf S$\\
1&2&$(13,7,6)$&1&2&4230&1&40&$\mathsf S$\\
1&2&$(13,8,5)$&2&4&7398&2&22&$\mathsf S$\\
1&2&$(13,9,4)$&2&4&8590&2&67&$\mathsf S$\\
1&2&$(13,10,3)$&2&4&8123&2&30&$\mathsf S$\\
1&2&$(13,11,2)$&1&2&5960&1&30&$\mathsf S$\\
1&2&$(13,12,1)$&1&2&3671&1&5&$\mathsf S$\\
1&2&$(14,6,6)$&1&2&1867&1&75&$\mathsf S$\\
1&2&$(14,7,5)$&1&2&4791&1&26&$\mathsf S$\\
1&2&$(14,8,4)$&3&6&7045&3&71&$\mathsf S$\\
1&2&$(14,9,3)$&3&5&7528&3&42&$\mathsf S$\\
1&2&$(14,10,2)$&3&6&7065&3&23&$\mathsf S$\\
1&2&$(14,11,1)$&2&3&5347&2&89&$\mathsf S$\\
1&2&$(14,12,0)$&2&2&3659&2&2&$\mathsf S$\\
1&2&$(15,6,5)$&1&2&1933&1&37&$\mathsf S$\\
1&2&$(15,7,4)$&2&4&3455&2&41&$\mathsf S$\\
1&2&$(15,8,3)$&3&6&4382&3&97&$\mathsf S$\\
1&2&$(15,9,2)$&3&6&4495&3&27&$\mathsf S$\\
1&2&$(15,10,1)$&3&5&4064&3&72&$\mathsf S$\\
1&2&$(15,11,0)$&2&2&3100&2&5&$\mathsf S$\\
1&2&$(16,6,4)$&2&4&1250&2&69&$\mathsf N$\\
1&2&$(16,7,3)$&2&4&1743&2&15&$\mathsf N$\\
1&2&$(16,8,2)$&4&8&2139&4&16&$\mathsf N$\\
1&2&$(16,9,1)$&4&6&2082&4&45&$\mathsf N$\\
1&2&$(16,10,0)$&4&4&1951&4&82&$\mathsf N$\\
2&2&$(12,12,10)$&3&3&36&3&68&$\mathsf F$\\
2&2&$(13,11,10)$&3&3&36&3&48&$\mathsf F$\\
2&2&$(13,12,9)$&6&6&62&6&38&$\mathsf F$\\
2&2&$(13,13,8)$&3&3&27&3&42&$\mathsf F$\\
2&2&$(14,10,10)$&6&6&46&6&83&$\mathsf F$\\
2&2&$(14,11,9)$&9&8&80&8&23&$\mathsf F$\\
2&2&$(14,12,8)$&16&15&123&15&34&$\mathsf F$\\
2&2&$(14,13,7)$&11&10&85&10&56&$\mathsf F$\\
2&2&$(14,14,6)$&9&8&62&8&68&$\mathsf F$\\
2&2&$(15,10,9)$&12&11&56&11&50&$\mathsf F$\\
2&2&$(15,11,8)$&19&17&85&17&31&$\mathsf F$\\
2&2&$(15,12,7)$&22&20&102&20&92&$\mathsf F$\\
2&2&$(15,13,6)$&18&16&76&16&13&$\mathsf F$\\
2&2&$(15,14,5)$&14&12&52&12&74&$\mathsf F$\\
2&2&$(15,15,4)$&5&4&11&4&16&$\mathsf F$\\
2&2&$(16,9,9)$&6&5&14&0&--&--\\
2&2&$(16,10,8)$&26&24&71&0&--&--\\
2&2&$(16,11,7)$&27&24&78&0&--&--\\
2&2&$(16,12,6)$&33&30&100&0&--&--\\
2&2&$(16,13,5)$&25&22&75&0&--&--\\
2&2&$(16,14,4)$&23&20&66&0&--&--\\
2&2&$(16,15,3)$&12&10&31&0&--&--\\
2&2&$(16,16,2)$&8&7&23&0&--&--\\
3&2&$(14,14,14)$&4&3&1&0&--&--\\
3&2&$(16,14,12)$&60&34&3&0&--&--\\
3&2&$(16,15,11)$&65&34&1&0&--&--\\
3&2&$(16,16,10)$&55&32&4&0&--&--\\
1&3&$(12,12,11)$&1&2&12&0&--&--\\
1&3&$(13,12,10)$&3&7&29&3&55&$\mathsf F$\\
1&3&$(13,13,9)$&1&4&13&1&94&$\mathsf F$\\
1&3&$(14,11,10)$&4&9&35&4&44&$\mathsf F$\\
1&3&$(14,12,9)$&8&16&62&8&21&$\mathsf F$\\
1&3&$(14,13,8)$&7&15&51&7&1&$\mathsf F$\\
1&3&$(14,14,7)$&5&10&39&5&9&$\mathsf F$\\
1&3&$(15,10,10)$&5&10&20&5&85&$\mathsf F$\\
1&3&$(15,11,9)$&8&18&40&8&61&$\mathsf F$\\
1&3&$(15,12,8)$&14&29&60&14&81&$\mathsf F$\\
1&3&$(15,13,7)$&11&24&47&11&14&$\mathsf F$\\
1&3&$(15,14,6)$&10&20&35&10&86&$\mathsf F$\\
1&3&$(15,15,5)$&4&8&8&4&91&$\mathsf F$\\
1&3&$(16,10,9)$&11&21&31&0&--&--\\
1&3&$(16,11,8)$&17&35&49&0&--&--\\
1&3&$(16,12,7)$&20&41&62&0&--&--\\
1&3&$(16,13,6)$&18&37&55&0&--&--\\
1&3&$(16,14,5)$&15&30&47&0&--&--\\
1&3&$(16,15,4)$&10&19&25&0&--&--\\
1&3&$(16,16,3)$&5&10&17&0&--&--\\
2&3&$(16,14,13)$&34&28&1&0&--&--\\
2&3&$(16,15,12)$&51&42&1&0&--&--\\
2&3&$(16,16,11)$&46&38&2&0&--&--\\
1&4&$(16,14,14)$&9&20&1&0&--&--\\
1&4&$(16,16,12)$&20&44&2&0&--&--\\
\end{longtable}
\endgroup

The complete source sums $\sum_\nu m_\nu b_\nu$ agree with the
whole-profile table.  This is also an independent completeness check
on the complement pairing.  The four earlier five-factor Waring labels
have zero $b_\nu$ at tail sixteen and contribute nothing to this table.
No coupled five-factor conclusion at tail fifteen is assumed to extend
automatically to weight $48$.

\subsection{Ten additional exact highest-space maps}

There are five first-row-sixteen types in each of
$\mu_{2,1}$ and $\mu_{1,2}$.  In the following table, $n_s,n_t$ are
complete source and target weight-space dimensions, and
$\Delta_s,\Delta_t,\Delta_\mu$ are the two raising minors and the
highest-map minor modulo $101$.
\[
\begin{array}{rrl|rr|rrr|rrr}
 p&q&\nu&n_s&n_t&m&t&r&\Delta_s&\Delta_t&\Delta_\mu\\\hline
2&1&(16,9,0)&29&21&4&3&3&85&86&51\\
2&1&(16,8,1)&69&54&4&4&4&4&56&60\\
2&1&(16,7,2)&111&91&3&3&3&63&98&70\\
2&1&(16,6,3)&143&120&2&2&2&69&56&66\\
2&1&(16,5,4)&161&136&1&1&1&52&72&6\\
1&2&(16,10,0)&33&33&4&4&4&47&43&82\\
1&2&(16,9,1)&81&92&4&6&4&34&29&45\\
1&2&(16,8,2)&136&172&4&8&4&94&93&16\\
1&2&(16,7,3)&180&240&2&4&2&75&34&15\\
1&2&(16,6,4)&212&291&2&4&2&41&43&69\\
\end{array}
\]
Every rank is $\min(m,t)$.  Hence all five new $\mu_{1,2}$ types are
injective, and the only new $\mu_{2,1}$ kernel is one copy of
$S_{(16,9,0)}E$.  Its lower partner is $(16,7,0)$, with multiplicity $2949$.

Here is a complete finite definition of these matrices.  In $V_j$, order
$(a,b,j-a-b)$ by increasing $a$ and then $b$.  Monomials are weakly
increasing index lists in each group, ordered lexicographically, with
source group order $(V_8,V_9)$ and target order $(V_8,E)$.
At each displayed $\nu$, include all monomials of that weight.
The source and target raising matrices stack $E_{12}$ and $E_{23}$ in
that order, with their entire output weight spaces at
$\nu+(1,-1,0)$ and $\nu+(0,1,-1)$.
Their entries are obtained by the product rule from
\[
 E_{12}x^\alpha=\alpha_1x^{\alpha+e_0-e_1},\qquad
 E_{23}x^\alpha=\alpha_2x^{\alpha+e_1-e_2}.
\]
The integral polarization rule defining $\mu_{p,q}$ gives every entry
of its matrix between the full source and target weight bases.

All selected minors use increasing pivot columns of modular reduced row
echelon form, followed by increasing pivot rows from the transpose of
that selected-column matrix.  If a raising matrix has $n$ columns and
highest multiplicity $m$, its selected square has size $n-m$.
Its determinant is a unit in $\mathbb Z_{(101)}$.
Set each free coordinate in turn equal to one, solve the pivot subsystem
over $\mathbb Q$, clear denominators, divide by the integer gcd, and
make the first nonzero coefficient positive.  Every resulting vector is
annihilated by every integer raising row.  Their free-coordinate minor
is a unit modulo $101$; thus these are $m$ independent characteristic-zero
highest vectors, and the exact character multiplicity makes the basis
complete.  In particular, no modular semisimplicity assertion is needed.

Apply the complete integer polarization matrix to each source basis
vector.  All target raising identities hold.  The images are expressed
in the complete target highest basis using its free coordinates, and the
resulting coordinate identities hold in every target coordinate.
Clear denominators separately in each highest-map column; these scalars
are again units at $101$.  The displayed positive minors therefore give
the actual characteristic-zero ranks.  The source and target dimensions
supply the reverse bounds.  For $(16,9,0)$ an additional primitive integer
kernel vector has twenty-three nonzero terms in the twenty-nine-term
source weight basis; it is annihilated over $\mathbb Z$ by both raising
operators and by the entire leading map.  It is not asserted to be a
kernel vector of the full padding substitution.

There are $255037$ source-raising entries, $336719$ target-raising entries,
and $190317$ polarization entries in these ten complete matrices.
They admit two direct combinatorial reconstructions, by individual input
slots and by output predecessors.  A further grouped-factor reconstruction
gives the same entries and checks all $69$ primitive integer highest
vectors and their images.  The thirty selected minor residues can be
recomputed either by normalized modular elimination or by fraction-free
condensation; every multiplication is exact in signed integer arithmetic.

\subsection{The polynomial-module removal and the full bound}

It remains to use the universal injection of
Lemma~\ref{lem-iii-lem-tail-fifteen-module} correctly in the presence of the
additional leading kernel.  Put
\[
 K_0=S_{(15,10,0)}E\oplus S_{(14,11,0)}E,\qquad
 T=\operatorname{Sym}^2V_8\otimes\operatorname{Sym}^2E,
 \quad J=\mu_{0,2}(\operatorname{Sym}^2V_9).
\]
That lemma proves injectivity of the $\operatorname{Sym}(V_7)$-linear map
\[
 M:K_0\otimes\operatorname{Sym}(V_7)
   \longrightarrow (T/J)\otimes\operatorname{Sym}(V_7)
\]
induced by $-D_2$.  The source has $945$ constant basis vectors and the
quotient has dimension $4670$.  Its specified $945$-square specialization
minor is $28$ modulo $101$, in a quotient basis over $\mathbb Z_{(101)}$.
The same polynomial minor is nonzero over $\mathbb Q$, so $M$ is
injective over the fraction field and then over the polynomial ring,
because its source is free.  Tensoring with
$U_6=\operatorname{Sym}(V_2\oplus\cdots\oplus V_6)$ preserves injectivity.
The new lower multiplicities are
\[
 [B:S_{(16,6,1)}E]=5772,\qquad
 [B:S_{(16,5,2)}E]=7625.
\]
Thus $B\otimes K_0$ has $\det^{16}$ multiplicity $13397$.

To justify subtracting this number, let $R_2\subseteq R$ consist of
relations whose entire $C_9$-degree-one component is zero; the degree-zero
component of every relation is already zero.  In a relation inspect the
$\ell^2$ coefficient of $C_8$-degree two.  The degree-one nonic term comes
only from $\mu_{2,1}$, using $-D_2$.  The degree-two nonic term is the
complete leading image $B\otimes J$.  Higher nonic degrees start later,
and the other degree-one profiles have different $C_8$-degrees.
Passing to $B\otimes(T/J)$ therefore imposes the same polynomial-module
equation on the complete $(2,1)$ leading kernel.
Choose an invariant complement $K'$ to $K_0$ in that kernel.
A solution projecting to zero in $B\otimes K'$ lies in $B\otimes K_0$
and hence vanishes by the injection.  Therefore the allowed component
injects into $B\otimes K'$.  Taking the finite $\det^{16}$ multiplicity
removes $13397$ directions.  This argument allows unknown complementary
components to determine known ones by cancellation; it does not assert
that the known components vanish separately in an arbitrary relation.

Before this removal, the rank table gives the following complete leading
allowances; the second column applies the module injection only where
specified:
\[
\begin{array}{rr|r|r}
 p&q&\text{leading allowance}&\text{remaining allowance}\\\hline
 2&1&16346&2949\\
 3&1&16698&16698\\
 4&1&478&478\\
 1&2&0&0\\
 2&2&12332&12332\\
 3&2&469&469\\
 1&3&4456&4456\\
 2&3&177&177\\
 1&4&49&49\\\hline
 &&51005&37608
\end{array}
\]
All other profiles are injective by the elementary arguments or have
zero source.  Applying the filtered-kernel inequality to $R_2$ and the
preceding complement bound to $R/R_2$ proves $\dim R\le37608$.
This is an intermediate bound. The remaining leading ranks are
computed in the following subsection.

\subsection{All remaining leading maps by weighted moment evaluation}
\label{sec-iii-subsec-tail-sixteen-moment-leading}

The thirty-nine types whose source dimensions enter the preceding
intermediate estimate can all be treated in small
highest-multiplicity spaces.  The following refinement uses actual
integral highest vectors specified by products of minors; their
coefficient expansions are unnecessary.

\begin{lemma}\label{lem-iii-lem-tail-sixteen-moments}
Every remaining leading map $\mu_{p,q}$ at tail sixteen has the rank
$\min(m_\nu,t_\nu)$ on each of the thirty-nine types in the table below.
Together with the preceding universal ranks and the polynomial-module
injection of Lemma~\ref{lem-iii-lem-tail-fifteen-module}, this gives
\[
 \dim\ker(\Phi|_{H_{16}})\le13632.
\]
Consequently, for every $d\ge8$,
\[
 q_{8,9}(9d-48,16,16,16)
 \ge\max\{0,a_{(9d-48,16,16,16)}(d,9)-13632\}.
\]
At degree thirteen this lower bound is $11678227$.
\end{lemma}

\paragraph{Integral highest vectors.}
Let $n=p+q\in\{4,5\}$ and introduce column vectors
$z_1,\ldots,z_n\in E$.  For $I=(i_1<\cdots<i_h)$, $h\le3$, define
\[
 \Delta_I(z)=\det(z_{i_b,a})_{1\le a,b\le h}.
\]
A product of these initial-row minors is projected into
$\operatorname{Sym}^pV_8\otimes\operatorname{Sym}^qV_9$ by sending a
slot monomial $z_i^\alpha$ to $c_{8,\alpha}$ for $i\le p$ and to
$c_{9,\alpha}$ for $i>p$, and multiplying the resulting generators.
The slot content is $(8^p,9^q)$ and the row weight is $\nu$.
This is an integral projection, with no averaging denominators.
Each initial-row minor is annihilated over $\mathbb Z$ by $E_{12}$ and
$E_{23}$: a row operation either acts on an absent row or replaces an
included row by another already included row.  The determinant then has
two equal rows.  Products inherit these identities by the derivation
rule, and the projection commutes with $\mathrm{GL}(E)$.
Thus every candidate is an actual characteristic-zero highest vector.

Here is the deterministic candidate list.  Enumerate semistandard
tableaux of shape $\nu$ and content $(8^p,9^q)$ using chains
\[
 0=\nu^{(0)},\nu^{(1)},\ldots,\nu^{(n)}=\nu,
\]
where each difference is a horizontal strip of the prescribed content
size.  For a final three-row shape $\lambda$, enumerate its predecessor
$\eta$ by the Cartesian ranges
$\lambda_{i+1}\le\eta_i\le\lambda_i$, with $\lambda_4=0$, retaining
the required total size, and recurse.  Fill each tableau row in increasing
label order and read its columns as initial-row minors.
Order the columns lexicographically.  Under the permutations
$\mathfrak S_p\times\mathfrak S_q$ of equal-degree slots, retain the
lexicographically least ordered column tuple, tracking the sign of every
column permutation.  If the same tuple occurs with both signs, its
symmetric projection is zero and is discarded.  Sort the resulting
distinct tuples lexicographically.
The positive basis minors below, rather than an assumption that an
arbitrary prefix spans, supply completeness.

\paragraph{Exact evaluation formulas.}
Choose five octic vectors $v_s$, five nonic vectors $w_s$, scalar weights
$b_s,c_s$, and $\ell$, and substitute
\[
 c_{8,\alpha}=\sum_{s=1}^5 b_s v_s^\alpha,
 \qquad c_{9,\alpha}=\sum_{s=1}^5 c_s w_s^\alpha.
\]
For a flag product $F$, its source value is the sum over all $5^n$
ordered assignments of slots to these vectors, multiplied by the
corresponding product of scalar weights.  This is exactly the value of
the projected symmetric-algebra polynomial, including assignments with
repeated vector labels.

For the image value, use octic vectors and octic weights in all slots.
Replace each nonic slot by $v_s+\epsilon_i\ell$, with a separate
$\epsilon_i$ for each of the $q$ nonic slots, and take the coefficient
$\epsilon_1\cdots\epsilon_q$.  Indeed,
\[
 [\epsilon](v+\epsilon\ell)^\alpha
 =\sum_i\alpha_i v^{\alpha-e_i}\ell_i,
\]
so the resulting value is precisely that of $\mu_{p,q}(F)$ in the
normalization of Section~\ref{sec-iii-sec-tail-sixteen-padding}.
The epsilon variables are distinct; no factorial is introduced.
An initial-row determinant has no nonzero term containing two epsilon
variables, since the two replaced columns would both equal $\ell$.
Thus its epsilon polynomial is affine, and multiplication of these
polynomials with squarefree masks yields the exact requested coefficient.
There are at most $16\cdot3125$ entries in the derivative state.

These evaluations have sufficient scope to detect all polynomials at the
required degrees.  If a homogeneous polynomial of degree $k\le5$ on
$\operatorname{Sym}^jE$ vanishes on all sums of five weighted pure powers,
it vanishes on sums of $k$ such powers.  The coefficient of
$b_1\cdots b_k$ is its polarization on Veronese vectors.
Pure powers span $\operatorname{Sym}^jE$, so multilinearity makes this
polarization identically zero and hence the original polynomial zero.
Apply this argument to the two source degrees separately and to the
image's octic degree $n\le5$.  The finite witnesses below nevertheless
use their displayed positive minors, without assuming that a finite
sample is generic.

\paragraph{Literal sample and minor selection.}
All residues are modulo $101$.  Order the maps lexicographically by
$(n,p,q,\nu)$.  Start with $s_0=2026112314$ and, before each draw, update
\[
 s\longleftarrow1664525s+1013904223\pmod{2^{32}}.
\]
Each point uses forty-three successive values: fifteen octic vector
coordinates modulo $101$, five octic weights $1+(s\bmod100)$,
fifteen nonic coordinates modulo $101$, five nonic weights of the same
form, and three $\ell$ coordinates modulo $101$.
Each map uses the next $m+5$ points, without resetting the sequence.
Evaluate successive sixteen-column prefixes of the canonical candidate
list, stopping after the first complete prefix of rank $m$, or at the
end of the list.  The tested prefix length is $u$ below.
The full tested source matrix is retained, including zero entries.
Select pivot columns in increasing order by reduced row echelon form,
then pivot rows by the same rule on the selected-column transpose.
Its $m$-square minor has residue $\Delta_s\ne0$.
These $m$ literal integral flags are therefore independent over
$\mathbb Q$; the exact source character $m$ proves that they form the
complete characteristic-zero highest space.  No lifting of an
unspecified modular highest-space basis is required.

Evaluate all $m$ selected flags under $\mu_{p,q}$ at every one of the
same $m+5$ points.  The identical pivot rule selects the image minor
$\Delta_\mu\ne0$ of size $r$.
The source and image evaluation matrices are reductions of actual
integer evaluation matrices at the indicated integer points.
Their nonzero residues prove characteristic-zero ranks at least $m$
and $r$, respectively.  In every case $r=\min(m,t)$; the full target
character therefore gives equality for the image rank.

\paragraph{Complete character and residue table.}
Here $m,t$ are the entire local source and target highest multiplicities,
$b=[B:S_{(16-\nu_3,16-\nu_2,16-\nu_1)}E]$, and $u$ is the tested
prefix length.  The first two character formulas in
Section~\ref{sec-iii-sec-tail-sixteen-padding}, with all partitions
$\nu_1\le16$, give the complete list after removal of the individually
already proved $61+45+10$ types.  It contains $869$ source highest copies.
Both determinant columns are modulo $101$.

\begingroup\small
\begin{longtable}{rrlrrrrrrr}
$p$&$q$&$\nu$&$m$&$t$&$b$&$u$&$r$&$\Delta_s$&$\Delta_\mu$\\\hline
\endfirsthead
$p$&$q$&$\nu$&$m$&$t$&$b$&$u$&$r$&$\Delta_s$&$\Delta_\mu$\\\hline
\endhead
1&3&$(12,12,11)$&1&2&12&1&1&45&96\\
1&3&$(16,10,9)$&11&21&31&16&11&70&80\\
1&3&$(16,11,8)$&17&35&49&29&17&1&54\\
1&3&$(16,12,7)$&20&41&62&48&20&68&60\\
1&3&$(16,13,6)$&18&37&55&32&18&56&5\\
1&3&$(16,14,5)$&15&30&47&48&15&27&54\\
1&3&$(16,15,4)$&10&19&25&16&10&8&13\\
1&3&$(16,16,3)$&5&10&17&16&5&78&69\\
2&2&$(16,9,9)$&6&5&14&12&5&69&65\\
2&2&$(16,10,8)$&26&24&71&48&24&31&69\\
2&2&$(16,11,7)$&27&24&78&48&24&5&87\\
2&2&$(16,12,6)$&33&30&100&64&30&9&24\\
2&2&$(16,13,5)$&25&22&75&48&22&41&74\\
2&2&$(16,14,4)$&23&20&66&48&20&55&88\\
2&2&$(16,15,3)$&12&10&31&29&10&57&17\\
2&2&$(16,16,2)$&8&7&23&15&7&74&99\\
3&1&$(16,9,8)$&12&9&62&32&9&18&24\\
3&1&$(16,10,7)$&19&14&118&48&14&8&37\\
3&1&$(16,11,6)$&21&15&135&48&15&91&53\\
3&1&$(16,12,5)$&20&15&139&48&15&8&33\\
3&1&$(16,13,4)$&17&12&111&32&12&61&6\\
3&1&$(16,14,3)$&12&9&84&32&9&74&53\\
3&1&$(16,15,2)$&7&5&41&16&5&81&44\\
3&1&$(16,16,1)$&3&3&26&10&3&9&61\\
1&4&$(16,14,14)$&9&20&1&32&9&40&3\\
1&4&$(16,16,12)$&20&44&2&96&20&17&85\\
2&3&$(16,14,13)$&34&28&1&224&28&33&58\\
2&3&$(16,15,12)$&51&42&1&336&42&3&45\\
2&3&$(16,16,11)$&46&38&2&320&38&13&93\\
3&2&$(14,14,14)$&4&3&1&16&3&96&62\\
3&2&$(16,14,12)$&60&34&3&464&34&83&65\\
3&2&$(16,15,11)$&65&34&1&496&34&80&31\\
3&2&$(16,16,10)$&55&32&4&416&32&54&57\\
4&1&$(14,14,13)$&4&3&1&16&3&83&60\\
4&1&$(15,14,12)$&16&9&1&48&9&7&84\\
4&1&$(16,13,12)$&24&14&2&112&14&23&11\\
4&1&$(16,14,11)$&40&23&4&224&23&97&72\\
4&1&$(16,15,10)$&42&24&3&96&24&90&18\\
4&1&$(16,16,9)$&31&19&4&144&19&49&12\\
\end{longtable}
\endgroup

Every weight coefficient used in this list is reconstructed by a complete
scalar or dictionary generating recurrence and the six-term Weyl
alternant.  The list is independently recovered by enumerating all
partitions with first row at most sixteen and positive source/lower
pairing, rather than selecting rows by an observed rank.
There are $179800$ tested source entries and $33952$ complete-basis image
entries, on $1064$ literal points.
A second evaluation formula reverses the base-five assignment order,
uses the Leibniz determinant expansion and cofactor derivatives, and
multiplies determinant polynomials by balanced disjoint-mask convolution.
It gives all the same $213752$ entries.
Each individual initial-row minor also satisfies both raising identities
by direct integer expansion, giving seventy-eight exact identities
across four and five slots.  The seventy-eight selected determinants
can be recomputed by fraction-free modular condensation.
The integer identities are evaluated exactly, and the numerical matrices
are computed by exact integer arithmetic with reductions modulo $101$.
No floating-point approximation or bound on an unreduced flag value is used.

\paragraph{The full filtered bound.}
The thirty-nine types previously retained $28775$ source directions.
Their proved leading ranks retain $4799$.
With all elementary cases, all earlier universal map ranks, and the same
$13397$ polynomial-module removal, the entire remaining profile list is
\[
\begin{array}{rr|r}
 p&q&\text{remaining kernel allowance}\\\hline
 2&1&2949\\
 3&1&8007\\
 4&1&198\\
 2&2&2245\\
 3&2&202\\
 2&3&31\\\hline
 &&13632
\end{array}
\]
The complete leading diagonal has kernel dimension $27029$ before the
$13397$ removal.  The complement argument in
Section~\ref{sec-iii-sec-tail-sixteen-padding} applies unchanged: it removes only
the previously proved $945$-dimensional polynomial submodule, and retains
the additional $S_{(16,9,0)}E$ kernel in full.
The leading filtration then bounds the entire centered relation space by
$13632$, and centering injects every original homogeneous equation space
into it.  This proves Lemma~\ref{lem-iii-lem-tail-sixteen-moments}. The following
higher-coefficient constraints complete the theorem.
The displayed residuals are allowances for the full restriction kernel;
leading-map deficiencies do not themselves give equations of $X$.

\subsection{Transferring the higher-coefficient injections}
\label{sec-iii-subsec-tail-sixteen-coupling-transfer}

The higher-coefficient maps constructed at tail fifteen are also universal
maps of fixed ternary modules.  Recomputing their lower partners, with
careful separation of the relation filtration, gives a further reduction.

\begin{lemma}\label{lem-iii-lem-tail-sixteen-coupling-transfer}
The whole centered restriction satisfies
\[
 \dim\ker(\Phi|_{H_{16}})\le8311.
\]
For every $d\ge8$ this implies
\[
 q_{8,9}(9d-48,16,16,16)
 \ge\max\{0,a_{(9d-48,16,16,16)}(d,9)-8311\}.
\]
At degree thirteen the lower bound is $11683548$.
\end{lemma}

\begin{proof}
Put $U_6=\operatorname{Sym}(V_2\oplus\cdots\oplus V_6)$ and
$B=U_6\otimes\operatorname{Sym}(V_7)$.
Let $R_j$ be the space of relations whose $C_9$-degrees below $j$ are zero.
The degree-zero coefficient gives $R=R_1$.
Lemma~\ref{lem-iii-lem-tail-sixteen-moments} supplies the complete leading
allowances, with the earlier polynomial-module removal already included:
\[
\begin{array}{c|lll}
q=1&(p=2):2949&(p=3):8007&(p=4):198\\
q=2&(p=2):2245&(p=3):202&\\
q=3&(p=2):31&&
\end{array}
\]
All $q\ge4$ leading maps are injective.
These allowances use the entire lower algebra $B$, including every
possible septic degree.  In particular, septic degree two in the
$(p,q)=(2,2)$ profile can occur at weight forty-eight and remains retained
unless explicitly removed below.

\paragraph{The $(3,1)$ profile.}
Let $K_{31}^{\mathrm{old}}$ be the actual thirty-eight-copy sum of the
seventeen leading-kernel types used in
Lemma~\ref{lem-iii-lem-tail-fifteen-mu31}.  Define
\[
 T_{31}=\operatorname{Sym}^3V_8\otimes\operatorname{Sym}^2E,
 \qquad J_{31}=\mu_{1,2}(V_8\otimes\operatorname{Sym}^2V_9),
 \qquad Q_{31}=T_{31}/J_{31}.
\]
That lemma constructs the characteristic-zero injection
\[
 \delta_{31,0}:K_{31}^{\mathrm{old}}\longrightarrow V_7\otimes Q_{31}
\]
induced by the second coefficient $-D_2$.
The source consists of the actual integral highest vectors and their full
irreducible modules.  The quotient removes the whole $J_{31}$ image,
with its basis defined over $\mathbb Z_{(101)}$ by the displayed unit
minors in that lemma.  Its definition is independent of a lower tail.

For an existing septic factor, the same coefficient map gives
\[
 \delta_{31,1}:V_7\otimes K_{31}^{\mathrm{old}}
 \longrightarrow\operatorname{Sym}^2V_7\otimes Q_{31}.
\]
The complete isotypic injections constructed in
Lemma~\ref{lem-iii-lem-tail-fifteen-mu31-septic} have weights
$(15,15,10)$, $(15,14,11)$, and $(15,13,12)$, with respectively
$22$, $25$, and $16$ source copies.  These are fixed submodules of the
actual domain, with full cancellation quotients, so their positive
minors remain valid after tensoring with new independent $U_6$ factors.

Here is the coefficient separation required for their use.
In an arbitrary relation, the first $\ell$ coefficient places its
$(3,1)$ part in $\ker\mu_{3,1}$.
Inspect the coefficient of $\ell^2$ with $C_8$-degree three and
$C_7$-degree $r+1$.
The $q=1$ contribution is precisely the septic-degree-$r$ part of this
profile, using $-D_2$.
The $q=2$ contribution is the complete $J_{31}$ image with septic degree
$r+1$.  Other $q=1$ profiles have different $C_8$-degrees; $q=0$ is zero;
and $q\ge3$ begins at higher $\ell$ degree.
No $C_6$ or lower replacement is possible at degree two.
Quotienting by the whole $J_{31}$ image therefore imposes
$\delta_{31,r}$ with independent $U_6$ coefficients.
The $r=0$ and $r=1$ outputs have different septic degrees, and the
previous $(2,1)$ polynomial-module constraint has $C_8$-degree two.
Thus all three constraints are separate.

For any selected injected submodule $W$, choose an invariant complement
$W'$ in the complete leading-kernel component of that septic degree.
A solution of the quotient equation with zero projection to
$U_6\otimes W'$ lies in $U_6\otimes W$ and is zero by injectivity.
The allowable component therefore injects into the complementary source.
This argument permits other components to determine the selected ones
by cancellation; separate vanishing is not assumed.
The independent target degrees just identified permit simultaneous
subtraction without overlap.

The new lower-partner counts in the table below remove $4309$ from
septic degree zero and $66$ from the three indicated degree-one types.
Consequently the $(3,1)$ allowance becomes
\[
 8007-4309-66=3632.
\]

\paragraph{The $(2,2)$ profile, inside $R_2$.}
Let $K_{22}^{\mathrm{old}}$ be the actual fourteen-copy sum of the ten
old eligible leading-kernel types in Lemma~\ref{lem-iii-lem-tail-fifteen-mu22}.
Put
\[
 T_{22}=\operatorname{Sym}^3V_8\otimes\operatorname{Sym}^3E,
 \qquad J_{22}=\mu_{0,3}(\operatorname{Sym}^3V_9),
 \qquad Q_{22}=T_{22}/J_{22}.
\]
That lemma constructs the injection
\[
 \delta_{22,0}:K_{22}^{\mathrm{old}}\longrightarrow V_7\otimes Q_{22}
\]
from the negative sum of the two ordered $D_1,D_2$ replacements.
Its quotient contains the complete cubic-nonic image $J_{22}$.

This map is applied only to $R_2$, where the entire $q=1$ component is
absent.  The degree-two leading coefficient then places the $(2,2)$ part
in its actual leading kernel.  Select $\ell$-degree three,
$C_8$-degree three, and $C_7$-degree one.
The quadratic-nonic contribution comes only from the septic-degree-zero
$(2,2)$ component, with one $D_1$ and one $-D_2$ replacement.
The cubic-nonic cancellation is exactly $J_{22}$ multiplied by one
septic factor.  The $(3,2)$ profile gives $C_8$-degree four, the other
profiles have different $C_8$-degrees, and $q\ge4$ starts later.
There is no $q=1$ correction because the relation belongs to $R_2$.
A $D_3$ term cannot occur: with two nonics the only positive orders
summing to three are $1+2$ and $2+1$.

Passing to $U_6\otimes(V_7\otimes Q_{22})$ removes every possible
cubic-nonic cancellation.  The same invariant-complement argument
subtracts the full new $U_6$ partner multiplicity $946$ of
$K_{22}^{\mathrm{old}}$ from $R_2/R_3$.
Septic degrees one and two have output septic degrees two and three and
are retained.  The resulting $(2,2)$ allowance is
\[
 2245-946=1299.
\]
This is a statement inside $R_2$; it does not require the $q=1$ part of
an arbitrary relation to vanish.

\paragraph{Complete lower partners.}
For a displayed high-module weight $\nu$ the unique partner is
$\nu^{c,16}=(16-\nu_3,16-\nu_2,16-\nu_1)$.
The column $k$ is the number of complete injected source copies,
$b=[U_6:S_{\nu^{c,16}}E]$, and $\Delta$ is the earlier nonzero
highest-map minor modulo $101$ at that same weight.
The labels $A_0,A_1,B_0$ mean respectively
$\delta_{31,0},\delta_{31,1},\delta_{22,0}$.
The two $B_1$ rows list the remaining $(2,2)$ degree-one weights.
Their complete lower multiplicities are zero, so no map rank or minor
at these weights is needed for the present reduction; the corresponding
entries are left blank.

\begingroup\small
\begin{longtable}{llrlrrr}
map&$\nu$&$k$&$\nu^{c,16}$&$b$&$kb$&$\Delta$\\\hline
\endfirsthead
map&$\nu$&$k$&$\nu^{c,16}$&$b$&$kb$&$\Delta$\\\hline
\endhead
$A_0$&$(12,12,9)$&1&$(7,4,4)$&67&67&24\\
$A_0$&$(13,10,10)$&1&$(6,6,3)$&56&56&34\\
$A_0$&$(13,11,9)$&1&$(7,5,3)$&94&94&82\\
$A_0$&$(13,12,8)$&1&$(8,4,3)$&119&119&49\\
$A_0$&$(13,13,7)$&1&$(9,3,3)$&52&52&30\\
$A_0$&$(14,10,9)$&1&$(7,6,2)$&110&110&52\\
$A_0$&$(14,11,8)$&3&$(8,5,2)$&169&507&69\\
$A_0$&$(14,12,7)$&3&$(9,4,2)$&186&558&73\\
$A_0$&$(14,13,6)$&2&$(10,3,2)$&125&250&37\\
$A_0$&$(14,14,5)$&1&$(11,2,2)$&75&75&19\\
$A_0$&$(15,9,9)$&1&$(7,7,1)$&38&38&69\\
$A_0$&$(15,10,8)$&4&$(8,6,1)$&119&476&56\\
$A_0$&$(15,11,7)$&4&$(9,5,1)$&139&556&50\\
$A_0$&$(15,12,6)$&5&$(10,4,1)$&148&740&11\\
$A_0$&$(15,13,5)$&4&$(11,3,1)$&100&400&22\\
$A_0$&$(15,14,4)$&3&$(12,2,1)$&61&183&71\\
$A_0$&$(15,15,3)$&2&$(13,1,1)$&14&28&86\\
$A_1$&$(15,15,10)$&22&$(6,1,1)$&0&0&15\\
$A_1$&$(15,14,11)$&25&$(5,2,1)$&2&50&66\\
$A_1$&$(15,13,12)$&16&$(4,3,1)$&1&16&59\\
$B_0$&$(14,11,9)$&1&$(7,5,2)$&76&76&17\\
$B_0$&$(14,12,8)$&1&$(8,4,2)$&116&116&80\\
$B_0$&$(14,13,7)$&1&$(9,3,2)$&77&77&47\\
$B_0$&$(14,14,6)$&1&$(10,2,2)$&56&56&28\\
$B_0$&$(15,10,9)$&1&$(7,6,1)$&53&53&9\\
$B_0$&$(15,11,8)$&2&$(8,5,1)$&78&156&39\\
$B_0$&$(15,12,7)$&2&$(9,4,1)$&92&184&97\\
$B_0$&$(15,13,6)$&2&$(10,3,1)$&66&132&87\\
$B_0$&$(15,14,5)$&2&$(11,2,1)$&44&88&97\\
$B_0$&$(15,15,4)$&1&$(12,1,1)$&8&8&89\\
$B_1$&$(15,15,11)$&--&$(5,1,1)$&0&0&--\\
$B_1$&$(15,13,13)$&--&$(3,3,1)$&0&0&--\\
\end{longtable}
\endgroup

Each $b$ is the complete six-term Weyl alternant of
\[
 \prod_{j=2}^6\prod_{|\alpha|=j}(1-x^\alpha)^{-1}
\]
at $\nu^{c,16}+\rho-\sigma\rho$, where $\rho=(2,1,0)$.
Coordinate truncation at eighteen is exact because all generator weights
are nonnegative.  A graded arbitrary-precision generating recurrence and
an independent scalar ungraded recurrence give the same thirty-two
lower characters and their $192$ individual Weyl coefficients.
The family totals are $4309$, $66$, $946$, and $0$.
The finite map ranks used here are precisely the earlier universal
injections; this calculation changes only their lower partners.

Finally,
\[
 \dim(R/R_2)\le2949+3632+198=6779,
 \qquad
 \dim(R_2/R_3)\le1299+202=1501.
\]
The complete higher leading maps give $\dim R_3\le31$.
Therefore
\[
 \dim R\le6779+1501+31=8311.
\]
Every original homogeneous equation space injects into this centered
kernel, as proved in Section~\ref{sec-iii-sec-tail-sixteen-padding}.
The degree-thirteen subtraction uses
Proposition~\ref{prop-iii-prop-next-two-padding-capacities} and equals
$11691859-8311=11683548$.
The remaining six profile allowances are
$2949,3632,198,1299,202,31$; they do not assert the existence of any
universal relation.
\end{proof}

The preceding lemma completes the proof of
Theorem~\ref{thm-iii-thm-tail-sixteen-bound}.
\section{A uniform last-row exclusion through thirteen}
\label{sec-iii-sec-last-row-thirteen}

\begin{theorem}[A uniform fourth-part exclusion]\label{thm-iii-thm-last-row-thirteen}
For every coefficient degree $d\geq0$ and every partition $\lambda\vdash9d$
with at most four rows, append zero parts if necessary. Then
\[
             \lambda_4\leq13
       \quad\Longrightarrow\quad
             K_9(\lambda)=a_\lambda(d,9).
\]
Consequently every four-row multiplicity obstruction against the determinant
of size nine must have $\lambda_4\geq14$, irrespective of the polynomial on
the other side. In particular,
\[
        K_9(71,17,7,4)=q_{8,9}(71,17,7,4)=142248,
\]
where $q$ refers to the permanent of size eight padded by one independent
variable.
\end{theorem}

We prove Theorem~\ref{thm-iii-thm-last-row-thirteen}, which places no bound on
the first three parts or on the coefficient degree.

The proof gives a complete $139246$-row coefficient system, split into
$47$ torus-weight blocks at one specified point. Three further Taylor
pieces are eliminated analytically using identities for every tangent
direction. A finite Laurent--Vandermonde argument recovers one full
unquotiented matrix from the block certificates; its rank then persists
on a source open set where no torus symmetry is assumed.

\subsection{The coefficient filtration and the tangent chart}

Let
\[
\begin{gathered}
 f:\operatorname{Mat}_9^3\longrightarrow\mathbb A^{219},\\
 f(A_1,A_2,A_3)=\left([x^\alpha]
               \det\left(I+\sum_{k=1}^3x_kA_k\right)\right)_{1\leq|\alpha|\leq9}.
\end{gathered}
\]
Label the target coordinates by $(j,\alpha)$, where $1\leq j\leq9$
and $|\alpha|=j$. Order them by $j$, then by
$\alpha=(a,b,j-a-b)$ with increasing $a$ and then increasing $b$.
Let $L$ consist of the coordinates with third exponent at most two,
$H_3$ those with third exponent three, and $Y_r$ those with third
exponent $r$ for $4\leq r\leq9$. Their dimensions are
\[
 \dim L=135,\qquad\dim H_3=28,\qquad
 (\dim Y_4,\ldots,\dim Y_9)=(21,15,10,6,3,1).
\]
The $163$ coordinates $Z=L\cup H_3$ and the $56$ remaining
coordinates $Y$ each retain the inherited coefficient order.

Simultaneous conjugation has $80$-dimensional orbits on a dense source
open, and these lie in fibres of $f$. Indeed a diagonal matrix with
distinct entries and a matrix with all entries nonzero have only scalar
common centralizers. Thus the generic rank of $df$ is at most
$243-80=163$. The exact point certificate below attains
\[
                      \operatorname{rank}df_Z=163.
\]
Fix its selected $163$ source columns. On the source open where this
square remains invertible, let $R_{Z,p}$ be its inverse, extended by
zero in the other source rows. Then $(df_Z)_pR_{Z,p}=I_{163}$.
Define the following affine target coordinates, with $p$ fixed:
\[
 C_p=(df_Y)_pR_{Z,p},\qquad
 N_p=Y-Y(p)-C_p\bigl(Z-Z(p)\bigr),\qquad
 T_p=H_3-H_3(p).
\]
The composite $N_p\circ f$ has zero first derivative at $p$:
all rows of $(df_Y)_p$ lie in the row span of $(df_Z)_p$, because the
full rank is $163$. Below write $N,T$ for $N_p,T_p$ when the point
is understood. With $L$ fixed, the change from $(H_3,Y)$ to $(T,N)$
is invertible and affine.

\subsection{A general weighted graph criterion}

The following formulation separates the universal implication from
the finite rank calculation. All varieties and maps in the statement
are over a characteristic-zero field.

\begin{lemma}\label{lem-iii-lem-weighted-graph-criterion}
Let $f:X\longrightarrow\mathbb A^{l+t+n}$ be a polynomial map from
an affine space, with target coordinates $(L,T_0,Y)$.
Suppose the generic rank of $df$ is $l+t$, and the projection
$f_Z$, where $Z=(L,T_0)$, has that full rank. Give $T_0$ positive
weight $w$ and give each $Y_i$ weight $w_i\geq w$; coefficient
polynomials in $L$ have weight zero. Fix an upper weight $b$ and put
$r=\lfloor b/w\rfloor$. Assume $r\geq2$.

Choose a rational right inverse $R_p$ of $(df_Z)_p$ on an open set.
At each point define
\[
 T=T_0-T_0(p),\qquad
 N=Y-Y(p)-(df_Y)_pR_p\bigl(Z-Z(p)\bigr).
\]
The substitution preserves the high-weight filtration, and
$d(N\circ f)_p=0$. Let $\mathcal M_b$ be the complete set of
monomials in $(T,N)$ of weight at most $b$ that contain at least one
normal variable. Pure tangent monomials are not in $\mathcal M_b$.

Fix $q\geq r+1$. For every $u\in\mathbb A^t$, put
$v=R_p(0,u)$ and recursively set
\[
 U_k=-R_p[t^k]f_Z\left(p+tv+\sum_{i=2}^{k-1}t^iU_i\right)
                  \qquad(2\leq k\leq q-1).
\]
Along this curve,
\[
 L(t)-L(p)=O(t^q),\qquad T(t)=tu+O(t^q),\qquad N(t)=O(t^2).
\]
For each $m\in\mathcal M_b$, source order $s\in\{r+1,\ldots,q\}$,
and sampled tangent input $u$, form the exact entry
\[
                         [t^s]m(T(t),N(t)).
\]
Suppose a finite evaluation matrix with rows $\mathcal M_b$ and
such columns has full row rank at one point where the chosen rational
frames are defined. Then the image ideal of $f$ contains no nonzero
polynomial of high weight at most $b$, with arbitrary polynomial
coefficients in $L$.
\end{lemma}

\begin{proof}
The nonzero maximal minor persists on a nonempty source open with
the sampled tangent inputs and frame pivots fixed. Let $P$ be an
image relation in the stated class, and fix a point of that open.
Because $df_Z$ is surjective and $d(N\circ f)=0$, the entire $Z$
component of its gradient is zero. In particular its tangent linear
Taylor term is zero.

Hold $L=L(p)$ fixed and expand the complete high polynomial in $T,N$.
Its coefficients consist of a constant, pure tangent polynomials
$Q_k(T)$ of degrees $2\leq k\leq r$, and one coefficient for each
monomial in $\mathcal M_b$. The constant is zero because $P(f(p))=0$.
In source orders $r+1$ through $q$, the pure tangent pieces have no
contribution: $T(t)=tu+O(t^q)$ gives
$Q_k(T(t))=t^kQ_k(u)+O(t^{q+k-1})$, and $k\geq2$.
Mixed lower-high terms start in order at least $q+1$. The only
possible pure lower contribution through order $q$ is linear, and
its coefficient is the already vanishing $Z$ gradient. Thus the
relation supplies exactly the homogeneous linear equations
encoded by the finite matrix. Full rank forces all coefficients
indexed by $\mathcal M_b$ to vanish.

The relation vanishes on these recursively corrected curves for
every tangent input $u$, not only for the finite sample. Its source
coefficient of order $k\leq r$ is now $Q_k(u)$, so each $Q_k$ is
identically zero. Consequently the entire high polynomial is zero
at the lower value $L(p)$. The projection to $L$ is dominant, since
it is part of the full-rank projection to $Z$. Its values on a
nonempty source open are dense. All coefficient polynomials in $L$
therefore vanish identically, proving $P=0$.
\end{proof}

\subsection{The complete weight-thirteen inventory}

Apply Lemma~\ref{lem-iii-lem-weighted-graph-criterion} with
$(l,t,n)=(135,28,56)$, tangent weight $3$, and normal weights and
dimensions
\[
 (4,21),(5,15),(6,10),(7,6),(8,3),(9,1).
\]
Take $b=13$ and $r=4$. We flatten the tangent coordinates through
source order eight, so the lemma applies with $q=9$; the four source
orders five through eight already give the required full row rank.
At fixed $L$, the complete polynomial class has ordinary high degree
at most four. All quartic terms containing a normal factor must have
three tangent factors and one factor from $N_4$.

The pure tangent terms of degrees two, three and four have dimensions
\[
 \binom{29}{2}=406,\qquad \binom{30}{3}=4060,
 \qquad \binom{31}{4}=31465.
\]
They are eliminated by the every-direction identities in the lemma,
in source orders two, three and four. Together with the constant and
linear tangent terms they account for $35960$ monomials. None is
discarded on the basis of a sampled kernel.

The normal-containing monomials form the following complete inventory.
Coordinates within $N_r$ retain their original coefficient order.
Products use ordinary symmetric monomials, without divided-power factors.
\[
\begin{array}{c|l|r}
\text{type}&\text{all allowed factors}&\text{dimension}\\\hline
N&N_4,\ldots,N_9&56\\
TN&T(N_4\oplus\cdots\oplus N_9)&1568\\
NN&N_rN_s,\quad r+s\leq13&1486\\
TTN&\operatorname{Sym}^2T(N_4\oplus N_5\oplus N_6\oplus N_7)&21112\\
TNN&T\cdot N_rN_s,\quad r+s\leq10&24528\\
NNN&\operatorname{Sym}^3N_4\oplus\operatorname{Sym}^2N_4N_5&5236\\
TTTN&\operatorname{Sym}^3T\cdot N_4&85260.
\end{array}
\]
In the two rows with indices $r,s$, require $4\leq r\leq s\leq9$.
The quadratic normal types are
\[
 (4,4),(4,5),(4,6),(4,7),(4,8),(4,9),
 (5,5),(5,6),(5,7),(5,8),(6,6),(6,7).
\]
For example, the three larger mixed dimensions are
\[
\begin{split}
21112&=\binom{29}{2}(21+15+10+6),\\
24528&=28\left(\binom{22}{2}+21\cdot15+21\cdot10+
                         \binom{16}{2}\right),\\
85260&=\binom{30}{3}\cdot21.
\end{split}
\]
The cubic normal dimension is
$5236=\binom{23}{3}+\binom{22}{2}\cdot15$.
Thus the complete row count is
\[
 |\mathcal M_{13}|=56+1568+1486+21112+24528+5236+85260=139246.
\]
An independent inventory is obtained by assigning the specified weights
to the $28+56$ labelled variables, recursively listing all nondecreasing
index tuples of total weight at most thirteen, and retaining those with
at least one normal index. This gives the same seven types and counts.

Write $N^{[j]}$ for the normal coefficient of source order $j$;
$N^{[0]}=N^{[1]}=0$. For each $s=5,6,7,8$ the rows are
\begin{equation}\label{eq-iii-eq-last-thirteen-rows}
\begin{array}{c|l}
N_i&(N^{[s]})_i\\
(TN)_{ij}&u_i(N^{[s-1]})_j\\
(NN)_{ij}&\displaystyle\sum_{a+b=s}(N^{[a]})_i(N^{[b]})_j\\
(TTN)_{ijk}&u_i u_j(N^{[s-2]})_k\\
(TNN)_{ijk}&\displaystyle u_i\sum_{a+b=s-1}(N^{[a]})_j(N^{[b]})_k\\
(NNN)_{ijk}&\displaystyle\sum_{a+b+c=s}
              (N^{[a]})_i(N^{[b]})_j(N^{[c]})_k\\
(TTTN)_{ijkl}&u_i u_j u_k(N^{[s-3]})_l.
\end{array}
\end{equation}
Every summation index in this display is at least two. These are
literal products of coefficient series, including when indices repeat.
For instance the order-six coefficient of $N_i^3$ is
$(N_i^{[2]})^3$, whereas its order-seven coefficient is
$3(N_i^{[2]})^2N_i^{[3]}$. This accounts for the multiplicities in
the ordinary symmetric monomial convention.

\subsection{The fixed point, interpolation, and rational frames}

All finite arithmetic in this certificate is in $\mathbb F_{101}$.
The point has
\[
 A_3=\operatorname{diag}(1,2,\ldots,9),
\]
and its only other nonzero entries are
\[
\begin{split}
 ((A_1)_{i,i+1})_{i=1}^{8}&=(39,56,10,86,71,41,100,94),\\
 ((A_2)_{i+1,i})_{i=1}^{8}&=(80,6,46,39,46,69,43,15).
\end{split}
\]
Use the $220$ interpolation points
\[
 (41+a,61+b,94+c)\pmod{101},\qquad
 a,b,c\geq0,\quad a+b+c\leq9,
\]
ordered by total degree and then increasing $a,b$.
The monomials of total degree at most nine use that same order.
The evaluation matrix is invertible: translated falling-factorial
polynomials give a triangular matrix with nonzero factorial diagonal,
since all degrees are below $101$.

Every grid matrix $M=I+\sum x_kA_k$ is invertible. The Jacobian
can be recovered by interpolating
\[
 \frac{\partial\det M}{\partial(A_k)_{ij}}
                =x_k\det(M)(M^{-1})_{ji}.
\]
An independent point reconstruction uses the signed complementary
$8$-by-$8$ minors in place of the inverse formula. It checks all
$17820$ complementary minors, the two interpolation inverse
identities, all $53460$ directional grid values, and all $53217$
Jacobian entries. The rank of the $135$ lower rows is $135$; the
rank of the $163$ tangent rows and of the full Jacobian is $163$.

To select source columns, Gaussian elimination scans columns from
left to right, takes the first available nonzero pivot row, normalizes
it, and eliminates that column from all other rows. On $J_Z$ this
selects a square with determinant $89$. The right inverse $R_Z$ is
the inverse of that square in those source rows and zero elsewhere.
Let $W$ have identity in the $56$ normal columns and entries
$-J_YR_Z$ in the tangent columns. Then
\[
                  J_ZR_Z=I_{163},\qquad WJ=0.
\]
The normal source coefficients are precisely $N^{[k]}=WF_k$, where
$F_k$ is the full raw coefficient vector of source order $k$.

The point is fixed by
\[
 D(\tau)=\operatorname{diag}(1,\tau,\ldots,\tau^8),\qquad
 (A_1,A_2,A_3)\longmapsto
 (\tau D A_1D^{-1},\tau^{-1}D A_2D^{-1},D A_3D^{-1}).
\]
Call the exponent of this action a \emph{charge}, to distinguish it
from the third-exponent weight used in the polynomial class.
The charge of source entry $(A_k)_{ij}$ is $\epsilon_k+i-j$, with
$\epsilon=(1,-1,0)$; the charge of the coefficient labelled by
$\alpha$ is $\alpha_1-\alpha_2$. The derivative, its selected
coordinate subspace, $R_Z$, and $W$ respect these charges. The
coefficient and source zero patterns are checked in full. Equivariance
also holds over the rationals: the selected source subspace is torus
stable and its map to the tangent chart is an isomorphism.

\subsection{Two source families and all forty-seven charge blocks}

Start at $s=2026112403$. Before each coordinate update
\[
 s\longleftarrow1664525s+1013904223\pmod{2^{32}},
 \qquad v_s=\lfloor s/65536\rfloor\bmod101.
\]
Read $4096$ consecutive blocks of $28$ residues as tangent inputs $u$.
Choose $U_2,\ldots,U_8$ by the recursion in
Lemma~\ref{lem-iii-lem-weighted-graph-criterion}. Thus
\[
 L(t)-L(p)=O(t^9),\qquad T(t)=tu+O(t^9),\qquad N(t)=O(t^2).
\]
At an interpolation point, write the matrix curve as
$M(I+\sum_{i=1}^{8}t^iB_i)$, with
\[
 B_1=M^{-1}\sum x_kv_k,
 \qquad B_i=M^{-1}\sum x_k(U_i)_k\quad(2\leq i\leq8).
\]
The complete determinant series through order eight is specified by
\[
 V_0=I,\qquad V_r=-\sum_{i=1}^{r}B_iV_{r-i},
 \qquad W_r=\sum_{i=1}^{r}i\operatorname{tr}(B_iV_{r-i}),
\]
\[
 c_0=1,\qquad c_r=\frac1r\sum_{j=1}^{r}W_jc_{r-j}
                       \quad(1\leq r\leq8).
\]
Only $V_0,\ldots,V_7$ are needed for the displayed coefficients.
Multiply by $\det M$ and interpolate to recover the ordinary coefficient
vector $F_r$; then $N^{[r]}=WF_r$. The recurrence follows by
differentiating the determinant and multiplying by the formal inverse.
Every denominator is a unit modulo $101$.

The second input family permutes the $28$ tangent labels by
$(a,b,c)\mapsto(b,a,c)$. Construct its source curves anew with the
\emph{same} original right inverse $R_Z$. Both source families are
separately reconstructed by inserting all final source corrections
simultaneously into the formal inverse recurrence. The reconstruction
checks $4096\cdot219\cdot8=7176192$ ordinary coefficient entries per
family, all tangent-flatness identities, and the support of every
correction in the selected source columns. This support and flatness
also prove uniqueness in the prescribed correction recursion.

Let $\pi$ be the permutation of all coefficient labels induced by
$(a,b,c)\mapsto(b,a,c)$, and let $\pi_T,\pi_N$ be its tangent and
normal permutations. In the common frame, direct equality holds between
the two complete ordinary coefficient arrays after applying $\pi$,
and between the two complete normal arrays after applying $\pi_N$.
The normal comparison has $9\cdot4096\cdot56=2064384$ entries,
including the zero coefficients in orders zero and one. The matrices
$R_Z,W$ themselves are identical in the two constructions. Thus the
reflection comparison concerns valid curves in one fixed rational
frame.

For clarity, the point also has the finite-field reflection
\[
 (A_1,A_2,A_3)\longmapsto
 (D^{-1}A_2^{\mathsf T}D,D^{-1}A_1^{\mathsf T}D,D^{-1}A_3^{\mathsf T}D),
\]
\[
 D=\operatorname{diag}(1,27,50,46,60,97,43,100,88).
\]
The coefficient comparison just described does not require this source
reflection to preserve the chosen source complement.

Order the rows by the seven types in
\eqref{eq-iii-eq-last-thirteen-rows}, then lexicographically by their tangent
index tuple and normal index tuple. Within each tuple the indices are
nondecreasing. Impose exactly the total-weight conditions in the
inventory. A row's charge is the sum of its variables' charges. All
charges $-23,\ldots,23$ occur, and there are no other charges.

Within a charge block retain inherited row order. Put the $4096$
columns of source order five first, followed by those of orders six,
seven and eight, always in input order. For nonpositive charge select
the lexicographically first independent set of columns in the first
family. For positive charge use the same column indices as its negative
partner, in the second family. To obtain the row permutation, apply
$\pi_T,\pi_N$ to the factors of each row, sort the two index tuples,
and find the resulting row in the negative block. This describes every
selected square without an arbitrary choice.

The table lists the common row count $r_w$ of charges $w$ and $-w$ and
the determinants of their selected original squares. The central block
occurs only once. Every determinant is a nonzero element of
$\mathbb F_{101}$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$w$&$r_w$&$\Delta_{-w}$&$\Delta_w$\\\midrule
0&10240&100&100\\
1&10059&54&54\\
2&9542&53&53\\
3&8756&25&25\\
4&7759&53&48\\
5&6657&79&79\\
6&5517&27&74\\
7&4432&7&7\\
8&3442&5&96\\
9&2599&32&32\\
10&1892&34&34\\
11&1344&36&36\\
12&918&6&6\\
13&615&40&40\\
14&393&68&33\\
15&249&4&97\\
16&147&3&3\\
17&88&13&88\\
18&47&54&54\\
19&26&72&29\\
20&12&19&82\\
21&6&35&35\\
22&2&89&89\\
23&1&23&23\\
\bottomrule
\end{tabular}
\end{center}

The rank construction stores residues in $0,\ldots,100$ and uses
rank-revealing elimination with panels of width at most $64$. Pivot
selection and triangular inversion use signed integer arithmetic.
The panel products use binary64 arithmetic only for nonnegative
integer products and partial sums bounded by
$64\cdot100^2=640000<2^{53}$. Every such product, sum and fused
multiply-add is exact, so conversion back to integers and reduction
modulo $101$ preserve the finite-field calculation. Residue subtraction
is in the range $-100,\ldots,100$. The product of the pivots, with the
tracked row-permutation sign, is the determinant of the selected square
in its original row and column order.

A separate reconstruction generates the complete weighted-monomial
inventory recursively and multiplies full truncated series, without
using the seven profile formulas. It reconstructs all
\[
                 139246\cdot16384=2281406464
\]
graph entries. Exact FLINT determinants independently verify each
nonpositive selected square, including the $10240$-row central square.
Each positive square is reconstructed in full and, after the explicitly
defined row permutation, equals its checked negative square. The
permutation sign gives its displayed determinant. Therefore all $47$
blocks, rather than only the central block or an asserted symmetric
half, have complete witnesses.

The source reconstructions and the series convolutions use signed
64-bit integer arithmetic. Residue products are at most $10000$;
the largest Jacobian/frame inner dimension is $243$, and the
interpolation inner dimension is $220$. The trace contraction has
$81$ summands and a multiplier at most eight, hence is at most
$6480000$ before reduction. These bounds also justify exactness of
the source arithmetic. The \href{\workbenchurl}{workbench} provides
the \emph{Weighted Thirteen Torus Graph Certificate}, which reconstructs
the point, both source families, the full inventory and every selected
minor from the finite data specified here.

\subsection{One unprojected matrix and the characteristic-zero conclusion}

At the fixed point, the right inverse, normal frame and source
corrections are torus-equivariant. Replacing a tangent coordinate $u_i$
by $\tau^{\operatorname{charge}(T_i)}u_i$ multiplies every row of
charge $w$ by $\tau^w$, separately in each source order. For
$\tau=1,\ldots,47$, the Laurent--Vandermonde matrix
\[
                 V_{\tau,w}=\tau^w,\qquad -23\leq w\leq23,
\]
has determinant $61$ modulo $101$. Multiplying its $\tau$-th row by
$\tau^{23}$ gives the ordinary Vandermonde matrix with exponents
zero through $46$, so its invertibility also follows directly.

Include these $47$ translates of every sampled tangent input from
both source families. Applying $V^{-1}$ to the translated columns
isolates each charge. The checked block squares therefore form a
nonzero block-diagonal square after column operations on one expanded
$139246$-row evaluation matrix. That matrix has full row rank before
projection and consequently has a nonzero maximal minor.

Freeze the finitely many translated tangent inputs and the selected
source columns when the source point varies. The rational frames are
defined on the common pivot open, and the expanded entries are rational
functions of the source point. The nonzero maximal minor therefore
persists on a nonempty open set, whose points need not have torus
symmetry. This is the open full-rank system required by
Lemma~\ref{lem-iii-lem-weighted-graph-criterion}.

Finally, lift the point and finite inputs to integer residues. Every
inverse denominator in the source frames, interpolation, recurrence
and torus translates is nonzero modulo $101$. A nonzero modular minor
therefore lifts to a nonzero rational minor. The generic rank bound
and the attained tangent rank give the same characteristic-zero
dimensions used in the lemma. It follows that the image has no
nonzero equation in the complete high-weight class of bound thirteen.

On the monic chart, a highest-weight polynomial of weight $\lambda$
has residual torus weight $(\lambda_2,\lambda_3,\lambda_4)$, while the
raw coefficient labelled by $\alpha$ has residual weight $\alpha$.
Every coefficient monomial therefore has total third exponent
$\lambda_4$. If $\lambda_4\leq13$, ignoring the nonnegative weights
of lower-coordinate factors places it in the class just excluded.
An equation of the determinant orbit closure must consequently have
zero monic restriction. For a homogeneous polynomial of coefficient
degree $d$, dehomogenization is injective because
$P(F)=F_0^dP(F/F_0)$ on $F_0\ne0$. Hence $P=0$.

This applies to the entire highest-weight space and proves
Theorem~\ref{thm-iii-thm-last-row-thirteen}. Since every padded multiplicity
is at most the ambient multiplicity, no four-row whole-isotypic gap
against the determinant occurs when $\lambda_4\leq13$. In particular,
Theorem~\ref{thm-iii-thm-tail13-injectivity} and the present exclusion give
full equality on the equal-tail-thirteen family.

\section{A fourth-relative-jet exclusion for the rectangle of side fifteen}
\label{sec-iii-sec-rectangle-fifteen}
\begin{theorem}[The rectangle $(15,15,15)$]\label{thm-iii-thm-padded-row15}
For every $d\ge0$ and every partition $\lambda\vdash9d$ of length at most
four, with missing parts interpreted as zero, $\lambda_2\le15$ implies
\[
 K_9(\lambda)=a_\lambda(d,9).
\]
Here $a_\lambda(d,9)$ is the ambient degree-$d$ multiplicity for
quaternary nonics and $K_9(\lambda)$ is the multiplicity after restriction
to $9\times9$ linear determinant pencils. Equivalently, this restriction
has zero kernel on the whole highest-weight space of type $\lambda$,
and hence on the entire $\lambda$-isotypic component.
\end{theorem}

\par\medskip\noindent\textbf{The complete differential class.}\quad
Put $E=\mathbb C^3$, $V_j=\operatorname{Sym}^j E$, and
$G^*=V_8\oplus V_9$. For $k\ge0$ define
\[
 \mathcal Q_k=
 \bigoplus_{p+q=k}\ \bigoplus_{\nu_1\le15}
 \left(\operatorname{Sym}^p V_8\otimes
       \operatorname{Sym}^q V_9\right)_\nu,
 \qquad
 \mathcal Q=\bigoplus_{k\ge0}\mathcal Q_k.
\]
The subscript denotes the entire isotypic summand, with all its
multiplicities. Every retained partition is contained in $(15,15,15)$.
Its total weight is at most $45$, whereas a high factor has weight at
least $8$. Thus $\mathcal Q_k=0$ for $k\ge6$.
The complete character calculation gives
\begin{equation}\label{eq-iii-eq-rectangle-fifteen-inventory}
\begin{array}{c|r|r|r}
k&\text{profile/type pairs}&\text{highest-weight copies}&
       \dim\mathcal Q_k\\ \hline
2&14&14&3843\\
3&98&146&32579\\
4&71&423&34591\\
5&14&108&1058
\end{array}
\end{equation}
Also $\mathcal Q_0=\mathbb C$ and $\mathcal Q_1=G^*$.
In particular the $1058$ degree-five directions are included in the
differential class; they do not supply additional rows to a test through
order four.

For lower coordinates $l$ and high coordinates $y$, define
$\mathcal C_y=\mathbb C[l]\otimes\mathcal Q$ using the indicated
polynomial representation on the $y$ coordinates. We also allow
localization in a nonzero polynomial in $l$. The class is closed
under translation in $y$, partial differentiation in $y$, and taking
homogeneous Taylor components in $y$. Indeed, polynomial
comultiplication can send $S_\nu E$ into
$S_\alpha E\otimes S_\beta E$ only when the corresponding
Littlewood--Richardson coefficient is nonzero. The skew-tableau
containment then gives $\alpha,\beta\subseteq\nu$, so both first parts
remain at most $15$. Evaluation or differentiation in either tensor
factor preserves the containment of the other. Arbitrary lower
coefficients, including the permitted localization, do not change this argument.

\begin{lemma}[A fourth-jet criterion in specified high coordinates]
\label{lem-iii-rectangle-fifteen-criterion}
Let $f=(l,g):X\longrightarrow L\oplus G$ be the restriction of a
polynomial map to a nonempty open subset $X$ of an affine space.
Derivatives and corrected source curves are taken in its affine
coordinates. Suppose $dl$ is surjective and $df$ has
constant maximal rank on a nonempty open set. Choose the affine high
coordinate change
\[
 y=B(l)g+b(l),
\]
where $B$ is invertible and $B,b$ are regular after localization in
the lower coordinates. Define $\mathcal C_y$ in these $y$ coordinates,
as above. The truncation is imposed after this change of high coordinates.
Choose a rational conormal frame $W$ for $df$ and a rational right
inverse $R$ of $dl$. For a relative tangent vector $v$ put
\begin{equation}\label{eq-iii-eq-rectangle-fifteen-curves}
\begin{aligned}
 H&=\tfrac12d^2f,\qquad T=\tfrac16d^3f,\qquad D_4=\tfrac1{24}d^4f,\\
 U&=-R H_l(v,v),\\
 Z&=-R\bigl(T_l(v,v,v)+2H_l(v,U)\bigr),\\
 F_2&=df(U)+H(v,v),\\
 F_3&=df(Z)+T(v,v,v)+2H(v,U),\\
 F_4&=D_4(v,v,v,v)+3T(v,v,U)+H(U,U)+2H(v,Z),\\
 (u,h,k)&=\bigl(B\,dg(v),B(F_2)_g,B(F_3)_g\bigr).
\end{aligned}
\end{equation}
The lower output of $A+tv+t^2U+t^3Z$ is constant through order three.
Using complete bases $q_a,r_b,s_c$ of
$\mathcal Q_2,\mathcal Q_3,\mathcal Q_4$, respectively, form the columns
\begin{equation}\label{eq-iii-eq-rectangle-fifteen-jet}
\begin{array}{c|ccc}
 &2&3&4\\ \hline
\text{conormal gradient}&WF_2&WF_3&WF_4\\
q_a&q_a(u,u)&2q_a(u,h)&q_a(h,h)+2q_a(u,k)\\
r_b&0&r_b(u,u,u)&3r_b(u,u,h)\\
s_c&0&0&s_c(u,u,u,u).
\end{array}
\end{equation}
Homogeneous polynomials are evaluated by their symmetric polarizations.
The full ordinary conormal gradient includes all linear high terms;
there are no separate $100$ linear rows.

If finitely many columns of
\eqref{eq-iii-eq-rectangle-fifteen-jet} have full row rank at one source point,
no nonzero element of $\mathcal C_y$ vanishes on the transformed image.
\end{lemma}
\begin{proof}
Let $P(l,y)\in\mathcal C_y$ vanish on that image, and set
$\widetilde P(l,g)=P(l,B(l)g+b(l))$.
The full ordinary gradient of $\widetilde P$ in $(l,g)$ belongs
to the conormal space. The degree-two, -three and -four high Taylor
components of $P$, taken in the $y$ coordinates, belong to
$\mathcal Q_2,\mathcal Q_3,\mathcal Q_4$ by the closure property above.
The lower increment starts in order four, so every mixed lower/high
term starts in order five. The $l$-dependence of $B,b$ contributes at
order four only through the full ordinary gradient.
Thus the coefficients of $t^2,t^3,t^4$ give exactly
\eqref{eq-iii-eq-rectangle-fifteen-jet}, whose injectivity forces the full
gradient, and hence every high first partial, to vanish.

The finite matrix is rational in the source point on the frame chart.
A nonzero maximal minor stays nonzero on a nonempty source open.
Each $y$ partial of $P$ therefore vanishes on that dense open, hence
on the image in the localized chart. It is again a member of
$\mathcal C_y$. Induction on high degree makes every high partial the
zero polynomial. The remaining polynomial in $l$ is zero because
surjectivity of $dl$ makes the lower map dominant.
This induction applies to high degree five as well: its first high
partials have degree at most four. It makes no degree-four assumption
about the original equation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-padded-row15}]
\par\medskip\noindent\textbf{The determinant source and centering.}\quad
Use the $243$-dimensional matrix source
\[
 f(A_1,A_2,A_3)
   =\det(I+x_1A_1+x_2A_2+x_3A_3),
\]
recording its $219$ nonconstant coefficients. The lower coordinates are
the $119$ coefficients of degrees one through seven, and the high
coordinates are the $100$ coefficients of degrees eight and nine.
Simultaneous conjugation has $80$-dimensional orbits on a dense source
open, contained in fibers. Thus all $164$-minors of the Jacobian vanish.
The rank-$163$ and lower-rank-$119$ minors below show that the conormal
and relative tangent-image dimensions are $56$ and $44$.

Monic centering is a triangular, invertible, $\mathrm{GL}_3$-equivariant
coordinate change when its first-jet parameter is retained.
In normalized tensor coordinates its high linear part is
\begin{equation}\label{eq-iii-eq-rectangle-fifteen-centering}
\begin{aligned}
 \delta C_{8,\alpha}
   &=\frac{\alpha!}{9!}\,\delta f_{8,\alpha},\\
 \delta C_{9,\alpha}
   &=\frac{\alpha!}{9!}
      \left(\delta f_{9,\alpha}
       -\sum_{i:\alpha_i>0}\frac{\operatorname{tr}(A_i)}9\,
                   \delta f_{8,\alpha-e_i}\right).
\end{aligned}
\end{equation}
The high change is affine over the lower coordinates. The low centered
coordinates are also an invertible triangular change of the original
low coefficients. Therefore arbitrary lower coefficients give the
class required by the criterion.
Its finite row count is
\[
 56+3843+32579+34591=71069.
\]

\par\medskip\noindent\textbf{Literal source, frame, and sample orders.}\quad
Work modulo $101$. Put
\[
 (H_1,\ldots,H_9)=(0,1,2,3,4,5,5,6,7),
 \qquad A_1=\operatorname{diag}(1,\ldots,9).
\]
Allow an entry of $A_2$ only where $H_i-H_j=1$, and an entry of $A_3$
only where $H_i-H_j=-1$. Traverse $A_2$ and then $A_3$ in row-major
order. Starting from $s=20261122$, update
\[
 s\longleftarrow1664525s+1013904223\pmod{2^{32}}
\]
at each allowed entry and assign
$1+(\lfloor s/2^{16}\rfloor\bmod100)$. Other entries are zero.
The source coordinate $(k,i,j)$ has charge
$H_j-H_i+(0,1,-1)_k$, and coefficient $x^\alpha$ has charge
$\alpha_2-\alpha_3$.

Order source coordinates by matrix number and then row-major entry.
Order output coefficients by total degree, then first exponent, then
second exponent. Elimination scans columns from left to right and
chooses the first available nonzero row, swaps it into the pivot
position, normalizes the pivot, and clears its column.
A kernel basis has its free columns in increasing order, each free
coordinate equal to one and the other free coordinates zero.
These conventions give the $56$-row kernel of the transpose Jacobian
as the conormal frame. Use the first $119$ lower pivot columns for the
right inverse, setting its other source rows to zero.
Take the canonical kernel basis of the lower Jacobian and retain its
first $44$ vectors with independent high images as the relative frame.
The independently checked full and lower minors are respectively
$85$ and $40$ modulo $101$.

Starting from $s=202611230521$, the same update, followed by
$\lfloor s/2^{16}\rfloor\bmod101$, gives successive $44$-tuples for
$5761$ relative sample vectors. Formula
\eqref{eq-iii-eq-rectangle-fifteen-curves} determines their corrections.
For coefficient extraction use the $220$ points
$(15,61,35)+\alpha$ modulo $101$, with $|\alpha|\le9$ in the output
order. Their monomial interpolation matrix and its inverse are checked
in both orders. All base determinant matrices there are invertible.
The literal source curves are also checked independently by evaluating
their determinants at $28$ distinct values of $t$ and interpolating
degree at most $27$. This reconstructs all
$5761\cdot219\cdot4=5046636$ positive-order coefficient entries.
The full Jacobian check covers all $53217$ entries.

\par\medskip\noindent\textbf{Complete integral coefficient bases and their orders.}\quad
The profile characters are the coefficients of
\begin{equation}\label{eq-iii-eq-rectangle-fifteen-character}
 \prod_{|\alpha|=8}(1-tz^\alpha)^{-1}
 \prod_{|\alpha|=9}(1-uz^\alpha)^{-1}.
\end{equation}
For each profile $(p,q)$, apply the six-term alternation
$\prod_{i<j}(1-z_j/z_i)$ and retain every partition with first part
at most $15$. An independent Adams--Newton calculation of symmetric
powers and a Jacobi--Trudi charge specialization give the same
complete inventory \eqref{eq-iii-eq-rectangle-fifteen-inventory}.

Order the $183$ positive records of degrees two through four by
$p+q$ increasing, then $p$ decreasing, then highest weight
lexicographically increasing. Within a record, the certificate fixes
the literal ordered list of integral highest flags.
For letters $v_0,\ldots,v_{p+q-1}$ of prescribed degrees $8^p9^q$, a
flag is a product of triple determinants $[abc]$, brackets
$[ab]=a_1b_2-a_2b_1$, and first-coordinate singletons.
The numbers of triple, pair, and singleton factors are
$\nu_3,\nu_2-\nu_3,\nu_1-\nu_2$.
The exponent vectors in a flag record are ordered by lexicographic
triple edges, lexicographic pair edges, and singleton index.
Expanding the flag and identifying a degree-$j$ letter monomial
$v^\alpha$ with $C_{j,\alpha}$ gives an integral highest vector.
All $583$ ordered exponent lists are printed in
Appendix~\ref{app-iii-app-rectangle-fifteen-flags}, with a fixed digit encoding.
They determine every highest flag without an external basis choice.

Use the $100$ variable labels $(j,\alpha)$ ordered by $j=8,9$, then
$\alpha_1$, then $\alpha_2$. A coefficient monomial is a sorted
multiset of these labels. For explicit elimination order, encode a
degree-$k$ monomial with increasing labels $i_0,\ldots,i_{k-1}$ as
$\sum_{a=0}^{k-1}i_a128^a$, and choose the smallest nonzero code as
pivot. Retain every highest flag in its original normalization; verify
its independence from previous highest flags until the full character
multiplicity is reached.

For each highest flag, start with its empty lowering word and process
the complete weight set in decreasing lexicographic order. Candidates
at a weight arrive in the order in which their retained parents were
processed, appending $E_{21}$ before $E_{32}$. Retain a candidate
exactly when it is independent of previous candidates at that weight,
and only retained vectors produce children. The action is
\[
 E_{rs}C_{j,\alpha}=\alpha_s C_{j,\alpha+e_r-e_s},
\]
extended as a derivation. All retained vectors keep their original
integer lowering words, not elimination remainders. The same convention
applies to every flag, including all $22$ copies of type $(15,12,7)$
in profile $(2,2)$.
The complete weight dimensions are checked from
\[
 \nu_1\ge a\ge\nu_2\ge b\ge\nu_3,\qquad a\ge c\ge b,\qquad
 \operatorname{weight}=(c,a+b-c,|\nu|-a-b).
\]
The $583$ highest copies give $71013$ ordinary coefficient rows.
Nonzero modular independence minors and the complete character
dimensions establish characteristic-zero completeness.
An independent two-exponent bracket expansion and tuple-key
dictionary lowering reconstruct all $133800705$ coefficients in the
$38648$ nonnegative-charge coefficient rows.

\par\medskip\noindent\textbf{The sixteen finite rank tests.}\quad
Within each charge, conormal rows come first in their frame order,
followed by coefficient rows in record, flag, and retained-weight
order. Candidate columns are ordered by Taylor order $2,3,4$ and then
sample number. Their counts and the complete selected minors are
\begin{equation}\label{eq-iii-eq-rectangle-fifteen-minors}
\begin{array}{r|r|rrr|r}
\chi&\text{rows}&n_2&n_3&n_4&\text{minor modulo }101\\ \hline
0&6293&70&718&5761&27\\
1&6129&62&723&5600&69\\
2&5705&60&720&5181&82\\
3&5051&49&717&4541&64\\
4&4264&44&695&3781&7\\
5&3418&40&653&2981&47\\
6&2615&37&600&2234&89\\
7&1893&37&530&1582&83\\
8&1311&34&464&1069&79\\
9&861&30&403&684&27\\
10&537&25&347&421&61\\
11&313&17&303&256&27\\
12&172&13&259&256&43\\
13&80&6&221&256&47\\
14&31&4&179&256&1\\
15&8&1&141&256&70
\end{array}
\end{equation}
Scan these columns from left to right, pivot in the first nonzero
remaining row, and clear entries below the pivot.
The selected pivot columns and final row permutations are recorded
literally. Determinants in
\eqref{eq-iii-eq-rectangle-fifteen-minors} use the original row order.

The \emph{Rectangle-Fifteen Exact Replay} in the
\href{\workbenchurl}{workbench} reconstructs every
one of the $178395599$ entries in these sixteen selected squares from
the independently reconstructed coefficients and source jets.
It then verifies each entire determinant by successive Schur
complements. Each pivot block has size at most $512$; both inverse
identities are checked, every trailing entry is updated, and
\[
 \det A=\operatorname{sgn}(P)\prod_i\det A_i
\]
is verified for the frozen row permutation.
All arithmetic is exact modulo $101$. Binary64 products are used
only for nonnegative integer sums bounded by $2048\cdot10000$ in
entry reconstruction and by $512\cdot10000$ in determinant
verification, both strictly below $2^{53}$.
The large matrices remain in byte storage.

\par\medskip\noindent\textbf{One common point in the torus family.}\quad
Let $\mathcal F$ be the $18$-dimensional affine family with the same
fixed diagonal $A_1$ and the same allowed supports of $A_2,A_3$, with
all $18$ allowed entries free. It is irreducible.
Let $\Omega$ be its nonempty open subset where the full and lower
Jacobian ranks are $163$ and $119$.
The torus of variable weights $(0,1,-1)$, paired with diagonal
conjugation of weights $H$, fixes every point of $\mathcal F$.
All row spaces split into charges $-15,\ldots,15$.

The corrected-jet rank is intrinsic to the local parametrized relative
image branch. The constant-rank theorem gives a smooth local branch
of dimension $163$, with a relative branch of dimension $44$.
This does not assert that the entire global determinant image is
smooth at the output point. Changing a conormal frame changes the
domain by an invertible map; changing relative formal parameters
acts invertibly on the truncated jet algebra.
A fourth source correction can make the lower jet constant through
order four. It changes $F_4$ by $df(Y)$, annihilated by $W$, and
does not affect high terms of degree at least two before order five.
Thus the displayed curve construction computes this intrinsic rank.
Its full-rank conditions are Zariski open on $\Omega$, independent of
the rational frame chart used to express them.

The involution
\[
 \tau(A_1,A_2,A_3)=(A_1^T,A_3^T,A_2^T)
\]
preserves $\mathcal F$ and $\Omega$: transpose reverses the entry
supports and leaves the fixed diagonal unchanged. Moreover
\[
 f_{\tau(A)}(x_1,x_2,x_3)=f_A(x_1,x_3,x_2).
\]
The variable swap preserves the complete $\mathrm{GL}_3$-stable
coefficient class and exchanges charges $\chi$ and $-\chi$.
Thus every positive-charge rank in
\eqref{eq-iii-eq-rectangle-fifteen-minors} gives the opposite-charge rank at
$\tau(A)$. All $31$ rank conditions are nonempty open conditions on
the same irreducible $\Omega$, so their intersection is nonempty.
No negative-charge rank at the unchanged numerical point is presumed.

Charge separation does not discard rows.
Evaluation at $31$ distinct nonzero torus translates of a relative
direction multiplies a charge-$\chi$ row by $t^\chi$.
The resulting Laurent--Vandermonde matrix is invertible; its linear
combinations separate every charge at each Taylor order.
Full charge ranks therefore give the full $71069$-row jet rank.

All flags and lowering words are integral. The source-frame,
interpolation, and centering denominators are invertible modulo
$101$, including the verified differential minors and factorials
through $9!$. Every nonzero modular minor consequently lifts to a
nonzero characteristic-zero minor.

\par\medskip\noindent\textbf{The rank-open passage in the full source.}\quad
At the common full-rank point in $\mathcal F$, choose a rational
frame chart of the full $243$-dimensional matrix source containing
that point. Some maximal minor of the full jet-coefficient matrix
is nonzero there. It is a rational function on that full source
chart, so it defines a nonempty rank-open subset of the full source,
not merely of $\mathcal F$.
The polynomial-vanishing and derivative induction above therefore
apply generically on the whole determinant parametrization.
The lower map is dominant by its rank-$119$ minor.
No persistence of torus symmetry at a general source point is used.
Lemma~\ref{lem-iii-rectangle-fifteen-criterion} excludes every nonzero
equation in the class $\mathcal C_y$ defined in centered high coordinates.

\par\medskip\noindent\textbf{Injection of the whole highest-weight space.}\quad
Let $P$ be any homogeneous highest-weight equation of type $\lambda$
with $\lambda_2\le15$.
Restriction to the monic chart is injective on homogeneous
polynomials: for leading coefficient $a_0\ne0$,
$P(f)=a_0^dP(f/a_0)$, so vanishing on the monic chart implies
vanishing on a dense open and hence identically.
The $\mathrm{GL}_3$ subgroup fixing the leading variable preserves
that chart, and the restricted polynomial is highest of weight
$\beta=(\lambda_2,\lambda_3,\lambda_4)$.
Retaining the first-jet parameter during the invertible equivariant
centering preserves this injection and highest weight.
There is no need to remove that lower parameter, since arbitrary
lower coefficients are already allowed.

Decompose into high and lower $\mathrm{GL}_3$ summands.
A nonzero high factor $S_\nu E$ can contribute to the type $\beta$
only through a tensor product $S_\nu E\otimes S_\alpha E$
containing $S_\beta E$ for a polynomial lower type $\alpha$.
Littlewood--Richardson containment gives $\nu\subseteq\beta$.
Hence $\nu_1\le\beta_1=\lambda_2\le15$, placing the whole polynomial
in $\mathcal C_y$. This argument applies to every vector in the
entire highest-weight multiplicity space. It imposes no
stabilization hypothesis on the first row or on $d$.

For a general determinant pencil with invertible leading matrix,
factor out that matrix to obtain a scalar multiple of
$\det(x_0I+x_1A_1+x_2A_2+x_3A_3)$.
This is the normalized dense open represented by the source used
above. Thus the monic restriction of $P$ vanishes on that source.
The differential criterion makes it zero, and monic injectivity
makes $P$ zero. Therefore the whole highest-weight restriction
kernel is zero, proving
$K_9(\lambda)=a_\lambda(d,9)$.
\end{proof}

\begin{corollary}\label{thm-iii-thm-padded-row14}
For every $d\ge0$ and partition $\lambda\vdash9d$ of length at most
four, $\lambda_2\le14$ implies $K_9(\lambda)=a_\lambda(d,9)$.
\end{corollary}
\begin{proof}
This is the subrectangle of Theorem~\ref{thm-iii-thm-padded-row15}.
\end{proof}
\section{Limits of individual flattening rank tests}
\label{sec-iii-sec-single-flattenings}

\subsection{Ordinary Koszul rank tests are already maximal on a diagonal pencil}

Let $V=\mathbb Q^4$, with basis $x_0,x_1,x_2,x_3$, and let
$f\in\operatorname{Sym}^9V$. For $0\le s\le8$ and $0\le p\le3$ define
\begin{equation}\label{eq-iii-eq-nonic-koszul-1}
 \begin{aligned}
 \mathcal K_{s,p}(f):&\ \operatorname{Sym}^sV^*\otimes\bigwedge^pV
 \longrightarrow \operatorname{Sym}^{8-s}V\otimes\bigwedge^{p+1}V,\\
 &D\otimes\omega\longmapsto
 \sum_{j=0}^3\partial_jD(f)\otimes(x_j\wedge\omega).
 \end{aligned}
\end{equation}
Derivatives in this formula are ordinary constant-coefficient derivatives.
This is the usual partial-derivative map followed by the exterior
derivative; see \citet[Section~6, pp.~17--18]{GesmundoLandsberg2019}. The argument
below specifies its normalization and proves the needed bounds directly.

Put
\begin{equation}\label{eq-iii-eq-nonic-koszul-2}
 \begin{aligned}
 u(s,p)&=\sum_{j=0}^{\min(s,p)}(-1)^j
             \binom4{p-j}\binom{s-j+3}3,\\
 b(s,p)&=\min\{u(s,p),u(8-s,3-p)\}.
 \end{aligned}
\end{equation}
Then every quaternary nonic satisfies
\begin{equation}\label{eq-iii-eq-nonic-koszul-3}
 \operatorname{rank}\mathcal K_{s,p}(f)\le b(s,p).
\end{equation}
To prove this, identify constant-coefficient differential operators with
the polynomial ring $R=\mathbb Q[y_0,y_1,y_2,y_3]$. The maps
\[
 \begin{aligned}
 \epsilon:&\ R_{s-1}\otimes\bigwedge^{p-1}V
       \longrightarrow R_s\otimes\bigwedge^pV,\\
 &D\otimes\omega\longmapsto\sum_i y_iD\otimes(x_i\wedge\omega).
 \end{aligned}
\]
form the homogeneous pieces of the Koszul complex for the regular
sequence $y_0,y_1,y_2,y_3$. This complex is exact in exterior degrees
less than four. Alternating dimensions therefore give
\[
 \dim\bigl((R_s\otimes\bigwedge^pV)/\operatorname{im}\epsilon\bigr)
 =u(s,p).
\]
Commutation of the derivatives and antisymmetry of the wedge product
give $\mathcal K_{s,p}(f)\epsilon=0$. This proves the first bound in
\eqref{eq-iii-eq-nonic-koszul-2}. The derivative pairing
$\langle\partial^\alpha,x^\alpha\rangle=\alpha!$, together with the
volume pairing on exterior powers, identifies the transpose of
$\mathcal K_{s,p}(f)$, up to a constant sign, with
$\mathcal K_{8-s,3-p}(f)$. Applying the first bound to this transpose
proves \eqref{eq-iii-eq-nonic-koszul-3}.

\begin{proposition}\label{prop-iii-prop-padded-nonic-single-koszul}
There is one product of nine rational linear forms for which equality
holds in \eqref{eq-iii-eq-nonic-koszul-3} for all $36$ pairs $(s,p)$. In particular, every ordinary
single Koszul flattening of quaternary nonics attains its maximum rank
on a diagonal $9\times9$ determinant pencil. No stricter
determinant-wide rank threshold for any of these maps can separate a
quaternary padded octic from the determinant locus.
\end{proposition}

Here is a complete finite witness. Let $f=\prod_{r=1}^9\ell_r$, where
the coefficient vectors of the nine linear forms are the rows of
\begin{equation}\label{eq-iii-eq-nonic-koszul-4}
 \begin{pmatrix}
79&71&75&63\\
66&25&55&19\\
60&100&67&91\\
4&97&24&50\\
57&73&90&25\\
21&53&39&79\\
21&76&22&25\\
53&42&31&45\\
39&87&18&8
 \end{pmatrix}.
\end{equation}
These integers define $f$ over $\mathbb Q$; calculations of the minors
below take place modulo $101$. This polynomial is
$\det\operatorname{diag}(\ell_1,\ldots,\ell_9)$, and is also a linear
form times an octic.

For full reproducibility, order degree-$r$ monomials by increasing
$(\alpha_0,\alpha_1,\alpha_2)$, with
$\alpha_3=r-\alpha_0-\alpha_1-\alpha_2$. Order exterior bases by the
lexicographically increasing subsets of $\{0,1,2,3\}$. In the matrix
of \eqref{eq-iii-eq-nonic-koszul-1}, use monomial order first and exterior order second, on both
rows and columns. Write $f=\sum_{|\gamma|=9}c_\gamma x^\gamma$.
The entry in row $(\beta,J)$ and column $(\alpha,I)$ is zero unless
$J=I\cup\{j\}$ for a unique $j\notin I$. In the latter case it is
\begin{equation}\label{eq-iii-eq-nonic-koszul-5}
 (-1)^{|\{i\in I:i<j\}|}\,
 c_{\alpha+\beta+e_j}\,
 \frac{(\alpha+\beta+e_j)!}{\beta!}.
\end{equation}
All ratios here are integers.

The following table gives $b(s,p):m(s,p)$, where $m(s,p)$ is a
nonzero $b(s,p)$-square minor modulo $101$. To select that square,
perform forward elimination on the complete matrix, scanning columns
from left to right and choosing the first remaining nonzero row at
each pivot. Record original row indices in their selected order and
pivot columns in their selected order. The square uses exactly those
rows and columns of the original matrix. Row normalization and
elimination are used only for this selection; its determinant is
computed on the original entries \eqref{eq-iii-eq-nonic-koszul-5}.
\begin{equation}\label{eq-iii-eq-nonic-koszul-6}
\begin{array}{c|rrrr}
s&p=0&p=1&p=2&p=3\\\hline
0&1:89&4:84&6:11&4:60\\
1&4:1&15:44&20:2&10:59\\
2&10:44&36:95&45:23&20:68\\
3&20:30&70:76&84:37&35:39\\
4&35:92&120:76&120:46&35:52\\
5&35:100&84:40&70:40&20:23\\
6&20:56&45:73&36:3&10:33\\
7&10:99&20:83&15:2&4:1\\
8&4:67&6:32&4:29&1:47
\end{array}
\end{equation}
Each nonzero modular determinant gives the same rank lower bound for
the displayed integer polynomial over $\mathbb Q$. Together with
\eqref{eq-iii-eq-nonic-koszul-3}, these $36$ minors prove the proposition. An independent
reconstruction expands \eqref{eq-iii-eq-nonic-koszul-4} by the $4^9$ assignments of one variable
to each factor, applies derivatives one at a time, and checks all
$360360$ entries and all $36$ minors, using the displayed formulas. The \emph{Quaternary Nonic Koszul
Rank Certificate}, available through the workbench, carries out this
finite reconstruction.

For the central maps, $s=4$ and $p=1,2$, the raw matrix dimensions are
$210\times140$ and $140\times210$, respectively, but the universal
rank bound is $120$.

The scope is specifically a rank-threshold test: there is no integer
$r<b(s,p)$ such that all $(r+1)$-minors vanish on the determinant locus.
This does not assert that every individual minor is nonzero there,
that there are no relations among minors, or that other Young
flattenings have the same property.

\subsection{A bounded family of general Pieri flattenings}

The equivariance issue for explicit Young flattenings is explained by
\citet[Section~1, arXiv pp.~1--2]{HaasIkenmeyer2021}. We specify the
complete representation and operator construction below. Let $V=\mathbb Q^4$. If $\mu/\lambda$ is a horizontal strip of size nine,
the Pieri rule gives, up to nonzero scalar, a unique equivariant map
\begin{equation}\label{eq-iii-eq-pieri-nonic-1}
\Phi_{\lambda,\mu}:\operatorname{Sym}^9V
 \longrightarrow\operatorname{Hom}(S_\lambda V,S_\mu V).
\end{equation}
Write $Y_{\lambda,\mu}(f)=\Phi_{\lambda,\mu}(f)$. Simultaneously adding
$(c,c,c,c)$ to $\lambda$ and $\mu$ tensors source and target with the
same one-dimensional determinant representation, and does not change
matrix ranks. We therefore normalize $\lambda_4=0$.

\begin{proposition}\label{prop-iii-prop-padded-young-nonic-200}
There are exactly eighteen normalized pairs in \eqref{eq-iii-eq-pieri-nonic-1} satisfying
\begin{equation}\label{eq-iii-eq-pieri-nonic-2}
13\le\min\{\dim S_\lambda V,\dim S_\mu V\},
 \qquad
 \max\{\dim S_\lambda V,\dim S_\mu V\}\le200.
\end{equation}
One product of nine rational linear forms makes every one of these eighteen
matrices have rank $\min\{\dim S_\lambda V,\dim S_\mu V\}$. Thus none
of these maps has a stricter rank bound on the determinant of size nine locus than
on all quaternary nonics.
\end{proposition}

\paragraph{Completeness of the bounded inventory.}
For $\lambda=(a,b,c,0)$ the Weyl dimension is
\begin{equation}\label{eq-iii-eq-pieri-nonic-3}
d(\lambda)=\prod_{1\le i<j\le4}
       \frac{\lambda_i-\lambda_j+j-i}{j-i}.
\end{equation}
At fixed $a$, its logarithm is concave on $0\le c\le b\le a$, because
it is a sum of logarithms of positive affine functions. Its minimum
is consequently at a vertex of that triangle. The dimensions at
$(b,c)=(0,0),(a,0),(a,a)$ are respectively
\[
 \binom{a+3}3,\quad
 \frac{(a+1)(a+2)^2(a+3)}{12},\quad
 \binom{a+3}3.
\]
The middle value is at least the other two. Hence $d(\lambda)\le200$
implies $a\le8$. The complete inventory is obtained by taking
$0\le c\le b\le a\le8$, and then every $\mu$ satisfying
\begin{equation}\label{eq-iii-eq-pieri-nonic-4}
\mu_1\ge a\ge\mu_2\ge b\ge\mu_3\ge c\ge\mu_4\ge0,
 \qquad |\mu|=a+b+c+9,
\end{equation}
and applying \eqref{eq-iii-eq-pieri-nonic-2}. This produces exactly the eighteen rows of the table
below; in particular it is not an inventory selected by successful ranks.

\paragraph{Rational module and operator definitions.}
Here are finite definitions of every matrix used in the certificate.
A Gelfand--Tsetlin pattern of top row $\lambda$ is a sequence
$m^{(1)},m^{(2)},m^{(3)},m^{(4)}=\lambda$ of integer rows with
\[
 m^{(k+1)}_i\ge m^{(k)}_i\ge m^{(k+1)}_{i+1}.
\]
Order patterns lexicographically by the tuple of rows, starting with
the row of length one. Its weight is
$w_k=|m^{(k)}|-|m^{(k-1)}|$, with $|m^{(0)}|=0$.
Put $l_{ki}=m^{(k)}_i-i+1$. In this basis use the rational operators
\begin{equation}\label{eq-iii-eq-pieri-nonic-5}
\begin{aligned}
 E_{kk}v_m&=w_kv_m,\\
 E_{k,k+1}v_m&=-\sum_{i=1}^k
 \frac{\prod_{j=1}^{k+1}(l_{ki}-l_{k+1,j})}
      {\prod_{j\ne i}^{k}(l_{ki}-l_{kj})}\,v_{m+\delta_{ki}},\\
 E_{k+1,k}v_m&=\sum_{i=1}^k
 \frac{\prod_{j=1}^{k-1}(l_{ki}-l_{k-1,j})}
      {\prod_{j\ne i}^{k}(l_{ki}-l_{kj})}\,v_{m-\delta_{ki}}.
\end{aligned}
\end{equation}
An invalid shifted pattern contributes zero; an empty product equals one.
These are the rational Gelfand--Tsetlin formulas of
\citet[Theorem~2.3, equations~(2.5)--(2.7), arXiv p.~9]{Molev2006}. The denominators are nonzero because the shifted entries
within a row are distinct. The complete interlacing-pattern character
is the Schur character, so these are the stated entire irreducible
modules, not subspaces of them.

Let $A$ and $B$ denote the matrices of this representation on
$S_\lambda V$ and $S_\mu V$. To determine
$X=\Phi_{\lambda,\mu}(x_0^9)$, allow an entry $X_{uv}$ only when the
target weight minus the source weight is $(9,0,0,0)$, and impose
\begin{equation}\label{eq-iii-eq-pieri-nonic-6}
B(E_{k,k+1})X-XA(E_{k,k+1})=0,\qquad k=1,2,3.
\end{equation}
Order allowed entries by target index then source index; order equations
by $k$, target index, and source index. Solve this rational homogeneous
system by left-to-right, first-available-row elimination. It has a
one-dimensional kernel in each of the eighteen cases. Set its unique free
coordinate to one, clear denominators by their positive least common
multiple, and divide all entries by their positive greatest common
divisor. This specifies one primitive integer highest operator, with
positive free coordinate. The exact equations \eqref{eq-iii-eq-pieri-nonic-6} are checked again
on this integer vector.

The Pieri rule implies that the highest-operator space of weight
$(9,0,0,0)$ in $\operatorname{Hom}(S_\lambda V,S_\mu V)$ has dimension one.
Therefore $X$ generates precisely the copy of $\operatorname{Sym}^9V$
which defines \eqref{eq-iii-eq-pieri-nonic-1}. This identifies the map canonically up to its
irrelevant common nonzero scalar.

For the following formula use indices $0,1,2,3$ for $V$. Set
$G_i=E_{i0}$ for $i=1,2,3$, and
\[
 \mathcal D_i(Z)=B(G_i)Z-ZA(G_i).
\]
The three $\mathcal D_i$ commute. Obtain $G_2$ and $G_3$ from simple
root operators by $E_{20}=[E_{21},E_{10}]$ and
$E_{30}=[E_{32},E_{20}]$. For
$\alpha=(a,b,c,d)$ of total degree nine the entire monomial map is
\begin{equation}\label{eq-iii-eq-pieri-nonic-7}
\Phi_{\lambda,\mu}(x^\alpha)
  =\frac{a!}{9!}\mathcal D_3^d\mathcal D_2^c\mathcal D_1^b(X).
\end{equation}
Indeed each $E_{i0}$ replaces one $x_0$ by $x_i$ and multiplies by
the current exponent of $x_0$. Thus the accumulated factor is $9!/a!$.
For $f=\sum c_\alpha x^\alpha$, sum the matrices \eqref{eq-iii-eq-pieri-nonic-7} with coefficients
$c_\alpha$. No tableau projection convention is left unspecified.

\paragraph{Literal determinant witness and complete minors.}
Use $f=\prod_{r=1}^9\ell_r$ with coefficient matrix
\begin{equation}\label{eq-iii-eq-pieri-nonic-8}
\begin{pmatrix}
79&71&75&63\\66&25&55&19\\60&100&67&91\\
4&97&24&50\\57&73&90&25\\21&53&39&79\\
21&76&22&25\\53&42&31&45\\39&87&18&8
\end{pmatrix}.
\end{equation}
This is a diagonal determinant pencil over $\mathbb Q$. The coefficient
$c_\alpha$ is, explicitly, the sum over assignments of one of the four
variables to each of the nine rows, with multiplicity vector $\alpha$,
of the products of the selected matrix entries.

Reduce \eqref{eq-iii-eq-pieri-nonic-5}--\eqref{eq-iii-eq-pieri-nonic-7} modulo $101$. All denominators in \eqref{eq-iii-eq-pieri-nonic-5} and \eqref{eq-iii-eq-pieri-nonic-7}
are units modulo $101$ for the listed modules. The primitive highest
operator has a nonzero reduction. Select a square of size
$r=\min\{d(\lambda),d(\mu)\}$ by forward elimination of
$Y_{\lambda,\mu}(f)$ over $\mathbb F_{101}$, scanning columns from
left to right and taking the first remaining nonzero row at each pivot.
Retain original row indices in pivot-selection order and the selected
columns in their selection order. The determinant below is computed
on that square of the original matrix.
\begin{equation}\label{eq-iii-eq-pieri-nonic-9}
\begin{array}{cc|rr|r}
\lambda&\mu&d(\lambda)&d(\mu)&\det\pmod{101}\\\hline
(4,4,4,0)&(9,4,4,4)&35&56&65\\
(5,5,5,0)&(9,5,5,5)&56&35&84\\
(3,3,3,0)&(9,3,3,3)&20&84&83\\
(6,6,6,0)&(9,6,6,6)&84&20&58\\
(6,6,6,0)&(10,6,6,5)&84&120&57\\
(5,4,4,0)&(10,4,4,4)&120&84&43\\
(4,3,3,0)&(10,3,3,3)&70&120&84\\
(7,7,7,0)&(10,7,7,6)&120&70&79\\
(5,4,4,0)&(9,5,4,4)&120&140&91\\
(5,5,4,0)&(9,5,5,4)&140&120&97\\
(5,3,3,0)&(11,3,3,3)&160&165&65\\
(8,8,8,0)&(11,8,8,6)&165&160&1\\
(3,2,2,0)&(10,2,2,2)&36&165&78\\
(8,8,8,0)&(10,8,8,7)&165&36&73\\
(4,4,3,0)&(9,4,4,3)&84&189&90\\
(6,5,5,0)&(9,6,5,5)&189&84&61\\
(5,5,5,0)&(10,5,5,4)&56&189&77\\
(6,5,5,0)&(10,5,5,5)&189&56&54
\end{array}
\end{equation}
Every displayed determinant is nonzero. Since the matrices are
reductions of the specified rational matrices with denominators prime
to $101$, every square is nonzero over $\mathbb Q$. This proves the
proposition, using the elementary upper bound $\operatorname{rank}Y\le r$.

\paragraph{Exact reconstruction scope.}
The independent reconstruction uses rational arithmetic to verify the
complete Chevalley--Serre presentation for all thirty-one distinct modules in
the table. For each module it verifies nine Cartan commutators,
18 Cartan/root identities, nine raising/lowering identities, four
ordered distant-root commutators, and eight ordered Serre identities.
It then solves every highest-operator system over $\mathbb Q$, verifies
the resulting primitive integer vectors, uses the commuting-root
formula \eqref{eq-iii-eq-pieri-nonic-7}, and reconstructs all eighteen selected nonzero minors. The
initial construction instead uses a different pattern ordering,
modular highest equations, and adjacent simple-root paths; every one
of its $220$ monomial maps satisfies all six simple-root intertwining
identities. The finite Lie identities and the complete Schur character identify the
entire characteristic-zero modules: finite-dimensional representations
of $\mathfrak{sl}_4$ are semisimple, and the prescribed center acts
by the total degree. The unique highest operator therefore gives the
required canonical Pieri map. The \emph{Bounded Quaternary Nonic Pieri
Certificate}, available through the workbench, implements all these
formulas and their separate reconstruction.

The conclusion concerns only the individual rank thresholds for the
18 specified maps. It does not exclude compatibility relations between
different maps, arbitrary polynomial combinations of their minors,
or maps outside \eqref{eq-iii-eq-pieri-nonic-2}.
\section{A rational quotient for the nonic equation problem}
\label{sec-iii-sec-catalecticant-quotient}

The individual rank tests above attain their maximum on determinants.
A rational combination of derivative catalecticants maps the nonic
coefficient space to a representation of dimension $165$ and preserves
the difference of four between the determinant and padded image
dimensions. Equations on this smaller target therefore give a concrete
further source of highest-weight polynomials.

Commutators of inverse Hankel blocks are standard in polynomial
reconstruction. \citet[Theorem~4.2 and Proposition~4.4, author version
pp.~9--10]{BrachatComonMourrainTsigaridas2010} characterize finite-rank
Hankel extensions by commuting multiplication matrices and their
Schur complements. \citet[Section~5, Claim~1, p.~13, and
Theorem~5.2, p.~14]{BernardiJelisiejewReigFite2026} identify the
Hankel and multiplication-tensor completion equations. Here the
commutators define a quotient of the given nonic coefficients, and the
finite Jacobians determine the dimensions of its two images.

Work over an algebraically closed field of characteristic zero. Let $D_9$
be the Zariski closure of determinants of $9\times 9$ matrices of linear
forms in four variables, and let $P_{1,8}$ be the closure of products of
a linear form and an octic. All rational images below are taken on the
nonempty open chart $\Delta f_{(9,0,0,0)}\ne 0$, and then closed.
We use positive coefficient weights: diagonal substitution
$x_i\mapsto t_i x_i$ gives $f_\alpha$ weight $\alpha$.

Write $f=\sum_{|\gamma|=9}f_\gamma x^\gamma$ and let
$D=\langle\partial_0,\partial_1,\partial_2,\partial_3\rangle$,
$E=\langle\partial_1,\partial_2,\partial_3\rangle$ be the spaces of
differential variables. Regard $f$ as the functional on
$\operatorname{Sym}^9D$ taking $\partial^\gamma$ to
$\gamma!f_\gamma$. Use ordinary
differential monomials and the multi-index factorial
$\gamma!=\prod_{i=0}^3\gamma_i!$. For $i=0,1,2,3$ define the symmetric matrices
\begin{equation}
 A_i(\alpha,\beta)=(\alpha+\beta+e_i)!f_{\alpha+\beta+e_i},
 \qquad |\alpha|=|\beta|=4.
\label{eq-iii-eq-catalecticant-1}
\end{equation}
Thus $A_i$ is the bilinear derivative catalecticant of $\partial_i f$,
and its size is 35. Work on $\Delta=\det A_0\ne 0$ and put
\begin{equation}
 C_{ij}=A_iA_0^{-1}A_j-A_jA_0^{-1}A_i,
 \qquad 1\le i<j\le 3.
\label{eq-iii-eq-catalecticant-2}
\end{equation}
Each $C_{ij}$ is alternating. If $D$ is a degree 3 differential
operator, commutation of derivatives gives
$A_j(x_0D)=A_0(x_jD)$, where $x_k$ in this operator expression denotes
multiplication by $\partial_k$. Consequently
\[
 C_{ij}(x_0D)=A_i(x_jD)-A_j(x_iD)=0.
\]
The three forms descend to the 15-dimensional quotient
$\operatorname{Sym}^4D/(\partial_0\operatorname{Sym}^3D)$.
Represent it by differential monomials in $\partial_1,\partial_2,\partial_3$.

Let $M$ be the $35\times 21$ matrix with rows degree 4 monomials in four
variables and columns degree 5 monomials in the last three variables:
\[
 M(\alpha,\beta)=(\alpha+\beta)!f_{\alpha+\beta},
 \qquad |\alpha|=4,\quad |\beta|=5,\quad\beta_0=0.
\]
Set $R=M^TA_0^{-1}M$, a symmetric 21-square matrix. The descended net is
the linear alternation
\begin{equation}
 L(R)_{ij;u,v}=R(x_i u,x_j v)-R(x_j u,x_i v),
 \qquad |u|=|v|=4,\quad u_0=v_0=0.
\label{eq-iii-eq-catalecticant-3}
\end{equation}
Its kernel consists exactly of Hankel matrices
$R_{\beta,\gamma}=h_{\beta+\gamma}$, a copy of
$(\operatorname{Sym}^{10}E)^*$ of dimension $66$. Indeed such matrices are
annihilated by \eqref{eq-iii-eq-catalecticant-3}. Conversely the displayed relation allows one to
move one unit between any two nonnegative degree 5 exponent vectors
without changing their sum, so every entry depends only on that sum.
The graph of such redistributions is connected for a fixed sum: move
a unit from a coordinate where the first exponent exceeds a target
exponent to one where it is smaller, using the opposite move in the
second exponent. Nonnegativity holds because the corresponding deficit
in the first exponent is supplied by the second exponent.
Thus the map has rank $231-66=165$. Its target is naturally the
quotient of symmetric bilinear forms by the Hankel subspace $\mathcal H$:
\begin{equation}
 \mathcal Q=
 \operatorname{Sym}^2\bigl((\operatorname{Sym}^5E)^*\bigr)/\mathcal H,
 \qquad \mathcal H\simeq(\operatorname{Sym}^{10}E)^*.
 \label{eq-iii-eq-catalecticant-4}
\end{equation}
Its linear coordinate-function module is
\[
 \mathcal W=\mathcal Q^*
 =\ker\bigl(\operatorname{Sym}^2(\operatorname{Sym}^5E)
       \longrightarrow\operatorname{Sym}^{10}E\bigr)
 \simeq S_{(8,2,0)}E\oplus S_{(6,4,0)}E.
\]
The tensor-product Pieri decomposition has summands
$S_{(10-i,i,0)}E$ for $0\le i\le5$; interchanging its two
factors acts by $(-1)^i$. The symmetric square therefore has
$i=0,2,4$. Multiplication removes the $i=0$ summand, giving the
formula above. The Weyl dimension formula gives $105+60=165$.

We use the positive pullback convention on bilinear forms:
$R^g(u,v)=R(gu,gv)$. If $\rho_j(g)$ denotes the matrix on ordinary
differential monomials, then $A_0$ transforms by
$\rho_4(g)^T A_0\rho_4(g)$ and $M$ by
$\rho_4(g)^T M\rho_5(g)$. Thus
$R\mapsto\rho_5(g)^T R\rho_5(g)$.
A linear coordinate $R_{u,v}$ has weight $\mathrm{wt}(u)+\mathrm{wt}(v)$
under this evaluated pullback. The polynomial functions on
$\mathcal Q$ form $\operatorname{Sym}(\mathcal W)$.
This distinguishes the bilinear forms from their coordinate functions.
Literal entries of a Hankel matrix are constant on pairs with fixed
sum, with no off-diagonal factor. The rational map is
$\kappa:f\mapsto[R]\in\mathcal Q$, represented in coordinates by $L(R)$.

\begin{proposition}\label{prop-iii-prop-catalecticant-quotient}
The rational map $\kappa$ is dominant onto $\mathcal Q$. Its restrictions
to the nonempty open chart $\Delta f_{(9,0,0,0)}\ne 0$ of $D_9$ and
$P_{1,8}$ satisfy
\[
 \dim\overline{\kappa(D_9)}=160,
 \qquad \dim\overline{\kappa(P_{1,8})}=164.
\]
Moreover,
$\overline{\kappa(P_{1,8})}
 =\overline{\kappa(x_0\operatorname{Sym}^8D^*)}$.
\end{proposition}

\begin{proof}
We first exhibit a four-dimensional family in each fibre.
For a linear form $\ell$ in $x_1,x_2,x_3$, set
\[
 f'(x)=f(x_0+\ell(x_1,x_2,x_3),x_1,x_2,x_3).
\]
Let $U$ denote the induced transformation on degree 4 differential operators. It
preserves $\partial_0\operatorname{Sym}^3D$ and acts as the identity
on its quotient. The chain rule gives
\[
 A'_0=U^TA_0U,\qquad
 A'_i=U^T(A_i+\ell_iA_0)U.
\]
The cross terms cancel in \eqref{eq-iii-eq-catalecticant-2}, so $C'_{ij}=U^TC_{ij}U$; hence
$\kappa(f')=\kappa(f)$. Also $\kappa(cf)=c\,\kappa(f)$. Under
$(x_1,x_2,x_3)\mapsto t(x_1,x_2,x_3)$, the descended forms gain
$t^{4+4+2}=t^{10}$. Therefore
\begin{equation}
 \kappa\bigl(t^{-10}f(x_0,t x_1,t x_2,t x_3)\bigr)=\kappa(f).
\label{eq-iii-eq-catalecticant-5}
\end{equation}
These translations and combined scalings form a four-dimensional
algebraic group preserving both determinant pencils and linear-times-octic
forms. On the chart $f_{(9,0,0,0)}\ne 0$, its four infinitesimal
directions are independent. The three translation directions have
linearly independent coefficients $9f_{(9,0,0,0)}$ at
$x_0^8x_1,x_0^8x_2,x_0^8x_3$, and zero coefficient at $x_0^9$.
The remaining direction
$(\sum_{i=1}^3x_i\partial_i-10)f$ has nonzero $x_0^9$ coefficient.
For completeness, $\dim P_{1,8}=4+165-1=168$: a generic octic is
irreducible, so a generic product has a unique linear factor, up to scalar.
On the source open where the coefficient matrix of $x_0$ is invertible,
a determinant is a scalar multiple of
$\det(x_0I+x_1T_1+x_2T_2+x_3T_3)$. Simultaneous conjugation has
80-dimensional orbits on a dense open of the 243-dimensional triple space.
Indeed a triple with a diagonal first matrix with distinct entries and
a second matrix with all entries nonzero has scalar common centralizer.
Thus $\dim D_9\le 243-80+1=164$. The 163-rank monic source
minor below, and the independent coefficient at $x_0^9$ supplied by
scalar multiplication, give the reverse inequality. Therefore the four
independent fibre directions give
\begin{equation}
 \dim\overline{\kappa(D_9)}\le 160,\qquad
 \dim\overline{\kappa(P_{1,8})}\le 164.
\label{eq-iii-eq-catalecticant-6}
\end{equation}
Both source opens meet $\Delta\ne 0$, as witnessed below. The group
transformations preserve this chart, because they multiply $\Delta$
by a nonzero character. Hence these are bounds on generic fibre dimensions,
not merely tangent-space bounds at a special point. Also a generic linear
factor $a x_0+\ell(x_1,x_2,x_3)$, $a\ne 0$, is changed to $a x_0$
by a translation of $x_0$. Translation invariance consequently gives
$\overline{\kappa(P_{1,8})}=\overline{\kappa(x_0\operatorname{Sym}^8D^*)}$.

\paragraph{Complete exact Jacobian witnesses.}
The following finite data prove the matching lower bounds. Work modulo 101.
Order homogeneous monomials by increasing first, second, then third
exponent, and use the last exponent to complete the total degree.
Construct the $315\times 231$ integer matrix of \eqref{eq-iii-eq-catalecticant-3}, ordering
$(i,j)$ lexicographically and then pairs $u<v$ of degree 4 ternary
monomials lexicographically. Symmetric degree 5 matrix entries are
ordered by pairs $\beta\le\gamma$. Select the first 165 independent rows
by left-to-right Gaussian elimination, recording original pivot-row
indices. These are the 165 output coordinates of $\kappa$ used below.

The pseudo-random rule is $s\leftarrow 1664525s+1013904223\pmod{2^{32}}$,
followed by output $\lfloor s/2^{16}\rfloor\bmod 101$. For padding,
start with $s=202611230621$ and use its first 165 outputs as the
degree 8 coefficients of $Q$; take $f=x_0Q$. The fixed-factor tangent
columns are all degree 9 monomials divisible by $x_0$, in the stated order.
Append the three directions $x_iQ$, $i=1,2,3$, for moving padding.
For determinants, take $T_0=I_9$ and generate the 243 entries of
$T_1,T_2,T_3$ in matrix and row-major order from seed 202611230611.
Use the determinant of $x_0I+\sum x_iT_i$.
The pairs $(f_{(9,0,0,0)},\Delta)$ at the padded and determinant points
are $(62,3)$ and $(1,59)$ modulo 101, respectively.

The derivative of the rational map is specified without numerical
differentiation. With $U=A_0^{-1}M$,
\begin{equation}
 dR=(dM)^TU+U^TdM-U^T(dA_0)U,
 \qquad d\kappa=L(dR).
\label{eq-iii-eq-catalecticant-7}
\end{equation}
For a matrix-entry source direction the derivative of the determinant
is its complementary $8\times 8$ minor, multiplied by the corresponding
variable. A scalar source direction is $f$ itself. The complete
rank/minor pairs are
\begin{equation}
\begin{array}{l|rr}
\text{map}&\text{rank}&\text{selected minor mod 101}\\\hline
Q\mapsto \kappa(x_0Q)&164&3\\
(\ell,Q)\mapsto \kappa(\ell Q)&164&3\\
(T_1,T_2,T_3)\mapsto f&163&88\\
(T_1,T_2,T_3)\mapsto \kappa(f)&160&16\\
(T_1,T_2,T_3,c)\mapsto \kappa(cf)&160&16\\
f\mapsto \kappa(f)\text{ at the determinant point}&165&72
\end{array}
\label{eq-iii-eq-catalecticant-8}
\end{equation}
Select each square by first-available-row forward elimination, scanning
columns left to right, and retain original row and column indices in
pivot-selection order. For the source derivative, dehomogenize $x_0=1$ and use the 220 interpolation
points $\alpha+(81,79,28)$, where $\alpha\in\mathbb Z_{\ge 0}^3$
and $|\alpha|\le 9$, ordered first by total degree and then by the
first and second exponents. The evaluation matrix has columns
$x^\beta$ in the same order. Gaussian inversion checks both inverse
identities. At each point, compute every complementary $8\times 8$
minor directly; multiplying by the corresponding coordinate gives all
243 source derivatives. Interpolation recovers all 53460 coefficient entries.
The shift is also reproducible as the first successful translated grid
under the same recurrence starting at 2026112303: use three consecutive
outputs per trial, and require all 220 base determinants to be nonzero;
the stated shift occurs at trial 16.

An independent complete reconstruction computes the rational-map Jacobian
by replacing, in turn, each of the 220 coefficients by $f_\gamma+t$,
performing Gaussian inversion of $A_0(t)$ in
$\mathbb F_{101}[t]/(t^2)$, and multiplying
$M(t)^TA_0(t)^{-1}M(t)$. The coefficients of $t$ give all 36300 entries
at each of the two points, without using \eqref{eq-iii-eq-catalecticant-7}. It verifies the two
polynomial inverse identities, every complete matrix in \eqref{eq-iii-eq-catalecticant-8}, all the
listed selected minors by scalar elimination, and the four kernel
directions at both points. Thus all arithmetic consists of integer
operations modulo 101; no numerical rank tolerance is used.

At both points $f_{(9,0,0,0)}\ne 0$ and $\Delta\ne 0$. Interpret the
residues of the point parameters as integers. Every entry of these rational
Jacobians has denominator a power of $\Delta$; the interpolation and
Gaussian divisions also have nonzero residues. A selected minor nonzero
modulo 101 is therefore a nonzero rational number at the integer lift.
The characteristic-zero rank is at least the stated finite rank. The
image-dimension bounds \eqref{eq-iii-eq-catalecticant-6} then force dimensions 160 and 164. The last
minor proves that the ambient rational map is dominant onto its
165-dimensional target. The finite construction is implemented by the
\emph{Nonic Catalecticant Quotient Certificate} in the workbench.
This proves the proposition.
\end{proof}

\begin{lemma}\label{lem-iii-lem-catalecticant-clearing}
Let $P$ be a homogeneous polynomial of degree $k$ on $\mathcal Q$,
highest for the positive coefficient action of $\mathrm{GL}(E)$, of
weight $\mu=(\mu_1,\mu_2,\mu_3)$. Then
\[
 \mathcal P(f)=\Delta(f)^k P(\kappa(f))
\]
is a polynomial of coefficient degree $36k$, highest in four variables
of weight
\[
 (104k,70k+\mu_1,70k+\mu_2,70k+\mu_3).
\]
The linear map $P\mapsto\mathcal P$ is injective in each degree.
In particular, cubic $\mathrm{SL}_3$ invariants give weight
$(312,220,220,220)$ in degree $108$.
\end{lemma}

\begin{proof}
Every entry of $\kappa$ is a polynomial of coefficient degree $36$
divided by $\Delta$, which has degree $35$. Clearing $k$ denominators
therefore gives a polynomial of degree $36k$.
Under substitution by $g\in\mathrm{GL}(E)$, the determinant of the
chain-rule matrix on $\operatorname{Sym}^4(\mathbb Q\oplus E)$ is
$(\det g)^{35}$: each of the three variable exponents has total $35$
in its $35$ monomials. The congruence action on $A_0$ gives
$\Delta\mapsto(\det g)^{70}\Delta$.
Under $x_0\mapsto s x_0$, the rows and columns of $A_0$ gain the
fourth-degree monomial factors and there is one additional factor $s$.
Thus $\Delta$ has $x_0$-weight $35+2\cdot 35=105$.
The same calculation in $M^TA_0^{-1}M$ gives $x_0$-weight $-1$
for $\kappa$. These torus weights give the stated four-part weight.
The positive roots within $E$ kill $P$, and $\Delta$ is their
semi-invariant. The three translations of $x_0$ by linear forms in $x_1,x_2,x_3$ fix both
$\kappa$ and $\Delta$, since their chain-rule matrices are unipotent.
They give the remaining highest-weight equations.
Every coordinate of $\mathcal Q$ has total $E$-weight ten, so
$|\mu|=10k$; the four-part weight has total $324k=9(36k)$.
Its first part is at least the second, since $\mu_1\le 10k$.

Dominance in Proposition~\ref{prop-iii-prop-catalecticant-quotient} implies
that a nonzero polynomial $P$ cannot pull back to zero. Multiplication
by the nonzero function $\Delta^k$ preserves this implication, proving
injectivity. For a cubic $\mathrm{SL}_3$ invariant,
$\mu=(10,10,10)$, giving the last assertion.
\end{proof}

This lemma constructs a specified subspace of an ambient highest-weight
space. It does not identify the whole isotypic component. Finding an
identity on $\overline{\kappa(D_9)}$ and comparing complete determinant
and padded multiplicities remain separate tasks.

\subsection{No quotient equations through degree three}

Let $\kappa$ be the rational 165-coordinate map above, defined where
$\Delta f_{(9,0,0,0)}\ne 0$, and let
$Z=\overline{\kappa(D_9)}$. Polynomial degree in this subsection means degree
in these 165 quotient coordinates, not degree in the coefficients of a nonic.

\begin{proposition}\label{prop-iii-prop-catalecticant-cubic}
Restriction of homogeneous cubic polynomials on the quotient to $Z$ is
injective. Consequently $Z$ has no nonzero polynomial equation of degree
at most three. The complete cubic space has dimension 762355 and contains
75 positive highest-weight types with 2813 highest-weight copies.
\end{proposition}

\begin{proof}

Here and below weights use the positive coefficient convention specified
for the rational quotient. We give the entire finite construction, including
the passage from the modular computations to characteristic zero.

\paragraph{The linear coordinates and their 36 strings.}
Write $R_{\alpha,\beta}=R_{\beta,\alpha}$ for the 231 literal symmetric
entries indexed by degree 5 ternary exponent triples. Order triples by
increasing first and then second exponent, and order unordered pairs
lexicographically. The elementary root actions on linear coordinate functions
are
\begin{equation}
 E_{ij}R_{\alpha,\beta}
 =\alpha_jR_{\alpha+e_i-e_j,\beta}
  +\beta_jR_{\alpha,\beta+e_i-e_j},\qquad 1\le i\ne j\le 3,
\label{eq-iii-eq-cubic-quotient-1}
\end{equation}
with a term omitted if its indicated coefficient is zero. They extend to
polynomials by the Leibniz rule. The two irreducible linear submodules are
generated by the primitive highest vectors
\begin{equation}
\begin{aligned}
a={}&R_{(5,0,0),(3,2,0)}-R_{(4,1,0),(4,1,0)},\\
b={}&R_{(5,0,0),(1,4,0)}-4R_{(4,1,0),(2,3,0)}
       +3R_{(3,2,0),(3,2,0)}.
\end{aligned}
\label{eq-iii-eq-cubic-quotient-2}
\end{equation}
Denote their spans by $A=S_{(8,2,0)}$ and $B=S_{(6,4,0)}$.
They have dimensions 105 and 60. Every displayed linear form vanishes on
the Hankel subspace. Complete linear bases can be obtained by applying
words in $E_{21},E_{32}$ to \eqref{eq-iii-eq-cubic-quotient-2}, retaining first independent vectors
weight by weight. Words of lengths at most 16 and 12, respectively, suffice:
these are the maximal distances, in simple roots, from the respective
highest weights to their lowest weights.

For a summand with highest weight $(a,b,0)$, its restriction to the
$\mathrm{GL}_2$ acting on coordinates 1 and 2 has one branch $(r,s)$ for
each $b\le r\le a$, $0\le s\le b$. Let $v_0$ be its $E_{12}$-highest
linear form, of weight $(r,s,10-r-s)$, normalized to have primitive integer
coefficients in the ordered raw $R$ entries and positive first nonzero
coefficient. This line is found by the ordinary rational kernel of $E_{12}$
in the corresponding weight space of $A$ or $B$. Put
\[
 \ell=r-s,\qquad v_j=E_{21}^{j}v_0\quad(0\le j\le\ell).
\]
Then
\begin{equation}
 \operatorname{wt}(v_j)=(r-j,s+j,10-r-s),\qquad
 E_{12}v_j=j(\ell-j+1)v_{j-1},\qquad E_{21}v_j=v_{j+1}.
\label{eq-iii-eq-cubic-quotient-3}
\end{equation}
The endpoint terms are zero. Order branches first by $A,B$, then by
increasing $r,s$, and order each string by increasing $j$. There are
21 branches in $A$,15 in $B$, and 165 resulting linear coordinates.

The literal raw-coordinate checks establish \eqref{eq-iii-eq-cubic-quotient-3}, all four simple-root
actions, and independence of these coordinates. More precisely, for each
weight, form the matrix of its coordinate vectors in the ordered raw
$R$ entries. Select the first independent rows by column-scanning Gaussian
elimination modulo 101. Its square determinant is nonzero modulo 101.
Thus every rational coordinate change is defined over
$\mathbb Z_{(101)}$. Expressing $E_{23}$ in this basis gives rational
coefficients with denominators at most 7, all units at 101. The independent
check also expresses $E_{32}$ exactly and verifies preservation of both
summands. This supplies the complete linear representation used below;
no numerical identification of a representation is assumed.

\paragraph{Complete character counts.}
The characters of $A$ and $B$ are the explicit string sums
\[
 \chi_{(a,b,0)}(x)=
 \sum_{r=b}^{a}\sum_{s=0}^{b}\sum_{j=0}^{r-s}
 x_1^{r-j}x_2^{s+j}x_3^{10-r-s}.
\]
For a character $\chi$, put
\begin{equation}
 h_0(\chi)=1,\quad h_1(\chi)=\chi,\quad
 h_2(\chi)=\tfrac 12\bigl(\chi^2+\chi(x^2)\bigr),\quad
 h_3(\chi)=\tfrac 16\bigl(\chi^3+3\chi\chi(x^2)+2\chi(x^3)\bigr).
\label{eq-iii-eq-cubic-quotient-4}
\end{equation}
For the four profiles $(p,q)=(3,0),(2,1),(1,2),(0,3)$, use
$H_{p,q}=h_p(\chi_A)h_q(\chi_B)$. For each partition
$\nu=(\nu_1,\nu_2,\nu_3)$ of 30, its multiplicity is
\begin{equation}
 m_{\nu,p,q}=
 \sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)
 [x^{\nu+\rho-\sigma\rho}]H_{p,q},\qquad \rho=(2,1,0).
\label{eq-iii-eq-cubic-quotient-5}
\end{equation}
These integer formulas give precisely the 75 positive types in the table
below and 2813 copies in total. The four full dimensions are
$198485,333900,192150,37820$, whose sum is
$\binom{167}{3}=762355$. The independent reconstruction obtains the
same complete characters by enumerating all 762355 monomials of degree 3
in the 165 literal linear coordinates, and then applying \eqref{eq-iii-eq-cubic-quotient-5}.

\paragraph{First raising kernel in small blocks.}
Fix a profile and a dominant weight $\nu$. The operator $E_{12}$ preserves
the multiset of three linear strings. For a nondecreasing string triple
$(s_1,s_2,s_3)$, let their lengths be $(\ell_1,\ell_2,\ell_3)$ and
their highest first coordinates $(r_1,r_2,r_3)$. The monomial basis in
this block consists of
\begin{equation}
 v_{s_1,j_1}v_{s_2,j_2}v_{s_3,j_3},\quad
 0\le j_i\le\ell_i,\quad
 j_1+j_2+j_3=r_1+r_2+r_3-\nu_1.
\label{eq-iii-eq-cubic-quotient-6}
\end{equation}
The third weight and the profile must agree with $\nu$ and the chosen
profile. When adjacent strings are equal impose the corresponding
$j_i\le j_{i+1}$. Order these triples lexicographically. The target
has the same conditions with the sum of the $j_i$ decreased by one.
By \eqref{eq-iii-eq-cubic-quotient-3}, replacing $j_i$ by $j_i-1$ has coefficient
$j_i(\ell_i-j_i+1)$; repeated factors are counted with multiplicity.

Since $\nu_1-\nu_2\ge 0$, raising is surjective to this target weight
in every finite-dimensional $\mathfrak{sl}_2$ module. Thus the block
kernel dimension is its source dimension minus its target dimension.
Compute a rational nullspace by reduced row echelon form, setting each
successive free variable to one in turn. Clear denominators in each
vector, divide by the integer gcd, and make its first nonzero coefficient
positive. The resulting vectors are checked to have zero integer raising
residuals and full rank modulo 101. Empty kernels are discarded. Ordered
first by string triple and then by free column, these give an exact
$\mathbb Z_{(101)}$ basis of the entire first raising kernel.
Only 3822 distinct nonempty templates are needed for all 75 types and
four profiles; a template depends on the three string lengths, their
equality pattern, and the sum in \eqref{eq-iii-eq-cubic-quotient-6}.

\paragraph{Second raising matrix and exact lifting.}
Let $k$ be this first-kernel dimension and let $\mathsf A$ be the matrix of
$E_{23}$ on it, expressed in the ordered full monomial basis of weight
$\nu+(0,1,-1)$ and the same profile. Its entries lie in
$\mathbb Z_{(101)}$. By \eqref{eq-iii-eq-cubic-quotient-5},
\begin{equation}
 \dim_{\mathbb Q}\ker\mathsf A=m_{\nu,p,q},\qquad
 \operatorname{rank}_{\mathbb Q}\mathsf A=k-m_{\nu,p,q}.
\label{eq-iii-eq-cubic-quotient-7}
\end{equation}
This exact rank upper bound is essential to the finite argument.

Reduce $\mathsf A$ modulo 101. Scan columns from left to right, choosing the first
available pivot row and reducing to row echelon form. The computed rank
is always $r=k-m_{\nu,p,q}$. To specify a positive square minor, take
these $r$ pivot columns and choose the first $r$ independent rows by the
same elimination on their transpose. The resulting $r\times r$ minor
is nonzero modulo 101; the empty minor is one. Let its row set be $I$,
column set $J$, and let $F$ be the remaining columns. The exact rational
highest vectors are defined by their free coordinates and
\begin{equation}
 N_F=I_m,\qquad N_J=-\mathsf A_{I,J}^{-1}\mathsf A_{I,F}.
\label{eq-iii-eq-cubic-quotient-8}
\end{equation}
The chosen inverse is over $\mathbb Z_{(101)}$. By \eqref{eq-iii-eq-cubic-quotient-7} the selected
rows span all rows over $\mathbb Q$, so $\mathsf A N=0$ in characteristic zero.
Their reductions are exactly the computed modular nullspace, with free
coordinates equal to the identity. This proves the lifting and completeness
of every highest basis without assuming that an arbitrary modular kernel
lifts. Every complete modular equation $\mathsf A N=0$ is also checked directly.

The profiles are used only to keep the raising matrices small. For each
fixed $\nu$, concatenate the highest vectors from all four profiles
before testing evaluation. The largest total multiplicity is 122, attained
at $(14,10,6)$. The largest first-kernel dimension in a single profile is 844;
the largest remaining matrix has shape $4160\times 755$.

\paragraph{Literal determinant evaluations.}
Work modulo 101 and use the recurrence
\begin{equation}
 s\leftarrow 1664525 s+1013904223\pmod{2^{32}},\qquad
 \text{output}=\lfloor s/2^{16}\rfloor\bmod 101.
\label{eq-iii-eq-cubic-quotient-9}
\end{equation}
Starting with seeds $202611230700,202611230701,\ldots$ in order,
take the first 243 outputs as the row-major entries of three $9\times 9$
matrices $T_1,T_2,T_3$, with matrix index first. Form
\[
 f=\det(x_0I_9+x_1T_1+x_2T_2+x_3T_3).
\]
Keep the first 128 points with $\Delta(f)\ne 0$. At each point evaluate
all 231 entries of $R=M^TA_0^{-1}M$, then the 165 integer linear forms,
the first-kernel polynomials, and \eqref{eq-iii-eq-cubic-quotient-8}. For each $\nu$, the resulting
$128\times m_\nu$ combined evaluation matrix has full column rank.
Select its square by first-available-row forward elimination, scanning
columns left to right, retaining original row indices in pivot order.
The nonzero determinant of this square is the residue in the table.

Two different coefficient calculations check all 128 source points.
The constructor evaluates the literal determinant at the 220 nonnegative
integer triples of total degree at most 9, with $x_0=1$, and inverts the
corresponding monomial evaluation matrix. The independent reconstruction
instead expands the determinant by row subsets: for a subset $S$ of
columns with $|S|=r$, append row $r$ to the already computed polynomials
for $S\setminus\{j\}$, with sign
$(-1)^{|\{k\in S\setminus\{j\}:k>j\}|}$.
Its terminal polynomial is the complete determinant. Coefficients are
ordered by increasing first, second, and third exponent, with the fourth
completing degree 9. The independent calculation then solves $A_0U=M$
directly and forms $M^TU$, checking every quotient entry against the
interpolation construction.

The independent reconstruction verifies the raw-coordinate actions, all
3822 integer templates, all 128 points, all 40404849 second-raising matrix
entries, every selected raising minor, and all 75 combined evaluation
minors. It reconstructs \eqref{eq-iii-eq-cubic-quotient-8} by the selected square solve, not by the
constructor's reduced row echelon form. All arithmetic is exact integer
or rational arithmetic, or arithmetic in $\mathbb F_{101}$.

\paragraph{Conclusion of the proof.}
Each chosen determinant point has an integer lift with nonzero $\Delta$.
The coordinate changes and \eqref{eq-iii-eq-cubic-quotient-8} have denominators that are units at 101.
Thus a nonzero evaluation minor modulo 101 is a nonzero rational minor.
Restriction is injective on every complete highest space in \eqref{eq-iii-eq-cubic-quotient-5},
including all mixtures of profiles. Its kernel in the cubic polynomial
space is a $\mathrm{GL}_3$ submodule; a nonzero such submodule in
characteristic zero contains a highest vector. Hence that kernel is zero.
Finally $\kappa(cf)=c\,\kappa(f)$ and the determinant family is a cone, so $Z$ is
a cone. A homogeneous relation of smaller degree would give a cubic
relation after multiplication by a suitable nonzero monomial. Every
inhomogeneous relation on a cone splits into homogeneous relations.
This proves the assertion through degree three.
\end{proof}

The complete finite construction is implemented by the
\emph{Nonic Cubic Quotient Certificate} in the workbench.

\paragraph{Complete highest-type evaluation table.}
Each entry gives $(\nu,m_\nu,\delta_\nu)$, where $\delta_\nu$ is the
selected combined evaluation minor modulo 101. The ordering and all point,
matrix, basis, and normalization rules required to reconstruct the table
are specified above.

\begingroup\small
\[
\begin{array}{rrr|rrr|rrr}
\nu&m_\nu&\delta_\nu&\nu&m_\nu&\delta_\nu&\nu&m_\nu&\delta_\nu\\\hline
(24,6,0)&1&33&(19,7,4)&39&89&(15,13,2)&23&36\\
(24,4,2)&1&21&(19,6,5)&24&3&(15,12,3)&58&96\\
(23,6,1)&1&22&(18,12,0)&7&71&(15,11,4)&89&51\\
(23,5,2)&2&45&(18,11,1)&15&80&(15,10,5)&119&46\\
(23,4,3)&1&28&(18,10,2)&39&53&(15,9,6)&113&58\\
(22,8,0)&2&42&(18,9,3)&54&66&(15,8,7)&68&64\\
(22,7,1)&3&69&(18,8,4)&67&62&(14,14,2)&14&84\\
(22,6,2)&6&29&(18,7,5)&48&64&(14,13,3)&31&87\\
(22,5,3)&4&9&(18,6,6)&26&20&(14,12,4)&74&34\\
(22,4,4)&4&23&(17,13,0)&2&43&(14,11,5)&102&61\\
(21,9,0)&2&64&(17,12,1)&16&68&(14,10,6)&122&54\\
(21,8,1)&5&72&(17,11,2)&38&85&(14,9,7)&89&63\\
(21,7,2)&10&48&(17,10,3)&65&33&(14,8,8)&44&70\\
(21,6,3)&12&80&(17,9,4)&84&10&(13,13,4)&21&61\\
(21,5,4)&7&78&(17,8,5)&84&36&(13,12,5)&58&49\\
(20,10,0)&4&48&(17,7,6)&50&30&(13,11,6)&83&56\\
(20,9,1)&9&32&(16,14,0)&5&59&(13,10,7)&91&60\\
(20,8,2)&21&17&(16,13,1)&14&22&(13,9,8)&53&59\\
(20,7,3)&21&85&(16,12,2)&40&72&(12,12,6)&41&55\\
(20,6,4)&23&35&(16,11,3)&67&47&(12,11,7)&51&27\\
(20,5,5)&6&61&(16,10,4)&106&94&(12,10,8)&58&63\\
(19,11,0)&3&16&(16,9,5)&105&10&(12,9,9)&19&79\\
(19,10,1)&13&4&(16,8,6)&94&17&(11,11,8)&18&97\\
(19,9,2)&26&46&(16,7,7)&29&29&(11,10,9)&17&15\\
(19,8,3)&38&28&(15,14,1)&7&11&(10,10,10)&7&32\\
\end{array}
\]
\endgroup

\subsection{Seven explicit scalar cubic covariants}

Let $Y=\overline{\kappa(D_9)}\subset\mathcal Q$ and write
$A=S_{(8,2,0)}E$, $B=S_{(6,4,0)}E$, so that
$\mathbb C[\mathcal Q]=\operatorname{Sym}(A\oplus B)$ in the
positive pullback convention fixed above.

\begin{proposition}\label{prop-iii-prop-catalecticant-small-degrees}
The space $(\operatorname{Sym}^3(A\oplus B))^{\mathrm{SL}(E)}$
has dimension seven. The construction below gives a basis
$P_1,\ldots,P_7$ with primitive integer raw-coordinate coefficients.
Their restrictions to $Y$ are independent; the cleared nonic
covariants have degree $108$ and highest weight $(312,220,220,220)$.
\end{proposition}

\begin{proof}
We specify complete highest bases and positive evaluation minors. This
also gives finite algorithms for evaluating every polynomial used in the
proof.

\paragraph{Integral linear coordinates.}
Order the degree-five exponent triples $(a,b,5-a-b)$ by increasing $a$
and then $b$, and order their unordered pairs lexicographically. This
gives $231$ ordinary symmetric coordinate functions $r_{\alpha,\beta}$.
The following two linear functions are highest vectors:
\begin{align*}
 a_*&=r_{(5,0,0),(3,2,0)}-r_{(4,1,0),(4,1,0)},\\
 b_*&=r_{(5,0,0),(1,4,0)}-4r_{(4,1,0),(2,3,0)}
       +3r_{(3,2,0),(3,2,0)}.
\end{align*}
Their weights are $(8,2,0)$ and $(6,4,0)$. Both annihilate every
Hankel form, since their coefficients sum to zero at each total exponent.
All root actions are specified by
\[
 E_{ij}r_{\alpha,\beta}
 =\alpha_j r_{\alpha+e_i-e_j,\beta}
  +\beta_j r_{\alpha,\beta+e_i-e_j},
 \qquad i\ne j,
\]
with a term omitted when its coefficient is zero. Extend by the product
rule to polynomial functions.

For each of $a_*,b_*$, repeatedly apply the lowerings $E_{21},E_{32}$
in that order. Process weights by decreasing first exponent, then
decreasing second exponent. At each weight process vectors in the order
in which they were generated, retaining the first independent vectors
modulo $1000003$. After each lowering, clear rational denominators,
divide the integer coefficients by their gcd, and make the first
nonzero raw coefficient positive. The weight multiplicities are those
of the patterns
\[
 \lambda_1\ge r\ge\lambda_2\ge s\ge\lambda_3,
 \qquad r\ge t\ge s,
 \qquad \mathrm{wt}(r,s,t)=(t,r+s-t,|\lambda|-r-s).
\]
There are $105$ and $60$ selected vectors. Each lies in the indicated
irreducible module because it is a genuine lowering of its highest
vector. Their joint $231\times165$ raw coefficient matrix has rank
$165$; its first independent rows, chosen by the transpose reduced row
echelon form, give determinant $509125$ modulo $1000003$.
They therefore form the complete linear coordinate module
$\mathcal W$. To compute root actions in this basis, solve in each
weight block and check the resulting equality in all $231$ raw
coordinates. Each separate irreducible weight block has dimension at
most three. This fixes the linear basis and all subsequent normalizations.

\paragraph{The complete seven scalar cubics.}
Let $h_j$ denote the complete symmetric character of degree $j$ in
three variables. The two linear characters are
\[
 a=h_8h_2-h_9h_1,\qquad b=h_6h_4-h_7h_3.
\]
For a character $c$, use
\[
 \operatorname{Sym}^2(c)=\frac{c^2+c(x^2)}2,
 \qquad
 \operatorname{Sym}^3(c)=\frac{c^3+3c\,c(x^2)+2c(x^3)}6.
\]
The six-term alternant at $(10,10,10)$ gives the complete inventory
\[
\begin{array}{l|r|r|r}
 \text{profile}&\text{dimension}&\text{weight dimension}&
 \text{invariants}\\\hline
 \operatorname{Sym}^3A&198485&2597&2\\
 \operatorname{Sym}^2A\otimes B&333900&5049&1\\
 A\otimes\operatorname{Sym}^2B&192150&3507&2\\
 \operatorname{Sym}^3B&37820&815&2
\end{array}
\]
A separate enumeration of all weakly increasing triples of pattern
basis vectors agrees coefficient by coefficient with these characters.
Their total dimension is $\binom{167}{3}=762355$.
Every scalar cubic has determinant character $\det^{10}$.

Only four small quadratic highest spaces are needed to construct the
seven invariants. In order, use
\[
\begin{array}{c|c|r|r|c}
 \text{quadratic source}&\text{highest weight}&
 \text{weight dimension}&\text{multiplicity}&\text{linear partner}\\\hline
 \operatorname{Sym}^2A&(10,8,2)&31&2&A\\
 \operatorname{Sym}^2A&(10,6,4)&63&1&B\\
 \operatorname{Sym}^2B&(10,8,2)&11&2&A\\
 \operatorname{Sym}^2B&(10,6,4)&21&2&B
\end{array}
\]
Their highest bases are obtained by the same exact free-column rule.
For a quadratic generator $Q_*$ with linear partner $C=A$ or $B$,
identify its highest line with the functional on the unique lowest
linear basis vector of $C$, normalized to value one. This identifies
the generated module with $\det^{10}\otimes C^*$.
Lower the quadratic by $E_{21},E_{32}$ while acting on its companion
functional by the negative transpose of the corresponding linear
operator. Apply every primitive normalization to both companions.
At a fixed complementary weight, let $Q_i$ be the selected quadratic
vectors and $L_{ij}$ their companion values on the corresponding
linear vectors $a_j$. The invariant contribution from this block is
\[
 \sum_{i,j}(L^{-1})_{ji}\,a_j Q_i.
\]
The matrices $L$ are invertible over $\mathbb Q$. Sum these contributions,
collect cubic monomials, clear denominators, and normalize primitively.
This defines the ordered seven polynomials $P_1,\ldots,P_7$ completely.
Their profile order is $A^3,A^3,A^2B,AB^2,AB^2,B^3,B^3$.

For a direct verification, expand each polynomial in the raw $r$ entries.
Every monomial has weight $(10,10,10)$ and each of
$E_{12},E_{23},E_{21},E_{32}$ annihilates it exactly over $\mathbb Z$.
The seven raw coefficient columns have a nonzero minor in rows
\[
 (2,71,224),\ (2,76,175),\ (2,87,224),\ (2,92,175),
 \ (2,102,224),\ (4,39,175),\ (4,57,175),
\]
where the entries are zero-based unordered-pair indices of the raw
cubic monomial. Its determinant is $272040$ modulo $1000003$.
The exact character count therefore proves that these seven
polynomials form the complete scalar invariant space.

\paragraph{Genuine determinant evaluations.}
For $j=0,\ldots,7$, use the recurrence~\eqref{eq-iii-eq-cubic-quotient-9},
starting at $202611230700+j$, to generate the $243$ row-major entries
of $T_1,T_2,T_3$. Set
$f_j=\det(x_0I_9+x_1T_1+x_2T_2+x_3T_3)$.
The complete scalar-cubic evaluations are
\[
\begin{array}{c|r|rrrrrrr}
 j&\Delta(f_j)&P_1&P_2&P_3&P_4&P_5&P_6&P_7\\\hline
 0&70&7&92&62&73&58&20&33\\
 1&22&58&58&56&74&57&64&66\\
 2&38&44&12&27&68&27&58&96\\
 3&26&81&95&35&25&32&40&100\\
 4&42&78&82&26&99&28&79&54\\
 5&60&26&66&5&21&63&32&99\\
 6&95&4&97&94&68&25&2&5\\
 7&59&12&67&74&31&16&42&60
\end{array}
\]
All entries are modulo $101$, and $P_i$ is evaluated at $\kappa(f_j)$.
The square in row order $(0,1,2,3,4,7,6)$ has determinant $62$.
The points and every evaluation have a second exact construction.
Evaluate each literal $9\times9$ determinant at the $220$ points
$\alpha\in\mathbb Z_{\ge0}^3$, $|\alpha|\le9$, after $x_0=1$,
and interpolate in all monomials of degree at most nine. The two
inverse identities of the interpolation matrix hold modulo $101$.
This reconstructs all eight coefficient vectors from $1760$ determinant
values. Form $A_0,M$, and all $231$ entries of $M^TA_0^{-1}M$
directly, then evaluate the highest polynomials from their expanded
raw coordinates. These values equal those obtained through the
$165$ linear coordinates in every entry. Gaussian elimination checks
all selected evaluation minors. The exact basis and two evaluation
constructions are implemented by the
\emph{Nonic Quotient Low-Degree Certificate} in the workbench.

Every displayed $\Delta(f_j)$ is nonzero modulo $101$. The same
rational evaluations are therefore defined at the integer lifts of
the matrix entries, and each positive modular minor is a nonzero
rational minor. The scalar-cubic restriction is injective.
This proves the proposition.
\end{proof}

\subsection{Regular covariants from rank-one vanishing jets}

The cubic functions just constructed admit substantial denominator
cancellation. This gives explicit regular highest-weight functions of
degree $38$. Their determinant restrictions are independent, so they
do not separate the two varieties.

\begin{lemma}\label{lem-iii-lem-catalecticant-divisibility}
The polynomial $\Delta=\det A_0$ is irreducible and reduced. Put
$N=M^T\operatorname{adj}(A_0)M$, so that $R=N/\Delta$.
Let $1\le r\le k$, and let $P$ be homogeneous of degree $k$ in the entries of a symmetric
$21\times21$ matrix. If, for arbitrary $z\in\mathbb C^{21}$ and
arbitrary symmetric $H$, all coefficients of $t^0,\ldots,t^{r-1}$ in
\begin{equation}
                         P(zz^T+tH)
\label{eq-iii-eq-catalecticant-jets}
\end{equation}
vanish identically, then $\Delta^r$ divides $P(N)$ in the polynomial
ring of quaternary nonic coefficients.
\end{lemma}

The primality assertion is a specialization of
\citet[Proposition--Definition~1.1, p.~547, and Theorem~2.1(2),
p.~552]{Eisenbud1988}. Indeed, multiplication of two nonzero quartic
differential operators is nonzero. The middle catalecticant is therefore
$1$-generic in that theorem. We give the incidence argument as well,
because the cancellation proof needs its generic one-dimensional kernel
and the corresponding local form of the adjugate. The block-matrix
identity used below is the scalar Schur-complement case of
\citet[Section~4, equation~(10), p.~773]{BrualdiSchneider1983}.

\begin{proof}
Let $V=D^*$, with $D$ the four-dimensional differential-variable space
defined above. The form $g=\partial_0f$ ranges freely over
$\operatorname{Sym}^8V$, a vector space of dimension $165$.
Consider
\[
 \mathcal I=\{([\Theta],g):
       0\ne\Theta\in\operatorname{Sym}^4D,\ \Theta g=0\}
 \subset\mathbb P(\operatorname{Sym}^4D)
              \times\operatorname{Sym}^8V.
\]
For every nonzero $\Theta$, the map $g\mapsto\Theta g$ onto
$\operatorname{Sym}^4V$ is surjective. Its adjoint under the
nondegenerate apolar pairings is multiplication by $\Theta$ from
$\operatorname{Sym}^4D$ to $\operatorname{Sym}^8D$, which is injective
in the polynomial ring. Thus $\mathcal I$ is a vector bundle of rank
$165-35=130$ over $\mathbb P^{34}$; it is irreducible of dimension
$164$. Its projection onto the octic factor is proper, since the other
factor is projective. Its image is exactly the zero set of the middle
catalecticant determinant.

That determinant is nonzero. Pure fourth powers span
$\operatorname{Sym}^4V$, so choose $35$ linear forms whose fourth
powers are a basis. The sum of their eighth powers has catalecticant
equal, up to a common nonzero scalar, to $UU^T$ for the invertible
matrix $U$ of those fourth powers. Its determinant is nonzero.
The determinant zero set is consequently a hypersurface of dimension
$164$, and the incidence description makes it irreducible. Its generic
incidence fibre has dimension zero. Since that fibre is the
projectivization of the catalecticant kernel, the generic kernel is
one-dimensional.

At a point with this kernel represented by $\Theta$, the adjugate
is a nonzero scalar multiple of $\Theta\Theta^T$. Differentiating
the determinant in an octic direction $h$ gives a nonzero scalar
multiple of the apolar pairing $\langle\Theta^2,h\rangle$.
The polynomial $\Theta^2$ is nonzero, so the pairing is nonzero for
some $h$. The irreducible hypersurface therefore occurs with
multiplicity one in the determinant. This proves irreducibility and
reducedness in octic coefficients. Pullback under the surjective linear
map $f\mapsto\partial_0f$ merely adjoins independent polynomial
variables after a linear change of coordinates. Thus $\Delta$ remains
prime in nonic coefficients.

Choose a principal $34\times34$ minor $\delta$ nonzero at a generic
corank-one point. Such a minor exists because a nonzero symmetric
rank-one adjugate has a nonzero diagonal entry. After simultaneously
reordering rows and columns, localize at $\delta$ and write
\[
 A_0=\begin{pmatrix}B&b\\b^T&c\end{pmatrix},\qquad
 w=\binom{-B^{-1}b}{1},\qquad \delta=\det B.
\]
The Schur-complement identity gives
\[
 \operatorname{adj}(A_0)
   =\delta ww^T+
          \Delta\begin{pmatrix}B^{-1}&0\\0&0\end{pmatrix}.
\]
For example, this follows by multiplying the usual block inverse by
$\Delta=\delta(c-b^TB^{-1}b)$; both sides are polynomial identities
in this localization. Hence
$N=\delta zz^T+\Delta H$ for a vector $z=M^Tw$ and a symmetric
matrix $H$ whose entries lie in the localization. By homogeneity, the
coefficient of $t^j$ in $P(\delta zz^T+tH)$ is $\delta^{k-j}$
times its coefficient in \eqref{eq-iii-eq-catalecticant-jets}. The assumed
identities imply $\Delta^r\mid P(N)$ after localizing at $\delta$.
Since $\Delta$ is prime and does not divide $\delta$, this divisibility
holds in the original polynomial ring as well.
\end{proof}

\begin{proposition}\label{prop-iii-prop-catalecticant-degree38}
There are three explicitly evaluable, linearly independent polynomial
highest-weight functions of coefficient degree $38$ and weight
$(102,80,80,80)$ obtained from the seven scalar cubics. Their restrictions
to $D_9$ are independent. There are likewise five such functions of
degree $73$ and weight $(207,150,150,150)$.
\end{proposition}

\begin{proof}
Use the ordered primitive integer cubic basis $P_1,\ldots,P_7$ of
Proposition~\ref{prop-iii-prop-catalecticant-small-degrees}. The coefficient
matrices imposing successive vanishing orders in
\eqref{eq-iii-eq-catalecticant-jets} have the following exact ranks:
\[
\begin{array}{c|rrrr}
\text{orders}&\text{rows}&\text{rank}&\text{kernel dimension}&
   \text{rank minor}\pmod{101}\\\hline
0&2485&2&5&61\\
0,1&31315&4&3&7\\
0,1,2&106978&7&0&41
\end{array}
\]
Here $H$ is an arbitrary symmetric matrix, without Hankel or
catalecticant restrictions. We specify the entire coefficient
calculation and exact kernels.

Number the $21$ degree-five ternary monomials from $0$ in the order
already used, and number their $231$ unordered pairs from $0$
lexicographically. For a raw cubic monomial
$r_a r_b r_c$, choose the $j$ factors contributing an $H$ entry.
The other $3-j$ factors each contribute their pair of $z$ indices.
Sort the $H$ indices and the $z$ indices separately. The coefficient
row key is the tuple consisting of $j$, the sorted $H$ indices,
and the sorted $z$ indices. Expand every term of every $P_i$, sum
equal keys, and order keys lexicographically. This includes all
ordinary multiplicities when factors coincide.

Beginning with no rows, scan this complete ordered list and select
the first rows increasing rank modulo $101$. In each selected row,
the first nonzero coordinate after elimination is the pivot. The
selected rows for cumulative orders through $0,1,2$ are respectively
the first $2,4,7$ rows of
\[
\begin{array}{c|l}
\text{order}&\text{remaining row key}\\\hline
0&(0,0,5,5,20,20)\\
0&(0,2,4,13,17,20)\\
1&(2,3,5,20,20)\\
1&(2,4,13,17,20)\\
2&(2,71,17,20)\\
2&(2,87,17,20)\\
2&(2,102,17,20)
\end{array}
\]
Their pivot columns are $P_1,P_2$; $P_1,\ldots,P_4$; and
$P_1,\ldots,P_7$, respectively. Integer elimination gives the
displayed nonzero residues. They prove the rank lower bounds over
$\mathbb Q$.

The first kernel has the following five primitive integer row vectors:
\[
\begin{pmatrix}
729&-49&3&0&0&0&0\\
34587&-2387&0&108&0&0&0\\
7182&-497&0&0&-27&0&0\\
17577&-1225&0&0&0&17496&0\\
633339&-44051&0&0&0&0&17496
\end{pmatrix}.
\]
The second kernel has the following three primitive integer row vectors:
\begin{equation}
 C=
 \begin{pmatrix}
35721&-2401&294&-1188&-1296&0&0\\
23247&-1127&1638&-2268&0&349920&0\\
319221&-28861&-23436&38556&0&0&-174960
 \end{pmatrix}.
\label{eq-iii-eq-catalecticant-three-cubics}
\end{equation}
Each row annihilates every coefficient row over the integers:
there are $12425$ and $93945$ zero residuals, respectively. The
five and three vectors are independent, as is already visible in
their last five and last three coordinates. Thus these identities
also give the rank upper bounds. The third rank minor is a
$7\times7$ nonzero square, so no nonzero scalar cubic vanishes
through jet order two. A separate expansion substitutes
$r_{uv}=z_uz_v+tH_{uv}$ in the $165$ linear generators first,
then multiplies the cubics; it gives every same integer coefficient
and determinant. This provides two direct ways to reproduce the
complete calculation from the specified cubic basis.

For the three rows of $C$, put $Q_j=\sum_i C_{ji}P_i$. By
Lemma~\ref{lem-iii-lem-catalecticant-divisibility},
\begin{equation}
 F_j(f)=\frac{Q_j(N(f))}{\Delta(f)^2}
       =\Delta(f)Q_j(R(f)),\qquad 1\le j\le3,
\label{eq-iii-eq-catalecticant-degree38-functions}
\end{equation}
are polynomials. Their degrees are $3\cdot36-2\cdot35=38$.
The numerator is highest of weight $(312,220,220,220)$ by
Lemma~\ref{lem-iii-lem-catalecticant-clearing}; the weight of $\Delta$
is $(105,70,70,70)$. Division by $\Delta^2$ therefore gives
weight $(102,80,80,80)$. The highest equations hold on the dense
open $\Delta\ne0$, and hence hold identically for the regular
quotients. The five rows of the first matrix similarly give
$P(N)/\Delta$, of degree $73$ and weight $(207,150,150,150)$.

These formulas are evaluable everywhere. On $\Delta\ne0$, use the
rational expressions. At an arbitrary $f$, choose the explicit form
$h=x_0Q$ with nonzero $\Delta(h)$ in the Jacobian construction above.
Then $\Delta(f+th)$ is a nonzero univariate polynomial, since its
leading coefficient is $\Delta(h)$. Divide $Q_j(N(f+th))$ exactly
by $\Delta(f+th)^2$ in $\mathbb Q[t]$ (or the coefficient field
of $f$), and take the constant term. Polynomial divisibility has
already been proved, so this evaluates $F_j(f)$ even on the divisor.
Use one denominator factor for the degree-$73$ functions.

Finally, the seven cubic restrictions to
$Y=\overline{\kappa(D_9)}$ are independent. Multiplication by a
nonzero power of $\Delta$ on the common dense chart cannot create
a relation among their independent linear combinations. This proves
the asserted independence on $D_9$, and in particular proves that
none of the displayed nonzero functions is a determinant equation.
\end{proof}

The jet condition is sufficient for divisibility. It need not describe
the entire $\Delta$-adic filtration after the special substitution
$N=M^T\operatorname{adj}(A_0)M$. The exact jet ranks concern arbitrary
$z,H$; no converse for that special substitution is used.

\subsection{What the quotient forgets about ordered traces}

There is a useful distinction between a trace identity and an equation
in the coefficients of a determinant form. The fundamental degree-ten
trace identity for $9\times9$ matrices is
\citet[Theorem~4.3(b), p.~318]{Procesi1976}; its full polarization
interpretation is given in Corollary~4.4, pp.~319--320. In the general
description of trace relations, Theorem~4.5, p.~320, allows arbitrary
monomial arguments. Recovering that ordered-word information from the
quotient is an additional problem.

\begin{proposition}\label{prop-iii-prop-catalecticant-trace-constraints}
On monic determinant triples
$f_T=\det(x_0I_9+x_1T_1+x_2T_2+x_3T_3)$, the rational quotient satisfies
\[
 \kappa(f_{T^T})=\kappa(f_T),\qquad
 \kappa(f_{tT})=t^{10}\kappa(f_T).
\]
It is also unchanged by $T_i\mapsto T_i+c_iI_9$. Consequently a
rational function recovered from the quotient is invariant under
simultaneous transpose and simultaneous multiplication by a tenth root
of unity. In particular
\[
 u(T)=\operatorname{tr}(T_1T_2T_3)-\operatorname{tr}(T_1T_3T_2)
\]
cannot be a rational function of the quotient.

For an arbitrary nonic $f$, let $F$ be a decic with $\partial_0F=f$.
In the decomposition
\[
 \operatorname{Sym}^5D
 =\partial_0\operatorname{Sym}^4D\oplus\operatorname{Sym}^5E,
\]
its middle catalecticant has the form
\[
 \operatorname{Cat}_{5,5}(F)
   =\begin{pmatrix}A_0&M\\M^T&H_h\end{pmatrix},
\]
where $h$ is the arbitrary ternary decic of integration and $H_h$
its Hankel matrix. Its Schur complement is $H_h-R$.
\end{proposition}

\begin{proof}
Simultaneous transpose preserves the determinant form itself. The
scalar-matrix shifts correspond to translations of $x_0$ already
shown to fix $\kappa$. For the scaling assertion, a coefficient
$f_\gamma(T)$ has matrix degree $|\gamma'|$, where the prime means
the three transverse exponents. Put
$D(t)_{\alpha,\alpha}=t^{|\alpha'|}$ on the degree-four row basis.
The literal factorial formulas for $A_0,M$ give
\[
 A_0(tT)=D(t)A_0(T)D(t),\qquad
 M(tT)=t^5D(t)M(T).
\]
Thus $R(tT)=t^{10}R(T)$, and the same is true after the linear
quotient by Hankel forms. These identities initially hold for $t\ne0$
and on the open chart; they are identities of rational functions.

Every rational function of $\kappa$ must respect these equalities.
But transposition changes the sign of $u$, by reversing each word
and using cyclic invariance of trace. The polynomial $u$ is nonzero:
the triple $E_{11},E_{12},E_{21}$, embedded in size nine, gives
$u=1$. Replacing $E_{11}$ by $E_{11}-I_9/9$ leaves this value
unchanged, since a commutator has trace zero. The parameter space of
triples is irreducible, and the nonempty open $\Delta\ne0$ meets
the nonempty open $u\ne0$. Hence the contradiction persists on
the domain of the quotient, including after trace centering.

For the final assertion, choose the antiderivative with zero ternary
decic part, and add $h(x_1,x_2,x_3)$. Pair two degree-five differential
operators with $F$. Two operators divisible by $\partial_0$ give
the pairing of their degree-four factors with $\partial_0f$, hence
the block $A_0$. One divisible operator gives the block $M$, since
$\partial_0F=f$. Two purely transverse operators see only $h$,
giving $H_h$. This proves every block with exactly the apolar
normalization fixed above. Eliminating the invertible block $A_0$
gives the displayed Schur complement.
\end{proof}

The fundamental trace identity with every argument a linear combination
of $T_1,T_2,T_3$ yields no extra coefficient equation. To check the
precise scope, write an arbitrary monic nonic as
\[
 f=x_0^9+e_1(x)x_0^8+\cdots+e_9(x),\qquad
 \log\bigl(1+e_1t+\cdots+e_9t^9\bigr)
   =\sum_{j\ge1}(-1)^{j-1}p_jt^j/j.
\]
For determinant forms, $p_j(x)=\operatorname{tr}(T(x)^j)$.
For arbitrary coefficients $e_j$, the same formal definition gives
all $p_j$ and the Newton recurrence. Since the defining polynomial
has degree nine, its tenth elementary symmetric coefficient is zero
identically. The degree-ten trace relation with ten equal arguments
is this identity, up to a nonzero scalar. Polarizing in the three
transverse variables gives exactly the relation with ten arguments
in their linear span, so it is still an identity for every monic
nonic. Word-valued arguments can carry further information; this
argument does not apply to them. To obtain an equation through that
route, one must recover or eliminate their ordered traces, subject
at least to Proposition~\ref{prop-iii-prop-catalecticant-trace-constraints}.

The antiderivative formula likewise imposes no determinant-specific
condition: it holds for all nonics. Nor can a rank-at-most-nine
symmetric completion contain the determinant quotient. The variety
of symmetric $21\times21$ matrices of rank at most $r$ has dimension
$21r-r(r-1)/2$: choose its image $r$-plane, of dimension $r(21-r)$,
and a nondegenerate symmetric form on it, with $r(r+1)/2$ parameters.
Its quotient image therefore has dimension at most $153$ for $r=9$,
less than the proved determinant image dimension $160$. At $r=10$
the dimension is $165$, which alone gives no equation in the quotient.
\section{Determinantal surfaces and reducible limits}
\label{sec-iii-sec-determinantal-surface-geometry}

The quaternary problem admits a geometric reconstruction whose remaining
parameters are line bundles on a plane curve. This gives a finite
membership problem on a dense open set and sharper necessary conditions
for first-order padded limits. These statements do not replace a global
equation or a comparison of entire highest-weight spaces.

\subsection{The nonic divisor lattice}

Deleting a column from a size-nine linear determinantal representation
of a smooth surface $S$ gives an arithmetically Cohen--Macaulay curve $C$
with resolution
\[
 0\longrightarrow\mathcal O_{\mathbb P^3}(-9)^8
 \longrightarrow\mathcal O_{\mathbb P^3}(-8)^9
 \longrightarrow\mathcal I_C\longrightarrow0.
\]
The converse recovers the determinant by adjoining a column
\cite[\S6, author-version pp.~15--17]{Beauville}.
The Hilbert polynomial is
\[
 \binom{t+3}{3}-9\binom{t-5}{3}+8\binom{t-6}{3}=36t-132,
\]
so $\deg C=36$ and $g(C)=133$. With $H$ the hyperplane class,
$K_S=5H$, and adjunction gives
\[
 H^2=9,\qquad H\cdot C=36,\qquad C^2=84.
\]
For a very general member of this determinantal component, $H,C$ generate the
Picard group; the row-addition divisor in
\cite[Theorem 1.9 and Corollary 1.10, p.~6]{LLV2024}
differs from this divisor by a hyperplane twist, which does not change
the generated lattice. Putting $D=C-4H$ gives
\begin{equation}\label{eq-iii-eq-nonic-picard-lattice}
 \operatorname{Pic}(S)=\mathbb ZH\oplus\mathbb ZD,
 \qquad
 \begin{pmatrix}H^2&H\cdot D\\H\cdot D&D^2\end{pmatrix}
 =\begin{pmatrix}9&0\\0&-60\end{pmatrix}.
\end{equation}
Every linear determinantal cokernel line bundle has divisor class $A$
with $A\cdot H=36$ and $A^2=84$. Writing $A=aH+bD$ forces
$a=4$ and $b=\pm1$. Both occur: transposition replaces $C$ by
$8H-C$. Uniqueness of a minimal resolution up to constant changes of
bases therefore gives exactly two representations, up to left/right
equivalence, on this general Picard-rank-two locus. This counts
representations of a fixed surface, not surfaces with prescribed
truncated normal coefficients.

The curve family has dimension $288-81-64+1=144$.
The resolution gives $h^0(\mathcal I_C(9))=28$, while the corresponding
linear system on a represented surface has dimension eight.
Thus the surface family has dimension $144+27-8=163$, in agreement with
\cite[Corollary 3.1, p.~10]{LLV2024}.
Its codimension in $\mathbb P^{219}$ is $56$.

\subsection{A finite projection onto four normal coefficients}

Consider the monic chart
\[
 F(x_0,x_1,x_2,z)
 =\det(x_0I_9+x_1A_1+x_2A_2+zA_3)
 =\sum_{j=0}^9z^jf_j(x_0,x_1,x_2).
\]
The coefficient counts of the ternary forms $f_j$ are
$55,45,36,28,21,15,10,6,3,1$; the coefficient of $x_0^9$ is fixed.

\begin{proposition}\label{prop-iii-prop-nonic-four-normal-coefficients}
The projection of the monic quaternary determinant variety onto the
$163$ free coefficients of $f_0,f_1,f_2,f_3$ is dominant and generically
finite. For a general fixed plane pencil $x_0I_9+x_1A_1+x_2A_2$, the
map $A_3\mapsto(f_1,f_2)$ is also dominant and generically finite.
The map $A_3\mapsto f_1$ has rank $45$.
\end{proposition}
\begin{proof}
Here is an exact integer specification of the Jacobian witnesses.
Work modulo $p=1000003$. Start with $s=2026112309$ and repeatedly set
\[
 s\leftarrow1664525s+1013904223\pmod{2^{32}},\qquad
 a=1+(\lfloor s/2^{16}\rfloor\bmod100).
\]
Fill $A_1,A_2,A_3$ in that order, row by row, with the resulting entries.
Order the monomials $x_1^ax_2^bz^c$ of total degree at most nine by total
degree, then increasing $a$, then increasing $b$.
Evaluate on the $220$ points $(11+a,17+b,23+c)$ in the same order.
The ordinary monomial evaluation matrix is invertible modulo $p$.
At these points, with $M=I_9+x_1A_1+x_2A_2+zA_3$, the derivative is
\[
 \frac{\partial\det M}{\partial(A_k)_{ij}}
 =x_k\det(M)(M^{-1})_{ji},\qquad (x_1,x_2,x_3)=(x_1,x_2,z).
\]
Interpolation gives the ordinary coefficient Jacobian with $243$ columns,
ordered by matrix and then by row. For each indicated row set, scan the
columns from left to right, taking the first nonzero available row as
pivot and eliminating below it. The selected pivot columns, in their
original order, specify a square minor. Recomputing its determinant on
the original rows gives
\[
\begin{array}{c|r|r|r}
 \text{largest normal order}&\text{rows}&\text{rank}&\text{minor modulo }p\\\hline
 0&54&54&691749\\
 1&99&99&779536\\
 2&135&135&994764\\
 3&163&163&314832
\end{array}
\]
The monic constant row is omitted. Restricting columns to the $81$
entries of $A_3$, the $45$ rows of normal order one have a nonzero minor
$617711$; the $81$ rows of normal orders one and two have determinant
$900171$.
These calculations use ordinary coefficient interpolation; both inverse
identities for the evaluation matrix and every matrix inverse are
checked. The complete point, row and column lists, and a scalar
determinant reconstruction are specified by
\emph{Nonic Coefficient Projection Certificate}, available with its certificate
through the \href{\workbenchurl}{workbench}.

The minors prove algebraic independence in characteristic zero.
The monic determinant variety is irreducible of dimension $163$; hence
the first projection is dominant with finite generic function-field
extension. The same argument applies to the $81$-dimensional space of
$A_3$ for a general fixed plane pencil. The normal-order-one map is linear
in $A_3$, so its nonzero $45$-row minor gives the final assertion.
\end{proof}

For a smooth plane nonic, the inequivalent plane representations form
the complement of the theta divisor in $\operatorname{Pic}^{27}$ of the
curve \cite[Propositions 3.1 and 3.3, author-version pp.~9--10]{Beauville}.
This space has dimension $28$. After choosing a plane representation,
the prescribed $f_1$ imposes $45$ linear conditions on $A_3$, leaving
$36$ affine variables. Prescribing $f_2$ gives $36$ quadratic equations
in those variables. Proposition~\ref{prop-iii-prop-nonic-four-normal-coefficients}
shows that their generic solution set is finite, with at most $2^{36}$
isolated solutions counted with multiplicity by B\'ezout.
After $f_0,f_1,f_2$ have been prescribed, the determinant family has
relative dimension $28$; the $28$ coefficients of $f_3$ cut it generically
finitely. The remaining $56$ coefficients can then be checked directly.

One explicit chart diagonalizes $A_1$ with distinct ordered eigenvalues
and normalizes eight nonzero entries of $A_2$ along a spanning tree for
the residual diagonal conjugation. The fixed binary restriction of
$f_0$ determines the eigenvalues, leaving $73$ entries of $A_2$ subject
to the other $45$ coefficients of $f_0$. Eliminating the $45$ linear
conditions from $f_1$ leaves $36$ entries for $A_3$. Thus, on this chart,
the reconstruction uses $109$ variables and $45+36+28=109$ conditions
from $f_0,f_2,f_3$, followed by the final $56$ coefficient checks.
The generic-finiteness assertion rests on the minors above, not on the
equality of these counts alone.

Every plane section of a padded form $\ell Q$ is reducible. Therefore a
reconstruction chart requiring a smooth plane section excludes the
entire padded locus. Clearing a denominator from this chart can produce
an equation that also vanishes on that locus; the projection does not
by itself give a separator there.

\subsection{Hodge classes and the quartic degree}

\paragraph{The infinitesimal Hodge condition.}
For a smooth nonic $F$, write
\[
 R_F=\mathbb C[x_0,x_1,x_2,x_3]/(\partial F).
\]
The infinitesimal condition for a primitive middle class represented by
$P\in(R_F)_{14}$ is the kernel of multiplication
\[
 \mu_P:(R_F)_9\longrightarrow(R_F)_{23},
 \qquad G\longmapsto PG,
\]
whose target has dimension $56$.
This Jacobian-ring formulation is described in
\cite[\S3.3, equations (36)--(39), p.~12]{Movasati2016}.
The fact that the general linear-determinantal class has rank $56$
requires a tangent-space statement, in addition to the dimension of the
determinantal locus. Leal, Lozano Huerta, and Vite
\cite[Proposition 2.5 and proof of Corollary 2, p.~9]{LLV2024}
supply this statement. Their ACM curve construction has $H^1(L)=0$, so
sections extend along deformations of the line bundle. The incidence
tangent space modulo the curve linear system therefore equals the tangent
space to the line-bundle deformation locus. Generic smoothness of the
ACM-curve Hilbert component gives the expected tangent dimension.
For degree greater than four, their obstruction diagram and surjectivity
of the embedded-to-abstract deformation map identify the rank of cup
product with $c_1(L)$ with the component codimension.
Their Corollary 3.1 (p.~10) makes that codimension $56$ for linear nonics.
The hyperplane class extends in every embedded deformation, so removing
its contribution does not change this rank.

Full rank with an unrestricted algebraic variable $P$ is nevertheless
an open condition in the ambient smooth nonic family, and hence cannot
by itself impose the determinantal Noether--Lefschetz condition.
At the Fermat nonic the Jacobian ring is
$\mathbb C[x_0,x_1,x_2,x_3]/(x_0^8,x_1^8,x_2^8,x_3^8)$;
multiplication by $(x_0+x_1+x_2+x_3)^{14}$ from degree $9$ to degree $23$
is surjective. Indeed, each factor $\mathbb C[x]/(x^8)$ is the
eight-dimensional irreducible $\mathfrak{sl}_2$ module with raising
operator multiplication by $x$. The tensor-product decomposition
is centered in total degree $14$. Every irreducible summand meeting
degree $23$ starts in degree at most $5$, and therefore also meets
degree $9$; the fourteenth power of the raising operator maps that
degree nontrivially onto its degree-$23$ line.
Thus a construction that discards the integral class and asks only for
full infinitesimal rank loses the global restriction.

\paragraph{The quartic count and its multiplicity.}
The reduced hypersurface of linear-determinantal quartics has degree
$320112$ \cite[Theorem 2, p.~15]{LLV2024}.
The number $640224$ arises instead as a class-counted
Noether--Lefschetz coefficient. The defining theta polynomial in
\cite[\S0.6 and Corollary 2, pp.~7--8; nodal correction in \S5.6,
p.~38]{MP2012}, evaluated at
\[
 A=\sum_{n\in\mathbb Z}q^{n^2/8},\qquad
 B=\sum_{n\in\mathbb Z}(-1)^nq^{n^2/8},
\]
and divided by $2^{22}$, gives after that correction
\[
 320q^{9/8}+5016q^{12/8}+76950q^{16/8}
 +136512q^{17/8}+640224q^{20/8}
\]
through exponent $20/8$, apart from the constant term.
These coefficients follow by finite integer convolution, since only
$|n|\le4$ can contribute in this range.
The relevant quartic lattice has matrix
$\left(\begin{smallmatrix}4&6\\6&4\end{smallmatrix}\right)$ and
discriminant $20$. It has two relevant divisor classes, exchanged by
the dual representation. There is no lower-discriminant overlap in this
coefficient: the only possible proper square quotient is $20/4=5$,
which is not a square modulo eight. The reduced degree is consequently
$640224/2=320112$. The $q^{12/8}$ coefficient here is computed directly from the
defining theta polynomial in the cited version. This quartic coefficient does not provide an equation
for determinant nonics.

\begin{corollary}[The complete four-row quartic correction]
\label{cor-iii-quartic-multiplicities}
Put $D=320112$. For every $d\ge0$ and every partition
$\lambda\vdash4d$ with at most four rows, append zeros to obtain
four parts. Then
\[
 K_4(\lambda)=a_\lambda(d,4)
      -a_{\lambda-(D,D,D,D)}(d-D,4),
\]
where the second term is zero if $d<D$ or $\lambda_4<D$.
In particular the entire four-row sector is ambient in every
coefficient degree below $D$, and the deficit at $(D,D,D,D)$
in degree $D$ is exactly one.
\end{corollary}
\begin{proof}
The reduced irreducible hypersurface identified above has a prime
principal ideal $(F)$ in
$A=\Sym(\Sym^4\C^4)$, with $F$ of coefficient degree $D$.
Its defining line is $\GL_4$-stable. Since scalars act on $A_D$
by $z^{4D}$, that line has character $\det^D$. Multiplication by
$F$ therefore gives the equivariant exact sequence
\[
0\longrightarrow\det^D\otimes A_{d-D}
  \xrightarrow{\ \cdot F\ }A_d
  \longrightarrow(A/(F))_d\longrightarrow0.
\]
The first term is zero when $d<D$. Every four-variable linear
determinant is a linear substitution of $\det_4$, and every such
substitution is a limit of invertible substitutions. Conversely,
restriction to four variables sends the full determinant orbit
closure into the closed four-variable determinant image.
Thus its coordinate ideal intersected with $A$ is exactly $(F)$.
Highest-weight polynomials with at most four rows use only those
coefficient variables, so the exact sequence computes the original
orbit-closure multiplicities. Complete reducibility and the
weight shift by $(D,D,D,D)$ give the formula. When $d=D$, the
left term is the one-dimensional representation $\det^D$.
\end{proof}

\subsection{Exact padded representations versus border limits}

For comparison with first-order arcs, suppose an exact representation
has the form
\[
 zQ(x_0,x_1,x_2,z)=\det(L_0(x_0,x_1,x_2)+zA),
\]
and $q=Q|_{z=0}$ is an irreducible octic. Its coefficient of $z$ is
$q=\operatorname{tr}(\operatorname{adj}L_0\,A)$, so $L_0$ has rank eight
over the ternary fraction field. Write
$\operatorname{adj}L_0=g_0u_0v_0^t$ with primitive vectors. Then
\[
 q=g_0v_0^tAu_0,
 \qquad \deg g_0+\deg u_0+\deg v_0=8.
\]
Irreducibility gives $g_0\propto1$ or $g_0\propto q$.
If either ternary kernel vector is constant, the last column, after
constant changes of bases, is $z$ times a constant vector. Expansion
along it gives an exact size-eight representation of $Q$.
Otherwise, after transposition, the possible kernel degrees are
\[
 (1,7),\ (2,6),\ (3,5),\ (4,4).
\]
If the rank is eight everywhere on $\mathbb P^2$, the kernel and cokernel
line bundles give
\[
 0\to\mathcal O(-a-1)\to\mathcal O(-1)^9\to\mathcal O^9
 \to\mathcal O(b)\to0.
\]
Its first two Chern-character identities are
$a+b+1=9$ and $b^2-(a+1)^2=-9$, forcing $a=b=4$.
The other three cases must have a plane rank-drop locus.
This list concerns exact representations, and intersection with the
padded locus does not commute automatically with taking the determinant
image closure.

Nor does a direct comparison of the Picard groups of the two components
of $H\cup V(Q)$ control every smoothing. In a generic deformation
$zQ+tG=0$, the double curve is a plane octic of genus $21$.
The restriction of $G$ has degree $9\cdot8=72$ on that curve and has
$72$ simple zeros. At each one the total space has local equation
$xy+ts=0$, an ordinary threefold node. A semistable modification introduces
additional classes. A border argument therefore needs to control the
degenerating sheaf or the higher normal cone, as well as the divisor
classes on the two original components.

\subsection{Simple smooth factors and kernel line bundles}
\label{sec-iii-subsec-simple-surface-factor}
\begin{theorem}[A simple smooth factor of a linear determinant]
\label{thm-iii-thm-simple-surface-factor}
Let $q\in\mathbb C[x_0,x_1,x_2,x_3]$ define a smooth irreducible surface
$S$ of degree $D\ge2$, with
$\operatorname{Pic}(S)=\mathbb Z[\mathcal O_S(1)]$.
If $q$ occurs with multiplicity one in the nonzero determinant of an
$s\times s$ matrix of homogeneous linear forms, then $s\ge2D-1$.
Other irreducible factors of the determinant may have arbitrary
multiplicities.
\end{theorem}
\begin{corollary}\label{prop-iii-prop-no-exact-picard-one-padding}
Let $Q$ define a smooth octic surface in $\mathbb P^3$ whose Picard group
is generated by the hyperplane class. For every nonzero linear form
$\ell$ and every $8\le s<15$, the form $\ell^{s-8}Q$ has no exact
size-$s$ linear determinantal representation. In particular $\ell Q$
has no exact size-nine representation. No transversality assumption
on the padding plane is required.
\end{corollary}

The exact-representation obstruction is a kernel-degree argument on a
smooth component. Sheshadri's affine version
\cite[Theorem 4.1 and its proof, pp.~9--10]{Sheshadri2026}
assumes that the entire determinant is irreducible and that its affine
cokernel is globally free of rank one. Here the Picard hypothesis instead
identifies the projective kernel line bundles on one simple component;
the remaining factors of the determinant are unrestricted.

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-simple-surface-factor}]
Write $\det M=qG$, with $q\nmid G$. At the generic point of
$S=V(q)$, the matrix has corank exactly one. Indeed, if every
$(s-1)$-minor were divisible by $q$, the determinant derivative formula
would make every partial derivative of $qG$ divisible by $q$.
Modulo $q$, these derivatives are $G\,\partial q/\partial x_i$.
At least one derivative of $q$ is nonzero of degree $D-1$, a
contradiction. In particular the adjugate is nonzero on $S$.

Regard the restricted matrix as
\[
 M_S:\mathcal O_S^s\longrightarrow\mathcal O_S(1)^s.
\]
Its rank-one kernel $K$ is a line bundle. To verify this at a closed
point, its image is torsion-free, since it is a subsheaf of a locally
free sheaf on the integral smooth surface. The image consequently has
depth at least one. The exact sequence
\[
 0\longrightarrow K\longrightarrow\mathcal O_S^s
 \longrightarrow\operatorname{im}M_S\longrightarrow0
\]
gives depth at least two for $K$. A maximal Cohen--Macaulay module over
the regular local ring of a smooth surface is free
\cite[Lemma 10.106.6, Tag 00NT]{StacksProject}.
At codimension-one points the same conclusion follows over a discrete
valuation ring. Thus $K$ is locally free of rank one everywhere.
Applying the argument to $M^{\mathsf T}$ gives a second line bundle $K'$.
The Picard hypothesis writes these as
\[
 K=\mathcal O_S(-a),\qquad K'=\mathcal O_S(-b).
\]
Their inclusions are nonzero vectors
\[
 u\in H^0(S,\mathcal O_S(a))^s,
 \qquad v\in H^0(S,\mathcal O_S(b))^s.
\]
Negative powers of the ample hyperplane bundle have no sections, so
$a,b\ge0$.

Every entry of $u$ lifts to a degree-$a$ homogeneous polynomial on
$\mathbb P^3$. The hypersurface restriction sequence proves this:
\[
 0\to\mathcal O_{\mathbb P^3}(a-D)
 \to\mathcal O_{\mathbb P^3}(a)
 \to\mathcal O_S(a)\to0,
\]
since $H^1(\mathbb P^3,\mathcal O(k))=0$ for every integer $k$.
For a lifted vector $U$, every entry of $MU$ is divisible by $q$.
If $a\le D-2$, those entries have degree less than $D$ and are zero.
The nonzero determinant makes $M$ invertible over the rational-function
field, so $U=0$, contrary to $u\ne0$. The transposed argument is identical.
Hence
\begin{equation}\label{eq-iii-eq-simple-factor-kernel-degrees}
 a\ge D-1,\qquad b\ge D-1.
\end{equation}

Each column of $\operatorname{adj}M|_S$ is a global section of
$K(s-1)=\mathcal O_S(s-1-a)$. Therefore it factors globally as
\[
 \operatorname{adj}M|_S=u\,w^{\mathsf T},
 \qquad w\in H^0(S,\mathcal O_S(s-1-a))^s.
\]
The other adjugate identity gives $w^{\mathsf T}M_S=0$.
One can cancel $u$ on its nonvanishing open set and extend the resulting
identity between sections of a locally free sheaf, or use directly that
the kernel inclusion is injective as a sheaf map. Factoring $w$ through
the transposed kernel now gives
\[
 w=g v,
 \qquad 0\ne g\in H^0(S,\mathcal O_S(s-1-a-b)).
\]
This is a global factorization through the kernel line bundles; no
rational section with unchecked poles is used. Nonvanishing implies
$s-1\ge a+b$. Together with
\eqref{eq-iii-eq-simple-factor-kernel-degrees}, this proves $s\ge2D-1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{prop-iii-prop-no-exact-picard-one-padding}]
The octic occurs with multiplicity one in each product
$\ell^{s-8}Q$. Theorem~\ref{thm-iii-thm-simple-surface-factor} requires $s\ge15$.
\end{proof}

The argument concerns a matrix representing the polynomial itself.
It gives no matrix at a limit point of the determinant image, so it
does not exclude the padded form from the determinant orbit closure.

\subsection{Restrictions on determinant limits at every arc order}
\label{sec-iii-sec-all-order-geometric-boundary}
\begin{corollary}[Restrictions on every padded nonic limit]
\label{cor-iii-cor-padded-nonic-boundary}
Let $Q$ be a smooth octic with
$\operatorname{Pic}(V(Q))=\mathbb Z[\mathcal O_{V(Q)}(1)]$, and let
$\ell=0$ be a transverse plane. If $\ell Q\in\mathcal D_9$, it admits
a formal matrix arc whose first nonzero determinant coefficient is
proportional to $\ell Q$ and whose nonzero center $A_0$ has closed
$\operatorname{SL}_9\times\operatorname{SL}_9$ orbit and determinant zero.
The center has no constant subspaces $U,W\subset\mathbb C^9$ with
$\dim U>\dim W$ and $A_iU\subset W$ for all four coefficient matrices.

If the center has generic rank eight, its cofactor ideal
$J=I_8(A_0)$ has height at most two. At every homogeneous height-two
prime $\mathfrak p$ for which $JR_{\mathfrak p}$ has height two and
one primitive kernel vector has a unit coordinate there, one has
\[
                         \ell\in JR_{\mathfrak p}.
\]
If, in addition, the cofactor gcd is constant and the two primitive
kernel bases share no curve, both kernels have degree four. Their
height-two unmixed ideals are $(\ell,h_u)$ and $(\ell,h_v)$, with
coprime plane forms of equal degree in $\{1,2,3,4\}$.
These conclusions hold at arbitrary first nonzero arc order. They do
not classify centers of generic rank at most seven, divisorial
cofactor loci, or curve components where both kernel vectors vanish.
\end{corollary}

Write \(R=\mathbb C[x_0,x_1,x_2,x_3]\) and
\(V_n=\operatorname{Mat}_n(\mathbb C)^4\).  We regard a point of \(V_n\)
as an \(n\times n\) matrix of linear forms.  The determinant map is
\(\Delta:V_n\to R_n\).  A formal arc with nonzero determinant has an
expansion
\[
 A(t)=A_0+tA_1+t^2A_2+\cdots,\qquad
 \Delta(A(t))=t^rF+O(t^{r+1}),\quad F\ne0.
\]
The following results concern this first nonzero coefficient, with
no bound on \(r\).  They distinguish restrictions on specified arc
centers from exclusion of a form from the full determinant closure.

\begin{theorem}[High cofactor height]
\label{thm-iii-thm-high-cofactor-all-order}
Let \(A_0\in V_n\), \(n\ge2\), have generic matrix rank \(n-1\), and
assume
\[
             \operatorname{ht}I_{n-1}(A_0)\ge3.
\]
Then \(n=2k+1\) is odd and \(A_0\) is constant left-right equivalent
to an alternating pencil whose submaximal Pfaffian ideal \(I\)
has height three.  The full determinant coefficient base scheme is
smooth at \(A_0\), of dimension \(3n^2-2n-1\), and its coefficient
differential has rank \((n+1)^2\).

After the same constant equivalence, every leading coefficient
of an arc through \(A_0\) belongs to \((I^2)_n\).
Consequently it cannot equal \(\ell^eQ\) if \(1\le e<k\) and \(Q\)
defines a smooth degree-\((n-e)\) surface transverse to the plane
\(\ell=0\).
\end{theorem}

\begin{proof}
We first prove the constant equivalence.  Choose primitive homogeneous
right and left kernel vectors \(u,v\), of degrees \(a,b\).  Unique
factorization gives
\[
 \ker_R A_0=Ru,\qquad
 \operatorname{adj}(A_0)=g\,uv^t.
\]
Indeed, a rational multiple of a primitive polynomial vector can
have polynomial coordinates only if that multiple is polynomial.
Applying this observation first to adjugate columns and then to its
rows gives the displayed factorization.  A nonconstant factor of
\(g\) would divide every cofactor, contrary to the height hypothesis.
Absorbing a nonzero scalar, we therefore have
\[
 a+b=n-1,\qquad
 I_{n-1}(A_0)=I_uI_v,\qquad
 \operatorname{ht}I_u,\operatorname{ht}I_v\ge3.
\]

Put \(C=\operatorname{coker}A_0\).  The exact sequence
\[
 0\longrightarrow R(-a-1)\xrightarrow{u}R(-1)^n
 \xrightarrow{A_0}R^n\longrightarrow C\longrightarrow0
\]
shows that \(C_{\mathfrak p}\) has depth at least
\(\operatorname{ht}\mathfrak p-2\) at primes of height at least three.
At every prime of height one or two, a cofactor is a unit; an
invertible \((n-1)\)-block and the zero determinant show that
\(C_{\mathfrak p}\) is free of rank one.  Thus no nonzero prime is
associated to \(C\), so \(C\) is torsion-free.  The map induced by
\(v^t\) is consequently an injection \(C\hookrightarrow R(b)\)
with image \(I_v(b)\).  Adjoining this ideal to \(R\) gives
\begin{equation}
\label{eq-iii-eq-all-order-kernel-resolution}
 0\longrightarrow R(-n)\longrightarrow R(-b-1)^n
 \xrightarrow{A_0}R(-b)^n\longrightarrow R
 \longrightarrow R/I_v\longrightarrow0.
\end{equation}
The Hilbert numerator is
\[
 H(z)=1-nz^b+nz^{b+1}-z^n.
\]
Since \(\dim R/I_v\le1\), it is divisible by \((1-z)^3\).
The identity \(H''(1)=n(2b-(n-1))\) gives
\(a=b=k=(n-1)/2\).  In particular \(k\ge1\), so
\eqref{eq-iii-eq-all-order-kernel-resolution} is
minimal.  Its length is three and its last free module has rank one.
It follows that \(I_v\) is a grade-three Gorenstein ideal.

The converse structure theorem of Buchsbaum and Eisenbud
\cite[Theorem~2.1(2), pp.~456--457; proof pp.~465--466]{BE1977}
now makes the middle differential of the localized minimal
resolution alternating after invertible changes of basis over
\(R_{\mathfrak m}\), where
\(\mathfrak m=(x_0,x_1,x_2,x_3)\).
For clarity, the applicable step uses the perfect product pairing
between the middle terms of a Gorenstein resolution
\cite[Proposition~1.1 and Theorem~1.5, pp.~451--455]{BE1977}.
After identifying those terms as duals, the differential product
rule and graded commutativity make the middle map alternating.
Taking the linear part of the local changes of basis replaces them
by their invertible constant terms.  Since \(A_0\) is homogeneous
linear, this proves constant left-right equivalence.  Cofactor
ideals are preserved by such changes, and for an odd alternating
matrix the cofactor ideal is the square of the submaximal Pfaffian
ideal.  Hence that ideal \(I\) has height three.

It remains to prove the smoothness and all-order assertions for an
alternating \(A_0\).  Let \(p=(p_1,\ldots,p_n)^t\) be its signed
degree-\(k\) Pfaffians.  The height-three Pfaffian resolution is
\begin{equation}
\label{eq-iii-eq-all-order-pfaffian-resolution}
 0\longrightarrow R(-n)\longrightarrow R(-k-1)^n
 \xrightarrow{A_0}R(-k)^n\xrightarrow{p^t}I
 \longrightarrow0.
\end{equation}
This is the forward part of the same structure theorem
\cite[pp.~463--464]{BE1977}.  In particular the entries \(p_i\) are
linearly independent over \(\mathbb C\), and the vector \(p\)
spans the fraction-field kernel of \(A_0\).

If a constant matrix \(D\) satisfies \(A_0D=D^tA_0\), then
\(Dp=\alpha p\) for a rational function \(\alpha\).  The
characteristic polynomial of \(D\) annihilates \(\alpha\).
Since it splits over \(\mathbb C\), \(\alpha\) is a constant
eigenvalue.  Independence of the \(p_i\) therefore gives
\(D=\alpha I_n\).  The differential of
\[
 \operatorname{GL}_n\times\operatorname{Alt}_n(R_1)
       \longrightarrow V_n,\qquad (L,B)\longmapsto LB
\]
has a one-dimensional kernel at \((I_n,A_0)\).  Its image closure
\(\mathcal B\) is irreducible of dimension
\begin{equation}
\label{eq-iii-eq-all-order-base-dimension}
 n^2+4\binom n2-1=3n^2-2n-1;
\end{equation}
the scalar action \((L,B)\mapsto(cL,c^{-1}B)\) gives the matching
upper bound.  Every point of \(\mathcal B\) has zero determinant.

We compute the square-ideal degree needed for the differential by an
explicit free complex. Write $\operatorname{Alt}_n$, $\operatorname{End}_n$,
and $\operatorname{SymMat}_n$ for the constant spaces of alternating,
arbitrary, and symmetric $n\times n$ matrices. Consider
\begin{equation}\label{eq-iii-eq-pfaffian-square-resolution}
\begin{split}
0\longrightarrow&\ \operatorname{Alt}_n\otimes R(-n-1)\nobreak\\
 \xrightarrow{d_3}&\ (\operatorname{End}_n/\mathbb C I_n)\otimes R(-n)\nobreak\\
 \xrightarrow{d_2}&\ \operatorname{SymMat}_n\otimes R(-(n-1))
 \xrightarrow{d_1}R,
\end{split}
\end{equation}
where
\[
 d_3(Y)=[YA_0],\qquad d_2([X])=A_0X-X^tA_0,
 \qquad d_1(S)=p^tSp.
\]
The scalar quotient makes $d_2$ well defined, and its output is
symmetric. The identities $A_0p=0$ and $A_0^t=-A_0$ give
$d_1d_2=0$ and $d_2d_3=0$. The image of $d_1$ is $I^2$:
diagonal matrices give $p_i^2$, while symmetric off-diagonal matrices
give $2p_ip_j$.

We verify exactness, so that this calculation does not depend on an
assumption about reduced base points. Outside $V(I)$, the matrix
$A_0$ has rank $n-1$. Over each residue field it is congruent to
$\operatorname{diag}(J,0)$ with $J$ invertible and alternating.
The image of $d_2$ then consists of all symmetric matrices with
bottom-right entry zero. For example, a symmetric top-left block
$S$ is obtained from $X_{11}=\tfrac12J^{-1}S$, and the top-right
column is $JX_{12}$ and is arbitrary. Hence
\[
 \rank d_2=\frac{n(n+1)}2-1.
\]
The first map is injective there. If $YA_0$ is scalar, applying it
to a nonzero kernel vector makes the scalar zero. The alternating
matrix $Y$ then kills an $(n-1)$-dimensional space, so it has rank
at most one. Its rank is even, and therefore $Y=0$.
Thus $\rank d_3=n(n-1)/2$, while $\rank d_1=1$.

These are the expected ranks of the complex. Every rank-drop
locus is contained in the height-three set $V(I)$, so the
corresponding maximal nonzero minor ideals have grade at least
three, or are the unit ideal. They meet the acyclicity bounds
$3,2,1$. The Buchsbaum--Eisenbud criterion
\cite[Proposition~10.102.9, Tag~00N1]{StacksProject} proves that
\eqref{eq-iii-eq-pfaffian-square-resolution} resolves $R/I^2$ after its
cokernel is appended. In degree $n$, its first module is zero,
and consequently
\begin{equation}\label{eq-iii-eq-all-order-square-dimension}
             \dim(I^2)_n
             =4\binom{n+1}{2}-(n^2-1)=(n+1)^2.
\end{equation}
This explicit square-ideal calculation is consistent with the
general syzygeticity theorem for height-three Gorenstein ideals
in \citet[Corollary~1.2, pp.~205--206, and the Example on p.~209]{SV1981}.

The adjugate identity gives
\[
 d\Delta_{A_0}(B)=p^tBp,\qquad
            \operatorname{im}d\Delta_{A_0}=(I^2)_n.
\]

Choose \((n+1)^2\) determinant coefficients with independent
differentials at \(A_0\).  Their common zero scheme \(X\) is smooth
of dimension \eqref{eq-iii-eq-all-order-base-dimension} near \(A_0\),
and contains \(\mathcal B\).
The local ring of \(X\) is a regular domain, and a nonzero ideal in
it has positive height.  Since \(\mathcal B\) has the same local
dimension, its local ideal in \(X\) is zero.  Every remaining
determinant coefficient vanishes on \(\mathcal B\), so belongs to
the ideal of the selected coefficients in the ambient local ring.
These selected coefficients therefore generate the full base ideal.

For an arbitrary arc through \(A_0\), express all coefficient
functions as regular linear combinations of the selected ones.
At their first nonzero \(t\)-order, the coefficient matrix is
replaced by its value at \(A_0\).  Its image is precisely the
differential image.  Hence the leading form lies in \((I^2)_n\),
regardless of how many earlier orders vanish.

Finally suppose that this form is \(F=\ell^eQ\) under the stated
smoothness and transversality assumptions.  The homogeneous Euler
identity and a local calculation give the equality of ideal sheaves
\begin{equation}
\label{eq-iii-eq-all-order-padded-jacobian}
 \widetilde{J_F}
     =\ell^{e-1}(\ell,Q)\mathcal O_{\mathbb P^3}.
\end{equation}
At the intersection, \(\ell,Q\) are independent regular parameters.
On the plane away from \(Q\), the remaining factor is a unit; on
\(Q\) away from the plane, smoothness makes the remaining Jacobian
ideal the unit ideal; and outside their union Euler's identity
again gives the unit ideal.  These stalk calculations establish
\eqref{eq-iii-eq-all-order-padded-jacobian} everywhere.
Since \(F\in I^2\), differentiation gives \(J_F\subset I\).
The resolution \eqref{eq-iii-eq-all-order-pfaffian-resolution} makes
\(I\) saturated, so the section \(\ell^e\) of the right side of
\eqref{eq-iii-eq-all-order-padded-jacobian} belongs to \(I_e\).
But \(I\) is generated in degree \(k>e\), and \(I_e=0\).
This is the required contradiction.
\end{proof}

For nonics the dimensions in the theorem are \(224\) and \(100\).
It excludes a smooth transverse plane times octic at every arc
order whenever the center has generic rank eight and cofactor
height at least three.  It uses no Picard-rank hypothesis.

\begin{proposition}[A closed semistable center]
\label{prop-iii-prop-closed-semistable-center}
Every point of the projective quaternary determinant closure admits
an arc representation with a nonzero center whose affine
\(\operatorname{SL}_n\times\operatorname{SL}_n\)-orbit is closed.
The center has no pair of constant subspaces \(U,W\subset\mathbb C^n\)
with \(\dim U>\dim W\) and \(A_iU\subset W\) for all four matrices.
If the target has no exact size-\(n\) representation, the center
is a null pencil.
\end{proposition}

\begin{proof}
We verify the generic stability needed for Mumford's valuative
lemma \cite[Lemma~5.3, p.~93]{Mumford1977}.
Let \(D=\operatorname{diag}(1,\ldots,n)\), and let \(P\) be the cyclic
permutation matrix.  The tuple \((I,D,P,0)\) has finite stabilizer:
a matrix commuting with \(D\) and \(P\) is scalar, and determinant
one leaves only \(n\)-th roots of unity.
Its orbit is closed.  To see this directly, for a matrix \(B\) with
characteristic polynomial \(\prod_{j=1}^n(z-j)\), put
\[
 E_j(B)=\prod_{i\ne j}\frac{B-iI}{j-i}.
\]
The simultaneous conjugacy orbit of \((D,P)\) is cut out by
\[
 \chi_B(z)=\prod_{j=1}^n(z-j),\quad C^n=I,\quad
 E_i(B)CE_j(B)=0\quad\text{for }i\not\equiv j+1\pmod n.
\]
Diagonalizing \(B\), these equations make \(C\) cyclic with
nonzero cyclic entries of product one; a diagonal conjugation makes
them all one.  The full left-right orbit is described by
\(\det A_0=1\), \(A_3=0\), and these closed equations for
\((A_0^{-1}A_1,A_0^{-1}A_2)\).  The inverse is regular on
\(\det A_0=1\).  This proves the closed-orbit assertion.

The stable locus is consequently a nonempty dense open cone
\cite[Table~1.1 and the paragraph preceding Proposition~1.3,
pp.~41--43]{Mumford1977}.  It meets the nonzero determinant locus.
Let \(U\subset\mathbb P(V_n)\) be the projectivization of their
intersection, where \(V_n=\operatorname{Mat}_n(R_1)\).
The closure of the graph of the determinant map
\(U\longrightarrow\mathbb P(R_n)\) in
\(\mathbb P(V_n)\times\mathbb P(R_n)\) has a proper surjective
projection to the projective determinant closure.  A curve through a point above
the prescribed target, with generic point in that graph, followed
by normalization and completion, gives a stable generic pencil
over \(\mathbb C((t))\).

Mumford's lemma applies to this stable generic vector.  After a
finite extension, a group element and scalar make it integral with
a nonzero closed-orbit specialization.  The group action preserves
the determinant, and the scalar multiplies it by its \(n\)-th power.
Thus the projective determinant limit is preserved.  If the
specialized determinant were nonzero it would give an exact
representation of the target, proving the final assertion.

It remains to exclude a shrinking pair \(U,W\).  Put
\(k=\dim U>l=\dim W\), and choose bases putting them first.
All four matrices have zero lower-left \((n-l)\times k\) block.
Use determinant-one one-parameter subgroups with left weights
\(n-l,-l\) on \(W,W^\perp\), and right weights \(n-k,-k\) on
\(U,U^\perp\).  In the action \(gA_ih^{-1}\), every possibly
nonzero block has positive weight, respectively
\(k-l,n+k-l,k-l\).  Hence the tuple tends to zero, contradicting
its nonzero closed orbit.
\end{proof}

\begin{theorem}[A local cofactor constraint at every order]
\label{thm-iii-thm-local-cofactor-all-order}
Let \(A_0\) be an \(n\times n\) matrix over \(R\) of generic rank
\(n-1\), put \(J=I_{n-1}(A_0)\), and let \(\mathfrak p\) be a
homogeneous height-two prime.  Suppose that
\(JR_{\mathfrak p}\) has height two and that one primitive left
or right kernel vector has a unit coordinate in \(R_{\mathfrak p}\).
Then every first nonzero determinant coefficient of every formal
matrix arc through \(A_0\) belongs to \(JR_{\mathfrak p}\).
There is no assumption on the residue rank at \(\mathfrak p\).
\end{theorem}

\begin{proof}
Write \(T=R_{\mathfrak p}\).  Transpose if necessary and complete
the unimodular left-kernel row to an invertible matrix over \(T\).
A fixed row operation makes the last row of the constant matrix
zero.  It preserves \(JT\) and multiplies every determinant
coefficient by a fixed unit.  Write the new constant matrix as
\(\binom{B}{0}\), with \(B\) of size \((n-1)\times n\).
The entries of its signed maximal-minor row \(c\) generate \(JT\),
and \(cB^t=0\).

We claim that every relation on \(c\) comes from a row of \(B\).
Over the fraction field, a row \(q\) with \(cq^t=0\) has a unique
expression \(q=hB\), because \(B\) has rank \(n-1\).
At each height-one prime of the UFD \(T\), a maximal minor of
\(B\) is a unit: otherwise \(JT\) would be contained in that
height-one prime.  Solving for \(h\) with this square submatrix
shows that every coordinate of \(h\) is regular there.  A reduced
fraction over a UFD that is regular at every height-one prime
has no nonunit denominator.  Therefore \(h\) belongs to \(T^{n-1}\),
and
\begin{equation}
\label{eq-iii-eq-all-order-local-syzygies}
                    \ker c=\operatorname{im}B^t.
\end{equation}
This directly proves the Hilbert--Burch syzygy statement needed
here, without a hypothesis on an \((n-2)\)-minor.

Let \(B(t)\) be the evolving top block, and let the determinant
start in order \(r\).  If the bottom row has been made zero
through order \(j-1\), write its order-\(j\) coefficient as \(q_j\).
For \(j<r\), the order-\(j\) determinant coefficient is
\(cq_j^t=0\).  By \eqref{eq-iii-eq-all-order-local-syzygies},
\(q_j=h_jB\) for a row
\(h_j\in T^{n-1}\).  Subtracting \(t^jh_jB(t)\) from the
bottom row has determinant one and removes this coefficient.
After the finite sequence \(j=1,\ldots,r-1\), the leading
coefficient is \(cq_r^t\in JT\).  Undoing the fixed unit
multiplier preserves membership.
\end{proof}

\begin{lemma}[Primitive kernel curves]
\label{lem-iii-lem-primitive-kernel-curve-degree}
Let \(Q\) define a smooth degree-\(D\) surface with
\(\operatorname{Pic}(Q)=\mathbb Z[\mathcal O_Q(1)]\).
The common zero set of a primitive homogeneous vector of degree
\(a<D\) contains no curve lying on \(Q\).
\end{lemma}

\begin{proof}
An irreducible curve on the smooth surface is an effective Cartier
divisor of class \(kH\), \(k>0\).
If all vector entries vanish on it, their nonzero restrictions
are multiples of its defining section of \(\mathcal O_Q(k)\);
in particular \(k\le a\).  The hypersurface sequence and
\(H^1(\mathbb P^3,\mathcal O(j))=0\) lift that section and the
quotient sections to polynomials.  The resulting polynomial
divisibilities hold exactly, because their differences have degree
\(a<D\) and vanish on \(Q\).  A common factor of positive degree
contradicts primitivity.
\end{proof}

\begin{corollary}[Nonic cofactor curves]
\label{cor-iii-cor-nonic-cofactor-curves-all-order}
Let \(A_0\) be a semistable nonic null pencil of generic rank eight.
Let \(Q\) be a smooth Picard-rank-one octic as in
Lemma~\ref{lem-iii-lem-primitive-kernel-curve-degree}.  If an arc through
\(A_0\) has leading determinant \(\ell Q\), then
\begin{equation}
\label{eq-iii-eq-all-order-nonic-curve-membership}
                 \ell\in I_8(A_0)R_{\mathfrak p}
\end{equation}
at every height-two cofactor component where the localized
cofactor ideal has height two and one primitive kernel is a unit.
\end{corollary}

\begin{proof}
Write \(\operatorname{adj}(A_0)=g\,uv^t\), with primitive
kernel degrees \(a,b\).  Semistability excludes a constant right
kernel and a constant left kernel by the shrinking-subspace
criterion.  Since \(a+b+\deg g=8\), it follows that
\(1\le a,b\le7\).  At a component in the statement, \(g\) is a
unit; otherwise it would give a height-one component of the
localized full cofactor ideal.  The opposite kernel vanishes on
the curve.  Lemma~\ref{lem-iii-lem-primitive-kernel-curve-degree} shows
that this curve is not contained in \(Q\), so \(Q\) is a unit in
\(R_{\mathfrak p}\).  Apply Theorem~\ref{thm-iii-thm-local-cofactor-all-order}
and divide by that unit.
\end{proof}

The unit-kernel hypothesis cannot be removed.  The homogeneous
linear arc
\[
 \begin{pmatrix}
 tz&x&y\\-x&0&tz\\-y&-tz&0
 \end{pmatrix}
 \quad\text{has determinant }t^3z^3.
\]
Its center has cofactor ideal \((x,y)^2\), but both primitive
kernels are \((0,-y,x)^t\).  At \((x,y)\) neither kernel is a
unit, and the leading coefficient is outside the cofactor ideal.
This example does not have a smooth padded target.
The local theorem allows residue rank below \(n-2\): the center
\[
 \begin{pmatrix}x&y&0\\0&x&y\\0&0&0\end{pmatrix}
\]
has a unit left kernel and cofactor ideal \((x,y)^2\), but its
residue rank at \((x,y)\) is zero, rather than \(n-2=1\).
Theorem~\ref{thm-iii-thm-local-cofactor-all-order} applies to this center.

Together these statements permit a putative padded nonic limit
to be centered at a closed semistable null pencil, exclude all
generic-rank-eight centers of cofactor height at least three,
and impose \eqref{eq-iii-eq-all-order-nonic-curve-membership} on the indicated
curve components of the
remaining centers.  Centers of generic rank at most seven,
divisorial cofactor loci, and components where both primitive
kernels vanish are not classified by these arguments.
The local row operations also need not preserve global linear
entries, so the local constraint is not a construction of a
global pencil arc.  No separating equation or multiplicity
inequality follows from these boundary restrictions alone.

\subsection{Balanced primitive centers at arbitrary determinant order}
\label{sec-iii-subsec-all-order-balanced-centers}

\begin{theorem}\label{thm-iii-thm-all-order-balanced-center}
Let $A_0\in\operatorname{Mat}_9(R_1)$ be a null pencil of generic rank
eight, where $R=\mathbb C[x_0,x_1,x_2,x_3]$. Suppose it has no constant
left or right kernel, and suppose
\[
 \operatorname{adj}(A_0)=uv^t
\]
for primitive homogeneous right and left kernel vectors whose projective
base loci share no curve component. Let $Q$ be a smooth octic with
$\operatorname{Pic}(V(Q))=\mathbb Z[\mathcal O_{V(Q)}(1)]$, and suppose
$V(\ell)$ meets $V(Q)$ transversely. If an arc of homogeneous linear
matrices through $A_0$ has leading determinant $\ell Q$, at any positive
order, then $\deg u=\deg v=4$. The height-two unmixed parts of their
component ideals have the form
\[
 J_u=(\ell,h_u),\qquad J_v=(\ell,h_v),
\]
where $h_u,h_v$ are plane forms of the same degree
$e\in\{1,2,3,4\}$ and have no common component. The unmixed parts retain
the generic multiplicities of the base curves; isolated or embedded
points of the full kernel ideals are allowed.
\end{theorem}

\begin{proof}
Put $a=\deg u$ and $b=\deg v$, so $a+b=8$. The absence of constant
kernels gives $1\le a,b\le7$.

Let $\mathfrak p$ be a height-two prime containing $I_u$. By the
no-common-curve hypothesis, $v$ has a unit component in
$T=R_{\mathfrak p}$. The full cofactor ideal is $I_uI_v$, and its
localization is $I_uT$, of height two. Theorem~\ref{thm-iii-thm-local-cofactor-all-order}
gives $\ell Q\in I_uT$. By
Lemma~\ref{lem-iii-lem-primitive-kernel-curve-degree}, the corresponding curve
is not contained in $V(Q)$, so $Q$ is a unit and $\ell\in I_uT$.
The same argument applies to every base curve of $v$.

Intersecting these localized ideals back in $R$ gives the height-two
unmixed parts $J_u,J_v$, including their generic multiplicities. Both
contain $\ell$. Modulo $\ell$, an unmixed height-one ideal of the UFD
$R/(\ell)$ is principal, so they are $(\ell,h_u)$ and $(\ell,h_v)$.
Allow $h=1$ when the corresponding curve part is empty, and write their
degrees as $\delta_u,\delta_v$. At least one entry of each primitive
vector is not divisible by $\ell$. Reduction of that entry modulo
$\ell$ gives
\begin{equation}\label{eq-iii-eq-all-order-balanced-degree-bounds}
 0\le\delta_u\le a,\qquad 0\le\delta_v\le b.
\end{equation}
The forms $h_u,h_v$ have no common component by hypothesis.

Primitivity gives $\ker_R A_0=Ru$. The complex
\begin{equation}\label{eq-iii-eq-all-order-balanced-kernel-complex}
 0\longrightarrow R(-9)\xrightarrow{u}R(-b-1)^9
 \xrightarrow{A_0}R(-b)^9\xrightarrow{v^t}R
\end{equation}
is exact at its two left terms. Let $T_b$ be its homology at
$R(-b)^9$. It has no height-one support, because a cofactor is a unit
at every height-one prime.

We compute its generic curve lengths. At a height-two prime where $u$
is a unit, splitting its injection leaves a free resolution of
$\operatorname{coker}A_0$ of length at most one. This cokernel has depth
at least one, so its finite-length submodule $(T_b)_{\mathfrak p}$ is
zero. At a base curve of $u$, the vector $v$ is a unit. The quotient
onto its rank-one ideal image is then free and splits. Dualizing
\[
 0\longrightarrow R(-a-1)\xrightarrow{u}R(-1)^9
 \xrightarrow{A_0}R^9\longrightarrow\operatorname{coker}A_0
 \longrightarrow0
\]
gives
$\operatorname{Ext}^2_R(\operatorname{coker}A_0,R)
 =(R/I_u)(a+1)$.
For a finite-length module over a regular local ring of dimension two,
its second Ext has the same length: a Koszul resolution proves this
for the residue field, and a composition series proves the general case
\cite[Lemma~47.16.4, Tag~0A7Q; Lemma~57.11.2, Tag~0G02]{StacksProject}.
Hence
\[
 \operatorname{length}(T_b)_{\mathfrak p}
 =\operatorname{length}(R/I_u)_{\mathfrak p}.
\]
Summing the generic lengths times the degrees of the curve components
shows that $T_b$ has curve degree $\delta_u$. Embedded or isolated
points do not affect this degree.

Taking the Euler characteristic of
\eqref{eq-iii-eq-all-order-balanced-kernel-complex} gives
\[
 \frac{1-9z^b+9z^{b+1}-z^9}{(1-z)^4}
 =\operatorname{Hilb}(R/I_v;z)-\operatorname{Hilb}(T_b;z).
\]
The numerator has second derivative $18(b-4)$ at one. Comparing the
coefficients of $(1-z)^{-2}$ yields
\begin{equation}\label{eq-iii-eq-all-order-balanced-curve-difference}
 \delta_v-\delta_u=9(b-4).
\end{equation}
Transpose if necessary so that $a\le b$. If $b\ge5$, the right side
is at least nine, whereas the left side is at most $\delta_v\le b\le7$.
Thus $a=b=4$, and $\delta_u=\delta_v=e\le4$.
If $e=0$, both primitive kernel ideals have height at least three,
so their product is the full cofactor ideal of height at least three.
Theorem~\ref{thm-iii-thm-high-cofactor-all-order} excludes the leading form
$\ell Q$ under the stated transversality hypothesis. Therefore $e>0$,
which proves the assertion.
\end{proof}

Semistability implies the absence of constant kernels, by the
shrinking-subspace argument in Proposition~\ref{prop-iii-prop-closed-semistable-center}.
At arbitrary order the no-common-curve condition is an explicit
hypothesis. The theorem does not assert
$Q\bmod\ell\in(h_u,h_v)$: local cofactor membership at generic curve
points does not supply global membership in $I_uI_v$.

\begin{proof}[Proof of Corollary~\ref{cor-iii-cor-padded-nonic-boundary}]
Corollary~\ref{prop-iii-prop-no-exact-picard-one-padding} excludes an exact
representation. Proposition~\ref{prop-iii-prop-closed-semistable-center}
therefore gives a closed semistable null center.
Theorem~\ref{thm-iii-thm-high-cofactor-all-order}, with $n=9$, $k=4$, and
$e=1$, excludes cofactor height at least three at generic rank eight.
The local membership is
Corollary~\ref{cor-iii-cor-nonic-cofactor-curves-all-order}.
When the cofactor gcd is constant and the two kernel bases share no
curve, Theorem~\ref{thm-iii-thm-all-order-balanced-center} proves the final
quartic-kernel assertion.
\end{proof}

\subsection{First-order padded limits and primitive kernel curves}
\label{sec-iii-subsec-first-order-boundary}
\begin{theorem}[First-order padded determinant limits]\label{thm-iii-thm-first-order-boundary}
Let $R=\mathbb C[x_0,x_1,x_2,x_3]$, let $\ell\in R_1$ be nonzero, and let
$Q\in R_8$ define a smooth surface with
$\operatorname{Pic}(V(Q))=\mathbb Z[\mathcal O_{V(Q)}(1)]$.
Suppose that $H=V(\ell)$ meets $V(Q)$ transversely and that
\[
 M(t)=L+tB+t^2B_2+\cdots\in\operatorname{Mat}_9(R_1)[[t]],
 \qquad \det M(t)=t\ell Q+O(t^2).
\]
Then $L$ has rank eight over $\operatorname{Frac}(R)$. Write
\[
 \operatorname{adj}L=g\,uv^t,\qquad Lu=0,\quad v^tL=0,
\]
where $u,v$ are homogeneous polynomial vectors whose component gcds are one.
The factor $g$ is constant, both vectors have degree four, and the
height-two unmixed parts
of their component ideals are
\[
 J_u=(\ell,h_u),\qquad J_v=(\ell,h_v),
\]
where $h_u,h_v$ are plane forms of the same degree $e\in\{1,2,3,4\}$ with
no common component. Moreover,
\[
 Q\bmod\ell\ \in(h_u,h_v)\subset R/(\ell).
\]
The unmixed parts retain the generic multiplicities of the base curves;
isolated or embedded points in the kernel ideals are allowed.
\end{theorem}

The first normal coefficient of the determinant imposes stronger conditions
than an unrestricted border representation. The following result isolates
these conditions without making an assertion about higher-order arcs.

We prove Theorem~\ref{thm-iii-thm-first-order-boundary}. The full
Picard and transversality hypotheses in that statement are used below.

We use two elementary duality facts. If $A$ is a regular local ring of
dimension $d$ and $N$ has finite length, then
\begin{equation}\label{eq-iii-eq-boundary-length-duality}
 \operatorname{Ext}_A^i(N,A)=0\ (i\ne d),\qquad
 \operatorname{length}\operatorname{Ext}_A^d(N,A)
 =\operatorname{length}N.
\end{equation}
A Koszul resolution proves this for the residue field, and induction on a
composition series proves the stated form. The functorial version is
\cite[Lemma 47.16.4, Tag 0A7Q; the regular-local specialization in
Lemma 57.11.2, Tag 0G02]{StacksProject}.
If $f$ is a nonzerodivisor and $fE=0$, the two-term resolution of $A/(f)$
and derived adjunction give
\begin{equation}\label{eq-iii-eq-boundary-cartier-duality}
 \operatorname{Ext}_A^j(E,A)
 \simeq\operatorname{Ext}_{A/(f)}^{j-1}(E,A/(f)),\qquad j\ge1,
\end{equation}
with the normal-bundle twist in the sheaf version
\cite[Lemmas 47.13.1 and 47.13.10, Tags 0A70 and 0BZH]{StacksProject}.
Only lengths and annihilation by $f$ are used below, so these twists do not
affect the argument.

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-first-order-boundary}]
The nonzero first derivative implies $\operatorname{adj}L\ne0$, whereas
$\det L=0$, so $\operatorname{rank}L=8$. Factoring a primitive nonzero
column of the rank-one adjugate, and then the common gcd of the remaining
row, gives the displayed polynomial factorization. Write
$a=\deg u$, $b=\deg v$, $c=\deg g$. Homogeneity and differentiation give
\begin{equation}\label{eq-iii-eq-boundary-factor-cases}
 a+b+c=8,\qquad \ell Q=g\,v^tBu.
\end{equation}
Thus $g$ is proportional to $1$, $\ell$, or $Q$.
If $u$ is constant, a constant column change makes the last column of $L$
zero. Replacing that column by the last column of $B$ produces a linear
matrix whose determinant is precisely the first derivative $\ell Q$.
The left-constant case follows by transposition. Both cases contradict
Corollary~\ref{prop-iii-prop-no-exact-picard-one-padding}, so $a,b>0$.

\paragraph{Primitive adjugate.}
Assume $g=1$, with $a,b>0$. Every kernel base curve lies in
$H\cup V(Q)$ because $\ell Q\in I_uI_v$. The primitive-degree
Lemma~\ref{lem-iii-lem-primitive-kernel-curve-degree} excludes curves on
$V(Q)$, since $a,b<8$. Thus every such curve lies in $H$.
The two bases share no curve: at a shared generic prime
$\mathfrak p=(\ell,h)$, product membership would give
$\ell Q\in\mathfrak p^2$. The octic is a unit there and
$\ell,h$ are regular parameters, contradicting
$\ell\notin\mathfrak p^2$.

Theorem~\ref{thm-iii-thm-all-order-balanced-center} now applies and proves
$a=b=4$, with unmixed ideals $(\ell,h_u)$ and $(\ell,h_v)$ of
equal plane degree $e\in\{1,2,3,4\}$ and no common component.
The first-order identity supplies one additional condition.
Finally $\ell Q\in(\ell,h_u)(\ell,h_v)$ and
\[
 ((\ell,h_u)(\ell,h_v):\ell)=(\ell,h_u,h_v),
\]
because $\ell$ is coprime to $h_uh_v$. Reduction modulo $\ell$ gives the
claimed plane complete-intersection condition.

\paragraph{A linear adjugate factor.}
Suppose next that $g=\ell$. Then $a+b=7$ and $Q\in I_uI_v$.
Lemma~\ref{lem-iii-lem-primitive-kernel-curve-degree} shows that both projective base schemes
$Z_u,Z_v$ are finite, since their degrees are at most seven and their
bases are contained in $V(Q)$. Their supports are disjoint: at a common
point $Q$ would lie in the square of the maximal ideal and its surface
would be singular. Constant vectors are included by taking an empty base.

Set $\mathcal M=\operatorname{coker}(\mathcal O(-1)^9\xrightarrow{L}
\mathcal O^9)$. Primitivity gives the resolution
\begin{equation}\label{eq-iii-eq-boundary-cokernel-resolution}
 0\to\mathcal O(-a-1)\xrightarrow{u}\mathcal O(-1)^9
 \xrightarrow{L}\mathcal O^9\to\mathcal M\to0.
\end{equation}
Let $\mathcal T$ be the kernel of the induced surjection
$\mathcal M\to I_{Z_v}(b)$. At every closed point this resolution gives
$\operatorname{depth}\mathcal M\ge1$, so $\mathcal T$ has no nonzero
point-supported subsheaf. Outside the two finite bases, $u,v$ have unit
components. Away from $H$ an eight-row minor is a unit. On $H$, an
eight-row minor is $\ell$ times a unit; since $\ell$ has order one, a
seven-row minor is a unit. Local elementary operations then give seven
unit blocks, one $\ell$ block, and a zero block. Thus $\mathcal T$ is
locally $\mathcal O_H$ away from finitely many points.
It follows that $\ell\mathcal T$ is point-supported and hence zero.
As a sheaf on the smooth plane, $\mathcal T$ is torsion-free of rank one.
Its double dual is reflexive of rank one and therefore a line bundle
\cite[Lemma 31.13.15, Tag 0B3N]{StacksProject}; the quotient by
$\mathcal T$ has finite support. Since $\operatorname{Pic}(H)=\mathbb Z$,
this gives
\begin{equation}\label{eq-iii-eq-boundary-plane-torsion}
 \mathcal T=I_{Z,H}(k)
\end{equation}
for a finite scheme $Z\subset H$ and an integer $k$.

At a point of $Z_v$, the vector $u$ has a unit component. Splitting the
first map of~\eqref{eq-iii-eq-boundary-cokernel-resolution} gives
$\operatorname{depth}\mathcal M\ge2$. The depth lemma for
$0\to\mathcal T\to\mathcal M\to I_{Z_v}(b)\to0$ gives
$\operatorname{depth}\mathcal T\ge2$, since an ideal in the regular local
domain has depth at least one. Thus $\mathcal T$ is free over the local
ring of $H$, by the maximal Cohen--Macaulay criterion over a regular local
ring \cite[Lemma 10.106.6, Tag 00NT]{StacksProject}, and $Z$ avoids $Z_v$.
At a point of $Z_u$, the vector $v$ has a unit component; the quotient onto
$I_{Z_v}(b)$ is free and splits. Dualizing
\eqref{eq-iii-eq-boundary-cokernel-resolution} gives
\[
 \mathcal Ext^2(\mathcal M,\mathcal O)=\mathcal O_{Z_u}(a+1).
\]
Equations~\eqref{eq-iii-eq-boundary-cartier-duality} and
\eqref{eq-iii-eq-boundary-plane-torsion} identify the corresponding
$\mathcal Ext^2(\mathcal T,\mathcal O)$ with the finite-length dual of
$\mathcal O_Z$, up to a line-bundle twist. It is annihilated by $\ell$.
At every possible support point these Ext modules agree. Therefore
$Z_u\subset H$ scheme-theoretically and
$\operatorname{length}Z=\operatorname{length}Z_u$.
Transposition proves $Z_v\subset H$ scheme-theoretically.
On the plane the schemes are cut by the respective degree-$a$ and
degree-$b$ component forms, so two general members and B\'ezout give
\begin{equation}\label{eq-iii-eq-boundary-bezout-lengths}
 L_u:=\operatorname{length}Z_u\le a^2,
 \qquad L_v:=\operatorname{length}Z_v\le b^2.
\end{equation}
For a constant vector the corresponding length and bound are both zero.

Writing $H$ also for the hyperplane class, the resolution and the quotient
give
\[
 \operatorname{ch}(\mathcal T)
 =9-9e^{-H}+e^{-(a+1)H}-e^{bH}+L_vH^3,
\]
whereas its plane description gives
\[
 \operatorname{ch}(\mathcal T)
 =e^{kH}-e^{(k-1)H}-L_uH^3.
\]
Comparison in degrees two and three yields
\[
 k=8a-28,\qquad L_u+L_v=9(a-b)^2+21.
\]
Since $a+b=7$, the difference between the required length and the
B\'ezout upper bound is
\[
 9(a-b)^2+21-a^2-b^2
 =\frac{17(a-b)^2-7}{2}\ge5,
\]
as $a-b$ is odd. This contradicts~\eqref{eq-iii-eq-boundary-bezout-lengths}.

\paragraph{An octic adjugate factor.}
If $g=Q$, then $a=b=0$. Constant row and column operations make $L$ an
$8\times8$ linear block together with a zero last row and column; the
block determinant is proportional to $Q$. Smoothness makes its cokernel
a line bundle $A$ on $V(Q)$, with resolution
$0\to\mathcal O(-1)^8\to\mathcal O^8\to i_*A\to0$.
Thus $\chi(A(t))=4t^2+12t+8$.
Since $K_{V(Q)}=4H$, Riemann--Roch gives $A\cdot H=28$, which is
incompatible with $\operatorname{Pic}(V(Q))=\mathbb ZH$ and $H^2=8$.
This is the usual determinantal line-bundle correspondence
\cite[\S6, author-version pp.~15--17]{Beauville}.
All three scalar-factor cases have now been treated.
\end{proof}

\begin{remark}\label{eq-iii-rem-first-order-closed-families}
The theorem gives bounded polynomial incidences. For each $e=1,2,3,4$,
use linear pencils $L,B$, quartic vectors $u,v$, a plane $H=V(\ell)$,
plane forms $h_u,h_v$ of degree $e$, and an octic $Q$, with
\[
 \operatorname{adj}L=uv^t,\quad v^tBu=\ell Q\ne0,
 \quad u_i=\ell r_i+h_us_i,\quad v_i=\ell r'_i+h_vs'_i,
\]
where $\deg r_i=\deg r'_i=3$ and
$\deg s_i=\deg s'_i=4-e$. Impose primitivity, rank eight, and no common
plane component for $h_u,h_v$. Each nonzero output belongs to the
determinant closure, since $\det(L+tB)=t\ell Q+O(t^2)$.
Taking the closure of the nonzero output graph in a projective
compactification, followed by proper projection, gives a closed family.
These four families cover the first-order limits in
Theorem~\ref{thm-iii-thm-first-order-boundary}.
Taking the graph closure, or the corresponding saturation before
elimination, is essential: unsaturated proportionality equations can
introduce arbitrary outputs over zero adjugates or zero first derivatives.
No equation or sufficiency assertion follows from the plane
complete-intersection condition alone.
\end{remark}

Higher-order arcs need additional analysis. For example, take
$L=\operatorname{diag}(x_0,\ell_2,\ldots,\ell_8,0)$ and let the only
nonzero entries of $B$ be $B_{1,9}=x_1$ and $B_{9,1}=x_2$. Then
\[
 \det(L+tB)=-t^2x_1x_2\prod_{i=2}^8\ell_i,
\]
although the adjugate scalar factor is $x_0\prod_{i=2}^8\ell_i$.
The leading higher-order coefficient need not retain that factor.
Rank-seven or lower base pencils also have zero first differential.
Thus the theorem does not cover the full determinant boundary or supply
a highest-weight separator.
\section{A hypersurface of first polars of quaternary determinants}
\label{sec-iii-sec-polar-hypersurface}

Let $V=\mathbb C^4$, with coordinates $x_0,x_1,x_2,x_3$, and let
$\mathcal D_9\subseteq\operatorname{Sym}^9V^*$ be the affine cone obtained
by closing the set of determinants of $9\times9$ matrices of linear forms.
Consider the two linear maps
\[
 \partial_0F=\frac{\partial F}{\partial x_0},\qquad
 T(F)=\frac{F-F(0,x_1,x_2,x_3)}{x_0}.
\]
The second expression is polynomial.  On octics put
$E(Q)=Q+x_0\partial_0Q$.  A monomial having $x_0$-exponent $8-t$ is an
eigenvector of $E$ with eigenvalue $9-t$, so $E$ is invertible and
$\partial_0=E\circ T$.

\begin{theorem}\label{thm-iii-thm-polar-hypersurface}
The varieties
\[
 Y_T=\overline{T(\mathcal D_9)},\qquad
 Y_\partial=\overline{\partial_0(\mathcal D_9)}
\]
are irreducible hypersurfaces of dimension $164$ in the
$165$-dimensional space of quaternary octics.  Let $P_\partial$ be a
homogeneous irreducible defining polynomial of $Y_\partial$.  Then
\[
 R(F)=P_\partial(\partial_0F)
\]
is a nonzero equation of $\mathcal D_9$, and its restriction to
$x_0\operatorname{Sym}^8V^*$ is nonzero.  More precisely,
\[
 R(x_0Q)=P_\partial(E(Q)).
\]
Thus the equation is nonzero on a Zariski open dense subset of the
linear-factor nonics $x_0Q$.
\end{theorem}

The theorem identifies a separating equation through an irreducible
eliminant.  The construction below specifies that eliminant without an
undetermined factor choice.  Its expanded coefficients, degree, and a
numerical evaluation on a specified octic remain to be determined.

\subsection{A dense chart and a complete finite rank certificate}

For a monic determinant, the coefficient matrix of $x_0$ is invertible.
Normalizing it and then conjugating the coefficient matrix of $x_1$
gives, on a dense open set,
\begin{equation}\label{eq-iii-eq-polar-chart}
 F=\det(x_0I_9+x_1D+x_2B+x_3C),\qquad
 D=\operatorname{diag}(d_1,\ldots,d_9),
\end{equation}
where the $d_i$ are pairwise distinct.  Diagonal conjugation can set the
eight nonzero entries $B_{1j}$, $2\le j\le9$, to prescribed nonzero
constants.  Indeed, for $S=\operatorname{diag}(1,s_2,\ldots,s_9)$,
choose $s_j=c_j/B_{1j}$ in $S^{-1}BS$.  Fix
\[
 (c_2,\ldots,c_9)=(23,53,28,58,95,39,91,8).
\]
The remaining source coordinates are the nine $d_i$, the $73$ unfixed
entries of $B$, and the $81$ entries of $C$.  Consequently this
polynomial chart has $163$ parameters and is dense in the monic
determinant image.

Here is a literal point at which a suitable Jacobian minor is nonzero.
The following calculations are in $\mathbb F_{101}$, with the displayed
integers also specifying rational lifts.  Set $D=\operatorname{diag}(1,\ldots,9)$
and
\[
 B=\begin{pmatrix}
33&23&53&28&58&95&39&91&8\\
20&5&95&62&27&49&75&80&41\\
73&33&47&57&59&48&1&2&92\\
44&22&65&26&91&77&34&49&97\\
73&28&99&34&11&23&37&47&31\\
93&17&100&19&83&31&72&37&32\\
9&31&68&74&45&80&76&36&68\\
86&44&56&91&0&76&73&82&39\\
7&73&37&14&31&81&17&2&19
\end{pmatrix},
\]
\[
 C=\begin{pmatrix}
38&75&55&2&18&47&35&40&29\\
4&63&4&99&45&71&97&52&94\\
96&17&16&82&87&65&15&8&34\\
58&81&64&83&2&34&99&76&3\\
41&84&0&69&80&22&64&53&53\\
35&54&34&61&85&20&64&5&11\\
59&9&68&69&44&35&97&96&48\\
99&28&42&58&23&85&37&7&23\\
2&27&80&55&63&69&36&78&96
\end{pmatrix}.
\]
Write
\[
 F=\sum_{a+b+c\le9}f_{abc}
 x_0^{9-a-b-c}x_1^ax_2^bx_3^c.
\]
Order the $220$ triples $(a,b,c)$ first by $t=a+b+c$, then by increasing
$a$, then by increasing $b$, with $c=t-a-b$.  Number them starting with
$0$.  Thus triple $0$ is $(0,0,0)$ and triple $164$ is $(8,0,0)$.
The selected output coordinates are exactly triples $1,\ldots,163$:
all the nonconstant coefficients with $t\le8$, except $f_{800}$.
The source columns are the $d_i$ in order, followed by the unfixed
$B$ entries in row order, followed by all $C$ entries in row order.
Let $J$ be the full $220\times163$ coefficient Jacobian in these orders.
Then
\begin{equation}\label{eq-iii-eq-polar-minor}
 \det J_{\{1,\ldots,163\},\{1,\ldots,163\}}=100
 \quad\text{in }\mathbb F_{101}.
\end{equation}

For completeness, the following recursion specifies every entry and
verifies the determinant without additional data.  Let
$\mathcal S=\{\gamma\in\mathbb Z_{\ge0}^3:|\gamma|\le9\}$, in the order
just given.  For $\gamma=(r,s,t)$ put
\[
 M_\gamma=I_9+rD+sB+tC.
\]
For source column $\nu$, let $(i_\nu,j_\nu)$ be its matrix entry and let
$s_\nu(\gamma)$ be $r$, $s$, or $t$ according as the entry belongs to
$D$, $B$, or $C$.  Define the arrays
\[
 w_0(\gamma)=\det M_\gamma,\qquad
 w_\nu(\gamma)=
 \det\bigl(M_\gamma+s_\nu(\gamma)E_{i_\nu j_\nu}\bigr)
 -\det M_\gamma.
\]
The second identity is an exact derivative identity because a determinant
is affine in each single matrix entry.

For any array $w$ on $\mathcal S$, define
\begin{align*}
 \Delta_\beta(w)
 &=\sum_{0\le\gamma\le\beta}
 (-1)^{|\beta|-|\gamma|}
 \prod_{i=1}^3\binom{\beta_i}{\gamma_i}\,w(\gamma),\\
 \mathcal I(w)(X_1,X_2,X_3)
 &=\sum_{\beta\in\mathcal S}\Delta_\beta(w)
 \prod_{i=1}^3\binom{X_i}{\beta_i},
 \qquad
 \binom{X}{k}=\frac{\prod_{j=0}^{k-1}(X-j)}{k!}.
\end{align*}
All denominators are invertible modulo $101$.  The multivariate Newton
formula gives the unique polynomial of total degree at most nine with
the prescribed values.  This follows by the triangular evaluation of
the binomial basis on the lower set $\mathcal S$, or by iterating the
one-variable finite-difference identity.  Thus
\[
 f_\alpha=[X^\alpha]\mathcal I(w_0),\qquad
 J_{\alpha\nu}=[X^\alpha]\mathcal I(w_\nu).
\]
To compute each determinant, use the following exact recursion.  The
empty determinant is $1$.  If the first column is zero, return $0$.
Otherwise swap its first nonzero entry into the first row, with swap
sign $\epsilon\in\{1,-1\}$, and write the resulting matrix as
$\left(\begin{smallmatrix}a&b\\c&H\end{smallmatrix}\right)$.  Return
\[
 \epsilon a\,\det(H-ca^{-1}b).
\]
Applying these operations to the displayed point gives
\eqref{eq-iii-eq-polar-minor}.  The \emph{Polar Projection Verifier} in the
\href{\workbenchurl}{workbench} implements these recursions using
integer arithmetic only.

\begin{proof}[Proof of Theorem~\ref{thm-iii-thm-polar-hypersurface}]
The nonzero minor proves algebraic independence of the $163$ selected
coefficient functions over $\mathbb Q$, hence over $\mathbb C$.
The monic $T$-image therefore has dimension at least $163$.  The dense
$163$-parameter chart gives the opposite bound.  Its target has $164$
free coefficients, so the closure is a hypersurface.

The determinant cone is irreducible, being the closure of a polynomial
image of an affine space.  Its linear images have irreducible closures.
Restoring the leading coefficient adds the cone scaling parameter, so
$Y_T$ has dimension $164$.  Its height-one prime ideal in the polynomial
ring on octic coefficients is generated by one irreducible polynomial
$P_T$.  The cone property makes this polynomial homogeneous.
Since $E$ is invertible, $P_\partial=P_T\circ E^{-1}$ defines $Y_\partial$.

The map $\partial_0$ is surjective on forms in characteristic zero, by
termwise integration.  Hence its pullback of the nonzero polynomial
$P_\partial$ is nonzero.  That pullback vanishes on $\mathcal D_9$ by
construction.  On $F=x_0Q$ it equals $P_T(Q)$, which is nonzero as a
polynomial in $Q$.  This proves the padding assertion.  The argument
uses the closure of a dense polynomial image; it does not infer
nonmembership from an empty, unsaturated chart fiber.
\end{proof}

\subsection{A finite norm specifying the irreducible equation}

Use the source parameters $p=(p_1,\ldots,p_{163})$ and the selected
coefficient functions $f_1,\ldots,f_{163}$ in the exact orders above.
The omitted coefficient is
\[
 h=f_{800}=e_8(d_1,\ldots,d_9).
\]
Introduce independent variables $u_1,\ldots,u_{163}$ and set
\begin{equation}\label{eq-iii-eq-polar-generic-algebra}
 K=\mathbb Q(u_1,\ldots,u_{163}),\qquad
 A=K[p]/(f_1-u_1,\ldots,f_{163}-u_{163}).
\end{equation}

\begin{proposition}\label{prop-iii-prop-polar-norm}
The algebra $A$ is a finite field extension of $K$.  If $M_h$ denotes
multiplication by $h$ on $A$, then
\[
 \chi(Z)=\det(ZI-M_h),\qquad
 \mu(Z)=\frac{\chi(Z)}{\gcd(\chi(Z),\chi'(Z))}
\]
with monic gcd is the monic irreducible minimal polynomial of $h$ over
$K$.  Clearing its rational-function denominators and removing its
polynomial content gives the irreducible defining equation of the
monic $T$-image.  Homogenizing with the leading octic coefficient gives
$P_T$, up to a nonzero scalar.
\end{proposition}

\begin{proof}
The nonzero Jacobian minor makes the $f_i$ algebraically independent.
The algebra in \eqref{eq-iii-eq-polar-generic-algebra} is the localization of
the domain $\mathbb Q[p]$ at the nonzero polynomials in the $f_i$.
It is therefore a domain.  Its transcendence degree over $K$ is zero,
and it is a finitely generated $K$-algebra.  Hence it is a finite
algebraic field extension.

Characteristic zero gives separability.  On a finite field extension,
the characteristic polynomial of multiplication by one element is a
positive power of its irreducible minimal polynomial.  Removing the
gcd with the derivative gives precisely that minimal polynomial;
there is no undetermined factor selection.

By Gauss's lemma, the primitive polynomial obtained from $\mu$ is the
irreducible generator of the kernel of
\[
 \mathbb Q[u_1,\ldots,u_{163},Z]\longrightarrow\mathbb Q[p],
 \qquad u_i\longmapsto f_i,\quad Z\longmapsto h.
\]
This is the defining prime ideal of the projected image closure.  If
$\widehat P$ is the primitive generator and $\delta$ its total degree,
then $q_0^\delta\widehat P(q_1/q_0,\ldots,q_{164}/q_0)$ is its
homogenization.  It is not divisible by $q_0$, because $\widehat P$ has
a term of total degree $\delta$.  The dense monic chart identifies its
zero set with $Y_T$.
\end{proof}

This norm is an exact finite definition, not a computed polynomial.
For example, a reduced Gr\"obner basis over $K$ determines a finite
standard-monomial basis of $A$ and hence $M_h$.  The affine generic
fiber is taken before the norm, so source components at infinity do
not introduce factors.  A direct projective resultant would require
that issue to be resolved.  Likewise, specialization at a pole of a
rational-function matrix for $M_h$ is not a valid evaluation procedure;
the primitive polynomial must first be formed.

The selected coefficient at transverse degree $k$ has source degree
at most $k$.  Affine B\'ezout bounds give
\[
 [A:K]\le
 \prod_{k=1}^8 k^{\binom{k+2}{2}-[k=8]}
 =2^6 3^{10}4^{15}5^{21}6^{28}7^{36}8^{44}.
\]
Homogenizing the parametrization to degree eight and intersecting its
image with $163$ general hyperplanes similarly gives
$\deg P_T\le8^{163}$.  These bounds prove finiteness; they do not make
the symbolic elimination a practical computation.

\subsection{The relative character and the multiplicity limitation}

Use $(g\cdot F)(x)=F(g^{-1}x)$ on forms and the induced action on
polynomial functions.  Put $\delta=\deg P_\partial$.

\begin{proposition}\label{prop-iii-prop-polar-character}
There are integers $a,b$ such that $P_\partial$ is a highest-weight
vector of type $(a,b,b,b)$, and
\[
 a+3b=8\delta,\qquad a>b\ge0,\qquad
 \left\lceil\frac{b+1}{2}\right\rceil\le\delta\le3b.
\]
The nonic equation $R=P_\partial\circ\partial_0$ has highest weight
\[
 (a+\delta,b,b,b)=(9\delta-3b,b,b,b).
\]
The numerical values of $\delta,a,b$ are not determined by the rank
certificate.
\end{proposition}

\begin{proof}
For $v=e_0$ one has
$\partial_{gv}(g\cdot F)=g\cdot(\partial_vF)$.
Consequently $Y_\partial$ is stable under the parabolic preserving
$\mathbb Cv$.  Write its elements as
$g=\left(\begin{smallmatrix}t&u\\0&A_3\end{smallmatrix}\right)$.
The generator line of the principal prime ideal is a character of this
parabolic, necessarily $t^a\det(A_3)^b$.  Its unipotent radical and the
$\mathrm{SL}_3$ Levi subgroup act trivially.  Since
$P_\partial\in\operatorname{Sym}^\delta(\operatorname{Sym}^8V)$,
this is a highest-weight line of type $(a,b,b,b)$ with
$a\ge b\ge0$ and $a+3b=8\delta$.

The inequality is strict, as the same finite point shows.  Let $f$ be
the coefficient vector reconstructed above, and restrict its indices
to the first $165$ triples, those of total degree at most eight.
Set
\[
 E_\alpha=9-|\alpha|,\qquad
 A_0=[\,Ef\mid EJ\,],\qquad
 (v_i)_\alpha=(\alpha_i+1)f_{\alpha+e_i},\quad i=1,2,3.
\]
Thus $A_0$ has $165$ rows and $164$ columns.  It contains the cone
scaling tangent and the $163$ source tangents to the derivative image;
$v_i$ is the coefficient vector of $\partial_iF$.  The determinant
recursion above gives
\[
 \det[A_0\mid v_1]=15,\qquad
 \det[A_0\mid v_2]=92,\qquad
 \det[A_0\mid v_3]=36
 \pmod {101}.
\]
Allowing the derivative direction to vary therefore makes the image
dense in the full octic space.  If $a=b$, the generator would span the
one-dimensional representation $\det^b$, making $Y_\partial$
$\mathrm{GL}_4$-stable, a contradiction.  Hence $a>b$, giving
$b\le2\delta-1$ and $a-b=4(2\delta-b)\ge4$.

The hypersurface meets the chart where the coefficient of $x_0^8$ is
nonzero.  Its irreducible equation is therefore not divisible by that
coefficient.  Some degree-$\delta$ monomial in the equation uses only
octic coefficients of $x_0$-weight at most seven.  Its $x_0$-weight is
$a$, so $a\le7\delta$.  Substituting $a+3b=8\delta$ gives
$\delta\le3b$.

Finally, covariance and $gv=tv$ give
$(g\cdot R)(F)=t^\delta(g\cdot P_\partial)(\partial_vF)$.
This proves the asserted highest weight of $R$.
\end{proof}

The $\mathrm{GL}_4$ span of $R$ is one irreducible copy which vanishes
on the determinant closure and restricts injectively to the padded
variety.  This does not determine the ranks on the entire isotypic
component.  Two distinct rank-one maps from a two-dimensional
multiplicity space already have different kernels while their ranks
are equal.  A conclusion $q(\lambda)>K_9(\lambda)$ therefore requires
the complete restriction ranks at the eventual weight
$\lambda=(9\delta-3b,b,b,b)$.  Theorems~\ref{thm-iii-thm-padded-row15} and~\ref{thm-iii-thm-sixth-four-variable}
imply $b\ge16$ and $\delta\ge13$, respectively, but do not supply
those ranks. If $\delta=13$, its tail would lie between $16$ and $25$;
no equality of this hypothetical degree with the actual degree is asserted.
\section{Exact computation in a fixed ambient dimension}
\label{sec-iii-fixed-dimension-computation}
The complete multiplicity can be computed without constructing an
exponentially tall tensor matrix when the ambient dimension is fixed.
The following proposition gives the exact parameter dependence and
separates it from a uniform complexity bound in the matrix size.

For this section write forms as tensors in $\Sym^nE$, where
$E=\C^N$. If $X_f=\overline{\GL(E)f}$, put
$m_\lambda(f)=[\C[X_f]_d:S_\lambda E^*]$ for $\lambda\vdash nd$.
Taking $E=V^*$ recovers the coordinate convention of the introduction.

\begin{proposition}[Exact multiplicities at fixed ambient dimension]\label{prop-iii-fixed-dimension-algorithm}
For each fixed ambient dimension $N\ge1$, every orbit-closure
multiplicity $m_\lambda(f)$ of a rational degree-$n$ form can be computed
exactly in time polynomial in the numerical degree $D=nd$ and the
coefficient bit length, for integers $n,d\ge1$. This follows from a compressed
coefficient kernel and weight extraction. The exponent of the polynomial
depends on $N$; this assertion is not polynomial in $\log d$ and does not
give a uniform polynomial-time algorithm when $N$ grows.
\end{proposition}

\paragraph{1. An integral spectral bound.}
Let $A$ be an $a\times b$ integer matrix of positive rank $r$, with
entries of absolute value at most $H$, and put $G=AA^{\mathsf T}$,
$T=\operatorname{tr}G\leq abH^2$. Then
\begin{equation}\label{eq-iii-computation-gap}
 \lambda_{\min}^{+}(G)\geq
 \begin{cases}
 1,&r=1,\\[1mm]
 \bigl((r-1)/T\bigr)^{r-1},&r>1.
 \end{cases}
\end{equation}
More generally the same bound holds for any nonzero positive semidefinite
integer symmetric matrix, with its own rank and trace.

\begin{proof}
If the positive eigenvalues are $\eta_1\leq\cdots\leq\eta_r$, their
product is the elementary symmetric coefficient $e_r(G)$, a positive
integer. For a Gram matrix it is also a sum of squared integer minors
by Cauchy--Binet. Thus $\prod_i\eta_i\geq1$.
If $r=1$ this proves the claim. Otherwise the arithmetic--geometric
mean inequality gives
\[
 \prod_{i=2}^r\eta_i\leq
 \left(\frac{\sum_{i=2}^r\eta_i}{r-1}\right)^{r-1}
 \leq\left(\frac{T}{r-1}\right)^{r-1},
\]
which proves \eqref{eq-iii-computation-gap}. The proof for an integer positive
semidefinite matrix uses the same integer characteristic coefficient.
\end{proof}

The exponential dependence on matrix dimension can occur even at fixed
entry height. If $S$ is the nilpotent superdiagonal shift of size $r$
and $A=I-HS$ with integer $H\geq2$, then
$A^{-1}=\sum_{j=0}^{r-1}H^jS^j$. Its top-right entry is $H^{r-1}$,
so $\|A^{-1}\|_2\geq H^{r-1}$ and
$\lambda_{\min}(AA^{\mathsf T})\leq H^{-2(r-1)}$.
This is a concrete limitation on dimension-independent spectral
separation from integrality alone.

\paragraph{2. A compressed integral coefficient kernel.}
Assume $f=\sum_{|\beta|=n}f_\beta x^\beta$ has integer coefficients;
rational inputs can be cleared of a common denominator without changing
the orbit span. Let $f_{\rm ten}\in(\mathbb C^N)^{\otimes n}$ be the
usual symmetric-tensor embedding and set
$v=(n!f_{\rm ten})^{\otimes d}$.
For matrices of variables $Z,W$, write
\[
 Z\cdot f=\sum_{|\beta|=n}g_\beta(Z)x^\beta,
 \qquad
 \Phi(Z)=Z^{\otimes D}v=\sum_{|\alpha|=D}Z^\alpha c_\alpha.
\]
There are
\[
 M=\binom{N^2+D-1}{D}
\]
column labels $\alpha$. Form the polynomial
\begin{equation}\label{eq-iii-computation-kernel}
 \mathcal K_f(Z,W)=
 \left(n!\sum_{|\beta|=n}\beta!\,
                     g_\beta(Z)g_\beta(W)\right)^d
       =\sum_{\alpha,\gamma}B_{\alpha\gamma}Z^\alpha W^\gamma.
\end{equation}
Let $C_f$ be the matrix with columns $c_\alpha$ in the tensor word basis. Then $B=C_f^{\mathsf T}C_f$ is an $M\times M$ positive semidefinite
integer matrix. Thus its kernel coefficients replace the exponentially
tall tensor-coordinate matrix without constructing its $N^D$ rows.

\begin{proof}
For a composition $\beta$ of $n$, the symmetric-tensor embedding of
the monomial $x^\beta$ is
$(\beta!/n!)$ times the sum of all distinct tensor words with
composition $\beta$. There are $n!/\beta!$ such words.
Consequently the coefficient of each such word in
$Z^{\otimes n}(n!f_{\rm ten})$ is $\beta!g_\beta(Z)$, and its
bilinear tensor inner product with the analogous expression in $W$ is
\[
 \sum_{|\beta|=n}\frac{n!}{\beta!}
                 (\beta!g_\beta(Z))(\beta!g_\beta(W))
 =n!\sum_{|\beta|=n}\beta!g_\beta(Z)g_\beta(W).
\]
Taking $d$ tensor powers gives \eqref{eq-iii-computation-kernel}. Comparing coefficients
gives $B_{\alpha\gamma}=c_\alpha^{\mathsf T}c_\gamma$.
The vectors are real and integral; the resulting real Gram matrix is
also positive semidefinite for the corresponding Hermitian inner product.
\end{proof}

For $\alpha=(\alpha_{ij})$, define its row-sum weight by
\[
 \operatorname{wt}(\alpha)_i=\sum_{j=1}^N\alpha_{ij}.
\]
The matrix $B$ is block diagonal by these weights. Denote the block
of weight $\mu$ by $B_\mu$ and set $r_\mu=\operatorname{rank}B_\mu$,
with $r_\mu=0$ if a coordinate of $\mu$ is negative or the block is
absent. For $\delta=(N-1,N-2,\ldots,0)$, the exact formula is
\begin{equation}\label{eq-iii-computation-weightformula}
 m_\lambda(f)=
 \sum_{\sigma\in S_N}\operatorname{sgn}(\sigma)
              r_{\lambda+\delta-\sigma\delta},
 \qquad \lambda\vdash D,\quad\ell(\lambda)\leq N.
\end{equation}
This is a signed Weyl extraction from positive Gram ranks, not a new
cancellation-free tableau rule.

\begin{proof}
For a diagonal matrix $t$, the identity
$\Phi(tZ)=t^{\otimes D}\Phi(Z)$ shows that $c_\alpha$ has weight
$\operatorname{wt}(\alpha)$. Distinct tensor-weight spaces are
orthogonal in the word basis, proving the block decomposition.
The coefficient span is exactly the $\GL(E)$ orbit span:
a functional vanishes on every coefficient if and only if its
polynomial evaluation vanishes on all matrices, equivalently on the
Zariski-dense invertible matrices. Hence $r_\mu$ is exactly the
dimension of the $\mu$ weight space of this orbit span.

Its character is $\sum_\mu r_\mu z^\mu$.
Multiplication by the Weyl alternant
$\sum_{\sigma\in S_N}\operatorname{sgn}(\sigma)z^{\sigma\delta}$
turns $s_\nu(z)$ into the alternant with exponent $\nu+\delta$.
The coefficient of $z^{\lambda+\delta}$ is therefore $m_\lambda(f)$:
the strictly decreasing dominant exponent occurs in precisely that
alternant, with coefficient one. Expanding this coefficient proves
\eqref{eq-iii-computation-weightformula}. The dual of this degree-$d$ orbit span is $\C[X_f]_d$: a coordinate polynomial vanishes on the cone exactly when its evaluation functional annihilates every $(g f)^{\otimes d}$. Thus its partition multiplicities are the stated coordinate-ring multiplicities.
\end{proof}

\paragraph{3. Exact cost and sufficient approximation precision.}
Let $H=\max\{1,|f_\beta|\}$ and put
\[
 H_B=N^{3D}(n!H)^{2d},\qquad T_0=MH_B.
\]
Every entry of $B$ has absolute value at most $H_B$.
Indeed each tensor coefficient has absolute value at most
$N^D(n!H)^d$, and each Gram entry sums $N^D$ products of two such
coefficients. Thus $\operatorname{tr}B_\mu\leq T_0$ for every block.
The spectral lemma, without knowing the block rank, gives
\begin{equation}\label{eq-iii-computation-uniformgap}
 \lambda_{\min}^{+}(B_\mu)\geq
 \eta_0:=T_0^{-(M-1)}
\end{equation}
for every nonzero block. To see this, use rank at most $M$,
$T_0\geq1$, and discard the factor $(r-1)^{r-1}\geq1$ from
\eqref{eq-iii-computation-gap}; a rank-one positive eigenvalue is at least one.

If a Hermitian approximation to each block has entrywise error
less than $\eta_0/(4M)$, its operator error is less than
$\eta_0/4$. The min--max principle then places each eigenvalue
within that distance of its exact value. Counting the approximate
eigenvalues above $\eta_0/2$ recovers the exact rank. For example,
entry precision of
\begin{equation}\label{eq-iii-computation-bits}
 p=\left\lceil (M-1)\log_2T_0+\log_2(8M)\right\rceil
\end{equation}
absolute entry error at most $2^{-p}$ suffices, with room for an
additional eigenvalue-approximation error at most $\eta_0/8$. For this integral coefficient matrix there is also a simpler exact
recovery route: absolute entry error below $1/2$ permits rounding each
entry to its exact integer, followed by exact elimination. The smaller
error above is needed only for the stated direct spectral threshold;
it must not be confused with a necessary precision for integer recovery.
The spectral statement is an explicit conditioning bound; it does not by itself bound the cost of a
random-matrix integration oracle.

For fixed $N$, $M$ is polynomial in $D$, and
\[
 \log H_B=O\bigl(D\log N+D\log n+d\log H\bigr).
\]
The $g_\beta$ and the kernel in \eqref{eq-iii-computation-kernel} can be expanded
by integer polynomial arithmetic in a fixed number of variables.
Their dense coefficient arrays, at degrees at most $D$ in each
matrix alphabet, have polynomial size in $D$.
Their coefficient bit lengths are bounded by the same elementary
factorial and multinomial estimates. Thus all kernel entries can
be computed in polynomial bit complexity for fixed $N$.
Exact rational elimination computes each required block rank in
polynomial bit complexity as well: intermediate reduced fractions
are ratios of minors, whose sizes are bounded by the factorial
expansion bound $M!H_B^M$. Formula \eqref{eq-iii-computation-weightformula} needs
at most $N!$ block ranks for a given label. This proves Proposition~\ref{prop-iii-fixed-dimension-algorithm}; \eqref{eq-iii-computation-bits} is polynomial in the
same numerical parameters.

There are two relevant limits to this conclusion. In GCT the ambient
dimension is $N=n^2$, so neither the size exponent nor the precision
bound is uniform polynomial in matrix size. Also, an orbit of one
fixed quaternary form is not the entire image of all four-variable
permanent pencils. Applying this algorithm to one specialization
does not compute the multiplicities of $\mathcal P_{m,4}$.
\section{What remains open}\label{sec-iii-open}
\subsection{The explicit nonic problem}

Theorems~\ref{thm-iii-thm-criterion} and \ref{thm-iii-thm-ray} establish multiplicity
obstructions for \((8,9)\), including every sufficiently large stretch
of each direction with \(\nu_4>0\) and \(\nu_1>s\). Theorem~\ref{thm-iii-thm-specified-ray} also identifies one explicit direction and
a numerical stretch with a gap, by constructing algebraically independent
highest-weight polynomials and bounding the complete determinant
multiplicity space. The resulting degree is too large for a practical
coefficient calculation, and no separating linear combination is selected.
The polar hypersurface in Theorem~\ref{thm-iii-thm-polar-hypersurface} supplies
a distinct, finite norm definition of a highest-weight equation that
survives padding. Its degree and numerical weight remain uncomputed, and
this single-copy assertion does not compare complete multiplicity spaces.
The next question asks for both a practical equation and a comparison of
full isotypic components. Theorems~\ref{thm-iii-thm-asymmetric-padding} and~\ref{thm-iii-thm-last-row-thirteen}
settle both full multiplicities at $(71,17,7,4)$ in degree eleven: they
are equal. Theorems~\ref{thm-iii-thm-sixth-four-variable} and~\ref{thm-iii-thm-last-row-thirteen}
prove that any answer must have coefficient degree at least thirteen and
fourth part at least fourteen. Theorem~\ref{thm-iii-thm-padded-row15} also
requires the second part to be at least sixteen. These conditions do not assert that an equation
exists at its first permitted value.

Theorems~\ref{thm-iii-thm-tail13-injectivity} and~\ref{thm-iii-thm-last-row-thirteen}
compute both restrictions at $d=13$ and $\lambda=(78,13,13,13)$:
both multiplicities equal the ambient value $472378$.
Theorems~\ref{thm-iii-thm-tail-fifteen-bound} and~\ref{thm-iii-thm-padded-row15}
likewise give
\[
 K_9(72,15,15,15)=q_{8,9}(72,15,15,15)=4314980.
\]
Both complete equal-tail families are therefore excluded as sources
of a multiplicity obstruction, uniformly in degree.

The remaining degree-thirteen search has $1987$ positive ambient
four-row types. Its smallest ambient multiplicity is $10955161$ at
$(30,29,29,29)$, followed by $11691859$ at $(69,16,16,16)$.
Theorem~\ref{thm-iii-thm-tail-sixteen-bound} gives
\[
 q_{8,9}(69,16,16,16)\ge11683548,
 \qquad a_{(69,16,16,16)}(13,9)-q_{8,9}(69,16,16,16)\le8311.
\]
Thus $8312$ independent determinant equations of that highest type
would suffice for a strict comparison of the whole isotypic component.
The determinant rank and the exact padded rank remain undetermined.
A practical separating equation and the strict comparison remain open.

\begin{question}\label{eq-iii-q-nonic}
Find a computationally accessible degree \(d\), a four-row partition
\(\lambda\vdash9d\), and a highest-weight polynomial \(P\) in the
coefficients of a quaternary nonic such that \(P\) vanishes on
\(\mathcal D_9\), is nonzero on \(\mathcal Z_{8,9}\), and the complete
weight-\(\lambda\) restriction maps prove
\(q_{8,9}(\lambda)>K_9(\lambda)\).
\end{question}

The fixed-direction converse leaves a second precise problem: can a
finite-degree comparison, or a sequence of changing four-row directions,
produce a multiplicity obstruction when \(n>\sqrt2\,m\)? The dimension
method and the asymptotic ratio do not decide it. For any answer based
on an explicit covariant, its restriction must be checked on the padded
variety itself, and its rank must be compared with the entire isotypic
component on the determinant side.

\subsection{Exact equal-size multiplicities}
The equal-size construction determines the determinant multiplicity
exactly and gives explicit independent permanent functions. It does
not determine $q_n(s\lambda_n)$ in every size and stretch. The cubic
Aronhold example shows that a natural algebra generated by a form
and its Hessian can miss a further ambient copy. A complete formula
for the permanent multiplicities would therefore require control of
additional generators and their relations, beyond the polynomial
subalgebras constructed here.

\subsection{More rows and changing directions}
Theorems~\ref{thm-iii-higher-phase} and
\ref{cor-iii-higher-complete-comparison} settle every fixed direction
through $2m$ rows, including the first-part boundaries and rectangular
directions. The separate rectangular classification extends through
$\min(2n-2,m^2)$ rows.
Strict directions with more than $2m$ rows are not covered.
Proposition~\ref{prop-iii-higher-next-row-period} shows why the same
two-product common family is insufficient at $2m+1$ rows for certain
odd parameters: its scalar symmetry removes every odd stretch of the
selected label. This is a property of that family. It gives no
vanishing statement for the full permanent or determinant cone.
A larger common family, or a method that does not require common
stable points, may have a different range.

The eventual reverse comparisons concern a fixed partition direction.
They do not bound all possible early stretches uniformly as the
direction changes. In particular, they leave open multiplicity gaps
at individual degrees beyond the fixed-direction phase boundary.
The trace restriction $md>n$ and the necessary row staircase remain
valid constraints on any proposed large-padding example.

\section{Results not yet established}
\label{sec-iii-not-established}
The following finite target is not a theorem of this paper. Put
\[
 \lambda=(69,16,16,16),\qquad d=13.
\]
The established ambient and padded bounds are
\[
 a_\lambda(13,9)=11691859,\qquad
 q_{8,9}(\lambda)\ge11683548.
\]
Write $I(\mathcal D_9)_{13,\lambda}^{\mathrm{hw}}$ for the
highest-weight space of determinant equations in this degree and
weight. A proof that
\begin{equation}\label{eq-iii-unestablished-8312}
 \dim I(\mathcal D_9)_{13,\lambda}^{\mathrm{hw}}\ge8312
\end{equation}
would give
\[
 K_9(\lambda)\le11691859-8312=11683547
      <q_{8,9}(\lambda).
\]
The inequality \eqref{eq-iii-unestablished-8312} has not been
established. The missing step is a certified rank deficit of at
least $8312$ in the full determinant restriction map for this
highest-weight space. The padded bound alone does not provide it,
and neither a single equation nor a rank computation on a proper
subspace would suffice. The determinant multiplicity and the exact
padded multiplicity at this label remain undetermined.

The finite norm construction of the polar hypersurface is proved,
but its numerical degree, highest weight, expanded coefficients,
and a complete multiplicity comparison have not been computed.
The exclusion theorems impose coefficient degree at least thirteen
and equal tail at least sixteen on such a rectangular candidate;
these necessary conditions do not establish a candidate at those
first permitted values.
\section*{Method and availability}
\emph{Who did what.} This paper is AI-produced. Its mathematics and text were developed by
GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 1 December 2026. On 4~December~2026 the abstract and
the first two paragraphs of the first section were rewritten, and this section regrouped, by
Claude Fable~5.2 (Anthropic) at effort max, without change to any statement or proof.

\emph{Checks.} Separate instances of GPT-6 Astra
independently re-proved the main theorems from their statements,
reconstructed the finite certificates, and refereed every argument on
1 December 2026. The independent reproof of the all-size dimension theorem
uses a different sparse family and exact finite rank certificates.
The records distinguish these reproofs from targeted proof checks and
computational replays. Before posting, Claude Opus~5.5 (Anthropic) at effort max compared the main statements that this paper shares with the two earlier texts of 1~December~2026, whose proofs it had followed and whose finite inputs it had recomputed with programs of its own, and found them unchanged except the staircase, which Corollary~\ref{cor-iii-padding-degree} strengthens here; it read the trace bound of Section~\ref{sec-iii-weighted-tail} with its proof, and checked the exponent of Theorem~\ref{thm-iii-main-higher} against the four-row case and against its example $(3,2^{m-1},1)$. It did not rerun the large finite certificates, which the run's separate computational auditor replayed. No human has checked the mathematics.

\emph{Records.} The accompanying programs and check records are in the
\href{\workbenchurl}{geometric complexity theory workbench}; the index of the records is \href{\recordurl}{Mathematics Workbenches}.
Every mathematical argument used to establish a new result is given
in this paper. Our text and original programs are dedicated to the public domain
under CC0 1.0.
\appendix
\section{Literal graph and residue-field data}
\label{app-iii-app-graph-data}
The following table defines the ordered graph list used in
Theorem~\ref{thm-iii-thm-specified-ray}. A graph word consists of $w$ triples,
separated by periods. Each digit denotes its vertex index. Within a
triple, the displayed order is the order of the alternating tensor slots.
The valency of a vertex is its number of appearances in the word and
specifies the symmetric tensor assigned to that vertex. Thus the table
specifies the full contraction before setting the quadratic tensor to
the identity. Graph $i$ defines $P_i$ by the formula in the proof; its
coefficient degree is $3w$ and its highest weight is $w(24,1,1,1)$.

\begingroup
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{rr@{\quad}l@{\qquad}rr@{\quad}l}
\toprule
$i$ & $w$ & \textnormal{graph word} & $i$ & $w$ & \textnormal{graph word}\\
\midrule
\endfirsthead
\toprule
$i$ & $w$ & \textnormal{graph word} & $i$ & $w$ & \textnormal{graph word}\\
\midrule
\endhead
1 & 2 & \texttt{012.012} & 79 & 7 & \texttt{014.014.134.234.234.234.234}\\
2 & 4 & \texttt{014.034.124.234} & 80 & 7 & \texttt{024.024.134.134.134.234.234}\\
3 & 4 & \texttt{034.034.123.124} & 81 & 7 & \texttt{014.034.134.134.234.234.234}\\
4 & 4 & \texttt{023.023.123.123} & 82 & 7 & \texttt{013.023.023.123.123.123.123}\\
5 & 4 & \texttt{013.023.123.123} & 83 & 7 & \texttt{014.014.034.134.234.234.234}\\
6 & 4 & \texttt{012.012.012.012} & 84 & 8 & \texttt{038.058.138.168.258.268.478.478}\\
7 & 4 & \texttt{012.013.023.123} & 85 & 8 & \texttt{028.038.157.168.268.358.478.478}\\
8 & 6 & \texttt{016.056.136.246.246.356} & 86 & 8 & \texttt{017.036.127.237.467.467.567.567}\\
9 & 6 & \texttt{056.057.126.126.347.347} & 87 & 8 & \texttt{057.057.127.167.237.367.467.467}\\
10 & 6 & \texttt{036.036.156.156.245.245} & 88 & 8 & \texttt{056.056.125.156.236.356.456.456}\\
11 & 6 & \texttt{015.036.126.236.456.456} & 89 & 8 & \texttt{016.016.256.256.356.356.456.456}\\
12 & 6 & \texttt{014.015.245.245.345.345} & 90 & 8 & \texttt{067.067.145.147.267.267.357.357}\\
13 & 6 & \texttt{025.025.145.145.345.345} & 91 & 8 & \texttt{026.057.157.167.267.347.347.567}\\
14 & 6 & \texttt{034.035.156.156.246.246} & 92 & 8 & \texttt{037.067.127.147.267.357.456.567}\\
15 & 6 & \texttt{014.046.134.256.256.356} & 93 & 8 & \texttt{017.017.267.267.357.367.457.457}\\
16 & 6 & \texttt{034.034.134.134.234.234} & 94 & 8 & \texttt{057.067.157.167.247.247.357.367}\\
17 & 6 & \texttt{045.045.123.123.345.345} & 95 & 8 & \texttt{045.045.145.145.245.245.345.345}\\
18 & 6 & \texttt{035.035.145.145.234.234} & 96 & 8 & \texttt{016.024.156.246.356.356.456.456}\\
19 & 6 & \texttt{015.023.145.245.345.345} & 97 & 8 & \texttt{036.056.126.136.245.456.456.456}\\
20 & 6 & \texttt{014.015.235.245.345.345} & 98 & 8 & \texttt{035.036.146.146.256.256.456.456}\\
21 & 6 & \texttt{034.045.135.135.245.245} & 99 & 8 & \texttt{016.056.126.236.346.456.456.456}\\
22 & 6 & \texttt{015.015.235.245.345.345} & 100 & 8 & \texttt{046.046.146.156.256.256.346.356}\\
23 & 6 & \texttt{035.045.145.145.235.235} & 101 & 8 & \texttt{046.046.156.156.236.246.356.456}\\
24 & 6 & \texttt{034.045.145.156.236.236} & 102 & 8 & \texttt{026.026.145.156.356.356.456.456}\\
25 & 6 & \texttt{025.025.136.146.345.346} & 103 & 8 & \texttt{056.056.134.156.236.256.456.456}\\
26 & 6 & \texttt{034.034.123.124.234.234} & 104 & 8 & \texttt{046.056.136.156.236.256.456.456}\\
27 & 6 & \texttt{013.034.124.234.234.234} & 105 & 8 & \texttt{046.046.156.156.246.256.356.356}\\
28 & 6 & \texttt{014.014.234.234.234.234} & 106 & 8 & \texttt{037.057.147.156.247.257.367.467}\\
29 & 6 & \texttt{034.034.124.124.234.234} & 107 & 8 & \texttt{016.067.157.257.257.347.347.467}\\
30 & 6 & \texttt{034.034.124.134.234.234} & 108 & 8 & \texttt{046.047.137.147.257.257.367.567}\\
31 & 6 & \texttt{025.035.134.134.245.245} & 109 & 8 & \texttt{015.015.234.245.345.345.345.345}\\
32 & 6 & \texttt{012.035.134.245.245.345} & 110 & 8 & \texttt{045.045.134.135.235.245.345.345}\\
33 & 6 & \texttt{013.013.245.245.245.345} & 111 & 8 & \texttt{023.045.125.145.345.345.345.345}\\
34 & 6 & \texttt{025.034.124.145.235.345} & 112 & 8 & \texttt{035.045.145.145.235.235.345.345}\\
35 & 6 & \texttt{024.024.135.135.245.345} & 113 & 8 & \texttt{035.045.125.125.345.345.345.345}\\
36 & 6 & \texttt{024.035.124.145.235.345} & 114 & 8 & \texttt{034.045.145.145.235.245.345.345}\\
37 & 6 & \texttt{013.025.135.245.245.345} & 115 & 8 & \texttt{045.045.124.135.245.345.345.345}\\
38 & 6 & \texttt{024.035.145.145.235.235} & 116 & 8 & \texttt{045.045.135.135.245.245.345.345}\\
39 & 6 & \texttt{013.023.123.123.123.123} & 117 & 8 & \texttt{035.045.145.145.235.245.345.345}\\
40 & 6 & \texttt{023.023.123.123.123.123} & 118 & 8 & \texttt{035.045.145.145.245.245.345.345}\\
41 & 6 & \texttt{023.034.123.124.124.134} & 119 & 8 & \texttt{036.036.123.126.456.456.456.456}\\
42 & 6 & \texttt{034.034.123.124.124.234} & 120 & 8 & \texttt{016.016.234.246.356.356.456.456}\\
43 & 6 & \texttt{013.024.124.134.234.234} & 121 & 8 & \texttt{036.046.126.136.256.345.456.456}\\
44 & 6 & \texttt{024.034.123.124.134.234} & 122 & 8 & \texttt{034.046.136.136.256.256.456.456}\\
45 & 6 & \texttt{013.034.124.134.234.234} & 123 & 8 & \texttt{014.036.146.246.256.356.356.456}\\
46 & 6 & \texttt{023.024.134.134.134.234} & 124 & 8 & \texttt{016.056.123.256.346.346.456.456}\\
47 & 6 & \texttt{024.024.134.134.134.234} & 125 & 8 & \texttt{036.036.136.146.256.256.456.456}\\
48 & 6 & \texttt{024.034.124.134.134.234} & 126 & 8 & \texttt{026.026.146.146.356.356.356.456}\\
49 & 6 & \texttt{024.035.123.135.145.245} & 127 & 8 & \texttt{046.056.126.126.346.356.356.456}\\
50 & 6 & \texttt{012.012.012.012.012.012} & 128 & 8 & \texttt{046.056.156.156.236.236.346.456}\\
51 & 6 & \texttt{012.013.023.023.123.123} & 129 & 8 & \texttt{024.034.124.134.234.234.234.234}\\
52 & 6 & \texttt{013.013.023.023.123.123} & 130 & 8 & \texttt{014.034.124.234.234.234.234.234}\\
53 & 6 & \texttt{012.013.023.123.123.123} & 131 & 8 & \texttt{034.034.124.134.234.234.234.234}\\
54 & 6 & \texttt{013.023.023.123.123.123} & 132 & 8 & \texttt{034.034.134.134.234.234.234.234}\\
55 & 6 & \texttt{023.023.023.123.123.123} & 133 & 8 & \texttt{035.045.145.145.235.235.235.245}\\
56 & 6 & \texttt{013.034.034.124.124.234} & 134 & 8 & \texttt{025.025.145.145.235.235.345.345}\\
57 & 6 & \texttt{014.034.034.124.124.234} & 135 & 8 & \texttt{045.045.145.145.235.235.235.345}\\
58 & 7 & \texttt{036.036.127.167.257.457.457} & 136 & 8 & \texttt{035.045.125.125.245.345.345.345}\\
59 & 7 & \texttt{046.056.124.124.356.356.456} & 137 & 8 & \texttt{035.045.145.145.235.235.245.345}\\
60 & 7 & \texttt{014.056.145.256.256.346.356} & 138 & 8 & \texttt{015.035.145.235.245.245.345.345}\\
61 & 7 & \texttt{036.045.146.156.236.256.456} & 139 & 8 & \texttt{045.045.135.135.235.245.245.345}\\
62 & 7 & \texttt{056.056.146.156.234.256.346} & 140 & 8 & \texttt{015.015.245.245.245.345.345.345}\\
63 & 7 & \texttt{036.056.126.126.345.456.456} & 141 & 8 & \texttt{045.045.125.145.235.245.345.345}\\
64 & 7 & \texttt{015.034.135.245.245.345.345} & 142 & 8 & \texttt{025.035.145.145.245.245.345.345}\\
65 & 7 & \texttt{014.035.145.235.245.345.345} & 143 & 8 & \texttt{026.026.156.156.236.346.346.456}\\
66 & 7 & \texttt{034.045.135.135.245.245.345} & 144 & 8 & \texttt{016.026.146.246.256.346.356.356}\\
67 & 7 & \texttt{025.025.145.145.345.345.345} & 145 & 8 & \texttt{013.023.123.123.123.123.123.123}\\
68 & 7 & \texttt{035.045.145.145.235.245.345} & 146 & 8 & \texttt{023.023.123.123.123.123.123.123}\\
69 & 7 & \texttt{025.025.136.136.346.456.456} & 147 & 8 & \texttt{034.034.124.124.124.134.234.234}\\
70 & 7 & \texttt{024.056.136.136.236.456.456} & 148 & 8 & \texttt{014.014.124.134.234.234.234.234}\\
71 & 7 & \texttt{046.056.136.136.236.245.456} & 149 & 8 & \texttt{024.034.124.134.134.134.234.234}\\
72 & 7 & \texttt{024.034.134.134.234.234.234} & 150 & 8 & \texttt{024.024.134.134.134.134.234.234}\\
73 & 7 & \texttt{045.045.123.135.235.245.345} & 151 & 8 & \texttt{024.024.134.134.134.234.234.234}\\
74 & 7 & \texttt{025.045.123.125.345.345.345} & 152 & 8 & \texttt{024.034.124.134.134.234.234.234}\\
75 & 7 & \texttt{023.045.135.135.245.245.345} & 153 & 8 & \texttt{034.034.124.124.134.234.234.234}\\
76 & 7 & \texttt{025.045.135.135.245.245.345} & 154 & 9 & \texttt{037.067.147.147.267.267.357.567.567}\\
77 & 7 & \texttt{025.045.125.125.345.345.345} & 155 & 9 & \texttt{067.067.147.147.257.257.367.367.567}\\
78 & 7 & \texttt{024.034.124.134.134.234.234} & 156 & 9 & \texttt{056.056.156.156.256.256.346.346.456}\\
\bottomrule
\end{longtable}
\endgroup

\noindent\begin{minipage}{\linewidth}
For the parameter order specified in the proof, the following array lists
all $158$ base parameters in row order. The additional parameter is $t=1$.
All entries are least nonnegative residues modulo $101$.
\[
\begin{array}{rrrrrrrrrrrrrr}
21 & 51 & 3 & 22 & 15 & 73 & 69 & 89 & 64 & 94 & 24 & 41 & 33 & 38\\
35 & 7 & 64 & 90 & 29 & 81 & 6 & 45 & 63 & 96 & 37 & 21 & 26 & 72\\
5 & 28 & 54 & 64 & 12 & 66 & 74 & 32 & 58 & 44 & 43 & 72 & 75 & 83\\
83 & 23 & 69 & 26 & 44 & 95 & 65 & 33 & 94 & 78 & 77 & 12 & 22 & 70\\
83 & 21 & 35 & 94 & 18 & 10 & 35 & 59 & 36 & 4 & 89 & 35 & 33 & 80\\
34 & 82 & 2 & 79 & 56 & 65 & 20 & 71 & 17 & 90 & 33 & 63 & 90 & 81\\
19 & 92 & 48 & 50 & 62 & 89 & 20 & 39 & 32 & 79 & 45 & 28 & 65 & 18\\
9 & 74 & 42 & 96 & 67 & 74 & 53 & 3 & 98 & 74 & 64 & 87 & 19 & 16\\
95 & 36 & 57 & 23 & 91 & 2 & 11 & 21 & 3 & 70 & 22 & 39 & 2 & 10\\
78 & 58 & 84 & 21 & 88 & 73 & 44 & 42 & 44 & 81 & 94 & 50 & 44 & 44\\
10 & 58 & 57 & 46 & 65 & 40 & 17 & 25 & 66 & 94 & 78 & 27 & 29 & 37\\
18 & 77 & 67 & 71\\
\end{array}
\]
\end{minipage}

There are $155$ free ordinary coefficients $B_3,\ldots,B_8$, followed by
$\ell_1,\ell_2,\ell_3$. The remaining coefficient forms are defined by
the formulas in the proof. For an additional scalar check, the next
array gives $P_1,\ldots,P_{156}$ at this point, in row order, modulo $101$:
\[
\begin{array}{rrrrrrrrrrrrr}
6 & 81 & 28 & 95 & 1 & 49 & 17 & 50 & 11 & 62 & 58 & 13 & 32\\
53 & 68 & 46 & 39 & 71 & 54 & 48 & 71 & 92 & 55 & 45 & 97 & 95\\
18 & 57 & 46 & 15 & 42 & 18 & 82 & 79 & 22 & 69 & 99 & 62 & 1\\
19 & 35 & 74 & 92 & 73 & 28 & 20 & 35 & 6 & 60 & 19 & 89 & 10\\
11 & 96 & 12 & 3 & 89 & 4 & 8 & 71 & 81 & 23 & 7 & 64 & 91\\
0 & 48 & 54 & 44 & 34 & 17 & 51 & 99 & 87 & 16 & 75 & 59 & 19\\
92 & 95 & 45 & 37 & 82 & 74 & 88 & 85 & 70 & 29 & 78 & 76 & 89\\
77 & 37 & 69 & 83 & 58 & 31 & 7 & 23 & 62 & 99 & 61 & 25 & 18\\
14 & 52 & 16 & 58 & 80 & 100 & 91 & 4 & 28 & 85 & 33 & 100 & 53\\
79 & 63 & 66 & 14 & 44 & 70 & 74 & 71 & 78 & 40 & 79 & 58 & 76\\
59 & 78 & 60 & 11 & 40 & 84 & 91 & 94 & 94 & 83 & 85 & 90 & 10\\
99 & 28 & 79 & 76 & 7 & 22 & 83 & 31 & 30 & 27 & 35 & 10 & 30\\
\end{array}
\]
The $156$ Jacobian rows are obtained by differentiating the displayed
contractions. Their minor on zero-based parameter columns
$0,1,\ldots,153,155,158$, in that order, is $41$ modulo $101$.
The source derivative entries and the invariant derivative entries are
reconstructed from these data; they are not further input tables.

For the determinant slice, enumerate matrix coordinates by
$(k,i,j)\mapsto81k+9i+j$ for $0\leq k<3$ and $0\leq i,j<9$.
Order the conjugation rows first by $i$, then by $j$, omitting $(8,8)$;
then put the three translations in order; then order the mixing rows
first by their output matrix and then by their input matrix. The minor
$55$ uses these rows in their stated order and the following columns in
increasing order:
\[
\begin{array}{rrrrrrrrrrrr}
0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\
12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23\\
24 & 25 & 26 & 27 & 28 & 29 & 30 & 31 & 32 & 33 & 34 & 35\\
36 & 37 & 38 & 39 & 40 & 41 & 42 & 43 & 44 & 45 & 46 & 47\\
48 & 49 & 50 & 51 & 52 & 53 & 54 & 55 & 56 & 57 & 58 & 59\\
60 & 61 & 62 & 63 & 64 & 65 & 66 & 67 & 68 & 69 & 70 & 71\\
72 & 73 & 74 & 75 & 81 & 82 & 83 & 84 & 85 & 86 & 87 & 88\\
89 & 90 & 91 & 92 & 162 & 163 & 164 & 165\\
\end{array}
\]
The matrix point is defined by the integer recurrence in the proof. These
indices fix the sign and ordering of the minor without a convention about
row permutations during elimination.
\section{Literal highest flags for the rectangle-fifteen theorem}
\label{app-iii-app-rectangle-fifteen-flags}

The following list fixes every highest flag used in the proof. In a record
$(p,q;\nu_1,\nu_2,\nu_3)$, put $k=p+q$ and give letters
$v_0,\ldots,v_{k-1}$ the degrees $8^p9^q$. Each decimal word is read
one digit at a time. Its first $\binom{k}{3}$ digits are the exponents
of triple determinants, its next $\binom{k}{2}$ digits are the exponents
of brackets, and its last $k$ digits are singleton exponents. Edges
are in increasing lexicographic order; singleton indices are increasing.
Thus word lengths are respectively $3$, $7$, and $14$ for $k=2,3,4$.
Leading zeroes are retained. Every exponent is at most nine, so the
encoding is unambiguous. Within each record the words are in their
literal left-to-right order.

For $k=4$ the edge orders are
$012,013,023,123$ and $01,02,03,12,13,23$.
For $k=3$ they are $012$ and $01,02,12$; for $k=2$ the sole pair is $01$.
A triple exponent $t_{abc}$ means $[abc]^{t_{abc}}$, a pair exponent
$e_{ab}$ means $(v_{a,1}v_{b,2}-v_{a,2}v_{b,1})^{e_{ab}}$, and a
singleton exponent $s_a$ means $v_{a,1}^{s_a}$. Multiply these factors
and identify each degree-$j$ letter monomial $v^\alpha$ with
$C_{j,\alpha}$. The lowering and row orders are exactly those specified
in the proof and apply uniformly to every word in this appendix.
The list has $183$ records and $583$ flags: $14$, $146$, and $423$
flags in degrees two, three, and four, respectively.

\begingroup
\small
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt}
\newcommand{\RectangleFifteenFlagRecord}[4]{\noindent
\((#1,#2;#3)\):\quad{\ttfamily #4}\par}
\RectangleFifteenFlagRecord{2}{0}{8,8,0}{800}
\RectangleFifteenFlagRecord{2}{0}{10,6,0}{622}
\RectangleFifteenFlagRecord{2}{0}{12,4,0}{444}
\RectangleFifteenFlagRecord{2}{0}{14,2,0}{266}
\RectangleFifteenFlagRecord{1}{1}{9,8,0}{801}
\RectangleFifteenFlagRecord{1}{1}{10,7,0}{712}
\RectangleFifteenFlagRecord{1}{1}{11,6,0}{623}
\RectangleFifteenFlagRecord{1}{1}{12,5,0}{534}
\RectangleFifteenFlagRecord{1}{1}{13,4,0}{445}
\RectangleFifteenFlagRecord{1}{1}{14,3,0}{356}
\RectangleFifteenFlagRecord{1}{1}{15,2,0}{267}
\RectangleFifteenFlagRecord{0}{2}{10,8,0}{811}
\RectangleFifteenFlagRecord{0}{2}{12,6,0}{633}
\RectangleFifteenFlagRecord{0}{2}{14,4,0}{455}
\RectangleFifteenFlagRecord{3}{0}{8,8,8}{8000000}
\RectangleFifteenFlagRecord{3}{0}{10,8,6}{6020020}
\RectangleFifteenFlagRecord{3}{0}{10,10,4}{4222000}
\RectangleFifteenFlagRecord{3}{0}{11,8,5}{5030030}
\RectangleFifteenFlagRecord{3}{0}{12,6,6}{6000222}
\RectangleFifteenFlagRecord{3}{0}{12,8,4}{4040040}
\RectangleFifteenFlagRecord{3}{0}{12,9,3}{3231021}
\RectangleFifteenFlagRecord{3}{0}{12,10,2}{2242020}
\RectangleFifteenFlagRecord{3}{0}{12,12,0}{0444000}
\RectangleFifteenFlagRecord{3}{0}{13,7,4}{4120132}
\RectangleFifteenFlagRecord{3}{0}{13,8,3}{3050050}
\RectangleFifteenFlagRecord{3}{0}{13,10,1}{1252030}
\RectangleFifteenFlagRecord{3}{0}{14,6,4}{4020242}
\RectangleFifteenFlagRecord{3}{0}{14,8,2}{2060060 2240042}
\RectangleFifteenFlagRecord{3}{0}{14,9,1}{1251041}
\RectangleFifteenFlagRecord{3}{0}{14,10,0}{0262040}
\RectangleFifteenFlagRecord{3}{0}{15,6,3}{3030252}
\RectangleFifteenFlagRecord{3}{0}{15,7,2}{2140152}
\RectangleFifteenFlagRecord{3}{0}{15,8,1}{1070070}
\RectangleFifteenFlagRecord{3}{0}{15,9,0}{0261051}
\RectangleFifteenFlagRecord{2}{1}{9,8,8}{8000001}
\RectangleFifteenFlagRecord{2}{1}{10,8,7}{7010011}
\RectangleFifteenFlagRecord{2}{1}{10,9,6}{6021010}
\RectangleFifteenFlagRecord{2}{1}{10,10,5}{5122000}
\RectangleFifteenFlagRecord{2}{1}{11,8,6}{6020021 6110012}
\RectangleFifteenFlagRecord{2}{1}{11,9,5}{5031020}
\RectangleFifteenFlagRecord{2}{1}{11,10,4}{4132010}
\RectangleFifteenFlagRecord{2}{1}{12,7,6}{6010122}
\RectangleFifteenFlagRecord{2}{1}{12,8,5}{5030031 5120022}
\RectangleFifteenFlagRecord{2}{1}{12,9,4}{4041030 4131021}
\RectangleFifteenFlagRecord{2}{1}{12,10,3}{3142020 3232011}
\RectangleFifteenFlagRecord{2}{1}{12,11,2}{2243010}
\RectangleFifteenFlagRecord{2}{1}{12,12,1}{1344000}
\RectangleFifteenFlagRecord{2}{1}{13,6,6}{6000223}
\RectangleFifteenFlagRecord{2}{1}{13,7,5}{5020132}
\RectangleFifteenFlagRecord{2}{1}{13,8,4}{4040041 4130032 4220023}
\RectangleFifteenFlagRecord{2}{1}{13,9,3}{3051040 3141031}
\RectangleFifteenFlagRecord{2}{1}{13,10,2}{2152030 2242021}
\RectangleFifteenFlagRecord{2}{1}{13,11,1}{1253020}
\RectangleFifteenFlagRecord{2}{1}{13,12,0}{0354010}
\RectangleFifteenFlagRecord{2}{1}{14,6,5}{5010233}
\RectangleFifteenFlagRecord{2}{1}{14,7,4}{4030142 4120133}
\RectangleFifteenFlagRecord{2}{1}{14,8,3}{3050051 3140042 3230033}
\RectangleFifteenFlagRecord{2}{1}{14,9,2}{2061050 2151041 2241032}
\RectangleFifteenFlagRecord{2}{1}{14,10,1}{1162040 1252031 1342022}
\RectangleFifteenFlagRecord{2}{1}{14,11,0}{0263030 0353021}
\RectangleFifteenFlagRecord{2}{1}{15,6,4}{4020243 4110234}
\RectangleFifteenFlagRecord{2}{1}{15,7,3}{3040152 3130143}
\RectangleFifteenFlagRecord{2}{1}{15,8,2}{2060061 2150052 2240043 2330034}
\RectangleFifteenFlagRecord{2}{1}{15,9,1}{1071060 1161051 1251042}
\RectangleFifteenFlagRecord{2}{1}{15,10,0}{0172050 0262041 0352032}
\RectangleFifteenFlagRecord{1}{2}{10,8,8}{8000011}
\RectangleFifteenFlagRecord{1}{2}{10,9,7}{7011010}
\RectangleFifteenFlagRecord{1}{2}{10,10,6}{6112000}
\RectangleFifteenFlagRecord{1}{2}{11,8,7}{7010021}
\RectangleFifteenFlagRecord{1}{2}{11,9,6}{6021020}
\RectangleFifteenFlagRecord{1}{2}{11,10,5}{5122010}
\RectangleFifteenFlagRecord{1}{2}{12,8,6}{6020031 6110022}
\RectangleFifteenFlagRecord{1}{2}{12,9,5}{5031030 5121021}
\RectangleFifteenFlagRecord{1}{2}{12,10,4}{4132020 4222011}
\RectangleFifteenFlagRecord{1}{2}{12,11,3}{3233010}
\RectangleFifteenFlagRecord{1}{2}{12,12,2}{2334000}
\RectangleFifteenFlagRecord{1}{2}{13,7,6}{6010132}
\RectangleFifteenFlagRecord{1}{2}{13,8,5}{5030041 5120032}
\RectangleFifteenFlagRecord{1}{2}{13,9,4}{4041040 4131031}
\RectangleFifteenFlagRecord{1}{2}{13,10,3}{3142030 3232021}
\RectangleFifteenFlagRecord{1}{2}{13,11,2}{2243020}
\RectangleFifteenFlagRecord{1}{2}{13,12,1}{1344010}
\RectangleFifteenFlagRecord{1}{2}{14,6,6}{6000233}
\RectangleFifteenFlagRecord{1}{2}{14,7,5}{5020142}
\RectangleFifteenFlagRecord{1}{2}{14,8,4}{4040051 4130042 4220033}
\RectangleFifteenFlagRecord{1}{2}{14,9,3}{3051050 3141041 3231032}
\RectangleFifteenFlagRecord{1}{2}{14,10,2}{2152040 2242031 2332022}
\RectangleFifteenFlagRecord{1}{2}{14,11,1}{1253030 1343021}
\RectangleFifteenFlagRecord{1}{2}{14,12,0}{0354020 0444011}
\RectangleFifteenFlagRecord{1}{2}{15,6,5}{5010243}
\RectangleFifteenFlagRecord{1}{2}{15,7,4}{4030152 4120143}
\RectangleFifteenFlagRecord{1}{2}{15,8,3}{3050061 3140052 3230043}
\RectangleFifteenFlagRecord{1}{2}{15,9,2}{2061060 2151051 2241042}
\RectangleFifteenFlagRecord{1}{2}{15,10,1}{1162050 1252041 1342032}
\RectangleFifteenFlagRecord{1}{2}{15,11,0}{0263040 0353031}
\RectangleFifteenFlagRecord{0}{3}{10,10,7}{7111000}
\RectangleFifteenFlagRecord{0}{3}{11,8,8}{8000111}
\RectangleFifteenFlagRecord{0}{3}{12,9,6}{6120021}
\RectangleFifteenFlagRecord{0}{3}{12,10,5}{5131020}
\RectangleFifteenFlagRecord{0}{3}{12,12,3}{3333000}
\RectangleFifteenFlagRecord{0}{3}{13,8,6}{6020131}
\RectangleFifteenFlagRecord{0}{3}{13,10,4}{4141030}
\RectangleFifteenFlagRecord{0}{3}{14,8,5}{5030141}
\RectangleFifteenFlagRecord{0}{3}{14,9,4}{4140041}
\RectangleFifteenFlagRecord{0}{3}{14,10,3}{3151040}
\RectangleFifteenFlagRecord{0}{3}{14,11,2}{2342021}
\RectangleFifteenFlagRecord{0}{3}{14,12,1}{1353020}
\RectangleFifteenFlagRecord{0}{3}{15,6,6}{6000333}
\RectangleFifteenFlagRecord{0}{3}{15,8,4}{4040151}
\RectangleFifteenFlagRecord{0}{3}{15,9,3}{3150051}
\RectangleFifteenFlagRecord{0}{3}{15,10,2}{2161050}
\RectangleFifteenFlagRecord{0}{3}{15,12,0}{0363030}
\RectangleFifteenFlagRecord{4}{0}{12,10,10}{22420000000200}
\RectangleFifteenFlagRecord{4}{0}{12,12,8}{04400004000000 23300002110000}
\RectangleFifteenFlagRecord{4}{0}{13,10,9}{22410000100210}
\RectangleFifteenFlagRecord{4}{0}{13,11,8}{03500003000200}
\RectangleFifteenFlagRecord{4}{0}{13,12,7}{03400103100100 13300102200010}
\RectangleFifteenFlagRecord{4}{0}{14,10,8}{02600002000400 03500002000310 04400002000220 22400000200220}
\RectangleFifteenFlagRecord{4}{0}{14,11,7}{02500102100300 03400102100210}
\RectangleFifteenFlagRecord{4}{0}{14,12,6}{02400202200200 03300202200110 03300203100101 04200203100011}
\RectangleFifteenFlagRecord{4}{0}{14,13,5}{02300302300100 03200303200001}
\RectangleFifteenFlagRecord{4}{0}{14,14,4}{02200402400000 03100402310000}
\RectangleFifteenFlagRecord{4}{0}{15,9,8}{02600001000510 03500001000420}
\RectangleFifteenFlagRecord{4}{0}{15,10,7}{01600101100500 02500101100410 03400101100320 12400100200320}
\RectangleFifteenFlagRecord{4}{0}{15,11,6}{01500201200400 02400201200310 03300202100211 04200202100121}
\RectangleFifteenFlagRecord{4}{0}{15,12,5}{01400301300300 02300301300210 02300302200201 03200302200111}
\RectangleFifteenFlagRecord{4}{0}{15,13,4}{01300401400200 02200402300101}
\RectangleFifteenFlagRecord{4}{0}{15,14,3}{01200501500100 02100502400001}
\RectangleFifteenFlagRecord{3}{1}{12,11,10}{13420001000100}
\RectangleFifteenFlagRecord{3}{1}{12,12,9}{04410003000000 13410002100000 23310001110000}
\RectangleFifteenFlagRecord{3}{1}{13,10,10}{12520000000300 13420000000210 23320000000111}
\RectangleFifteenFlagRecord{3}{1}{13,11,9}{03510002000200 13410001100110 13410002000101}
\RectangleFifteenFlagRecord{3}{1}{13,12,8}{03500003100100 04400003100010 12500002200100 13400002200010 13400003100001 22400001300010}
\RectangleFifteenFlagRecord{3}{1}{13,13,7}{03400103200000 04300103110000 05200103020000}
\RectangleFifteenFlagRecord{3}{1}{14,10,9}{02610001000400 03510001000310 04410001000220 12510000100310 13410000100220 13410001000211}
\RectangleFifteenFlagRecord{3}{1}{14,11,8}{02600002100300 03500002100210 03500003000201 04400002100120 11600001200300 12500001200210 13400001200120 13400002100111 13400003000102 23300001200021}
\RectangleFifteenFlagRecord{3}{1}{14,12,7}{02500102200200 03400102200110 03400103100101 04300102200020 04300103100011 04300104000002 05200102110020 05200103010011 06100102020020 12400101300110 13300101300020}
\RectangleFifteenFlagRecord{3}{1}{14,13,6}{02400202300100 03300202300010 03300203200001 04200202210010 04200203110001 05100203020001 11400201400100 15000201130010}
\RectangleFifteenFlagRecord{3}{1}{14,14,5}{02300302400000 03200302310000 04100302220000 05000302130000 11300301500000}
\RectangleFifteenFlagRecord{3}{1}{15,9,9}{02160000005010 12150000004011 22140000003012}
\RectangleFifteenFlagRecord{3}{1}{15,10,8}{00261000105000 00171010005000 12050000025000 00262000004001 10251000104001 10161010004001 22040000024001 10252000003002 00352000003101 20241000103002 00441000103200 32030000023002 14030000023020 20242000002003}
\RectangleFifteenFlagRecord{3}{1}{15,11,7}{12041000034000 11051010024000 10061020014000 02051100024000 00252100103001 00162110003001 00252011003001 22031000033001 21041010023001 13031000033010 03041100023010 23020000133010 00253100002002 00343001002002}
\RectangleFifteenFlagRecord{3}{1}{15,12,6}{12032000043000 11042010033000 10052020023000 02042100033000 01052110023000 00062120013000 22021000143000 21031010133000 32010000243000 22022000042001 21032010032001 20042020022001 13022000042010 12032100032001 11042110022001 10052120012001 03032100032010}
\RectangleFifteenFlagRecord{3}{1}{15,13,5}{12023000052000 11033010042000 10043020032000 02033100042000 01043110032000 00053120022000 22012000152000 21022010142000 20032020132000 32001000252000 22013000051001 20033020031001}
\RectangleFifteenFlagRecord{3}{1}{15,14,4}{12014000061000 11024010051000 10034020041000 02024100051000 01034110041000 00044120031000 22003000161000 21013010151000 20023020141000}
\RectangleFifteenFlagRecord{3}{1}{15,15,3}{12005000070000 10205000250000 01025110050000 20104010250000}
\RectangleFifteenFlagRecord{2}{2}{12,12,10}{13420002000000 22420001100000 23320001010000}
\RectangleFifteenFlagRecord{2}{2}{13,11,10}{12520001000200 13420001000110 14320001000020}
\RectangleFifteenFlagRecord{2}{2}{13,12,9}{03510003000100 04410003000010 12510002100100 13410002100010 13410003000001 14310002010010}
\RectangleFifteenFlagRecord{2}{2}{13,13,8}{03500004100000 04400004010000 12500003200000}
\RectangleFifteenFlagRecord{2}{2}{14,10,10}{11620000000400 12520000000310 13420000000220 14320000000130 15220000000040 22420000000211}
\RectangleFifteenFlagRecord{2}{2}{14,11,9}{02610002000300 03510002000210 04410002000120 05310002000030 12510001100210 12510002000201 13410001100120 13410002000111 14310001100030}
\RectangleFifteenFlagRecord{2}{2}{14,12,8}{02600003100200 03500003100110 03500004000101 04400003100020 04400004000011 05300003010020 11600002200200 12500002200110 12500003100101 13400002200020 13400003100011 13400004000002 14300002110020 14300003010011 15200002020020 22400002200011}
\RectangleFifteenFlagRecord{2}{2}{14,13,7}{02500103200100 03400103200010 03400104100001 04300103110010 04300104010001 05200103020010 11500102300100 12400102300010 13300102210010 14200103020001 30400100500010}
\RectangleFifteenFlagRecord{2}{2}{14,14,6}{02400203300000 03300203210000 04200203120000 05100203030000 11400202400000 20400201500000 21300201410000 24000201140000 30300200510000}
\RectangleFifteenFlagRecord{2}{2}{15,10,9}{10170010005000 20160010004001 11160100004001 30150010003002 21150100003002 21150010003011 40140010002003 31140100002003 31140010002012 50130010001004 41130100001004 60210000100005}
\RectangleFifteenFlagRecord{2}{2}{15,11,8}{10070120004000 20060120003001 20060030003010 11060210003001 30050120002002 30050030002011 21050210002002 21050120002011 21050030002020 40040120001003 40040030001012 31040210001003 31040120001012 31040030001021 62000000030004 60200000210004 53000000030013 51020110010004 51200000210013}
\RectangleFifteenFlagRecord{2}{2}{15,12,7}{10060220103000 10060131003000 20050220102001 20050131002001 20050130102010 20050041002010 11050310102001 30040220101002 30040131001002 30040130101011 30040041001011 30040040101020 21040310101002 21040221001002 21040220101011 52001000040003 43001000040012 60100010220003 51100100220003 51100010220012 42010200120003 40030220100003}
\RectangleFifteenFlagRecord{2}{2}{15,13,6}{10050320202000 10050142002000 20040320201001 20040230201010 20040142001001 20040052001010 11040410201001 11040320201010 42002000050002 60000020230002 51000110230002 51000020230011 42000200230002 42000110230011 42000020230020 40200200410002 40200110410011 40200020410020}
\RectangleFifteenFlagRecord{2}{2}{15,14,5}{10040420301000 10040153001000 32003000060001 50001020240001 41001110240001 41001020240010 32001200240001 32001110240010 40100210420001 40100120420010 31100300420001 31100210420010 22010400320001 20030420300001}
\RectangleFifteenFlagRecord{2}{2}{15,15,4}{40002020250000 31002110250000 40000220430000 31000310430000 20200400610000}
\RectangleFifteenFlagRecord{1}{3}{12,12,11}{23330001000000}
\RectangleFifteenFlagRecord{1}{3}{13,12,10}{13420002000100 22420001100100 23320001100010}
\RectangleFifteenFlagRecord{1}{3}{13,13,9}{13410003100000}
\RectangleFifteenFlagRecord{1}{3}{14,11,10}{12520001000300 13420001000210 22420000100210 23320000100120}
\RectangleFifteenFlagRecord{1}{3}{14,12,9}{03510003000200 04410003000110 12510002100200 13410002100110 13410003000101 22410001200110 23310001200020 23310002100011}
\RectangleFifteenFlagRecord{1}{3}{14,13,8}{03500004100100 04400004100010 12500003200100 13400003200010 13400004100001 22400002300010 23300002210010}
\RectangleFifteenFlagRecord{1}{3}{14,14,7}{03400104200000 04300104110000 05200104020000 12400103300000 13300103210000}
\RectangleFifteenFlagRecord{1}{3}{15,10,10}{61120000000005 52120000000014 43120000000023 42220000000113 33220000000122}
\RectangleFifteenFlagRecord{1}{3}{15,11,9}{62010000020004 53010000020013 52110000020103 52110001010004 43110000020112 43110001010013 42210000020202 33210001010112}
\RectangleFifteenFlagRecord{1}{3}{15,12,8}{62000000130003 61100000220003 53000000040102 53000001030003 52100000130102 52100001120003 44000000040111 43100000040201 43100001030102 43100002020003 42200000130201 42200001120102 33200000040300 33200002020102}
\RectangleFifteenFlagRecord{1}{3}{15,13,7}{52001000140002 51101000230002 50201000320002 43001000050101 43001001040002 42101000140101 42101001130002 41201000230101 40301000320101 33101000050200 32201001130101}
\RectangleFifteenFlagRecord{1}{3}{15,14,6}{42002000150001 41102000240001 40202000330001 33002000060100 32102000150100 32102001140001 31202000240100 31202001230001 30302000330100 22202001140100}
\RectangleFifteenFlagRecord{1}{3}{15,15,5}{32003000160000 31103000250000 30203000340000 22103001150000}
\RectangleFifteenFlagRecord{0}{4}{12,12,12}{33330000000000}
\RectangleFifteenFlagRecord{0}{4}{14,12,10}{13510002000200 14410002000110}
\RectangleFifteenFlagRecord{0}{4}{14,13,9}{14400003100010}
\RectangleFifteenFlagRecord{0}{4}{14,14,8}{04400104100000 05300104010000}
\RectangleFifteenFlagRecord{0}{4}{15,11,10}{13510001000310}
\RectangleFifteenFlagRecord{0}{4}{15,12,9}{12600002100300 13500002100210 14400002100120}
\RectangleFifteenFlagRecord{0}{4}{15,13,8}{03500103100200 04400104000101}
\RectangleFifteenFlagRecord{0}{4}{15,14,7}{03400203200100 04300204100001}
\RectangleFifteenFlagRecord{0}{4}{15,15,6}{04200303210000}
\endgroup
\section{The complete seventh-form-degree image minors}
\label{app-iii-app-seventh-image-minors}
The following table contains every label in the Pieri reduction.
The finite matrices, point generator, and tensor normalization are defined
in Section~\ref{sec-iii-sec-seventh-form-degree-method}.
\begingroup\scriptsize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}lrrr@{\qquad}lrrr@{}}
\caption{Complete image minors for the $140$ seventh-form-degree components.}\label{tab-iii-tab-seventh-gate-minors}\\
\toprule $\lambda$&$m$&$p$&$\Delta$&$\lambda$&$m$&$p$&$\Delta$\\\midrule\endfirsthead
\toprule $\lambda$&$m$&$p$&$\Delta$&$\lambda$&$m$&$p$&$\Delta$\\\midrule\endhead
$(19,12,7,4)$&268&107&81&$(24,6,6,6)$&11&107&102\\
$(19,12,8,3)$&272&107&73&$(24,7,6,5)$&27&107&63\\
$(19,12,9,2)$&202&107&32&$(24,8,6,4)$&88&107&65\\
$(19,12,10,1)$&105&107&34&$(24,9,6,3)$&127&107&102\\
$(19,13,6,4)$&229&107&30&$(24,10,5,3)$&122&107&83\\
$(19,13,7,3)$&270&107&16&$(24,10,6,2)$&171&107&74\\
$(19,13,8,2)$&243&107&88&$(24,11,4,3)$&100&107&96\\
$(19,13,9,1)$&143&107&49&$(24,11,6,1)$&135&107&28\\
$(19,14,5,4)$&141&107&98&$(24,12,3,3)$&39&107&17\\
$(19,14,6,3)$&226&107&66&$(24,12,4,2)$&140&107&87\\
$(19,14,7,2)$&232&107&14&$(24,12,5,1)$&123&107&53\\
$(19,14,8,1)$&158&107&4&$(24,12,6,0)$&90&107&58\\
$(19,15,4,4)$&63&107&46&$(24,13,4,1)$&105&107&66\\
$(19,15,5,3)$&144&107&4&$(25,6,6,5)$&11&107&11\\
$(19,15,6,2)$&184&107&68&$(25,7,5,5)$&9&107&82\\
$(19,15,7,1)$&139&107&62&$(25,7,6,4)$&42&107&83\\
$(19,16,4,3)$&78&107&83&$(25,8,5,4)$&53&107&82\\
$(19,16,5,2)$&121&107&24&$(25,8,6,3)$&82&107&43\\
$(19,16,6,1)$&107&107&97&$(25,9,5,3)$&87&107&12\\
$(19,17,4,2)$&64&107&32&$(25,9,6,2)$&118&107&62\\
$(19,17,5,1)$&65&107&45&$(25,10,4,3)$&83&107&20\\
$(19,18,4,1)$&33&107&19&$(25,10,5,2)$&127&107&10\\
$(20,12,6,4)$&245&107&28&$(25,10,6,1)$&109&107&55\\
$(20,12,7,3)$&272&107&68&$(25,11,3,3)$&35&107&75\\
$(20,12,8,2)$&255&107&98&$(25,11,5,1)$&105&107&68\\
$(20,12,9,1)$&139&107&27&$(25,11,6,0)$&72&107&6\\
$(20,13,5,4)$&156&107&55&$(25,12,4,1)$&96&107&96\\
$(20,13,6,3)$&251&107&54&$(26,6,5,5)$&2&107&60\\
$(20,13,7,2)$&253&107&105&$(26,6,6,4)$&20&107&19\\
$(20,13,8,1)$&173&107&72&$(26,7,5,4)$&26&107&29\\
$(20,14,4,4)$&87&107&77&$(26,7,6,3)$&41&107&103\\
$(20,14,5,3)$&172&107&30&$(26,8,5,3)$&56&107&28\\
$(20,14,6,2)$&236&107&71&$(26,8,6,2)$&82&107&77\\
$(20,14,7,1)$&168&107&85&$(26,9,4,3)$&60&107&2\\
$(20,15,4,3)$&104&107&33&$(26,9,5,2)$&89&107&95\\
$(20,15,5,2)$&162&107&18&$(26,9,6,1)$&76&107&59\\
$(20,15,6,1)$&143&107&30&$(26,10,3,3)$&25&107&62\\
$(20,16,4,2)$&109&107&25&$(26,10,5,1)$&84&107&26\\
$(20,16,5,1)$&99&107&46&$(26,10,6,0)$&63&107&71\\
$(20,17,4,1)$&62&107&57&$(27,6,5,4)$&12&107&72\\
$(21,12,5,4)$&155&107&8&$(27,6,6,3)$&18&107&12\\
$(21,12,6,3)$&250&107&85&$(27,7,5,3)$&30&107&50\\
$(21,12,7,2)$&252&107&96&$(27,7,6,2)$&40&107&33\\
$(21,12,8,1)$&167&107&14&$(27,8,4,3)$&41&107&91\\
$(21,13,4,4)$&86&107&78&$(27,8,5,2)$&62&107&4\\
$(21,13,5,3)$&186&107&38&$(27,8,6,1)$&50&107&88\\
$(21,13,6,2)$&242&107&69&$(27,9,3,3)$&20&107&95\\
$(21,13,7,1)$&178&107&30&$(27,9,5,1)$&59&107&9\\
$(21,14,4,3)$&119&107&48&$(27,9,6,0)$&44&107&93\\
$(21,14,5,2)$&189&107&79&$(28,5,5,4)$&1&107&84\\
$(21,14,6,1)$&165&107&61&$(28,6,5,3)$&13&107&53\\
$(21,15,4,2)$&128&107&36&$(28,6,6,2)$&20&107&104\\
$(21,15,5,1)$&123&107&93&$(28,7,4,3)$&25&107&55\\
$(21,16,4,1)$&86&107&34&$(28,7,5,2)$&32&107&75\\
$(22,12,4,4)$&91&107&45&$(28,7,6,1)$&26&107&87\\
$(22,12,5,3)$&175&107&48&$(28,8,3,3)$&11&107&49\\
$(22,12,6,2)$&242&107&43&$(28,8,5,1)$&39&107&30\\
$(22,12,7,1)$&168&107&44&$(28,8,6,0)$&33&107&89\\
$(22,13,4,3)$&124&107&100&$(29,5,5,3)$&2&107&105\\
$(22,13,5,2)$&191&107&89&$(29,6,4,3)$&14&107&18\\
$(22,13,6,1)$&169&107&94&$(29,6,5,2)$&17&107&64\\
$(22,14,4,2)$&149&107&39&$(29,6,6,1)$&11&107&3\\
$(22,14,5,1)$&135&107&93&$(29,7,3,3)$&7&107&23\\
$(22,15,4,1)$&100&107&80&$(29,7,5,1)$&22&107&3\\
$(23,12,4,3)$&117&107&42&$(29,7,6,0)$&16&107&3\\
$(23,12,5,2)$&183&107&51&$(30,5,5,2)$&3&107&20\\
$(23,12,6,1)$&159&107&63&$(30,6,3,3)$&3&107&53\\
$(23,13,4,2)$&143&107&66&$(30,6,5,1)$&10&107&88\\
$(23,13,5,1)$&136&107&80&$(30,6,6,0)$&11&107&19\\
$(23,14,4,1)$&107&107&65&$(31,5,5,1)$&2&107&17\\
\bottomrule\end{longtable}\endgroup

\section{Complete deterministic sixth-map kernel verification}
\label{app-iii-app-exact-sixth-verifier}

The \emph{Exact Sixth Canonical Kernel} in the
\href{\workbenchurl}{workbench} is reproduced below in full. It constructs
its integer matrix and vector from the definitions in
Section~\ref{sec-iii-sec-exact-sixth-kernel}, then checks the fixed minor, every
integer image coordinate, the three raising equations, and the nonzero
sextic evaluation. The optional finite-field library only accelerates
Gaussian elimination; the standard-library elimination is included.

\begin{lstlisting}[language=Python,basicstyle=\ttfamily\footnotesize,
columns=fullflexible,keepspaces=true,breaklines=true,
showstringspaces=false,frame=single,rulecolor=\color{black!25},
numbers=left,numberstyle=\tiny\color{black!50},numbersep=6pt,
xleftmargin=12pt,framexleftmargin=9pt,tabsize=4]

"""Complete deterministic certificate for the four-variable h_(6,6) kernel.
No stored matrix, vector, random seed, or external data are read.
The only optional dependency is python-flint, used to accelerate modular
linear algebra. Pass --pure-python for the standard-library fallback.
"""
import json
import math
import sys
from collections import Counter, defaultdict
from functools import lru_cache
from itertools import product

MU = (25, 5, 5, 1)
P = 1000003
J = 1141                         # Zero-based basis index.
SCALE = 1296000
SPECIAL = (0, 0, 0, 2, 11, 96)


def decode(c):
    t = (c % 8, (c // 8) % 8, c // 64)
    return (6 - sum(t),) + t


def encode(a):
    return a[1] + 8*a[2] + 64*a[3]


def complete_basis():
    tails = MU[1:]
    types = sorted((a + 8*b + 64*c, (a, b, c))
                   for a, b, c in product(*(range(t+1) for t in tails))
                   if 0 < a+b+c <= 6)
    result = []

    def visit(rem, start, chosen):
        if not any(rem):
            result.append(tuple(sorted((0,)*(6-len(chosen)) + chosen)))
            return
        if len(chosen) == 6:
            return
        for k in range(start, len(types)):
            code, t = types[k]
            if all(t[i] <= rem[i] for i in range(3)):
                visit(tuple(rem[i]-t[i] for i in range(3)),
                      k, chosen+(code,))

    visit(tails, 0, ())
    result.sort()
    assert len(result) == 1145 and len(set(result)) == 1145
    return result


@lru_cache(None)
def allocations(n, bounds):
    return tuple(d for d in product(*(range(min(n,b)+1) for b in bounds))
                 if sum(d) == n)


@lru_cache(maxsize=100000)
def step(state, row_code):
    groups = list(Counter(state).items())
    out = defaultdict(int)

    def visit(k, rem, cols, multiplicity):
        if k == len(groups):
            assert not any(rem)
            out[tuple(sorted(cols))] += multiplicity
            return
        c, m = groups[k]
        for d in allocations(m, rem):
            newcols = []
            for increment, count in zip((0, 1, 8, 64), d):
                newcols.extend([c+increment]*count)
            factor = math.factorial(m)
            factor //= math.prod(math.factorial(x) for x in d)
            visit(k+1, tuple(r-x for r, x in zip(rem, d)),
                  cols+newcols, multiplicity*factor)

    visit(0, decode(row_code), [], 1)
    return tuple(out.items())


def column(source):
    states = {(0,)*6: 1}
    for code in source:
        if code == 0:           # An all-x1 row leaves every tail unchanged.
            continue
        nxt = defaultdict(int)
        for state, multiplicity in states.items():
            for target, count in step(state, code):
                nxt[target] += multiplicity*count
        states = nxt
    return states


def normalizer(source):
    return math.prod(math.factorial(6) //
                     math.prod(math.factorial(x) for x in decode(c))
                     for c in source)


def solve_standard_library(matrix, rhs):
    """Return determinant and solution over F_P by exact elimination."""
    n = len(matrix)
    a = [[x % P for x in row] + [b % P]
         for row, b in zip(matrix, rhs)]
    determinant = 1
    for k in range(n):
        pivot = next(i for i in range(k, n) if a[i][k])
        if pivot != k:
            a[k], a[pivot] = a[pivot], a[k]
            determinant = -determinant
        d = a[k][k]
        determinant = determinant*d % P
        inverse = pow(d, -1, P)
        a[k][k:] = [x*inverse % P for x in a[k][k:]]
        for i in range(k+1, n):
            q = a[i][k]
            if q:
                a[i][k:] = [(x-q*y) % P
                           for x, y in zip(a[i][k:], a[k][k:])]
    z = [0]*n
    for i in range(n-1, -1, -1):
        z[i] = (a[i][n] - sum(a[i][k]*z[k]
                             for k in range(i+1, n))) % P
    return determinant % P, z


def modular_solve(matrix, rhs):
    if '--pure-python' not in sys.argv:
        try:
            from flint import nmod_mat
        except ImportError:
            pass
        else:
            m = nmod_mat([[x % P for x in row] for row in matrix], P)
            b = nmod_mat([[x % P] for x in rhs], P)
            solution = m.solve(b)
            return int(m.det()), [int(solution[i,0])
                                  for i in range(len(rhs))]
    return solve_standard_library(matrix, rhs)


def construct_and_verify():
    assert all(P % d for d in range(2, math.isqrt(P)+1))
    basis = complete_basis()
    index = {a: i for i, a in enumerate(basis)}
    n = len(basis)
    cols = []
    D = []
    for a in basis:
        image = column(a)
        c = [0]*n
        for b, count in image.items():
            c[index[b]] = count
        d = normalizer(a)
        assert sum(c) == d
        cols.append(c)
        D.append(d)
    keep = [i for i in range(n) if i != J]
    minor = [[cols[c][r] for c in keep] for r in keep]
    rhs = [-cols[J][r] for r in keep]
    determinant, z = modular_solve(minor, rhs)
    assert determinant == 44700
    v = [0]*n
    v[J] = 1
    for i, a in zip(keep, z):
        v[i] = a if a <= P//2 else a-P
    # The modular solution only proposes v. These integer checks prove it.
    assert any(v) and max(map(abs, v)) == 480
    assert sum(x != 0 for x in v) == 582
    assert all(sum(cols[j][i]*v[j] for j in range(n) if v[j]) == 0
               for i in range(n))
    assert all(v[i]*D[i] % SCALE == 0 for i in range(n))
    w = [v[i]*D[i]//SCALE for i in range(n)]
    assert max(map(abs, w)) == 180 and math.gcd(*w) == 1
    raising = [defaultdict(int) for _ in range(3)]
    for a, coefficient in zip(basis, w):
        if not coefficient:
            continue
        rows = [decode(c) for c in a]
        assert tuple(sum(r[k] for r in rows) for k in range(4)) == MU
        for k in range(3):
            for j, row in enumerate(rows):
                if row[k+1]:
                    changed = list(row)
                    changed[k] += 1
                    changed[k+1] -= 1
                    target = [encode(r) for i, r in enumerate(rows) if i != j]
                    target.append(encode(changed))
                    raising[k][tuple(sorted(target))] += coefficient*row[k+1]
    assert all(not any(r.values()) for r in raising)
    assert v[index[SPECIAL]] == 48 and w[index[SPECIAL]] == 1
    support_F0 = {0, 2, 11, 96}
    value = sum(coefficient * math.prod(
        math.prod(math.factorial(x) for x in decode(c)) for c in a)
        for a, coefficient in zip(basis, w) if set(a) <= support_F0)
    assert value == 5159780352000
    result = {'weight': MU, 'basis_size': n, 'prime': P,
              'deleted_zero_based_row_and_column': J,
              'minor_determinant_mod_prime': determinant,
              'integer_image_nonzero_coordinates': 0,
              'kernel_support': sum(x != 0 for x in v),
              'raising_images_zero': True,
              'Phi_at_F0': value,
              'weight_block_nullity_over_Q': 1}
    print(json.dumps(result, indent=2))
    return basis, v, w


if __name__ == '__main__':
    construct_and_verify()
\end{lstlisting}


\begin{thebibliography}{99}

\bibitem[Alper et al.(2017)]{ABV2017}
Alper, J., Bogart, T., \& Velasco, M. (2017).
A lower bound for the determinantal complexity of a hypersurface.
\emph{Foundations of Computational Mathematics, 17}(3), 829--836.
\url{https://doi.org/10.1007/s10208-015-9300-x}.

\bibitem[Beauville(2000)]{Beauville}
Beauville, A. (2000). Determinantal hypersurfaces.
\emph{Michigan Mathematical Journal, 48}, 39--64.
\href{https://doi.org/10.1307/mmj/1030132707}{doi:10.1307/mmj/1030132707}.

\bibitem[Benoist(2012)]{Benoist2012}
Benoist, O. (2012). Degr\'es d'homog\'en\'eit\'e de l'ensemble des intersections compl\`etes singuli\`eres.
\emph{Annales de l'Institut Fourier, 62}(3), 1189--1214.
\url{https://doi.org/10.5802/aif.2720}.

\bibitem[Bernardi et al.(2026)]{BernardiJelisiejewReigFite2026}
Bernardi, A., Jelisiejew, J., \& Reig Fit\'e, O. (2026).
\emph{Hankel and multiplication tensor completions for cactus rank}.
arXiv:2606.30600v2.
\url{https://arxiv.org/abs/2606.30600v2}.

\bibitem[Boralevi et al.(2025)]{BCMV2025}
Boralevi, A., Carlini, E., Micha{\l}ek, M., \& Ventura, E. (2025).
On the codimension of permanental varieties.
\emph{Advances in Mathematics, 461}, Article 110079.
\url{https://doi.org/10.1016/j.aim.2024.110079}.

\bibitem[Brachat et al.(2010)]{BrachatComonMourrainTsigaridas2010}
Brachat, J., Comon, P., Mourrain, B., \& Tsigaridas, E. P. (2010).
Symmetric tensor decomposition.
\emph{Linear Algebra and its Applications, 433}(11--12), 1851--1872.
\url{https://doi.org/10.1016/j.laa.2010.06.046}.
Author version: \url{https://arxiv.org/abs/0901.3706v2}.

\bibitem[Brualdi and Schneider(1983)]{BrualdiSchneider1983}
Brualdi, R. A., \& Schneider, H. (1983).
Determinantal identities: Gauss, Schur, Cauchy, Sylvester, Kronecker,
Jacobi, Binet, Laplace, Muir, and Cayley.
\emph{Linear Algebra and its Applications, 52--53}, 769--791.
\url{https://doi.org/10.1016/0024-3795(83)80049-4}.

\bibitem[Buchsbaum and Eisenbud(1977)]{BE1977}
Buchsbaum, D.~A., \& Eisenbud, D. (1977).
Algebra structures for finite free resolutions, and some structure
theorems for ideals of codimension 3.
\emph{American Journal of Mathematics, 99}(3), 447--485.
\url{https://doi.org/10.2307/2373926}.

\bibitem[Bump and Gamburd(2006)]{BumpGamburd2006}
Bump, D., \& Gamburd, A. (2006).
On the averages of characteristic polynomials from classical groups.
\emph{Communications in Mathematical Physics, 265}(1), 227--274.
\url{https://doi.org/10.1007/s00220-006-1503-1}.

\bibitem[B\"urgisser et~al.(2019)]{BIP}
B\"urgisser, P., Ikenmeyer, C., \& Panova, G. (2019).
No occurrence obstructions in geometric complexity theory.
\emph{Journal of the American Mathematical Society, 32}(1), 163--193.
\url{https://doi.org/10.1090/jams/908}.
Author version: \url{https://arxiv.org/abs/1604.06431}.

\bibitem[Chardin(1989)]{Chardin1989}
Chardin, M. (1989). Une majoration de la fonction de Hilbert et ses cons\'equences pour l'interpolation alg\'ebrique.
\emph{Bulletin de la Soci\'et\'e Math\'ematique de France, 117}(3), 305--318.
\url{https://doi.org/10.24033/bsmf.2124}.

\bibitem[Cheung et~al.(2015)]{CIM2015}
Cheung, M.-W., Ikenmeyer, C., \& Mkrtchyan, S. (2015).
\emph{Symmetrizing tableaux and the 5th case of the Foulkes conjecture}
(arXiv:1509.03944v1). arXiv.
\href{https://arxiv.org/abs/1509.03944v1}{https://arxiv.org/abs/1509.03944v1}.

\bibitem[Derksen(2001)]{Derksen2001}
Derksen, H. (2001). Polynomial bounds for rings of invariants.
\emph{Proceedings of the American Mathematical Society, 129}(4), 955--963.
\url{https://doi.org/10.1090/S0002-9939-00-05698-7}.

\bibitem[D\"orfler et~al.(2019)]{DIP}
D\"orfler, J., Ikenmeyer, C., \& Panova, G. (2019).
On geometric complexity theory: Multiplicity obstructions are stronger than occurrence obstructions.
In \emph{46th International Colloquium on Automata, Languages, and Programming (ICALP 2019)}, LIPIcs, 132, 51:1--51:14.
\url{https://doi.org/10.4230/LIPIcs.ICALP.2019.51}.
Journal version: \emph{SIAM Journal on Applied Algebra and Geometry, 4}(2), 354--376 (2020),
\url{https://doi.org/10.1137/19M1287638}. Theorem locators refer to the conference version.

\bibitem[Efremenko et al.(2018)]{ELSW2018}
Efremenko, K., Landsberg, J.~M., Schenck, H., \& Weyman, J. (2018).
On minimal free resolutions of sub-permanents and other ideals arising in complexity theory.
\emph{Journal of Algebra, 503}, 8--20.
\url{https://doi.org/10.1016/j.jalgebra.2018.01.021}.
Source version used: \url{https://arxiv.org/abs/1504.05171v3}.

\bibitem[Eisenbud(1988)]{Eisenbud1988}
Eisenbud, D. (1988). Linear sections of determinantal varieties.
\emph{American Journal of Mathematics, 110}(3), 541--575.
\url{https://doi.org/10.2307/2374622}.

\bibitem[Gesmundo and Landsberg(2019)]{GesmundoLandsberg2019}
Gesmundo, F., \& Landsberg, J. M. (2019).
Explicit polynomial sequences with maximal spaces of partial derivatives
and a question of K. Mulmuley.
\emph{Theory of Computing, 15}(3), 1--24.
\href{https://doi.org/10.4086/toc.2019.v015a003}{doi:10.4086/toc.2019.v015a003}.

\bibitem[Grenet(2012)]{Grenet}
Grenet, B. (2012, May 25).
\emph{An upper bound for the permanent versus determinant problem}.
Author manuscript, unnumbered theorem, p.~3.
\url{https://www-verimag.imag.fr/~grenetb/publis/Gre11.pdf}.

\bibitem[Haas and Ikenmeyer(2021)]{HaasIkenmeyer2021}
Haas, L. J., \& Ikenmeyer, C. (2021).
\emph{Young flattenings in the Schur module basis}
(arXiv:2104.02363v1).
\href{https://arxiv.org/abs/2104.02363v1}{arXiv:2104.02363v1}.
Published in \emph{Varieties, Polyhedra, Computation}, pp.~455--475,
EMS Press (2025),
\href{https://doi.org/10.4171/ECR/22/15}{doi:10.4171/ECR/22/15}.

\bibitem[Ikenmeyer(2015)]{Ikenmeyer2015}
Ikenmeyer, C. (2015). \emph{On McKay's propagation theorem for the
Foulkes conjecture} (arXiv:1509.04957v1). arXiv.
\href{https://arxiv.org/abs/1509.04957v1}{https://arxiv.org/abs/1509.04957v1}.

\bibitem[Ikenmeyer and Kandasamy(2020)]{IK}
Ikenmeyer, C., \& Kandasamy, U. (2020).
Implementing geometric complexity theory: on the separation of orbit closures via symmetries.
In \emph{Proceedings of the 52nd Annual ACM Symposium on Theory of Computing} (pp.~713--726).
Author version: \url{https://arxiv.org/abs/1911.03990}.

\bibitem[Isaev(2017)]{Isaev2017}
Isaev, A. (2017). On the image of the associated form morphism.
\emph{Saitama Mathematical Journal, 31}, 89--101.
\url{https://www.rimath.saitama-u.ac.jp/research/pdf/smj31-5.pdf}.

\bibitem[Kadish and Landsberg(2014)]{KL}
Kadish, H., \& Landsberg, J. M. (2014).
Padded polynomials, their cousins, and geometric complexity theory.
\emph{Communications in Algebra, 42}(5), 2171--2180.
\href{https://doi.org/10.1080/00927872.2012.758268}{doi:10.1080/\allowbreak00927872.2012.758268}.
Author version: \href{https://arxiv.org/abs/1204.4693v1}{arXiv:1204.4693v1}.

\bibitem[Landsberg(2015)]{LandsbergSurvey}
Landsberg, J.~M. (2015). Geometric complexity theory: An introduction for geometers.
\emph{Annali dell'Universit\`a di Ferrara, 61}, 65--117.
Author version: \url{https://arxiv.org/abs/1305.7387v3}.

\bibitem[Landsberg et~al.(2013)]{LMR}
Landsberg, J.~M., Manivel, L., \& Ressayre, N. (2013).
Hypersurfaces with degenerate duals and the geometric complexity theory program.
\emph{Commentarii Mathematici Helvetici, 88}(2), 469--484.
\url{https://doi.org/10.4171/CMH/292}.

\bibitem[Leal et~al.(2024)]{LLV2024}
Leal, M., Lozano Huerta, C., \& Vite, M. (2024).
The Noether--Lefschetz locus of surfaces in $\mathbb P^3$ formed by determinantal surfaces.
\emph{Mathematische Nachrichten, 297}(12), 4671--4688.
\url{https://doi.org/10.1002/mana.202400132}.
Author version: \url{https://arxiv.org/abs/2303.09028v3}.

\bibitem[Losev(2006)]{Losev}
Losev, I. V. (2006). \emph{The Kempf--Ness theorem and invariant theory}.
\href{https://arxiv.org/abs/math/0605756}{arXiv:math/0605756}.

\bibitem[Luna(1973)]{Luna1973}
Luna, D. (1973). Slices \'etales.
\emph{M\'emoires de la Soci\'et\'e Math\'ematique de France, 33}, 81--105.
\url{https://doi.org/10.24033/msmf.110}.

\bibitem[Maulik and Pandharipande(2012)]{MP2012}
Maulik, D., \& Pandharipande, R. (2012).
\emph{Gromov--Witten theory and Noether--Lefschetz theory}
(arXiv:0705.1653v3). arXiv.
\href{https://arxiv.org/abs/0705.1653v3}{https://arxiv.org/abs/0705.1653v3}.

\bibitem[Mignon and Ressayre(2004)]{MR}
Mignon, T., \& Ressayre, N. (2004).
A quadratic bound for the determinant and permanent problem.
\emph{International Mathematics Research Notices, 2004}(79), 4241--4253.
\url{https://doi.org/10.1155/S1073792804142566}.
Author version, July 20, 2004, Proposition~3.1, p.~8, and Theorem~2, p.~10.

\bibitem[Molev(2006)]{Molev2006}
Molev, A. I. (2006). Gelfand--Tsetlin bases for classical Lie algebras.
In M. Hazewinkel (Ed.), \emph{Handbook of Algebra} (Vol.~4, pp.~109--170).
Elsevier. Author version:
\href{https://arxiv.org/abs/math/0211289v2}{arXiv:math/0211289v2}.

\bibitem[Movasati(2016)]{Movasati2016}
Movasati, H. (2016).
\emph{Gauss--Manin connection in disguise: Noether--Lefschetz and Hodge loci}
(arXiv:1411.1766v2). arXiv.
\href{https://arxiv.org/abs/1411.1766v2}{https://arxiv.org/abs/1411.1766v2}.

\bibitem[Muir(1905)]{Muir}
Muir, T. (1905).
The Hessian of a general determinant.
\emph{Transactions of the Royal Society of Edinburgh, 40}(1), 203--207.
\url{https://doi.org/10.1017/S008045680003427X}.

\bibitem[Mukai(2003)]{Mukai}
Mukai, S. (2003). \emph{An introduction to invariants and moduli}.
Cambridge University Press.

\bibitem[Mulmuley and Sohoni(2008)]{MS2}
Mulmuley, K. D., \& Sohoni, M. (2008).
Geometric complexity theory II: Towards explicit obstructions for embeddings
among class varieties. \emph{SIAM Journal on Computing, 38}(3), 1175--1206.
\href{https://doi.org/10.1137/080718115}{doi:10.1137/080718115}.
Author version: \href{https://arxiv.org/abs/cs/0612134}{arXiv:cs/0612134}.

\bibitem[Mumford(1977)]{Mumford1977}
Mumford, D. (1977).
Stability of projective varieties.
\emph{L'Enseignement Math\'ematique, 23}, 39--110.
\href{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1977a--StabilityLecturesIHES-Swiss.pdf}{Author's original article.}

\bibitem[OpenAI(2026a)]{OpenAI2026Border}
OpenAI. (2026a, September 24). \emph{A cubic lower bound for border determinantal complexity of the permanent} [Preprint].
\url{https://github.com/openai/math/tree/main/preprints/A-cubic-lower-bound-for-border-determinantal-complexity-of-the-permanent-September-24-2026}.

\bibitem[OpenAI(2026b)]{OpenAI2026Sixth}
OpenAI. (2026b, September 25). \emph{Foulkes' conjecture for the sixth symmetric power} [Preprint].
\url{https://github.com/openai/math/tree/main/preprints/Foulkes-Conjecture-for-the-Sixth-Symmetric-Power-September-25-2026}.

\bibitem[OpenAI(2026c)]{OpenAI2026Foulkes}
OpenAI. (2026c, September 25). \emph{Quadratic stabilization of the canonical Foulkes--Howe map} [Preprint].
\url{https://github.com/openai/math/tree/main/preprints/Quadratic-Stabilization-of-the-Canonical-Foulkes-Howe-Map-September-25-2026}.

\bibitem[Pak and Panova(2013)]{PP}
Pak, I., \& Panova, G. (2013).
Strict unimodality of $q$-binomial coefficients.
\emph{Comptes Rendus Math\'ematique, 351}(11--12), 415--418.
\url{https://doi.org/10.1016/j.crma.2013.06.008}.
Lemma~3, p.~2 of the author version:
\url{https://www.math.ucla.edu/~pak/papers/StrictCR.pdf}.

\bibitem[Procesi(1976)]{Procesi1976}
Procesi, C. (1976). The invariant theory of $n\times n$ matrices.
\emph{Advances in Mathematics, 19}(3), 306--381.
\url{https://doi.org/10.1016/0001-8708(76)90027-X}.

\bibitem[Reichstein and Vistoli(2017)]{RV}
Reichstein, Z., \& Vistoli, A. (2017).
On the dimension of the locus of determinantal hypersurfaces.
\emph{Canadian Mathematical Bulletin, 60}(3), 613--630.
\href{https://doi.org/10.4153/CMB-2016-070-8}{doi:10.4153/CMB-2016-070-8}.

\bibitem[Sheshadri(2026)]{Sheshadri2026}
Sheshadri, K. (2026). \emph{Determinant boundaries and gaps in
determinantal complexity} (arXiv:2611.03554v1).
\href{https://arxiv.org/abs/2611.03554v1}{arXiv:2611.03554v1}.

\bibitem[Simis and Vasconcelos(1981)]{SV1981}
Simis, A., \& Vasconcelos, W.~V. (1981).
The syzygies of the conormal module.
\emph{American Journal of Mathematics, 103}(2), 203--224.
\url{https://doi.org/10.2307/2374214}.

\bibitem[The Stacks Project Authors(2026)]{StacksProject}
The Stacks Project Authors. (2026). \emph{The Stacks Project}.
Proposition 10.102.9 (Tag 00N1), Lemma 10.106.6 (Tag 00NT),
Lemma 31.13.15 (Tag 0B3N), Lemma 33.20.4(2) (Tag 0B2L), Lemmas 47.13.1 and 47.13.10
(Tags 0A70 and 0BZH), Lemma 47.16.4 (Tag 0A7Q), and
Lemma 57.11.2 (Tag 0G02).
\href{https://stacks.math.columbia.edu/tag/00N1}{https://stacks.math.columbia.edu/tag/00N1};
\href{https://stacks.math.columbia.edu/tag/00NT}{Tag 00NT};
\href{https://stacks.math.columbia.edu/tag/0B3N}{Tag 0B3N};
\href{https://stacks.math.columbia.edu/tag/0B2L}{Tag 0B2L};
\href{https://stacks.math.columbia.edu/tag/0A70}{Tag 0A70};
\href{https://stacks.math.columbia.edu/tag/0BZH}{Tag 0BZH};
\href{https://stacks.math.columbia.edu/tag/0A7Q}{Tag 0A7Q};
\href{https://stacks.math.columbia.edu/tag/0G02}{Tag 0G02}.

\bibitem[Xie(2026)]{Xie2026}
Xie, Y. (2026). \emph{Dimensions of permanental varieties in arbitrary size}
[Preprint, version~1]. arXiv.
\url{https://arxiv.org/abs/2609.27320v1}.

\end{thebibliography}
\end{document}